\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,longtable,array,microtype}
\usepackage[hidelinks,hypertexnames=false,bookmarksnumbered,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Periodic mixed-mode billiards and sharp two-term Weyl laws for three-dimensional elasticity},
 pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\theoremstyle{plain}
\newtheorem*{highlemma}{Lemma H}
\newtheorem*{quadlemma}{Lemma Q}
\newtheorem*{ranklemma}{Lemma R}
\newtheorem*{nestedlemma}{Lemma N}
\allowdisplaybreaks[2]
\newsavebox{\formulabox}
\newcommand{\fitformula}[2]{%
  \sbox{\formulabox}{$\displaystyle #2$}%
  \ifdim\wd\formulabox>#1\linewidth
    \resizebox{#1\linewidth}{!}{\usebox{\formulabox}}%
  \else\usebox{\formulabox}\fi}
\title{Periodic mixed-mode billiards and sharp two-term Weyl laws for three-dimensional elasticity}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle
\begin{abstract}
In a bounded open subset of \(\mathbb R^3\) with smooth boundary, the regular billiard return for every finite cyclic word of positive slownesses differs from the identity at some finite Taylor order at each fixed point. The Gaussian curvature may vanish on a set of positive area or to infinite order at a contact. The fixed set lies in a countable union of smooth hypersurfaces in the four-dimensional section and hence has measure zero.
We use this nullity to prove sharp two-term Weyl laws for the constant isotropic Lam\'e system.
At unit density, with \(\mu>0\) and \(3\lambda+2\mu>0\), localized wave packets give a remainder \(o(R^2)\) in counting eigenvalues at most \(R^2\) under zero displacement or zero traction on the entire boundary. Neither convexity nor connectedness of the boundary is required. Static half-space solutions determine the surface coefficients, including the Rayleigh contribution for zero traction.
A billiard return agreeing with the identity to all orders would yield an algebraic itinerary whose positive optical action determines an orientation of the initial line. We show that the field recording the itinerary cannot contain the required square root. For a fixed number of flights the least uniform order bound is computable independently of the wall and the slownesses.
\end{abstract}

\part{The results and the optical obstruction}
\section{Regular returns and the elastic counting problem}\label{sec:INTRO}
In a ball, four flights alternating between two slownesses can close for a whole hypersurface of initial conditions. Can the regular periodic rays of a single prescribed word fill a set of positive measure?

On a smooth wall the Gaussian curvature may vanish on a set of positive area, for instance on a plane patch. An argument restricted to contacts of nonzero curvature would then omit a set of initial data that need not be null. Even at a single contact the curvature may vanish to every order.

We use the optical action, to which every flight contributes positively. If the return agreed with the identity to all orders, the action would determine an orientation of the initial line. We reduce such a return to an algebraic itinerary and show that the field recording it cannot contain the square root needed to choose this orientation.

Let \(\Omega\subset\mathbb R^3\) be bounded and open with \(C^\infty\) boundary \(Y\) and outward unit normal \(\nu\). A ray leaves \(y\in Y\) with momentum \(p\), \(|p|=n>0\), and follows the open chord to its first subsequent contact. Its direction is \(p/n\) and its travel time on a chord of length \(\ell\) is \(n\ell\). At each contact the ray conserves the tangential component \(\eta\) of its momentum. For prescribed outgoing slowness \(n'\), the incident and departing normal components are
\[
   \sqrt{n^2-|\eta|^2},\qquad -\sqrt{(n')^2-|\eta|^2}.
\]
A word prescribes the successive slownesses. Regularity requires both radicands to be strictly positive at every selected contact. We treat thresholds for unselected branches separately. On the based section a return restores the point, the tangential momentum and the sheet. The canonical measure on this section is \(dy\,d\eta\) on \(T^*Y\).

\begin{theorem}[Regular periodic rays]\label{thm:geometry}
For any word \(n_0,\ldots,n_m=n_0\), \(m\ge1\), of positive slownesses, let \(B\) be the return map on a regular chart. At each fixed point the Taylor series of \(B-\mathrm{id}\) has a nonzero term of finite positive order. The regular fixed set lies in a countable union of smooth hypersurfaces in the four-dimensional section. In particular it has section measure zero.
\end{theorem}

The equal-slowness case includes ordinary specular reflection. In elasticity a ray may change sheets repeatedly before returning to its initial sheet. Since the two shear polarizations travel on the same sheet, two slownesses suffice to describe the geometry, although the amplitudes still require a matrix calculation.

At unit density, with constant Lam\'e parameters \(\mu>0\) and \(3\lambda+2\mu>0\), the stress and the elastic operator are
\[
 \begin{aligned}
 \sigma(u)&=2\mu\,\operatorname{sym}\nabla u+\lambda(\operatorname{div}u)I,\\
 Lu&=-\operatorname{div}\sigma(u)
    =-\mu\Delta u-(\lambda+\mu)\nabla\operatorname{div}u .
 \end{aligned}
\]
We denote by \(L_{\mathcal B}\) the realization with one of the two boundary conditions
\[
 \begin{array}{lll}
 D & u=0 &\text{on all of }\partial\Omega,\\
 F & \sigma(u)\nu=0 &\text{on all of }\partial\Omega .
 \end{array}
\]
Here \emph{mixed mode} refers to conversion between compressional and shear rays. We consider no spatial junction between clamped and free boundary conditions. The slownesses, speeds and squared slowness ratio are
\[
 n_P=(\lambda+2\mu)^{-1/2},\qquad n_S=\mu^{-1/2},\qquad
 c_j=1/n_j,\qquad g=n_P^2/n_S^2\in(0,3/4).
\]
The counting function \(N_{\mathcal B}(R)=\#\{k:\lambda_k(L_{\mathcal B})\le R^2\}\) counts multiplicities and includes the free rigid motions.

\begin{theorem}[Sharp two-term Weyl laws]\label{thm:weyl}
For each \(\mathcal B\in\{D,F\}\), as \(R\to+\infty\),
\begin{equation}\label{eq:weyl}
 N_{\mathcal B}(R)=
 \frac{|\Omega|}{6\pi^2}(n_P^3+2n_S^3)R^3
 +|Y|b_{\mathcal B}R^2+o(R^2),
\end{equation}
where
\begin{equation}\label{eq:coeff}
 b_D=-\frac{2g^2+g+3}{16\pi\mu(1+g)},\qquad
 b_F=\frac{2g^2-3g+3}{16\pi\mu(1-g)} .
\end{equation}
Neither convexity nor connectedness of the boundary is required. The conclusion holds throughout the stated range of the Lam\'e parameters.
\end{theorem}

Each component of \(\Omega\) contributes three translations and three infinitesimal rotations under \(F\). Indeed the energy vanishes precisely for zero symmetric gradient, which by differentiation makes the displacement affine with skew linear part on each component. Hence the multiplicity at zero is \(6b_0(\Omega)=O(1)\).

We return to the four flights in the ball. They attain the dimension bound in Theorem~\ref{thm:geometry} even with mode conversion. In the unit ball the vector \(y\times p\) is conserved along a chord and across each jump. For \(h=|y\times p|>0\) the motion is planar, and a chord of slowness \(n\) advances the radius through \(2\arccos(h/n)\) in the positive sense about this vector. Thus the four flights of slownesses \(a,b,a,b\) close when
\[
 h=\frac{ab}{\sqrt{a^2+b^2}},\qquad
 \arccos(h/a)+\arccos(h/b)=\pi/2 .
\]
Here \(0<h<\min(a,b)\), and the final direction is determined by the radius, the conserved vector and the inward sign. Since \(h=|\eta|\), these regular fixed points form a smooth hypersurface. The total angle has strictly negative derivative in \(h\), so the return defect has order one there.

\subsection{The curvature hypothesis and the scope of the result}\label{sec:context}
The ball illustrates the distinction between the size of a family of periodic rays and the order of contact of the return map with the identity. Our question concerns the latter at each regular periodic ray, including rays with one or more contacts on flat pieces of the wall.

For ordinary Euclidean reflection, Callis~\cite[Conjecture~3]{Callis} attributes the infinite-order periodicity conjecture to Safarov and Vassiliev. Peng and Wu~\cite[Theorems~A--B]{PWscalar} already prove the equal-slowness specialization of Theorem~\ref{thm:geometry} for smooth Euclidean billiards in every dimension \(d\ge2\). The optical-action argument for changing slowness also has precedents. Wu and Peng~\cite[Theorems~A--C]{WPoptics} treat restricted algebraic, polyhedral and concentric itineraries. Peng and Wu~\cite[Theorem~A]{PWelastic} give unconditional weighted elastic laws for noncircular algebraic domains, balls and concentric spherical shells. On general smooth domains their weighted and almost-everywhere interior laws are conditional on nullity of the regular periodic rays. We verify this hypothesis in dimension three and give a direct proof of the weighted trace formula in Corollary~\ref{cor:weighted}.

The closest result is Wu and Peng~\cite[Theorem~E]{WPmulti}. Under \(K\ne0\) almost everywhere on the wall, with \(K\) denoting Gaussian curvature, it gives regular-word nullity and both three-dimensional laws \eqref{eq:weyl}--\eqref{eq:coeff}. That class already includes nonconvex analytic cavities. Its orientation argument allows arbitrary positive flight slownesses and yields finite-order nonidentity where every marked formal Gaussian curvature is nonzero.

We remove the curvature hypothesis in dimension three. For every prescribed positive word the obstruction occurs at finite order at every regular fixed point. Pointwise finiteness suffices for the measure argument, but for a fixed number of flights a terminating jet test also gives the least uniform bound (Corollary~\ref{cor:jetbound}).

We retain the earlier argument of differentiating the optical action and testing the resulting orientation character. To allow curvature that vanishes to infinite order, we reconstruct the exterior wall from unrestricted jets and compare two folds in a joint local ring. The ensuing algebraic problem requires an induction over contacts that allows both changes on formal planes and transport through ruled walls.

\subsection{Conditional asymptotics and surface terms}\label{sec:history}
Ivrii~\cite{Ivrii} proved a conditional two-term law for the scalar Laplace--Beltrami problem assuming periodic-billiard nullity. For regularly elliptic, formally self-adjoint semibounded systems with constant characteristic multiplicities, Vasil'ev~\cite[Theorems~1.2 and~6.1]{V84} allows mode switching. The conditional two-term law requires exclusions for absolute periodicity and for dead ends, including finite-time accumulation of reflections.

For isotropic Hamiltonians Vasil'ev~\cite[Theorem~2]{V86} verifies the exclusions when each tangent hyperplane lies locally on the domain side. This nonpositive-curvature hypothesis does not cover arbitrary smooth cavities. Safarov~\cite[Theorem~1.1 and Example~6.3]{Safarov} treats returning trajectories, including plane elasticity on a hemisphere. For the periodic rays the pointwise conclusion of Theorem~\ref{thm:geometry} gives more than the required measure estimate. Dead ends require a separate argument, given in \S\ref{sec:NULLITY:2}.

The physical calculation of surface terms goes back to Dupuis, Mazo and Onsager~\cite{DMO}. Safarov and Vassiliev~\cite[\S6.3, (6.3.2)]{SV} record both three-dimensional elastic coefficients and explain the Rayleigh contribution under \(c_l/c_t>\sqrt2\), equivalently \(g<1/2\). For the general coefficients, odd dimensions and their history see Capoferri, Friedlander, Levitin and Vassiliev~\cite[Fact~1.5, Theorems~1.8 and~1.10, Remark~1.11(ii)]{CFLV}. Our \(b_D,b_F\) have the \(\mu^{-1}\) scaling of their Theorem~1.8, whereas the odd-dimensional display prints \(\mu\) in place of \(\mu^{-1}\) for \(d=3\).

Part~VI gives a self-contained derivation over \(0<g<3/4\), including \(g=1/2\). Wave packets give the sharp remainder, after which static half-space lifts identify the coefficients. Since the last collar uses the entire spectral projector, the free surface spectrum is already included.

\subsection{How the proofs fit together}\label{sec:route}
How much of a ray can we recover from its unoriented line? The action argument below shows that a formal return would recover the missing sign. To rule this out we first have to pass from arbitrary Taylor graphs to algebraic incidences (Part~II). Even then, adjoining one intersection after another can turn a nonsquare into a square. In Part~III we keep track of the classes that become squares by computing two kernels in a single induction. The induction depends on local tests for incidence, matching and transfer, proved in Part~IV.

In particular the polynomial-integral classification needed in \S\ref{sec:DUAL} is the case of Glutsyuk~\cite[Theorem~1.25]{Glutsyuk} for an irreducible nonlinear curve distinct from the absolute and generating a rationally integrable angular billiard. The absolute may be a smooth conic or a pair of distinct lines. We give the local argument for the arcs used here. The classes left by the local tests must satisfy norm equations. Part~V treats these equations, including the correction forced by one exceptional angular exchange. The dependency table in \S\ref{sec:INDUCTION:2} separates the comparisons at a fixed length from those on shorter words.

A reader interested in the spectral argument can pass directly from the measure conclusion to Part~VI. Comparing with free propagation only up to the first contact costs the same order on every dyadic shell near the boundary. We obtain a summable estimate by following suitable rays for longer times. Only once the sharp limit is known to exist do we use the heat trace to identify its value.

\clearpage
\tableofcontents
\clearpage
\section{Lines, action and orientation}\label{sec:ACTION}
An unoriented line gives the ratios of the momentum components. Recovering the momentum itself at a prescribed slowness requires a square root. We shall extract it from the action by comparing its nonzero physical value with its expression in the common scale of the ratios.

We use \(Q(X)=X\cdot X\) also over \(\mathbb C\), extending the dot product bilinearly. At each slot we use the real Taylor graph in fixed orthonormal coordinates. We call it algebraic if a nonzero polynomial vanishes on it formally. Its kernel in \(\mathbb C[X_1,X_2,X_3]\) is then a height-one prime, since two graph coordinates are independent. An irreducible generator is unique up to a scalar and can be chosen real by conjugation. Different slots may use the same wall. We take the actual germ at the selected mark.

\subsection{The action of an interval}\label{sec:ACTION:1}

Let \(p_i\) be the momentum on flight \(i\), with \(p_i^2=N_i=n_i^2>0\), from \(X_i\) to \(X_{i+1}\). The jump \(p_i-p_{i-1}\) is normal to the wall. For the physical row the two normal components have opposite signs. A transverse hit, followed by a strict choice of the outgoing root, is locally invertible on line coordinates by reverse incidence.

Thus any flight line supplies four independent coordinates, even as formal power series. Each position is a submersion, so the graph derivatives at an algebraic slot agree in the formal fraction field with those from the irreducible polynomial at its generic point. In particular the normal has nonzero square there by reality. These assertions concern that field, even if a polynomial is singular at the center of expansion.

At a periodic state with all Taylor derivatives of the return equal to those of the identity, the physical impulse
\[
A=\sum_i(p_{i-1}-p_i)\cdot X_i
         =\sum_i n_i|X_{i+1}-X_i|
\]
is a \textbf{positive real constant} in this field. In fact the \(dX_i\) terms vanish by tangential continuity, and the \(dp_i\) terms telescope since each displacement is parallel to \(p_i\) and \(p_i\cdot dp_i=0\). The constant field of the four formal partial derivatives is \(\mathbb C\), as one sees in an iterated Laurent field. Positivity uses the real central physical lengths only.

To separate the scale from the incidence data on a finite algebraic arc, choose a nonzero component \(p_*\) of an initial momentum, using complex coordinates if convenient. The initial line, all marked positions and all momenta divided by \(p_*\) generate a field \(E\) finite over the rational four-variable initial line field. At each incidence one adjoins a root of the line-section polynomial and a root of the normal equation of degree at most two. With \(v=p_{\mathrm{initial}}/p_*\) put \(s=v^2\), so \(p_*^2=N_{\mathrm{initial}}/s\). The property that \(s\) is square in \(E\) is independent of the choice of component or of flight, since the ratio of the two direction squares is a constant times a square in \(E\).

For a linear interval use rational intercepts \(Y_0,Y_1\) of its bounding lines and write \(q\) for the terminal momentum. The same telescoping gives
\[
dA=Y_0\cdot dp_0-Y_1\cdot dq .
\]
Sliding an intercept leaves this formula unchanged by the shell equations.

We allow the exterior lines of the interval to be related by a fixed similarity
\[
(X,p)\longmapsto(kOX+c, Op/k),\qquad k>0,\ O^tO=I .
\]
The equality refers to affine lines with momenta. Positions representing them may slide freely. With \(q\) the terminal momentum, define the excess to be \(A+c\cdot q\). Its derivative vanishes by the endpoint formula above. At a formal periodic identity one takes \(k=1,O=I,c=0\). A cyclic itinerary has strictly positive excess, including the closing flight. We use the similarity version because a shorter interval between two matched positions can have this property without being a cycle in the cavity.

\begin{lemma}[Orientation lemma]\label{lem:Orientation}
Suppose a field of ratios contains the initial line, the terminal momentum in the common scale and the total \(A/p_*\). If the exterior similarity holds and its excess is a nonzero constant, this field contains a square root of \(s\).
\end{lemma}

\begin{proof}
Indeed, dividing \((A+c\cdot q)/p_*\) by the constant excess gives \(1/p_*\), which on multiplication by \(n_{\mathrm{initial}}\) yields the desired square root. Thus only the indicated observations need be retained. We shall distinguish the fully marked field described above from the smaller field of recorded data, in which some intermediate choices may be lost.
\end{proof}

\begin{corollary}[Deletion and complementary arcs]\label{cor:arcs}
One may omit a single contact in the orientation test on a physical cycle. Alternatively it suffices to exclude orientation separately on two complementary algebraic arcs.
\end{corollary}
\begin{proof}
If one contact of a putative cycle is omitted, its position is recovered by intersecting the final and initial lines. At a generic point these are nonparallel. Parallelism with the physical signs would require zero tangential momentum throughout a free section. The momentum ratios recover the omitted term of the impulse. This gives the same obstruction on the remaining arc.

For a second consequence, suppose two cuts divide the cycle into algebraic arcs and \(s\) is nonsquare on each marked arc separately. Retain both exterior lines with momenta in the common scale in a field \(B\) generated by these data. This is a subfield of each arc field by the formal identity. Use a component on the first bounding line as the common scale, rescaling by the known ratio if the other list starts on the second bounding line. The extensions of \(B\) are finite. For the unscaled impulse \(A_I\) of either arc \(I\), telescoping gives
\[
dA_I=Y_0\cdot dp_0-Y_1\cdot dp_1
\]
with \(Y_0,Y_1\) any rational intercepts of its bounding lines, \(p_0,p_1\) their momenta. Hence the differential has coefficients in \(B(\sqrt s)\). Normalized trace from \(E_I(\sqrt s)\) to that field commutes with the four initial derivatives by separability, so \(A_I\) differs from its normalized trace by a constant. Therefore
\[
A_I/p_*\in E_I\cap B(\sqrt s)=B
\]
by the nonsquareness assumption. Adding the two terms contradicts constancy and positivity of the action. The argument needs no nonsquareness assertion on a compositum.
\end{proof}

\subsection{Reduction at a smooth return}\label{sec:ACTION:2}

\begin{lemma}[Reduction lemma]\label{lem:Reduction}
A formal interval of transverse physical jumps with positive central flights and positive excess would give such an interval of algebraic germs on a free set of real lines.
\end{lemma}

The proof of Lemma~\ref{lem:Reduction} occupies Part~II. We first show that a dependence between two individually free markings identifies their entire differential fields. The point is to compare two conjugates that share a line, even when the original markings do not. A minimal dependence then isolates a block of contacts between two exterior marks. Squared normal changes add through the block. After cancellations its first fold acts on the incident line by one or two near reflections.

The main difficulty is to compare tangencies when the exterior marking and the first fold have dependent conormals. We reconstruct the exterior graph over the transverse locus even at infinite transcendence degree. We can then vary the initial height independently. On the resulting joint cover the switched discriminant must be a square, forcing an ordinary specular symmetry. Its algebraic reflection curves violate a transverse area identity in both normal ranks.

\subsection{Excluding the algebraic interval}\label{sec:ACTION:3}

\paragraph{Conventions for the field calculation.}
A mark records a particular intersection with a wall. A gap is a sequence of plane laws, possibly empty. At a nonlinear step we call the surface whose reflection or conversion is under study the acting surface, or actor. Its active space is the span of its normals. An observation on an end line may retain only the projection to that space. A probe tests the polynomial of intersection with a wall without selecting a root.

We write square classes additively when comparing products. Thus \([f]+[g]=[fg]\), and the zero class consists of squares. A prime means an irreducible divisor on the indicated model. An offset prime involves a line intercept even after extension of the direction coefficients. An odd order at such a prime cannot be contributed by a function of direction alone.

Why retain a marked intersection without adjoining all its conjugates? An unrestricted normal closure of the heights can change the field in which we test for squares. Even a linearly disjoint extension can enlarge a square-class kernel, as the example in Remark~\ref{rem:disjoint} shows.

We place the cut defining \(K\) immediately before the first nonlinear mark, \emph{after} any initial plane interval, and use a nonzero real component \(p_*\) of the momentum there as scale.
Let \(K\) be the field of rational functions over \(\mathbb C\) in two projective directions and two offsets. We write \(s=(p/p_*)^2\). The plane field \(L\) adjoins the momentum ratios of all finite strings of plane laws as in \S\ref{sec:ANGLES:1}. Its finite parts lie in normal extensions with group of order a power of two. At the generic projective null conic \(s=0\), every plane choice, on every sheet, lifts in integral powers of the uniformizer. Thus \(\sqrt{s}\notin L\). The same field is available on reversing any such string, since the offsets change affinely with invertible linear part and the scaled actions of the string are in the field.

The interval field \(E\) of \S\S\ref{sec:FIELDS:1}--\ref{sec:FIELDS:2} contains the starting line, each nonlinear active position and active momenta in ratio coordinates, and the prescribed end observations. For the comparison at hand retain the whole final ray and the \textbf{total} scaled impulse \(A/p_*\). The active coordinates at a cylinder are the two perpendicular to its constant axis. All other nonlinear surfaces use three.

The freedom to omit internal plane choices distinguishes \(E\) from the fully marked field of \S\ref{sec:ACTION:1}. We choose a representative of smallest nonlinear length under the explicit interchanges and shortenings of \S\ref{sec:FIELDS:2} and \S\ref{sec:CIRCLE:2}. These preserve the comparison in the indicated exterior charts and the excess, and permit signed internal flight parameters. A plane-only representative is impossible already by the preceding paragraph.

\begin{lemma}[Kernel lemma]\label{lem:Kernel}
At the first nonlinear mark, adjoin its passive direction coefficients to \(K,E\), giving \(K_0,E_0\) as in \S\ref{sec:ANGLES:3}. For full active span this does nothing. The two kernels on square classes
\[
\ker(K_0^*/K_0^{*2}\to E_0^*/E_0^{*2}),\qquad
 \ker(L^*/L^{*2}\to (LE_0)^*/(LE_0)^{*2})
\]
are generated on their respective bases by the same visible signed quadratic pairings. Every nonempty product of distinct generators has a simple odd offset component, even over algebraically closed direction coefficients.
\end{lemma}

The precise fields are in Table~\ref{tab:fields}. We use the lists of \S\ref{sec:NESTED:2} with the passive stopping rule of \S\ref{sec:ANGLES:2}. The calculation over the smaller field rules out any nontrivial directional class in its kernel before transport. To control classes arriving from a shorter suffix across a gap we need the calculation over the enlarged field as well. The distinction appears already in \eqref{eq:INDUCTION:D1}.

Assume Lemma~\ref{lem:Kernel} for the moment. To finish the algebraic exclusion, include any initial plane interval. Its momentum scale changes by a known nonzero ratio, and its own contribution to the scaled impulse is known in \(L\). Thus on the field of the lemma we have
\[
(A+c\cdot q)/p_* .
\]
The direction character \([s]\) is nonzero over \(L\), has no odd offset component and hence survives on the compositum. But a nonzero constant excess would give \(1/p_*\) by division by that constant and thus a root of \(s=N_{\mathrm{in}}/p_*^2\). This contradiction proves the exclusion. In particular neither the sign of an intermediate flight after shortening nor any cancellation among elastic amplitudes was used to infer nonperiodicity.

\clearpage
\part{From smooth contacts to algebraic walls}
The obstruction in Part~I concerns a field finite over the field of lines. At a smooth contact even the derivatives of a single wall may generate a field of infinite transcendence degree. We shall show that a formal interval of transverse physical jumps with positive central flights, exterior similarity and positive excess would give such an interval with algebraic wall germs. The first step is to understand what a dependence between two markings says about their derivatives.
\section{Free markings, common lines and changes of constants}\label{sec:INCIDENCE}
Two markings may lie on different lines. By taking conjugates over a field containing the line of the first marking, we can compare two determinations on that same line. The argument requires no speed law, analytic continuation, growth bound on jets or finite-generation hypothesis.

\subsection{Working at regular generic centers}\label{sec:INCIDENCE:1}

Let \(k\) be a real closed field of constants, initially the reals. For algebraic arguments we work over \(C=k(i)\). The phase consists of four independent increments in an oriented line chart. Each graph is a real formal series at a regular mark, with transverse incoming and outgoing lines. Its individual field
\[
J=C(x_1,x_2,y=f(x),f_\alpha(x):|\alpha|\ge1)
\]
has commuting graph derivations and common constants \(C\). This follows by viewing it inside formal fractions, or an iterated Laurent series field. It injects into phase fractions by the rank-two position submersion. The same constant-field assertion holds for phase derivatives and is preserved by algebraic extension, by differentiating a minimal polynomial. At a regular incidence the position coordinates and two independent direction coordinates give independent phase coordinates.

We may impose finitely many generic nonvanishings when working with a formal identity. Pass to the real closure of a real iterated Laurent field in the phase increments with each successive variable positive infinitesimal. Use the Taylor operators at this new point with fresh formal increments, taking every individual recentering along its own graph. Strict signs at the old center persist. Every nonzero minor under consideration is now a unit at the new center. The chain rule for formal composition shows that the line identity and the prescribed jumps and flights persist.

Here is why this operation does not change a count of nonalgebraic slots. In a differential field with commuting derivations and constants \(C\), a finite independent list over \(C\) has a matrix of all its mixed derivatives, including order zero, of full column rank over the field. Otherwise differentiate a shortest normalized column relation and subtract the shifted rows. This makes each coefficient constant.

Thus a finite list of independent monomials in the individual coordinates and jets remains independent as recentered series even over the enlarged constants. Apply this at the graph point, whose two new position coordinates remain submersive in phase. In particular the polynomial relations after recentering are precisely those obtained by extending constants. The same test works for monomials in a joint phase field. It will also be used at a complex generic point and with arbitrary coefficient extensions.

Minimize also over extensions of the constants. A wholly algebraic positive-excess list over a real closed extension descends to a realization over the reals. Move to a generic center where all height polynomials give smooth graph projections by separability. The coefficients, axes, centers, momenta, central roots, similarity and excess are finite data. Transversality, positivity and smooth choice of sheet impose polynomial equations and strict inequalities.

Recursive implicit solution, including the normal equation, gives every Taylor coefficient of the ray identity rationally in these data. Clear the nonzero denominators. The resulting polynomials generate a finitely generated ideal, so a finite sublist suffices for real closed field transfer. Retain any required original coefficients as constants and impose the explicit replacement forms in the same description. The chosen real branches are analytic by implicit solution.

\subsection{A pencil calculation}\label{sec:INCIDENCE:2}

Write a line as \((b+a z,z)\) with both \(a,b\) two-vectors. Let \(E\) contain \(C(a,b)\), with commuting coordinate derivatives and constants \(C\). These are the hypotheses on a regular differential path field, since changing line coordinates uses an invertible Jacobian in that field. Holding a free variable \(Z\) fixed, put
\[
D_j=\partial_{a_j}-Z\partial_{b_j}.
\]
\begin{lemma}[Pencil constants]\label{lem:pencil}
Then
\begin{equation}
E(Z)^{D_1,D_2}=C(Z,b+aZ).
\tag{\thesection.I1}\label{eq:INCIDENCE:I1}
\end{equation}
\end{lemma}
\begin{proof}
To prove it use formal Taylor notation also when the coefficients are abstract differential elements. For a joint constant \(H\) one has
\[
H(a+A,b+B,Z+U)=H(a,b+B+(Z+U)A,Z+U).
\]
First show rationality in \(B,U\) on the left with \(A=0\). For an indeterminate vector \(v\) and scalar \(t\), the identity gives
\[
H(a,b+vt,Z+t)=H(a+v,b-Zv,Z+t).
\]
The right side is rational of bounded degree in \(t\) over the fraction field of \(E(Z)[[v]]\) by the original rational dependence on \(Z\). The series on the left has coefficients in \(E(Z,v)\). A denominator with constant coefficient 1 and the same degree bound can be chosen there. Vanishing of the high coefficients after multiplying out is a linear system in finitely many unknowns, and its augmented rows have finite rank. Substitution \(B=vt,U=t\) is injective on formal series and is inverted rationally by \(v=B/U\).

This proves the assertion, and the first identity gives rationality of the whole translation. In the rational expression change from increments to the new absolute coordinates. Coefficient derivatives at fixed new coordinates kill it by the Taylor rule. Normalizing a coefficient of the reduced denominator and using coprimality makes all coefficients constants, including for \(\partial_Z\). On setting increments to zero this proves \(H\in C(a,b,Z)\), since these coordinates are independent. Now change from \(b\) to \(b+aZ\) to get \eqref{eq:INCIDENCE:I1}.
\end{proof}

At a transverse mark let \(y=f(b+ay)\). If \(y\) is algebraic over \(E\), the field \(E(y)\) already contains all the individual jets. Indeed one recovers the gradient from
\[
f_j=\frac{\partial_{b_j}y}{1+a\cdot\nabla_b y}
\]
and then differentiates with the invertible minor of \(b+ay\) in \(b\). If \(y\) is transcendental, the two \(D_j\) evaluated at \(Z=y\) kill every individual coordinate and jet. Equation \eqref{eq:INCIDENCE:I1} gives the exact common constants of \(E(y)\) for them. A field and a field of constants in an overfield are linearly disjoint over the constants of the former contained in the latter. Differentiate a shortest dependence over the field among independent constants, normalizing one coefficient to one. Thus
\begin{equation}
\fitformula{.83}{
E(y)\quad\text{and}\quad J
          \quad\text{are linearly disjoint over }C(y,b+ay).
}\tag{\thesection.I2}\label{eq:INCIDENCE:I2}
\end{equation}
The pencil variables \(a\) are independent over \(J\). This follows from independent incidence coordinates by separating the two direction variables from the graph coordinates. Clearing denominators and expanding in a basis of \(J\) over the position field shows that
\begin{equation}
E\otimes_{C(a,b)}J(a)\ \longrightarrow\ E(J)
\tag{\thesection.I3}\label{eq:INCIDENCE:I3}
\end{equation}
is injective. The same proof works after any finite algebraic extension of \(E\), which still has constants \(C\) and a transcendental \(y\). In particular \(E(J)/E\) is regular. One may include the chosen orientation and momentum level of the ray throughout by finite base change. For the single incidence of a nonalgebraic mark, the height is transcendental over its bare line, by the three independent position coordinates and the free pencil. Thus its field is geometrically integral over that line. We use ``free'' for \eqref{eq:INCIDENCE:I3} and the corresponding oriented statement.

If two nonalgebraic marks at lines belonging to a differential field \(E\) are each free separately, either the iterated product is free, or
\begin{equation}
\fitformula{.83}{
E(J_P,J_Q)\text{ is finite over each of }
                        E(J_P),\ E(J_Q).
}\tag{\thesection.I4}\label{eq:INCIDENCE:I4}
\end{equation}
Indeed if one height stays transcendental after adjoining the other whole incidence, the two tensor injections compose by associativity and localization. Reading them in the opposite order gives the same free product. Otherwise the finite alternative gives \eqref{eq:INCIDENCE:I4} in both orders. This uses no comparison of infinite transcendence degrees.

\subsection{A common-line lemma}\label{sec:INCIDENCE:3}

\begin{lemma}[Two markings on a common line]\label{lem:common}
Suppose both marks in \eqref{eq:INCIDENCE:I4} are on the \textbf{same} line. Then they coincide. The assertion also applies to conjugate markings in algebraic field extensions with their lifted derivatives.
\end{lemma}
\begin{proof}

At a generic tangency of the first graph \(P\), take its individual jets and a free tangent direction, with the additional background \(E\) chosen by independent relative parameters over the line and compatible algebraic lifts. The directions \((a,1)\) satisfy \(\nabla f\cdot a=1\). A generic tangency is ordinary, since identically zero second form would give a plane. The tangent line is algebraically generic.

In fact the fixed graph and tangent angle give rank three on lines at ordinary tangency. The full position projection in the first-jet locus has rank three by nonalgebraicity. Varying the position normally and adjusting the direction for tangency gives a fourth line direction, as evaluation at the mark against its normal shows. This proves dominance on the first-jet incidence. Adding more jets does not affect it.

Graph and tangent direction increments give the three tangent derivatives. We recover the fourth coordinate by
\[
w=1-\nabla f\cdot a,\qquad b=x-a f(x),
\]
solving for one slope. The selected \(E\) data use their Taylor transport along the line. This embeds the given \(E(J_P)\). On any finite individual truncation containing the first jet the tangent data have exactly one fewer parameter than the full incidence, and \(w\) restores it by lowest order. Independent relative parameters of \(E\) stay independent in residue. The truncated free product is integral by \eqref{eq:INCIDENCE:I3}, so the dimension count on every such truncation proves injection.

Algebraic parts of \(E\) over the relative basis lift from the chosen residues by simple roots since their own bases are generic. This is the same coefficient construction as \S\ref{sec:RECONSTRUCT:1}. At the generic center the coefficient field has the three tangential differentiations, obtained by translating the graph and direction and transporting \(E\) by the resulting line increments.

Put the finite field \eqref{eq:INCIDENCE:I4} in Puiseux series in \(w\) over an algebraic closure of the residue field. At nonzero \(w\) the phase derivatives are the four parameter derivatives changed by an invertible matrix. Consider the projective limit of \(Q\). In the tangential derivatives its rank is either one or two, by the dimension of the pencil and the graph identity.

In rank one, the full pencil through the limiting point is tangent to the line hypersurface. Hence the conormal marks that point. But this conormal marks \(P\) uniquely, and \(P\) has rank two. In rank two the full graph is restored in a regular chart by the same rank argument as \S\ref{sec:RECONSTRUCT:2}, using a uniformizing root of \(w\) if necessary. If it is tangent to the line in residue, it too marks the conormal. We detail why a transverse limit is impossible.

The other nearby intersection of the first graph on this line is shifted along \((a,1)\) by
\[
s=\frac{2w}{a^t f''a}+O(w^2).
\]
This follows by factoring out the known root. Changing the first marking to this point fixes the line and \(E\). It changes graph coordinates by \(s a\), keeps the free slope coordinate fixed and sends \(w\) to \(-w+O(w^2)\). The substitution extends to the Puiseux field by Taylor translation on the coefficient field with identity residue, uniquely on each separable coefficient lift, and a choice of uniformizer root with nonzero leading term.

In the transverse case it fixes \(Q\) and all its jets. Indeed the restored graph obeys the graph chain rule in all three coefficient directions and the uniformizer, hence it is translated on itself. The transverse solution on the unchanged line with that residue is unique. By \eqref{eq:INCIDENCE:I4} the switched \(P\) would then be algebraic over \(E(J_Q)\), hence over \(E(J_P)\).

Here is the independence contradiction in detail. Even with the old generic \(P\) and its jets fixed, the displacement \(s a\) in its graph coordinates gives an independent substitution in two formal variables. For a nonzero series in those variables use its lowest nonzero homogeneous part. Its value on the generic tangent \(a\) cannot vanish, since \(\nabla f\cdot a=1\) meets a dense set of projective directions, and the leading factor of \(s\) is nonzero.

By the Taylor independence test of \S\ref{sec:INCIDENCE:1} the second position thus has three algebraically independent coordinates over the first individual field. The actual line supplies only two additional parameters over the first individual field, so this position remains transcendental over the first incidence. A relative basis of \(E\) over the line remains independent even over the two point data. Indeed both points and the line have series coefficients in the first tangent field alone, and taking lowest order in a cleared relation would contradict independence of the basis residues over that field. Algebraic choices of \(E\) cannot change the conclusion. This excludes the transverse case.

Thus \(Q_0=P_0\). Their position functions agree throughout the three tangential variables. Rank two recovers the identical recentered graph by differentiating in the same two independent coordinates. By ordinary tangency the near intersection equation has only the two roots already described. The second was just proved transcendental over \(E(J_P)\). Hence \(Q=P\).
\end{proof}

\subsection{Precise use of the lemma}\label{sec:INCIDENCE:4}

\begin{corollary}[Conjugate markings]\label{cor:conjugate}
With arbitrary lines in \(E\), \eqref{eq:INCIDENCE:I4} implies
\begin{equation}
E(J_P)=E(J_Q).
\tag{\thesection.I5}\label{eq:INCIDENCE:I5}
\end{equation}
\end{corollary}
\begin{proof}
For if the height of \(P\) had a distinct conjugate over \(E(J_Q)\), the conjugate would be individually free over \(E\) on the very same first line. Its height is algebraic over \(E(J_P)\) by \eqref{eq:INCIDENCE:I4}, and its graph identities hold by uniqueness of differential extension in characteristic zero. The common-line lemma makes the two heights equal. Thus the height lies in \(E(J_Q)\) and so do all its jets. Reverse the argument for equality. The same-line condition was only needed for the two conjugates.
\end{proof}

An additional useful observation concerns an algebraic gap, with \(E\) finite over either line. If the two positions had joint phase rank four, their fields would be independent over the constants, by using both graph-coordinate pairs as the four formal variables. But \eqref{eq:INCIDENCE:I5} is algebraic over \(J_P\) and two direction variables, whereas \(J_Q\) alone has three independent position coordinates over \(J_P\) in this case. Thus a dependent adjacent pair has rank at most three. This argument remains valid when both individual fields have infinite transcendence degree.

\clearpage
\section{Focal correspondences and optical blocks}\label{sec:SMOOTH}
The rank bound just proved leaves open the possibility that two dependent positions move together. We examine the ray map across the intervening algebraic contacts to determine how this can happen. Grouping successive dependent contacts into blocks will allow us to follow the first fold even when normal changes cancel inside a block.
\subsection{Reduction theorem}\label{sec:SMOOTH:1}

Take a finite list of transverse physical jumps at real formal wall graphs. Each momentum has a prescribed positive length, called its level. At each jump the tangential component persists and the two normal components are nonzero of opposite signs. Internal flights have positive central lengths. Suppose the map of the exterior oriented lines is a fixed similarity
\[
(X,p)\longmapsto(k O X+c, Op/k),\qquad k>0,\quad O^tO=I
\]
as a four-variable formal identity. If \(q\) is the terminal momentum, require positive excess
\[
A+c\cdot q>0,\qquad A=\sum_i (p_i^--p_i^+)\cdot X_i .
\]
This is constant by \(dA=X\cdot dp-Z\cdot dq\), where \(X,Z\) are any representatives on the initial and final lines. The derivative follows by tangential continuity and telescoping. A regular periodic word with a formally identical return has such a list by cutting it at any flight. Its excess is the sum of its positive flight times.

\begin{proposition}[Reduction with control of the slots]\label{prop:reduce}
Existence of this formal list implies existence of such a list of real algebraic germs with the same allowed levels. One can retain an ordered subsequence of the original slots, replacing some nonalgebraic occurrences by planes or by quadrics whose top part is indivisible by the Euclidean quadratic. Sheets of originally algebraic germs need only have the original equations. No convergence or finite transcendence bound on the starting Taylor graphs is required.
\end{proposition}

We first isolate the optical block at which to apply reconstruction. The transverse-area argument in \S\ref{sec:AREA} completes the proof.

Among such lists with the stated restrictions on slots we minimize first the number of nonalgebraic marks and then the length. We allow real closed extensions and regular generic recentering as in \S\ref{sec:INCIDENCE:1}, which proves also the final passage back to the reals. Throughout the formal arguments the same assertions hold with \(C\), the algebraic closure of the current real constants, in place of \(\mathbb C\).

In particular all generic rank statements at which real signs matter may be taken at real regular centers. The minimum is a pair of nonnegative integers. An empty list has zero excess, since a similarity inducing the identity on all the oriented lines with unchanged momentum is the identity. Reversal preserves excess and the permitted finite levels. An argument on the reversed order can be returned to the original order by reversal.

Write \(J\) for the individual field of position and derivatives, \(h=\operatorname{trdeg}_C J\). A nonalgebraic mark has three independent position coordinates. Call it L if its normal line is algebraic over the position, and H otherwise. At L all jets are algebraic over the position by differentiating separable equations along the two graph derivatives. In fact the first derivatives already generate a field containing the higher ones over position. Thus \(h=3\) in L and \(h\ge4\) in H. Normals, frames and choices of local finite sheets may always be included where specified. They do not alter these degree statements.

\subsection{Which contacts need grouping}\label{sec:SMOOTH:2}

Suppose the minimum has a nonalgebraic occurrence. Between successive such occurrences \(X,Z\), take the gap consisting of the strictly intervening algebraic events. Their ray map is algebraic, invertible locally by reversal, and symplectic since the difference of the momentum forms at each jump kills the tangent plane. Its full field is finite over either exterior ray. Join the two occurrences if their individual incidences are dependent over that gap field, in the sense of \eqref{eq:INCIDENCE:I4} in \S\ref{sec:INCIDENCE}. Each alone is free because the gap is finite. By \eqref{eq:INCIDENCE:I5} the two adjunctions are equal. In particular the types agree and the joint position rank is below four.

Let the departing and arriving momenta be \(p=a u,q=b v\) with unit directions. To compute the joint rank we need the transverse displacement at the second position when the first position is fixed and the initial momentum varies. We take the points at signed distances \(s,t\) from the feet along the two lines as origins for the transverse displacement and momentum coordinates. In these coordinates write
\[
\fitformula{.98}{
DF=\begin{pmatrix}A_0&B\\ C_0&D\end{pmatrix}.
}
\]
Projecting the second position transversely to its ray now gives joint rank \(2+\operatorname{rank} B\). In fixed foot frames the moving \(B\) is
\begin{equation}
B(s,t)=B_*-(s/a)A_*+(t/b)(D_*-(s/a)C_*).
\tag{\thesection.S1}\label{eq:SMOOTH:S1}
\end{equation}
For a nonzero kernel vector \(\xi\), symplecticity gives a nonzero left kernel vector \(D\xi\) and
\[
\langle D\xi,B_s\xi\rangle=-|\xi|^2/a,\qquad
      \langle D\xi,B_t\xi\rangle=|D\xi|^2/b .
\]
These follow from \(D^t B=B^tD,\ D^t A_0-B^t C_0=I\). At rank one solve \(\det B=0\) for \(t=T(y,s)\), with \(y\) the input line. At rank zero use one scalar pairing with fixed central kernel vectors. Either equation has a simple real solution with \(T_s>0\), algebraic over the gap and \(s\).

Consider the lift on five independent variables \(y,s\) to the two positions \((X,Z)\). The two charts \((X,p)\) and \((Z,q)\) are full coordinates since \(T_s\ne0\). On the actual pair, freeing \(s\) adds exactly one to the joint rank by transversality at \(X\). This rank persists on the lift. Indeed all entries and minors are algebraic over the gap with \(s\) adjoined, and the actual \(s\) is transcendental over the gap. More precisely the chosen simple branch is embedded by substituting the actual \(s,t\) in its function field, using the irreducible factor containing that branch. Every larger minor which vanishes on the pair therefore vanishes on the lift.

In joint rank two the resulting three-dimensional image has \(Z=\psi(X)\). Independence of the two direction variables follows by the rank calculation, and \(D\psi\) is invertible. Closedness of \(p\cdot dX-q\cdot dZ\) gives \(p-D\psi^t q=f(X)\). Varying \(p\) over its sphere yields \(f=0\) and \(D\psi=(a/b)O(X)\) by comparison of the centered spheres. A constant Gram matrix forces all second derivatives of \(\psi\) to vanish, by differentiating the three pairwise scalar products and combining their cyclic permutations. Hence \(\psi(X)=(a/b)OX+c\) with constant \(O,c\). On the intervening list alone one now has
\[
\fitformula{.98}{
A_{\mathrm{gap}}+c\cdot q=A_{\mathrm{gap}}+Z\cdot q-X\cdot p
                =\sum_{\text{flights from }X\text{ to }Z} n_j\ell_j>0 .
}
\]
This contradicts the minimum, including if the intervening list is empty.

\subsection{The four-dimensional position correspondence}\label{sec:SMOOTH:3}

In joint rank three the lift has four-dimensional image \(R\). It is locally algebraic, since the lift is algebraic of generic differential rank four in characteristic zero. Both position projections are submersive. The two original walls pull back to the same smooth hypersurface of \(R\). Indeed on the lift the equation selecting the first point on its wall implies the second by the actual branch, and each is a regular parameter. Their ideals agree by simple division and the submersion to \(R\). The one-form \(p\cdot dX-q\cdot dZ\) descends to \(dS\) on \(R\), since it is closed and annihilates the extra coordinate on the lift.

Choose unit fields \((e,0),(0,f)\) on \(R\) in the two projection kernels. They are tangent to that common hypersurface. On the extra direction fiber over fixed \(X,Z\), \(p\cdot e=P\) and \(q\cdot f=Q\) are fixed by \(dS\). The two momenta trace circles immersively, by the full charts on the lift, with nonzero radii \(r,l\). On the common horizontal plane \(e\cdot dX=f\cdot dZ=0\), write \(dZ=L\,dX\). The difference \(p_\perp-L^tq_\perp\) is fixed by descent. Comparing an open circle with the translated ellipse gives
\begin{equation}
L=(r/l)O,\qquad p_\perp=L^tq_\perp,\qquad
             dS=P e\cdot dX-Q f\cdot dZ.
\tag{\thesection.S2}\label{eq:SMOOTH:S2}
\end{equation}
These comparisons of circles and spheres use polynomial identities in a rational chart and work over real closed constants.

The fields commute. For H, a nonzero derivative of \(e\) along \((0,f)\) on the wall would give a vector independent of \(e\) tangent to the first wall at the same point. Both vectors are algebraic over \((X,p)\) on the lift, so their cross product would give the first normal algebraically over \((X,p)\). The two direction variables are free over the individual field by transversality. Hence this normal would be algebraic over \(X\), contrary to H. Vanishing persists on the lift by the same free \(s\) argument as in \S\ref{sec:SMOOTH:2}. Reverse for the other field.

For L fix \(X\) and vary its free pencil over algebraic arcs. By \eqref{eq:INCIDENCE:I5} at this adjacent pair, \(Z\) and all its jets are algebraic along them, since the first graph data stay fixed and the gap is algebraic. The graph chain rule holds along these motions. They span the nonzero projection kernel direction at \(Z\), by joint rank three.

The space of all such algebraic motion velocities on that fixed graph has dimension at most one and is defined over \(J_Z\), by \S\ref{sec:FOLDS:4}. Thus the direction is algebraic over \(Z\) alone by the L condition. Reverse for the other direction. Each equation for a component ratio over its own position holds on the lift by free \(s\). The cross derivatives vanish there by separability and unit normalization. This proves commutation also at L.

Consequently \(e=e(X), f=f(Z)\) on the lift. Their commuting flows on \(R\) give a common two-dimensional base, by starting on a transverse two-disk. Its coordinates descend to each position separately since they are constant along both fibers. The walls are inverse images of the same base curve, since both fibers are tangent to the common hypersurface. The two horizontal metrics on the base are conformally equivalent for \emph{independent} choices along the two fibers by \eqref{eq:SMOOTH:S2}.

\subsection{The fiber directions}\label{sec:SMOOTH:4}

We give details of the rigidity argument because treating a typical focusing direction as a fixed axis in advance would omit rotations.

Let \(K\) be the full real formal fraction field of the input line variables. The projective components of \(e\) belong to \(K(s,t)\), since the lift uses a simple root, and its differential and kernel lines are then obtained by linear algebra. The equation \(\det B(s,t)=0\) has degree two in \(t\) over \(K(s)\). In fact \(D_0=D_*-(s/a)C_*\) is generically invertible, since \(D_*+iC_*\) times its conjugate transpose is invertible by the real full row rank and symplecticity. Reverse for degree two in \(s\).

By \eqref{eq:INCIDENCE:I1}, in the real version with the two slopes and affine height on the input line, the joint pencil constants at fixed \(X\) in \(K(s)\) are exactly the rational field in \(X\) over the real constants. Any component ratio of \(e\) outside that field therefore has degree two over \(K(s)\), since in an algebraic extension a pencil constant has constant minimal-polynomial coefficients. Its conjugate gives a different projective \(e'\) also fixed in the momentum variables at fixed \(X\). Both directions are real in the ordered extension, since the conjugate lies in the same real quadratic field.

At fixed \(X\) the right kernel is spanned by \(p\times e\) by the circle motion. For the conjugate it is spanned by \(p\times e'\). The matrix \((B_*-(s/a)A_*)D_0^{-1}\) is symmetric. Thus \(D_0(p\times e)\) and \(D_0(p\times e')\) are orthogonal as eigenvectors for the two distinct roots of \eqref{eq:SMOOTH:S1}. This is orthogonality in the \textbf{output} momentum plane. At fixed \(X\), \(D_0\) is exactly the differential of \(q\) in the input momentum. Write
\[
\fitformula{.98}{
p=c e+r(c)u(\phi),\quad r^2=a^2-c^2,\qquad
  q=q_0(c)+l(c)O(c)u(\phi),\qquad c'=p\cdot e' ,
}
\]
with \(u\) a unit circle in \(e^\perp\). Here \eqref{eq:SMOOTH:S2} gives the form of \(q\). The second position depends only on \(c\), since the direction fiber is precisely the circle. Orthogonality implies
\begin{equation}
c'_\phi\, q_c\cdot q_\phi=c'_c\, l(c)^2 .
\tag{\thesection.S3}\label{eq:SMOOTH:S3}
\end{equation}
This is a Laurent polynomial identity on the circle at fixed \(c\). For the nonzero projection \(z'\) of \(e'\) to \(e^\perp\), substitute \(u=\pm z'/\sqrt{(z')^2}\). Its square is nonzero by reality. Both left sides vanish, whereas the two values of \(c'_c\) differ by \(2c\sqrt{(z')^2}/r\) up to sign. This contradiction shows that \(e\) is projectively rational over \(X\), and likewise \(f\) over \(Z\).

Now \(\xi=p\times e\) determines \(t\) rationally from \eqref{eq:SMOOTH:S1} over \(K(s)\), since \(D_0\xi\ne0\). Reversal determines \(s\) rationally in \(t\). Hence \(t\) is fractional linear in \(s\). After clearing its denominator the nonzero rank-one matrix \(B(s,t)\) has entries of degree at most two. The projective degrees \(d,d'\) on this line of the right and left kernels \(\xi,\eta=q\times f\) therefore satisfy \(d+d'\le2\), by extracting relatively prime row and column pairs. The fixed invertible matrix in foot frames takes
\[
[(-s\xi/a,\xi)]\longmapsto[(-t\eta/b,\eta)].
\]
These tuples have degrees \(d+1,d'+1\) after homogenization, so \(d=d'\le1\).

Write the direction \(e\) as a polynomial vector \(V(X)\) with relatively prime components. On a generic line \(X_0+\tau u\), \(u\times V\) has no common finite zero of its components. The common zeros of \(V\) have dimension at most one. Lines through a regular point parallel there to \(V\) have dimension at most three. Both families miss a generic line. A top degree \(m\) drops in the cross product only if the top vector is \(X L_{m-1}(X)\). It then drops by exactly one, since the next term has part \((u\times X_0)L_{m-1}(u)\) depending on the free intercept. Thus
\begin{equation}
V=b_0+M X+(d_0\cdot X)X.
\tag{\thesection.S4}\label{eq:SMOOTH:S4}
\end{equation}
The symmetric derivative of \(V\) compressed to \(V^\perp\) is scalar. Indeed by \eqref{eq:SMOOTH:S2} the horizontal metrics at any two values of one fiber parameter are conformal, by comparing both with a fixed point of the other fiber. Differentiate the metric on horizontal lifts of fixed base vectors along \(V\). Their brackets with \(V\) are vertical, giving twice the compression of that symmetric derivative. Hence
\begin{equation}
\fitformula{.83}{
(\operatorname{sym}M+X\odot d_0)|_{V^\perp}
                       \text{ is scalar}.
}\tag{\thesection.S5}\label{eq:SMOOTH:S5}
\end{equation}
Here the symmetric product includes the factor \(1/2\).

For \(d_0\ne0\) take \(X=T w+z d_0/d_0^2\) with \(w\perp d_0\). Divide by \(T\) and take the leading coefficients at infinity with \(z\) generic. The compression of \(w\odot d_0\) to the plane perpendicular to \(Mw+zw\) is scalar. On a real two-plane the eigenvalue difference of such a compressed product is the product of the projected lengths. Thus \(Mw+zw\) is parallel to \(w\) or \(d_0\). Since generic \(z\) excludes the latter possibility, we obtain \(M=\gamma I+w_0 d_0^t\).

Translating the origin by \(-w_0\) leaves a scalar linear part. Equation \eqref{eq:SMOOTH:S5} now forces \(V\) parallel to \(X\) for generic \(X\), so the direction is radial. For affine \(V\) of nonconstant direction, \eqref{eq:SMOOTH:S5} forces \(\operatorname{sym} M=\gamma I\). A nonscalar real symmetric matrix has only finitely many two-planes with scalar compression, since their scalar must be the middle eigenvalue and the remaining nonzero quadratic can have at most two plane factors. Constant directions are translations. The resulting directions are those of
\[
V=b_0+\gamma X+\omega\times X .
\]
If \(\omega\ne0\) and \(\gamma\ne0\), translate to the unique fixed center. The two complex transverse coordinates on an orbit have factors \(e^{(\gamma\pm i|\omega|)t}\), algebraically independent for generic initial position. Indeed distinct nonnegative exponent pairs give distinct exponents and the exponential series are independent by a Vandermonde determinant.

When \(\gamma=0,\ \omega\ne0\) and there is nonzero axial translation, the orbit has both \(t\) and \(e^{i|\omega|t}\), algebraically independent by the same exponential-polynomial argument, or by successively applying powers of the constant-coefficient first-order operators. Either case contradicts the algebraic one-dimensional fibers of \(R\). Thus only translations, radial lines and rotations remain. The first two have pencil degree zero, the last degree one. Both ends have the same degree.

\subsection{The common metric and the block transfer}\label{sec:SMOOTH:5}

Across one pair use fiber parameters \(s,t\) and the common base \(x\). The horizontal covectors on the base are identical by \eqref{eq:SMOOTH:S2}, and \(S\) has no base derivative in orthogonal fiber coordinates. Thus the two vertical momenta are \(S_s,-S_t\), with \(S_{st}\ne0\). At fixed first position the second fiber parameter and the extra circle variable give independent coordinates of momentum. The circle accounts for the whole direction at fixed first vertical momentum, proving the nonzero derivative.

For translation or radial fibers take distance or logarithmic radius. Over real closed constants the latter coordinate is the formal series for \(\log(r/r_0)\) at \(r_0>0\), with \(r=r_0\exp(s)\). The metrics become \(\rho(s)^2(ds^2+g_1)\), \(\rho'(t)^2(dt^2+g_2)\), with factors \(1\) or the exponential of the parameter. Here \(\rho'\) denotes the second factor. Writing \(g_2=\Lambda(x)^2g_1\) and comparing the norms of the common horizontal covector, we find
\[
a^2\rho^2-S_s^2=\Lambda(x)^2\big(b^2(\rho')^2-S_t^2\big)>0 .
\]
At fixed fiber parameters only the conformal factor in this equality can depend on the base point, so \(\Lambda\) is constant. Comparison of curvature excludes a flat base paired with the unit sphere, and on two spheres gives \(\Lambda=1\). A plane homothety and a spherical isometry are the restrictions of the corresponding fixed Euclidean similarities, the latter by matching a point and orthonormal frame and using uniqueness of the formal geodesic series.

For rotations use angles and half-plane coordinates \((r,z)\), \((r',z')\) in the meridians. Here the metric has vertical coefficient \(r^2\) and Euclidean horizontal part. Thus
\[
S_s^2=c_0 S_t^2+d_1,\qquad
     c_0=\Lambda^2 r^2/(r')^2,\qquad d_1=r^2(a^2-\Lambda^2 b^2).
\]
Both coefficients are constant since \(S_t^2\) varies independently of base. It follows that \(r'\) is a function of \(r\) alone. Conformality gives \(z'=z'(z)\) with the same absolute first derivative, so the two are affine. The identity \(b^2 c_0(r')^2=a^2 r^2-d_1\) forces \(r'=c r\), \(z'=\pm c z+\text{constant}\), \(c>0\). This too lifts to a spatial similarity identifying the fibers.

At a mark shared by two joins the directions coincide projectively. In H two distinct directions give the normal algebraically from their cross product. In L both directions are algebraic motion velocities on that wall from the proof of commutation. Their span has dimension at most one. Parallelism on the wall extends to ambient space by Zariski density of position, and the affine generators are proportional (use primitive representatives). Therefore each maximal joined run is one block with common base and one profile curve. Call a singleton a block as well. We use no joining operation on the exterior ends of the whole list.

In a nonsingleton return to radial distance in the radial case. After identifying base frames by the fixed similarities we have at slot \(i\)
\begin{equation}
\fitformula{.83}{
h_i(x)^2ds_i^2+R_i(s_i)^2 g(x),\qquad
  p\cdot dX=\pi_i\,ds_i+k_i\,dx,\qquad
  \pi_i^2/h_i^2+|k_i|_{g^{-1}}^2/R_i^2=n_i^2.
}\tag{\thesection.S6}\label{eq:SMOOTH:S6}
\end{equation}
The \(R_i\) are positive constants or are \(s_i\) in the radial case. Angular coordinates in differentials can be implemented by rational circle charts in fields. The two vertical variables transform invertibly across each gap by \(S\), independently of the base and the horizontal direction. In particular \(d\pi'\wedge ds'=d\pi\wedge ds\). These transfers are algebraic on the indicated charts.

They were obtained from the algebraic lifted relation at any generic horizontal angle, and are independent of that angle. In the radial case they are algebraic over the two vertical variables alone, since one may fix generic values of the passive base and angle on an algebraic presentation. Equivalently use separability and differentiate a minimal polynomial in each independent suppressed coordinate.

At a jump the vertical momentum and the base component tangent to the common curve persist. Write \(w\) for the initial normal component in an orthonormal base frame. The normal component changes sign at every physical jump and has square after \(j\) events
\begin{equation}
w_j^2=w^2+D_j,\qquad
             D_j=\sum_{i\le j}R_i^2\big((n_i^+)^2-(n_i^-)^2\big).
\tag{\thesection.S7}\label{eq:SMOOTH:S7}
\end{equation}
In a singleton use the ordinary Euclidean normal component, with \(R=1\) and both tangent components conserved. Write \(D\) for the final sum. The whole block is finite over its first incidence and input line, and also in reverse. Indeed all gap choices, vertical variables and normal roots are algebraic and finite in number. Each individual graph recovers the profile derivatives by a transverse section, and the same derivatives recover all graph jets over that common base point by inverse differentiation. The chart transformations use finitely many algebraic entries and their successive derivatives. There is no independent recentering along the base between members of a block.

\subsection{Cancellation and the shortest interval}\label{sec:SMOOTH:6}

If \(D=0\) identically and parity is even, the two exterior horizontal covectors agree. The identity for \(D\) holds with both initial vertical variables free, since they are independent section coordinates. This also holds on the ambient five-dimensional input. On that input take the terminal base and horizontal covector unchanged and use the vertical transfers to give the terminal position and momentum. The norm is correct by \eqref{eq:SMOOTH:S7}, and
\[
p\cdot dX_1-q\cdot dX_m=\sum_i dS_i .
\]
Both pullbacks of the line symplectic forms thus agree. They have rank four and the same one-dimensional kernel. The terminal ray is independent of slide of the starting position. It follows that replacing the common profile by any curve with the same point and tangent at the central data preserves the exterior map. To check that the prescribed fixed gaps are indeed the ones used, solve each successive intersection on the lifted focal relation. The next point has the same base, hence lies on the new wall. Transversality and the same central choices give the unique nearby solutions. All real strict signs and lengths persist and the action is unchanged by its derivative and central value.

For a radial or translation block take a plane through the original point with the given tangent plane, containing the relevant fiber. For rotation choose \(A z+B r^2+C=0\) fitting the meridian tangent at \(r>0\). The same fixed fiber identifications give all replacements. These are planes or quadrics of the stipulated kind. This contradicts minimality. When \(D=0\) and parity is odd the same ambient map after a single specular reflection at the first mark gives the actual final ray. The slide-independent map here is algebraic by evaluating on an algebraic section of the incoming ray. A singleton reflection has this factorization with the identity second map.

Now adjoin blocks in order. If the last block were free over all preceding data at its first incidence, its first height would be transcendental there. Its output ray is algebraically fixed over those data by the given similarity and algebraic suffix. A singleton is impossible since the two nonparallel rays recover its position. A nonzero jump with a free tangential component cannot be parallel. For a nonsingleton apply a field derivation fixing the prefix and giving the first height derivative one, extended by a transcendence basis and separability.

This is a field variation, distinct from phase derivatives. The first position varies along the fixed input ray, the last along the fixed output ray. Their common base velocity is nonzero by the free initial pencil and \eqref{eq:SMOOTH:S6}. The two exterior horizontal covectors are therefore proportional. Their conserved profile-tangent component is generically nonzero, so they are equal. This is the cancellation just excluded. Thus some failure of free adjunction exists.

Choose a shortest interval in blocks in either order for which the last block fails to be free over the previous ones. Leading and trailing algebraic data amount to finite extensions and do not change the height test. Let \(A\) be the last mark of the first block, \(B\) the first of the last, and \(E\) the intervening field including both boundary rays. Minimality gives both separate incidences free over \(E\). Their joint adjunction is dependent, since including the rest of either exterior block costs only a finite extension over the facing incidence.

Formula \eqref{eq:INCIDENCE:I5} gives \(E(J_A)=E(J_B)\). There must be a strictly interior block, since otherwise the two adjacent marks would have been joined. For the first interior block \(M\), the algebraic map back to the \(A\)-ray is the intervening gap in reverse. The remaining middle \(G_0\) starts on the output of \(M\). In reverse order minimality gives free adjunction of the last incidence of \(M\) over \(G_0(J_B)\). Thus the block data and \(G_0(J_B)\) have independent relative transcendence bases over that output ray. Intersections between their finite algebraic parts are allowed. This proves item 1 of \S\ref{sec:FOLDS:1} with the infinite-field convention.

\subsection{The first fold of an arbitrary block}\label{sec:SMOOTH:7}

We verify the specialization for \S\ref{sec:RECONSTRUCT}. At the first mark let the input be ordinarily tangent and take the free direction in its tangent plane. Nonzero second directional form holds generically since the graph is nonplanar. The input projection from the marked data on a fixed graph is a fold. This follows by solving for the critical point of the intersection equation along the line and extracting the unit in its quadratic preparation.

Its normal coordinate has order one in \(w\). On the divisor, \eqref{eq:SMOOTH:S7} gives either unit roots or signed \(w\)'s when the partial sum is identically zero. In a nonsingleton the first vertical variables are still generic since the free tangent direction gives a free vertical momentum. No nonzero partial sum in those variables vanishes generically here.

For \(D\ne0\) change \(w\) to \(-w\) at the first point. At fixed first vertical data and fixed tangential component the terminal normal is the same simple root. Thus the output is fixed. The input momentum changes by \(-2w/R_1\) times the physical unit normal. For \(D=0\) use the odd factorization in \S\ref{sec:SMOOTH:6}. On the specularly reflected ray choose the other nearby point of the first graph and reflect back there. The order-one change of the input momentum is now \(-4w/R_1\) times the unit normal.

Indeed the normal component of the reflected ray at the second root is the negative of that at the first to leading order, by the divided intersection equation. The first-order position displacement is along the ray. In both cases the action on the input is the projected \(T^j\) of \S\ref{sec:FOLDS:1}, with \(j=1,2\) respectively. The actual change of marked coordinates is the identity in residue, negates the incoming normal to first order, and is invertible. The turn of the input about the marked point is a nonzero multiple of the symplectic dual of the tangent conormal. This proves \eqref{eq:RECONSTRUCT:2} in \S\ref{sec:RECONSTRUCT}.

For regular lifting of algebraic data one needs \textbf{dominance on the divisor}, including intermediate rays. We give that check for both types. All assertions are about generic complex data on the indicated components.

\textbf{H.} In a singleton the normal varies at fixed position. Both the incident tangent circles and the circles of output momenta with prescribed normal component sweep the whole momentum quadric densely. Their radii are nonzero and their planes vary, so a one-dimensional irreducible image is impossible. In a longer block the normal varies over the entire projective horizontal line at fixed position.

Vertical variables transfer invertibly. Thus at each stage the position is generic with independent vertical momentum, and the horizontal vector has fixed components in a variable orthonormal frame. Its squared length is generically nonzero by \eqref{eq:SMOOTH:S6}. Its direction fills the horizontal circle. All the needed rays are generic, using the gap transfers defined on the ambient lift before taking the fold.

\textbf{L with constant scales.} The normal is an algebraic unit field \(n(X)\) on a finite cover of position. Its orthogonal planes are integrable by the commuting graph-derivative rule. The second form in them is not identically zero. Each momentum has prescribed normal component \(d\) with respect to this field, computed by \eqref{eq:SMOOTH:S7}, also for a singleton. Its tangential circle has nonzero radius. In a block this follows by testing the constant squared radius at an ordinary real transverse input. At any stage of level \(b\),
\[
R_i^2 (b^2-d^2)
                    = |k_{\mathrm{initial}}|^2 + R_i^2\pi_i^2/h_i^2>0
\]
where the right side uses the \emph{full} initial horizontal norm and the ordinary stage's vertical variables. For a singleton the squared radius is the incident squared level. At the tangency the independent vertical momentum fills the circle densely. Write \(q=\beta u+d n\) on it with unit \(u\perp n\), \(\beta^2=b^2-d^2\ne0\). Loss of rank in projection to lines requires a slide along \(q\), thus \(q\cdot D_q n=0\). Its even part as a function of \(u\) is \(\beta^2 u\cdot D_u n\), which is not identically zero. The resulting rank four proves dominance.

\textbf{L with radial scales.} Use the unit sphere as common base and let
\[
l^2=|k|^2=s^2(b^2-\pi^2),\qquad
       z=(\pi+i l/s)/b .
\]
The gap preserves \(l\), taking compatible roots. It preserves \(d\pi\wedge ds=dl\wedge d\theta\) where \(z=e^{i\theta}\), by \eqref{eq:SMOOTH:S6} and the gap primitive. Thus \(z'=z\,a(l)\) with \(a\) algebraic over the field of \(l\). Indeed \(z'/z\) is algebraic in the two vertical variables and has zero derivative at fixed \(l\). A jump keeps \(s,\pi\) and adds \(s^2\Delta(b^2)\) to \(l^2\). If \(l^2/l_0^2\), relative to the first input, is constant at any stage then it is one.

To see this take a place at \(z_0=\infty\) over generic \(l_0\) and extend to the finite vertical tower. Initially \(s\) tends to zero and \(\pi\) has a pole. A jump preserves these properties and the residue of \(l^2\). The new \(z\) has a zero or pole since \(z+z^{-1}=2\pi/b\). Each gap factor is a unit because \(l\) has transcendental residue. A zero or pole of \(z\) and the same residue of \(l^2\) persist, with \(s\) of positive order and \(\pi\) of negative order. The constant ratio must equal its residue.

Take a unit frame \(T,N\) tangent and normal to the profile in the sphere, defined on the finite base cover. It depends only on the base since the lifted graph is a union of radial fibers. Algebraically, differentiate at fixed base and along the free radius or take a generic fixed radius section. Put
\[
\nabla_T T=\kappa N,\qquad \nabla_N T=\sigma N .
\]
Here \(\kappa\) cannot be constant. Otherwise \(N+\kappa x\) is fixed along the curve, forcing a circular or great-circle profile and an algebraic wall. At each stage of the first fold write \(k^\sharp=\tau T+w_*N\). Then \(\tau^2=l_0^2\), \(w_*^2=l^2-l_0^2\) are algebraic functions of the current vertical variables alone. If \(w_*=0\), the ordinary tangent projection applies with a free tangent direction. Otherwise \(w_*/\tau\) is nonconstant by the place calculation. At fixed stage the four parameters \(x,s,\pi\) are recovered from position and momentum on this incidence. Loss of rank on projecting to lines would require the slide
\[
\dot s=\pi,\quad \dot\pi=l^2/s^3,\quad
       \dot x=k^\sharp/s^2,\quad \nabla_{\dot x}k^\sharp=0
\]
to be tangent to it. These are the equations of a Euclidean straight line in spherical coordinates. Differentiating \(w_*\) gives
\[
\pi\partial_s w_*+(l^2/s^3)\partial_\pi w_*
       =-\frac{\tau^2}{s^2}\big(\kappa+(w_*/\tau)\sigma\big).
\]
The independent base derivatives would force both \(\kappa,\sigma\) constant since the ratio varies in the vertical variables. This contradiction proves dominance also here.

At the generic first tangency one may now choose a compatible place for the finite block choices and the gap back to \(A\). More explicitly, first take the free first jet field and independent direction pencil, then its ordinary tangent divisor. Position, frame, initial vertical momentum and vertical transfer bases stay generic there. Each vertical stage therefore lifts simply. For each internal gap its own bare line stays generic by the preceding calculations, so its finite optical data lift simply.

The only normal roots that can vanish there split as in \eqref{eq:SMOOTH:S7}. This gives integral series on the actual compositum by extending the place and using uniqueness of the separate lifts, as in \S\ref{sec:RECONSTRUCT:1}. These arguments only require one compatible component at \(M\). The exterior incidence will be free over the resulting residue, allowing arbitrary generic \(A\) flags on a given component.

\subsection{Conclusion}\label{sec:SMOOTH:8}

For either of the two possible switches, \S\S\ref{sec:SMOOTH:6}--\ref{sec:SMOOTH:7} supply the hypotheses of \S\ref{sec:RECONSTRUCT} for arbitrary \(h\), including the derivative formula \eqref{eq:RECONSTRUCT:2}. We still have to identify the exterior graph after the switch. The reconstruction in \S\ref{sec:RECONSTRUCT} shows that at a free transverse incidence at the first fold the switched line meets the same recentered graph.

This identification lets us compare the two discriminants in \S\S\ref{sec:FOLDS:2}--\ref{sec:FOLDS:3}. The comparison and its use in \S\S\ref{sec:FOLDS:4}--\ref{sec:FOLDS:5} are understood in the formal coordinates and finite truncations of \S\ref{sec:RECONSTRUCT:6}. What matters is that a \textbf{single} specular reflection at \(M\) preserves the tangent locus of each selected exterior graph. To obtain the contradiction in \S\ref{sec:AREA} we need one further fact in type H, a lower bound for the span when the normal varies.

At an H flag the pair \((X,u)\) of position and unit tangent direction has dimension five, since the varying plane normals give a dense union of tangent circles. Hence the position on the line varies on every component over the geometric generic line. The conormals in transverse position and direction coordinates have columns \((n,t n)\) for mark \(b+t u\), up to fixed level factors. Their span has dimension at least two.

If it has dimension two, the line of projective rank-one matrices they fill has one fixed factor by the determinant of a sum. As \(t\) varies this must be the normal factor. In particular the normal is algebraic over the line on that component, so the position-normal locus has dimension four (dimension five would allow a free normal in \(u^\perp\)).

At fixed tangent plane \((n,n\cdot X)\) the whole plane belongs to its position fiber. Indeed the varying mark fills its line algebraically, and at the original fixed position and normal the possible \(u\)'s fill the direction circle in the plane. Thus the plane family has dimension two. The lines in one plane give two-dimensional leaves for the annihilator of the span, since their velocities obey \(n\cdot\dot b=n\cdot\dot u=0\).

Normalize \(n^2=1\) on the selected cover. The symplectic orthogonal to those leaves is spanned, in foot and unit direction coordinates, by
\[
Y=(n,0),\qquad Z=(-(b\cdot n)u,n).
\]
They have nonzero pairing. The direction component of \([Y,Z]\) is \(Yn\), perpendicular to \(n,u\). If the normal map of the plane family has rank two, \(Yn=0\) would make the plane fixed to first order, contradicting \(Y(b\cdot n)=1\) then. If it has rank one, \(n\) is determined discretely by \(u\) on its fixed normal curve. Thus \(Yn=0\), and the transverse foot component of the bracket is \(-\operatorname{pr}_{u^\perp}Zn\), orthogonal to \(n\).

Vanishing would require \(Zn=-u\), impossible since the tangent to the fixed normal curve cannot contain every free \(u\) at fixed \(n\). Rank zero is impossible for a two-dimensional family of planes. This proves the needed failure of involutivity. Only the finite locus of position and first derivatives enters this calculation.

\clearpage
\section{Reconstruction and the joint discriminant}\label{sec:RECONSTRUCT}
How can we recognize the exterior graph from the data that survive at a fold? In finite transcendence degree an extra relation in the residue would lower the dimension. This argument loses its force in infinite transcendence degree, where we use relative differentials to locate the mark. We allow nonidentity gaps, whole blocks and dependence between algebraic choices inside and outside a block.

\subsection{The setup and the two specializations}\label{sec:RECONSTRUCT:1}

All fields are of characteristic zero. A ray always includes its momentum, with the level fixed. At each of the exterior marks \(A,B\) let \(J\) denote the field of position and all graph derivatives. In the path field \(E\) strictly between the two marks the resulting correspondence is
\begin{equation}
E(J_A)=E(J_B)=U.
\tag{\thesection.R1}\label{eq:RECONSTRUCT:1}
\end{equation}
Both are free incidences over \(E\). Thus the position has a free height and the remaining individual jets have their full field over position. The two relative degrees of transcendence are \(h_A-2,h_B-2\), possibly infinite. These equalities follow by choosing the height and then a transcendence basis over the position. In particular one degree is infinite exactly when the other is.

From the input of the first nonalgebraic block \(M\) in the middle the map back to the \(A\)-line is an algebraic symplectic map \(F\). Denote the field of the rest, starting at the \textbf{output} of \(M\), by \(G_0\). The block with \(F\) and \(G_0\) have independent transcendence parameters relative to this output. We keep their actual algebraic identifications.

At the first ordinary tangency of \(M\) use the following facts about the block, established in the smooth reduction.

\begin{itemize}
\item With the graph of its first mark fixed, the input projection to lines \(\pi\) is a fold. Its three tangential parameters \(\theta\) and one normal parameter \(w\) can be chosen so that input coordinates are \((\theta,z=w^2)\). In particular \(w\) has order one in the physical incoming normal. Take all individual graph jets and an independent tangent direction as generic center. Both exterior lines of the block and all lines needed for finite gap choices are algebraically generic there. The hypersurface traced by the input in its three tangential variables has conormal marking the contact of \(M\).
\item On the marked chart there is a second choice of the block fixing its output, agreeing on the divisor and obtained by a change \(C\) of the marked coordinates. When the total squared normal change is nonzero one reflects the input normally at the same point. Otherwise one chooses the other nearby intersection on the specularly reflected line and reflects back there. The block in this latter case acts by a single reflection followed by a slide-independent map. In both cases
\begin{equation}
\pi'=\pi C,\qquad
          \pi'-\pi=w\,V(\theta)+O(w^2),
\tag{\thesection.R2}\label{eq:RECONSTRUCT:2}
\end{equation}
where \(V\) is a nonzero multiple of the characteristic of the tangency hypersurface. Here \(C\) need not equal the map \(T^j\) on marks in \S\ref{sec:FOLDS:1}. Only its \textbf{projection} is \(\pi T^j\). The actual switch \(C\) changes the sign of \(w\) to first order.
\item All selected block and \(F\) data lift in integral powers of \(w\) at a compatible place. Other normal roots are either units with a chosen sign or have already been split as signed multiples of the first normal variable. The output is unchanged to all orders by the switch. The two line maps at regular points are locally symplectic with respect to the forms at the indicated levels.
\end{itemize}

Over the first jet field of \(M\) use the independent direction pencil. Tangency loses one parameter and the free normal restores it at each finite truncation containing the first jet, hence also for unrestricted jets. Lift the block roots on the selected branch by implicit solution. Choose a relative basis for \(G_0\) with independent residues. Comparing least \(w\)-orders proves independence over the block series on each finite subset.

Extend the place to the actual compositum, first over the pure transcendental part. Separability over the generic ray and basis gives simple algebraic lifts in integral powers after residue extension. Replacing constant basis lifts by Taylor translation in the output line preserves the residues and all relations. Indeed both presentations are finite étale on each finite sublist, so the idempotents selecting factors remain on their specified residue factors. The chain rule preserves the \(G_0\) equations. This argument requires no disjointness of optical sheets.

Write \(K_0\) for the resulting middle residue coefficient field, enlarged algebraically as needed. Its three coefficient differentiations are along the fixed \(M\)-graph and free tangent angle, acting by Taylor transport on \(G_0\). They commute in tangential coordinates. They can be constructed before choosing the fold coordinates by translating the first graph and slope variables, lifting the simple roots, and translating the later data by the induced increments on the output line.

Composition follows from the graph chain rule and uniqueness of simple lifts. In choosing \((\theta,z)\) use formal coordinates based on the fixed graph, for instance three line coordinates and the fourth measured from its critical value. A unit times the squared normal variable then gives \(z\). At a generic center the coefficients of this coordinate change require just the jets and separable lifts. We have embeddings
\[
\iota,\iota': E\longrightarrow K_0((w)).
\]
The second is the switched first one. It is injective because the marked coordinate substitution is invertible, with tangential translation, identity residue and \(w\mapsto -w+O(w^2)\). It fixes the output and \(G_0\). On the punctured chart the derivations in the four independent parameters, changed by the inverse ray differential at either exterior line, give precisely the phase identities of these embeddings.

Two observations about these embeddings will be useful.

\begin{enumerate}
\item One may join either exterior marking \textbf{freely in residue} at its line over \(K_0\), then transport it by simple intersection on that recentered graph. Its relative basis stays independent even over \(K=K_0((w))\) by reduction of the lowest coefficient in any finite relation. The full free product after extension to \(K\) thus embeds.

Indeed it is geometrically integral by free incidence, and any proposed kernel can be tested on a finitely generated subalgebra containing the basis elements for the particular finite algebraic expressions in the test. Alternatively each element algebraic over the retained pure basis lies in a field after localization at the nonzero basis polynomials. The independent residues make this localization legitimate.
\item If \(A\) was joined in this way, \eqref{eq:RECONSTRUCT:1} gives a free \(B\) over \(K\) as well, by extension of scalars from \(\iota(E)\). This is freeness in the \emph{field} and makes no assertion yet about the residues of \(B\). Since its bare line agrees for \(\iota,\iota'\), one can read \eqref{eq:RECONSTRUCT:1} backwards over \(\iota'(E)\) with that very same \(B\). All denominators in the inverse expression are nonzero in the series field.

Thus it gives a mark \(A'\), with its differential identities, on \(F(\pi')\), free over \(K\) there. To check differentiation, use the common \(B\)-line as phase coordinates. Both embeddings use the same \(G_0\) and output. Their pullbacks of the graph differentiation rules of \(B\) agree. Differentiating \eqref{eq:RECONSTRUCT:1} on each side now gives the assertion. This construction does not require a free pair of block copies on a common output.
\end{enumerate}

The goal is to show that with \(A\) freely joined in residue, the expression for \(A'\) is the switched hit on the \textbf{same} recentered graph. When \(h_A\) is finite we will reach this setup by initially joining \(B\). With infinite \(h_A\) we start by joining \(A\) itself.

\subsection{Possible limits of a marking}\label{sec:RECONSTRUCT:2}

Consider the line \(F(\pi)\) or \(F(\pi')\) and a marking \(Q\) on it satisfying the graph identities and free over \(K\). Here the full series may have coefficients involving the free residual marking. In a projective chart take the limiting point \(Q_0\) on the line at \(w=0\). Throughout this section rank refers to differentiation along the three tangential parameters with the individual graphs held fixed. The line has rank three, so the point has rank at least one by the two-dimensional pencil. Its rank is at most two by the graph identity, which holds in a regular projective chart as well by the chain rule. We claim the following.

\begin{itemize}
\item Rank one is impossible.
\item In rank two the point restores a transverse affine graph, with its full list of jets regular in some affine graph chart. The conormal of the three-dimensional line image \textbf{cannot be marked by \(Q_0\)}.
\end{itemize}

First suppose the point has rank one. By the formal rank theorem the hypersurface of lines is locally the lines meeting a curve in projective space. At fixed point both direction parameters are free by the immersed line map. The characteristic motion on this hypersurface is algebraic with all hypersurface jets algebraic along it. At finite position hold the point fixed and vary the unit direction with its pairing with the curve tangent fixed. This is a smooth conic germ at a generic such direction.

The assertion about the characteristic follows from the form \(du\wedge dX\) up to a nonzero constant. At infinity hold direction fixed on its direction curve and translate the perpendicular foot along the perpendicular to that curve within the direction tangent space. This too follows from the same form. The hypersurface jets follow algebraically by inverting an immersion minor with the fixed curve jets. In either case we work at generic parameters, so the rank condition gives the asserted parametrization and a nonzero tangent motion.

Pull this motion back through the algebraic symplectic \(F\). Its hypersurface jets also lift algebraically. The conormal of the ordinary \(M\)-tangency determines the marked point and tangent plane. Differentiating that point map and inverting a rank-two minor gives every graph derivative. This yields algebraic motion of the graph jets along the characteristic. At this tangency the characteristic turns the direction \(u\) by the unit normal \(n\) at the contact.

The position velocity is \(c u\) with \(c\,u\cdot D_u n=-1\), by differentiation of tangency. The vector \(u\) is a free tangent direction over the individual jet, contradicting the bound of one on the span of algebraic motion velocities in \S\ref{sec:FOLDS:4}. This contradiction uses only the first graph in the block, including in the case of infinite derivative fields.

In rank two use two position coordinates with an invertible derivative minor at \(w=0\). Inverting that minor on the series gives regular derivatives of the remaining coordinate as a function of the two, and does so at every order. Equivalently change formal variables to those two coordinates, one remaining tangent parameter and \(w\).

The rank-two identity at nonzero \(w\) says that the remaining position coordinate is independent of the last two parameters. Hence it is the Taylor graph at \(Q_0\). This argument applies in a projective chart. A graph lying entirely at infinity in residue would force the nearby point to stay at infinity as well, impossible. Use now a generic affine graph projection. Its jet transformations are rational by implicit differentiation.

If the image conormal marked \(Q_0\), the point would be determined over \(K_0\) by that conormal. So would all graph jets by the rank-two inversion. With a transverse hit this already determines the entire series over \(K\). At a tangent hit the germ is an ordinary tangency. Indeed the rank-three line map factors through the three-dimensional tangent incidence of the restored graph.

Vanishing second form in the chosen direction would give a kernel there by sliding the mark along that direction. Preparation therefore gives a quadratic over the series ring of the middle field. Either possibility contradicts the free height over \(K\). Conversely a tangent hit would mark the conormal by differentiation of incidence. This proves both claims.

\subsection{Finite exterior field}\label{sec:RECONSTRUCT:3}

Assume \(h_A<\infty\) and join \(B\) freely in residue, writing \(K_1=K_0(J_B^0)\). Then \(A\) is given by \eqref{eq:RECONSTRUCT:1} and free over \(K\). By \S\ref{sec:RECONSTRUCT:2} it restores a transverse graph with jet field \(J_A^0\) over the constants. Its entire expansion has coefficients in \(K_0(J_A^0)\), by simple intersection and Taylor translation, also after a generic affine graph change. Conversely in \eqref{eq:RECONSTRUCT:1} express each initial \(B\)-coordinate in terms of \(A\) and \(E\). Its constant term uses only these coefficients, even when division requires the first nonzero terms at positive orders. Thus
\[
K_0(J_A^0)=K_1,\qquad
              \operatorname{trdeg}_{K_0}K_1=h_A-2.
\]
This proves the required free incidence of \(A\) in residue. More explicitly, polynomial relations of the individual graph and line specialize in the regular chart. The unlocalized algebra of these generators over the ray field is geometrically integral by inclusion in the regular incidence field. A nonzero additional relation would lower the finite transcendence degree, by taking a finite subalgebra containing it and lifts of a full independent basis of the image. Consequently all nonzero individual denominators may now also be inverted.

We now apply \(C\) to the expression for \(A\) in \(E,J_B\). This keeps the later data and \(B\) fixed, by transitivity of Taylor transport on the unchanged output line. In the reflecting case the marked graph parameters of \(M\) change by a formal increment as well. Both along these tangential translations and along \(w\), the position and jet expressions at \(A\) obey the graph identities. The graph Taylor translations compose, so the switched expression is on the identical recentered graph. Through \eqref{eq:RECONSTRUCT:1} it is the required rational expression in the old and new block and gap data, later middle, and original \(A\). This equality of expansions is at a free transverse residual \(A\).

\subsection{A cotangent test when the exterior field is infinite}\label{sec:RECONSTRUCT:4}

For the differential argument we return to the original unspecialized fields in \eqref{eq:RECONSTRUCT:1}. Let \(D\) range over the four commuting coordinate derivatives of the phase. On the relative differentials \(\Omega_{U/E}\) use
\[
\nabla_D(f\,dg)=D(f)\,dg+f\,d(Dg).
\]
This is well defined since \(D\) preserves \(E\). It transforms linearly under a phase change of basis with coefficients in \(E\), since the relative differential of such a coefficient is zero.

For a graph \(y=f(x_1,x_2)\) with jets \(f_I\) put
\[
\beta_I=df_I-\sum_{j=1}^2 f_{I+e_j}\,dx_j,\qquad
    \mathcal U=\ker\big(\Omega_{J/\mathbb C}\longrightarrow J^2\big)
\]
using evaluation on the two graph derivatives. The \(\beta_I\) span this kernel. For either end, free incidence identifies \(U\otimes_J\mathcal U\) with \(\Omega_{U/E}\). In line coordinates \(x=b+a y\) this takes the individual differentials modulo \(dx_j-a_j df_0\), the precise quotient by tensor product and localization. These two relations project isomorphically onto the graph directions by transversality. On the remaining forms one obtains
\[
\nabla_D\beta_I=\sum_j(Dx_j)\,\beta_{I+e_j}.
\]
For example the differentials of \(Dx_j\) cancel on expanding \(d(Df_I)\). The formula on the individual field itself holds with graph coordinate derivatives.

Filter \(\mathcal U\) by the span of these forms through order \(k\). Its associated graded is a cyclic module over \(J[\xi_1,\xi_2]\), generated by the symbol of \(\beta_0\), with the variables acting by increasing indices. This is well defined since derivatives of coefficients have lower order. Let \(Z\) be the zero set of the homogeneous annihilator in graph covectors over an algebraic closure. With infinite transcendence degree it contains a nonzero covector. Indeed otherwise powers of both variables kill the module by the Nullstellensatz. This makes \(\mathcal U\) finite dimensional, contrary to the calculation of differentials by a transcendence basis.

On \(\Omega_{U/E}\) the induced filtration for this end is obtained by taking all phase derivatives of its order-zero generator through order \(k\), because \(dx\) has phase rank two. Its symbol set is the image of \(Z\) by the transpose of the phase differential of \(x\). To see this directly, the action of the four symbols factors by the surjection on symmetric algebras induced by that rank-two differential. The graded vector spaces are the individual ones with coefficients extended to \(U\).

The two resulting filtrations on the \emph{same} relative differential space are within a bounded shift \(s\) in both directions. Each generator is a finite linear combination of derivatives of the other. An operator of order \(p\) whose symbol kills the first graded module sends its filtration step \(k\) into step \(k+p-1\) for every \(k\). Its \(N\)-th power takes the second step \(k\) into the second step at most \(k+Np-N+2s\). With \(N>2s\) the \(N\)-th power of the symbol kills the other graded module. Thus the two symbol zero sets agree in common phase coordinates. All polynomial rings here have finitely many symbol variables.

In ambient position covectors take \(W_X\) to be the preimage of the span of \(Z\) under restriction to the graph tangent plane. This is a space defined over \(J\) by conjugation invariance of its normalized minors. The same rule is used in every copy of that individual marking. Its dimension is at least two and it contains the graph normal. On the ray \(l\) through \(X=b+t u\) it gives a nonzero subspace
\begin{equation}
\mathcal W(X,l)=
 \big\{\dot l\longmapsto \xi\cdot(\dot b+t\dot u):
                       \xi\in W_X,\quad \xi\cdot u=0\big\}.
\tag{\thesection.R3}\label{eq:RECONSTRUCT:3}
\end{equation}
Indeed lift a graph covector to one annihilating the ray direction by adding the unique normal multiple. Its pullback is exactly \eqref{eq:RECONSTRUCT:3}. The equality of the phase symbol spans shows that the inverse transpose of the derivative of the middle map from the line of \(A\) to the line of \(B\) carries \(\mathcal W(A)\) onto \(\mathcal W(B)\). Every nonzero such covector marks its position uniquely, also in the projective compactification. In transverse line coordinates its two columns are proportional with ratio the marked height, allowing the point at infinity. This property is closed for simultaneous projective limits of covectors and positions.

\subsection{Infinite exterior field}\label{sec:RECONSTRUCT:5}

Join \(A\) freely in residue. Read the identity of \S\ref{sec:RECONSTRUCT:4} over each of the two embeddings of \S\ref{sec:RECONSTRUCT:1}, using observation 2 there. Both use the same \(\mathcal W(B)\). Consequently the map sending \(F(\pi)\) to \(F(\pi')\) by changing the first block choice at fixed output transports \(\mathcal W(A)\) to \(\mathcal W(A')\) by inverse transpose. This comparison is at the level of \emph{phase} derivatives. In computing it the two maps to the unchanged output have the same image point and the derivatives of their common later path cancel. They are symplectic on the punctured chart, so for symplectic dual vectors the transformation is the ordinary derivative.

In the line coordinates of \eqref{eq:RECONSTRUCT:2}, namely \((\theta,z=w^2)\), we can absorb \(F\) into the coordinate change on both sides. The derivative on vectors then takes the form
\begin{equation}
I+O(w)+\frac{(V(\theta)+O(w))\otimes dz}{2w}.
\tag{\thesection.R4}\label{eq:RECONSTRUCT:4}
\end{equation}
Indeed the order-two part of the map difference can have a bounded derivative in the \(z\) column, which is included in the numerator correction. All other columns of the difference are \(O(w)\). The leading \(V\) is the transported characteristic, nonzero.

To see whether the singular part of this derivative contributes, choose a nonzero regular vector in the symplectic dual of \eqref{eq:RECONSTRUCT:3} at \(A\) with nonzero residue. We take its coefficients to be fixed in the transverse expansion, in a basis given by the individual rational rule regular at the free generic center. All such vectors are constant up to \(O(w^2)\) at fixed \(\theta\), since the line and the transverse \(A\) intersection on its fixed graph depend on \(w^2\).

If any such vector had nonzero \(dz\) component at zero, its image would converge projectively to the characteristic. The corresponding covector would mark the limit of \(A'\), contrary to \S\ref{sec:RECONSTRUCT:2} since it is then the conormal of the line hypersurface. Hence all of these \(dz\) components are \(O(w^2)\). The singular term in \eqref{eq:RECONSTRUCT:4} therefore tends to zero, leaving the \emph{same} nonzero limiting vector. Its dual marks both \(A^0\) and the limit of \(A'\), forcing those points to agree.

This equality holds as a function of the tangential parameters. The common position has rank two by \S\ref{sec:RECONSTRUCT:2}. Inverting a rank-two minor therefore gives identical restored graph jets. The switched expression for \(A'\) is the simple intersection on this very same graph, to all orders. This proves the desired assertion without counting the dimensions of infinite residual fields.

\subsection{Passing to the two tangencies}\label{sec:RECONSTRUCT:6}

What is established is a coefficientwise identity at a free \(A\) over the first-fold residue. One may thus introduce its own transverse graph initial condition as in \S\ref{sec:FOLDS:3}. In particular the conclusion is stronger than the equality of the projective marks at one point. Both the recentering and the lift in \(w\) use the initial jets of precisely that residual graph.

For use with infinite fields, the formal meaning of the other parameters is as follows. At a generic jet take a transcendence basis containing the three position coordinates, extending a basis for the finite field of position and first derivatives. Move height with the two projected graph coordinates fixed, and lift the remaining jets by fixing the extra independent parameters and lifting each simple algebraic element from its given value.

Then translate in the two graph directions by the commuting Taylor homomorphism. At fixed transverse parameters this is the graph with those initial jets, to every finite order. Additional variations of the low-order jet coordinates work in exactly the same way. At no stage must the set of all jets have a finite-dimensional analytic realization.

Choose an independent tangent flag and jets of \(A\) on a component over the middle residue. At each finite truncation containing first derivatives, let \(d\) be the transcendence degree of the truncated individual field. Its tangent flag has dimension \(d+1\), hence \(d-3\) relative to the line. The projection is generic on a component because the incidence adds one free angle. Independent relative parameters preserve genericity after residue extension.

Restore the initial height, setting all first-fold tangential increments to zero. Differentiating the prepared equation gives order one in its root for the normal angle at \(A\). Comparing least orders with lifted independent residue functions gives relative dimension at least \(d-2\), the full free dimension. The truncated incidence is geometrically integral as a subfield of the regular full incidence. Thus the substitution is injective, also with the other increments restored by specialization. This tests every numerator and denominator without subtracting infinite cardinals.

For reflection curves only the position and normal locus of \(M\) needs an algebraic arc. The tangent locus is submersive over the line. Motion along the tangent ray with normal varied by the graph rule changes the angle simply, and the larger incidence is smooth by the pencil presentation. Choose the arc in étale fiber coordinates and lift the remaining jets formally as above.

A generic line increment may precede the fiber increment. Translate each lifted jet back in the two graph coordinates to the initial section. Its separating basis values give the transverse increments and all other values agree by simple lifting. Thus the first-integral identities hold throughout the local marked chart. Formal Frobenius on the finite-dimensional line space suffices.

\subsection{The joint discriminant at a double tangency}\label{sec:FOLDS}
At the double tangency the two tangent covectors may be dependent. We vary the initial height of the exterior graph in its own jet variety before comparing the discriminants.
\subsection{The two projections at the first fold}\label{sec:FOLDS:1}
We collect the inputs for the remaining step of Proposition~\ref{prop:reduce}. A symplectic identity alone would give no meromorphic change of marking.

\begin{enumerate}
\item We keep the notation \(J,h,A,B,M,F,G_0,E\) of \S\ref{sec:RECONSTRUCT:1}. Type L means the normal and hence all jets are algebraic over the generic position. In type H the normal varies over it. If a nonalgebraic block survives, the shortest dependence across arbitrary intervening algebraic optics gives
\begin{equation}
E(J_A)=E(J_B),\qquad h_A=h_B.
\tag{\thesection.J1}\label{eq:FOLDS:1}
\end{equation}
Both markings are individually free over \(E\). In reverse the \(M\)-block is free in relative transcendence parameters over the later data with \(B\). A free incidence has relative dimension \(h-2\) over its line and is geometrically integral there.
\item At the ordinary first tangency use the double cover with input projections \(\pi,\pi'\) of \eqref{eq:RECONSTRUCT:2}, equal at \(w=0\). On the fixed graph \(M\) let \(T\) reflect and then select the other nearby intersection on the reflected line. Then
\begin{equation}
\fitformula{.83}{
\pi'=\pi T^j,\quad j=1\ \text{or}\ 2 .
}\tag{\thesection.J2}\label{eq:FOLDS:2}
\end{equation}
Here \(j=1\) for a nonzero total squared-normal change and \(j=2\) for the uncancelled zero-change block. This local relation is independent of critical angles elsewhere. The lifts in \S\ref{sec:RECONSTRUCT:1} leave the residual \(A\)-incidence free over the middle residue. For transverse \(A\), the switched \(A'\) on \(F(\pi')\) is rational in the two block and gap lifts, later data and initial \(A\)-incidence. Its \(w\)-series lies on the same recentered graph.
\item In type H it suffices to use the span bound of \S\ref{sec:SMOOTH:8} on one generic component. The algebraic-motion bound below uses only composition and recentering (\S\ref{sec:INCIDENCE:1}).
\end{enumerate}

For item~2 the graph on the transverse locus is the one with the individual derivatives at the residue \(A\). The reconstruction in \S\ref{sec:RECONSTRUCT} uses \eqref{eq:FOLDS:1} in both directions. It identifies the switched series coefficientwise on the free incidence, even at removable poles. No deformations of the actual cavity are assumed.

\subsection{Varying a graph and its tangent leaves}\label{sec:FOLDS:2}

All calculations below are local near generic complex data on the indicated irreducible varieties. One may use formal coordinates and algebraic coefficient extensions. Equivalently use analytic charts on the smooth locus, interpreting identities of Taylor coefficients at generic data as identities of germs. We explain the latter convention first for finite fields. For arbitrary fields use the formal coordinates of \S\ref{sec:RECONSTRUCT:6}. Throughout, first integrals can be taken in formal coordinates on the finite-dimensional line space.

If \(J\) has finite transcendence degree, it is finitely generated as a field. Once a finite graph truncation has full transcendence degree, the next layer is algebraic, and differentiating its separable equations recovers successive layers. On the smooth locus of a model of \(J\), the two graph derivations are commuting rational vector fields. They are independent by evaluation on the graph coordinates. On a regular chart they give local analytic coordinates \((x_1,x_2,\lambda)\) by their flows starting on a transverse section, with \(\lambda\) of dimension \(h-2\).

Graph position and all graph derivatives are the corresponding functions on this chart. At fixed \(\lambda\) they describe an actual graph by the chain rule. The section can be chosen algebraic in local implicit coordinates. Formal Taylor coefficients of the flows are rational on the regular jet variety. All higher derivatives may be obtained on one open chart by localizing at the finitely many denominators of the generating data and vector fields.

As in \S\ref{sec:FOLDS:1} the ambient position projection has rank three at the generic point. For fixed \(x\), a transverse section parameter, say \(\lambda_1\), therefore moves graph height to first order. This is also true in an arbitrary regular graph projection by a change of coordinates. For an ordinary tangent line \(l\) the discriminant of the two local intersections is a simple equation
\[
\Delta(l,\lambda)=0 .
\]
Indeed solve for the critical line parameter in the graph incidence function by the nonzero second directional derivative, and take the critical value times a unit. In particular \(\partial_{\lambda_1}\Delta\ne0\) for a suitable parameter since the derivative of the critical parameter makes no contribution. The ray differential at fixed leaf is proportional to
\begin{equation}
\fitformula{.83}{
\alpha(\dot b,\dot u)=N\cdot(\dot b+t\dot u),\qquad
                  X=b+tu,\quad u^2=1,\quad b\cdot u=0,
}\tag{\thesection.J3}\label{eq:FOLDS:3}
\end{equation}
where \(N\) is a normal to the graph. On a tangent incidence the line map is dominant, by rank three of the position projection and ordinary tangency. At L it is locally an algebraic isomorphism on a finite sheet. In fact there are three position variables and one tangent angle, and sliding \(X\) along \(u\) with \(u\) fixed is ruled out by the nonzero second form. At H there may be positive-dimensional fibers over a ray.

An identity of formal expansions at generic jet data can be used jointly in local analytic charts by straightening the graph derivations as above and preparing the simple or quadratic equations on the common chart. The relevant maps are analytic there. Their coefficients vanish identically if they vanish in the function field, by clearing algebraic chart denominators order by order. In particular no convergence of a graph at a singular point of its algebraic model is required. All derivative, incidence and bracket tests below concern generic charts only.

\subsection{The two-variable square test with a transverse initial condition}\label{sec:FOLDS:3}

A square root in the transverse completion alone would tell us too little. In the cusp example of Remark~\ref{rem:completion} the binomial expansion gives such a root, although the discriminant has odd order along a prime of the joint ring. We therefore vary the initial condition of the exterior graph independently of the first fold. This supplies a transverse parameter even when the two conormals on ray space coincide.

Fix compatible generic tangent flags of \(M\) and \(A\) over \(L,F(L)\), with independent transcendence parameters over the bare line and the compatible finite choices, on the proper sheet of \(F\). Let \(\theta\) be three coordinates on the \(M\)-fold. Keeping the leaf of \(M\) fixed for now, we vary the \textbf{initial condition of the exterior graph} by \(\lambda\) as in \S\ref{sec:FOLDS:2}, starting at this \(A\) tangency. We work with
\begin{equation}
\fitformula{.83}{
\begin{aligned}
       d&=\Delta(F(\pi(\theta,w)),\lambda),\\
       d'&=\Delta(F(\pi'(\theta,w)),\lambda),\\
       S&=k[[\theta,w,\lambda]],\qquad
       R=S[a]/(a^2-d)
 \end{aligned}
}\tag{\thesection.J4}\label{eq:FOLDS:4}
\end{equation}
over an algebraically closed coefficient field containing the joint center. We may absorb a unit into \(a\) or the prepared discriminant. Because \(d_{\lambda_1}\) is a unit, both \(R\) and \(R/(w)\) are regular local domains. The original height and graph jets are regular in \(R\). This regularity persists when the two ray conormals are parallel, even identical as functions of their common ray.

\begin{lemma}[Square in the joint field]\label{lem:joint}
\(d'\) is square in \(\operatorname{Frac}R\).
\end{lemma}
\begin{proof}
To justify application of \S\ref{sec:FOLDS:1} item 2, put \(k_1=\operatorname{Frac}(R/(w))\). Embed \(R\) in \(k_1[[w]]\) with \(\theta,\lambda\) fixed and \(a\) lifted from its simple residue root. The embedding is injective because in the free basis \(1,a\), at the least coefficient of \(w\) there can be no cancellation since \(d|_{w=0}\) is a regular parameter in \(k[[\theta,\lambda]]\).

Freeness of the restored transverse \(A\) modulo \(w\) follows at every finite truncation from \S\ref{sec:RECONSTRUCT:6}, even over the entire infinite middle residue. For finite fields of jets the joint center with later data has transcendence degree
\[
(h_M+1)+(h_A+1)+(\operatorname{trdeg}G_0-4)-4 .
\]
The two flags contribute their tangent dimensions, the later data their relative basis, and identification of lines removes four. Finite choices have no effect, including coincident rational flags of relative dimension zero. Independent center functions retain independent constant terms. The angle at \(A\) is a unit times \(a\) modulo \(w\) by differentiating the prepared equation. As in \S\ref{sec:RECONSTRUCT:6}, this restores exactly the missing dimension, even with only \(\lambda_1\) varying. Geometric integrality gives the embedding and the flows of \S\ref{sec:FOLDS:2} retain the graph identities.

Lift the initial graph to \(k_1[[w]]\) with \(\lambda\) held fixed. The first nonzero denominator coefficient in the meromorphic reconstruction is rational in the residue data and survives by injectivity. All inputs, including both block lifts, the gap and the later Taylor data, belong to \(\operatorname{Frac}R\). So does the switched height.

Its series satisfies the prepared quadratic on \(F(\pi')\). Indeed translation of the graph to the simple residue root composes with translation along \(w\), with the same initial jets and no derivative of \(\lambda\). The equation transferred back to \(\operatorname{Frac}R\) is polynomial in the height. No power series is evaluated at a possible pole at the closed center.
\end{proof}

Integral closedness gives a root \(h_0+a h_1\in R\), with \(h_i\in S\). Its reduction modulo \(w\) is \(\pm a\), since \(d'=d\) there and the residue ring is a domain. Thus \(h_1\) is a unit and \(2h_0h_1=0\), so
\begin{equation}
d'=d\,h_1^2 .
\tag{\thesection.J5}\label{eq:FOLDS:5}
\end{equation}
Consequently \(T^j\) preserves the ideal of \(d\). It follows that \(T\) preserves the same ideal. Indeed \(T\) fixes the whole fold pointwise, and \(w\) maps to \(w+O(w^2)\) because the reflection and the other-root interchange both negate the normal angle to first order. Its linear map at the center is unipotent, with \(\lambda\) fixed. On each finite local jet quotient the induced operator is unipotent by the degree filtration, hence is a polynomial in its \(j\)-th power by the finite binomial expansion. The ideal is closed for the maximal-ideal topology, giving the assertion.

We have proved the following assertion on nearby charts, including variations of the starting \(M\)-jet. Use the smooth locus of the ordinary tangent incidence, its local coordinates of \S\ref{sec:FOLDS:2} and the independent choices above. Formula \eqref{eq:FOLDS:5} is a generic Taylor identity, so the resulting tangency preservation holds for these families by the analytic convention of \S\ref{sec:FOLDS:2}. Equivalently it holds after adjoining transverse parameters of \(M\) to \eqref{eq:FOLDS:4} as well, since simple lifts there are taken at fixed transverse parameters, and the identical dimension check uses the original constant terms.

\begin{corollary}[Preservation of the exterior leaf]\label{cor:leaf}
If \(X\) is a nearby \(M\)-mark on \(L\) and \(F(L)\) is tangent to a nearby \(A\)-leaf on the specified local chart, then \(F(R_XL)\) is tangent to the \textbf{same} \(A\)-leaf there. Here \(R_X\) is ordinary specular reflection at that mark.
\end{corollary}

This statement is local at the chosen joint flag. It does not require that the physical event at \(M\) be specular. For the application below the \(A\)-leaf may be selected independently at every initial line. Merely transporting the conormal of an unspecified leaf would be weaker.

\subsubsection{Why the two completions suffice}\label{sec:FOLDS:3.1}

Here are further details of the substitution in \eqref{eq:FOLDS:4}. They apply if the graph field has infinitely many generators. Only finitely many transverse parameters are made indeterminates at one time. Put all other initial data in the coefficient field, with the independent choices of \S\ref{sec:RECONSTRUCT:6}. Let \(D=R/(w)\), let \(a_0\) be the residue of \(a\), and let \(\mathfrak n\) be the maximal ideal of \(D\). The normal-angle element \(a_0\) is nonzero and is a parameter of \(D\). The injection into \(\operatorname{Frac}(D)[[w]]\) takes
\[
a \longmapsto a_0\sum_{j\ge0}\binom{1/2}{j}
       \left(\frac{d(\theta,w,\lambda)-d(\theta,0,\lambda)}{a_0^2}\right)^j .
\]
In particular the coefficient of \(w^i\) uses at most \(a_0^{-2i}\) as denominator apart from units. The initial prepared root, and the incidence coordinates evaluated on it, therefore have \(w^0\) terms in \(D\), with displacements from the joint center in \(\mathfrak n\). The same holds for their coordinate derivatives computed by simple solution at the generic \(w=0\) point, allowing powers of \(a_0\) in their denominators.

For an explicit composition rule take a series \(H(z)\) over the coefficient field at the joint center and a series \(z(w)=z_0+\sum_{i\ge1}z_iw^i\) with \(z_0\in\mathfrak n\) and \(z_i\in\operatorname{Frac}(D)\). This can be vector-valued. Through \(w^n\) the substituted expression is the finite sum
\[
\sum_{|\alpha|\le n}\frac{\partial^\alpha H(z_0)}{\alpha!}
                      (z(w)-z_0)^\alpha \pmod{w^{n+1}} .
\]
The coefficients involving \(H\) converge in \(D\) for its \(\mathfrak n\)-adic topology. All remaining denominators at this order can be cleared by a single nonzero element of \(D\). Approximating by polynomials in \(z\) proves that this operation respects multiplication and successive recentering, including for a unit that is removed in quadratic preparation. This is exactly the rule for the actual simple-root expansions of the switched point.

The graph variables have their residue displacements in \(\mathfrak n\), and the variable \(w\) itself has zero residue. An arbitrary meromorphic rational expression need not have this property. For the expression supplied by \eqref{eq:FOLDS:1} it follows \textbf{after} the equality of expansions at a free transverse incidence has been proved. Hence its prepared quadratic vanishes in the embedded field and then in \(\operatorname{Frac}(R)\).

To pass from finite sets of transverse parameters to the whole marked graph, first solve \(d=0\) for \(\lambda_1\) by its unit derivative. In the resulting restriction of \(d'\), each coefficient of bounded total degree uses only finitely many graph jets. Their simple algebraic lifts involve only finitely many members of the separating bases in \S\ref{sec:RECONSTRUCT:6}. Varying just these members therefore gives the same coefficient, which vanishes by \eqref{eq:FOLDS:5}. The same finite dependence holds for the single reflection, by the finite jet argument above. This passage restricts regular tangency equations only. It requires no specialization of a meromorphic inverse at a pole.

\begin{remark}[The transverse completion]\label{rem:completion}
The distinction can be seen already with \(d=\lambda+w^2,\ d'=\lambda+w^2+w^3\). At fixed \(\lambda=0\) both roots have integral series. Even in \(\operatorname{Frac}(D)[[w]]\) a square root of \(d'\) exists by binomial expansion around \(a_0\). But here \(R=k[[w,a]]\) with \(\lambda=a^2-w^2\), and \(d'=a^2+w^3\) has odd order at the irreducible cusp. Indeed the monic quadratic in \(a\) does not split over \(k((w))\) by the odd valuation. Thus the square root cannot lie in \(\operatorname{Frac}(R)\). The rational inverse from the actual incidence fields is what excludes this example in \eqref{eq:FOLDS:4}. A root in the completed field alone would give no such exclusion.
\end{remark}

\section{Characteristic directions and transverse area}\label{sec:AREA}
The joint discriminant has reduced the switch to a symmetry under ordinary reflection. To contradict this symmetry we must control a whole arc of reflected lines. An algebraic arc may have the prescribed characteristic direction at its initial point alone. A transverse area form will force tangency along the arc.
\subsection{A distribution on the line space of the exterior mark}\label{sec:FOLDS:4}

A motion called algebraic below is a one-parameter germ with all stated coordinates algebraic over the rational function field of the parameter, allowing an extension of the coefficient field. At a generic graph jet let \(D_X\) be the span of the initial position velocities of algebraic motions with algebraic jets on that \textbf{fixed} recentered graph. Then
\begin{equation}
\dim D_X\le1.
\tag{\thesection.J6}\label{eq:FOLDS:6}
\end{equation}
Indeed \(D_X\) is in the tangent plane and defined over the jet field by invariance of its normalized Plücker coordinates under coefficient automorphisms. It has a real structure for real graph labels. If two independent velocities existed, compose the two motions. The first translates the jet field by its graph motion. This is a field embedding into series with the given constant terms by the graph derivative rule.

Extend to the coefficient field of the second motion by fixing independent elements and lifting separable algebraic elements with their original values. Translate the second motion's coefficients this way. Composition is on the graph by the chain rule, algebraic in the two parameters, and has full position rank. This makes the graph algebraic, contrary to the hypothesis. Polynomial independence under coefficient extension here follows by finite row rank of the coefficient lists of monomials, or by formal recentering and its inverse.

We construct a locally algebraic involutive distribution \(\mathcal B\) of dimension at most two on the line space at \(A\). It will contain the velocities of the algebraic ray curves given by \S\ref{sec:FOLDS:3}. In dimension two it is symplectic and its symplectic orthogonal is \textbf{not} involutive.

\subsubsection{Type L at A}\label{sec:FOLDS:4.1}

Use the algebraic tangent chart
\[
(X,u),\qquad u^2=1,\qquad u\cdot n(X)=0
\]
with \(n\) a chosen unit normal on the finite position cover. These are four variables, étale over ordinary tangent lines, as explained in \S\ref{sec:FOLDS:2}. A tangent incidence of a fixed leaf is obtained by letting \(X\) vary in that leaf. The plane field \(n^\perp\) is integrable because the two graph derivatives commute and agree with the unique lifts to the finite position cover. Write \(S(v,u)=u\cdot D_v n\) on this plane, a symmetric bilinear form. The letter \(S\) here denotes the second form only. It is not identically zero at the generic jet, since that would make the graph planar.

Define \(\mathcal B\) by \(\dot X\in D_X\), with the tangent angle free. It is involutive, being the inverse image by a submersion of a line or zero distribution on the position cover. Algebraic ray motion within the same tangent leaf lifts to algebraic position and jets by the finite cover. Its initial velocity lies in \(\mathcal B\) by definition of \(D_X\). The assertion applies at every generic parameter of such a motion by recentering.

Suppose \(\dim D_X=1\), and choose a unit field \(v\) along it, possible by the real structure and an algebraic lift. Choose the oriented orthonormal basis \(v,f=n\times v\) and write \(u=cv+sf,\ z=-sv+cf\), with \(c^2+s^2=1\). In \((\dot X,\dot u)\) order a basis of \(\mathcal B\) is
\[
(0,z),\qquad (v,-S(v,u)n).
\]
The line symplectic form pulls back to a nonzero constant multiple of \(\sum du_i\wedge dX_i\). Its pairing on these vectors is proportional to \(-s\ne0\) generically. The orthogonal plane has a basis of fields \(P,Z\) with
\begin{equation}
\fitformula{.83}{
\begin{array}{c|cc}
      & \dot X & \dot u\\ \hline
 P    &u&-S(u,u)n\\
 Z    &n&\big(S(v,u)/s\big) z-(u\cdot D_n n)n .
 \end{array}
}\tag{\thesection.J7}\label{eq:FOLDS:7}
\end{equation}
Indeed the defining constraints are \(z\cdot\dot X=0\) and \(v\cdot\dot u+S(v,u)n\cdot\dot X=0\). The position component of \([P,Z]\), paired with \(z\), is
\[
S(u,z)-S(v,u)/s.
\]
If this vanished identically, multiplying by \(s\) and evaluating the polynomial at \(s=0\) and at \(c=0\) would give \(S(v,v)=S(v,f)=0\). The remaining term \(cs^2 S(f,f)\) would force the whole second form to vanish. Thus the orthogonal distribution is not involutive.

\subsubsection{Type H at A}\label{sec:FOLDS:4.2}

Fix a geometric component of tangent flags over the generic line. Let \(W\) be the span of \eqref{eq:FOLDS:3} over that component. \S\ref{sec:SMOOTH:8} gives \(\dim W\ge2\). Put \(\mathcal B=\operatorname{ann} W\), with the finite sheet of the span understood. A distribution of dimension at most one is involutive. In dimension two, \S\ref{sec:SMOOTH:8} proves involutivity of \(\mathcal B\) and failure of involutivity of \(\mathcal B^\omega\).

In that case the normal is constant projectively on the component, the height varies, and the two independent forms with columns \((N,tN)\) have nonzero symplectic pairing, proportional to \((t'-t)N^2\). Thus \(\mathcal B\) is symplectic. These uses of \S\ref{sec:SMOOTH:8} need no relation between \(A\) and \(M\).

To test a motion against \(W\) take finitely many generic flags spanning \(W\), chosen independently over the line in this component. If a nearby output line is tangent to each of those fixed recentered graph leaves, its velocity lies in \(\mathcal B\). Indeed their conormals annihilate that velocity. The lifted flags remain in the local sheets of the chosen component and still span by a nonzero minor.

For the sheet assertion one may extend the line field to define the component, work on a regular local branch of that finite extension and avoid the intersections of distinct components. The incidence projection is smooth at the generic points, and a near contact on a fixed leaf continues its jet by the graph equations. This is sufficient even when the full set of flags is infinite.

In what follows pull \(\mathcal B\) back by \(F\) to the input line chart of \(M\). All its asserted properties are invariant under this algebraic symplectic isomorphism.

\subsection{Algebraic reflection curves}\label{sec:FOLDS:5}

Start at a generic tangent of \(M\) on the line \(L\). With \(L\) fixed, vary the \(M\)-mark, including its individual jets, on the \textbf{algebraic incidence}. For an infinite field take an algebraic curve only in the position and normal coordinates and lift the rest formally as in \S\ref{sec:RECONSTRUCT:6}. Choose a local curve algebraic in these coordinates across \(w=0\) with nonzero derivative of \(w\).

This is possible because both the full incidence and its tangency divisor project submersively to the generic line. Explicitly, the mark can slide along the line to first order in the tangent graph direction \(u\), with jets differentiated by the graph rule. This changes \(u\cdot n\) by the nonzero second form in direction \(u\). Extend this velocity to an algebraic arc on the smooth fiber by étale coordinates. Further along the arc the individual graph leaf is allowed to change.

The lines
\[
L_t=R_{X(t)} L
\]
are algebraic in \(t\). At \(t=0\) their velocity is a nonzero multiple of
\begin{equation}
C_M=\omega^{-1}\alpha_M .
\tag{\thesection.J8}\label{eq:FOLDS:8}
\end{equation}
Indeed specular reflection changes direction by \(-2(u\cdot n)n\), and the mark remains on \(L\), so the line turns about the initial mark at that instant. These assertions use the ordinary specular switch from \S\ref{sec:FOLDS:3}, even at a conversion.

\textbf{Tangency to \(\mathcal B\).} For type L at \(A\), choose its generic tangent flag above \(F(L)\). By \S\ref{sec:FOLDS:3} the algebraic curve \(F(L_t)\) stays on the tangent hypersurface of its fixed recentered graph. The lifted position and jets are algebraic along the curve. This is an algebraic motion allowed in \eqref{eq:FOLDS:6}, hence the curve is tangent to \(\mathcal B\) after pullback. At H choose the finite basis of flags of \S\ref{sec:FOLDS:4.2}. The same \S\ref{sec:FOLDS:3} applies to every one of the finitely many choices on the same sheet of \(F\), because the initial exterior incidence is free over the middle residue. All corresponding tangencies are preserved, giving the same conclusion.

This tangency holds on the entire nearby fiber. At L it is algebraic in the input line and choices since \(D_X\) is defined over \(J_A\). At H the independent flags and finite basis vary by submersion. For each nearby initial line join a tangent mark to a nearby transverse one by an algebraic arc, using straight lines in étale fiber coordinates as in \S\ref{sec:RECONSTRUCT:6}. Such arcs fill a neighborhood and preserve all local first integrals of \(\mathcal B\). These integrals are on line space even though the chosen exterior leaves can vary with the starting line.

We need two facts about \eqref{eq:FOLDS:8}.

\begin{itemize}
\item If \(M\) is H, even one geometric component of the generic choices of \(C_M\) spans at least two dimensions by \S\ref{sec:SMOOTH:8}. Nearby flags on that component suffice by algebraic density.
\item If \(M\) is L, \(C_M\) is a line field on the finite tangent sheet. \textbf{No regular algebraic curve through a generic such line is everywhere tangent to \(C_M\).} Otherwise lift it to the \(M\) position and jets, algebraically. In the tangent chart the characteristic is precisely the first row of \eqref{eq:FOLDS:7}, as follows also from \eqref{eq:FOLDS:3}. Its position moves in the nonzero tangent direction \(u\). Since the line stays tangent, this is motion on a fixed \(M\)-leaf by the integrable plane field and the jet identities. It would put \(u\) in \(D_X\) at \(M\). But \(u\) is an independent tangent direction over the individual jet, and \eqref{eq:FOLDS:6} holds for \(M\) too.
\end{itemize}

It follows that \(\dim\mathcal B\ge2\). In dimension zero \eqref{eq:FOLDS:8} is impossible, and in dimension one either the H span is too large or the curves just constructed are integral curves of the characteristic line field at L. Hence \(\dim\mathcal B=2\).
It remains to constrain the \emph{whole} arc. Its initial velocity alone cannot distinguish a nonalgebraic characteristic from an algebraic curve tangent to it. The transverse two-form below forces every velocity into a single algebraic line on the finite sheet.
We now use only smooth finite-dimensional algebraic incidence charts, with fixed-leaf tangency from \eqref{eq:FOLDS:5}, the motion bound \eqref{eq:FOLDS:6} and the span calculation of \S\ref{sec:SMOOTH:8}.
\subsection{A local statement on a symplectic fourfold}\label{sec:AREA:1}

Let \((L,\omega)\) have dimension four over a characteristic-zero field. Let \(\mathcal B\) be an involutive rank-two subbundle, symplectic at the generic point. At such a point we form the symplectic orthogonal \(\mathcal H=\mathcal B^\omega\) and define the transverse area form by
\[
\Omega(Y,Z)=\omega(\operatorname{pr}_{\mathcal H}Y,
                          \operatorname{pr}_{\mathcal H}Z).
\]
Here projection is along \(\mathcal B\). Thus \(\Omega\) has kernel \(\mathcal B\) and \(\omega-\Omega\) has kernel \(\mathcal H\). When the data are algebraic, so is \(\Omega\).

\begin{lemma}[Transverse area identity]\label{lem:area}
Let \(U,V:I\to L\) be submersions from a regular incidence chart. Allow finite étale choices, always working on a sheet where \(U,V\) take values in a common line chart. Assume the following.

\begin{enumerate}
\item A local section of \(U\) satisfies \(V=U\) there.
\item The differential \(dV\) sends \(\ker dU\) into \(\mathcal B\).
\item At a general point there is a four-plane in the incidence tangent space on which \(dU,dV\) are isomorphisms and \(dV(dU)^{-1}\) is symplectic.
\end{enumerate}

Then in a formal neighborhood of the section
\begin{equation}
V^*\Omega=U^*\Omega .
\tag{\thesection.A6}\label{eq:AREA:A6}
\end{equation}
Consequently \(dV(\ker dU)\subset\ker d\Omega\). Wherever \(d\Omega\ne0\), the latter kernel is a single line in \(\mathcal B\).
\end{lemma}
\begin{proof}

To prove this, observe that \(d\Omega(B_1,B_2,Y)=0\) for \(B_i\) in \(\mathcal B\), by involutivity. Thus \(d\Omega=\vartheta\wedge\Omega\) for some one-form \(\vartheta\), as follows by taking two covectors annihilating \(\mathcal B\) as the first members of a coframe. In particular, if \(d\Omega\ne0\) then \(\ker d\Omega=\mathcal B\cap\ker\vartheta\) has rank one. Take coordinates \((x,t)\) with \(U=x\) and the section \(t=0\). All the terms of \(V^*\Omega\) involve only \(dx\)'s by assumption 2. Cartan's formula gives
\[
\partial_{t_i}(V^*\Omega)=(V^*\vartheta)(\partial_{t_i})\,V^*\Omega .
\]
Dividing the coefficients by any unit coefficient makes their ratios independent of \(t\). At zero the two pullbacks agree by assumption 1. Thus they are proportional by a unit. On the plane of assumption 3 the symplectic map carries their kernels into each other, hence carries the symplectic orthogonals into each other. On the orthogonals the two-form agrees with the symplectic form. This fixes the unit as one, proving \eqref{eq:AREA:A6}. Differentiate it and use surjectivity of \(dV\) to obtain the kernel inclusion. All the identities survive at the section. This proof uses neither a choice of transverse first integrals nor numerical convergence of the formal section.
\end{proof}

Another expression for the test follows for \(Y,Z\) in \(\mathcal H,\ X\in\mathcal B\) from \(d\omega=0\), giving
\[
d\Omega(Y,Z,X)=\omega([Y,Z],X).
\]
Thus \(d\Omega\ne0\) is equivalent to failure of involutivity of \(\mathcal H\). We give direct computations of this nonvanishing for the two ray geometries.

\subsection{Algebraic normal over position}\label{sec:AREA:2}

An algebraic normal need not make the graph algebraic. The exponential graph in Remark~\ref{rem:exp} illustrates the remaining freedom. To detect it we compute how the transverse area varies as the tangent direction turns at a fixed mark.

Let \(X\) be the tangent mark, \(n=n(X)\) a unit normal and \(v\) a unit vector along the space of algebraic motion of the graph, which in this case has dimension one. With \(f=n\times v\), we write
\[
u=c v+s f,\qquad z=-s v+c f,\qquad c=\cos\theta,\quad s=\sin\theta .
\]
These are ordinary étale circle coordinates at a generic tangent direction. Divide the line symplectic form by its fixed momentum length, obtaining \(\omega=\sum_i du_i\wedge dX_i\). Write \(S(a,u)=u\cdot D_a n\) on the tangent plane. The distribution is given by \(dX\parallel v\). In the moving coframe \((v^\flat,f^\flat,n^\flat,d\theta)\), with the first three forms acting on \(dX\), one has
\begin{equation}
\Omega=-\frac{S(u,u)}s\, f^\flat\wedge n^\flat .
\tag{\thesection.A7}\label{eq:AREA:A7}
\end{equation}
Indeed \(\omega(v,\partial_\theta)=s\) makes the vertical plane symplectic, and the Pfaffian in this frame is \(-S(u,u)\). For example if \(D_nu=H z-(u\cdot D_n n)n\) at fixed angle, the two entries pairing \(v,f\) with \(n\) are \(-S(v,u)+sH,-S(f,u)-cH\). The angle entries are \(s,-c,0\), giving the claimed Pfaffian. Since \(\omega-\Omega\) has rank two, its Pfaffian is zero, yielding \eqref{eq:AREA:A7}. Conversely this determines the unique coefficient with the given vertical kernel.

The coefficient varies with \(\theta\). A constant would change sign under \(u\mapsto-u\), hence be zero, contrary to the nonzero second form. Thus \(d\Omega\ne0\) by its angle component. This includes a rank-one second form and requires no curvature sign. The calculation works on the finite position cover since the chosen direction depends only on those coordinates.

\subsection{Varying normal over position}\label{sec:AREA:3}

When the conormal span has dimension two, the leaves on lines are the lines in a two-dimensional family of planes \(n\cdot X=h\), by \S\ref{sec:SMOOTH:8}. Keep the same normalization of \(\omega\). In unit-direction and foot coordinates \(u,b\), the transverse form is
\begin{equation}
\Omega=(n\cdot du)\wedge(n\cdot db).
\tag{\thesection.A8}\label{eq:AREA:A8}
\end{equation}
Indeed it has the required kernel and agrees with \(\omega\) on \((n,0),(-(b\cdot n)u,n)\) in foot, direction order. These vectors span the orthogonal. Replacing the foot by any \(X=b+t u\) in \eqref{eq:AREA:A8} adds only a multiple of the first factor to the second.

If the normal map has rank two, write \(h=h(n)\) and \(Y=h n+\nabla_{S^2}h\). Choose \(X=Y+t(n\times u)\) on the line. Then \(n\cdot du=-u\cdot dn\) and \(n\cdot dX=-t(n\times u)\cdot dn\), so \(\Omega\) is \(t\) times the oriented area form on the unit normal sphere. Its derivative in the offset \(t\) is nonzero.

In rank one let the plane parameters be \((\psi,h)\) with \(n=n(\psi)\) and \(n'\ne0\). Then
\[
\Omega=-(u\cdot n')\,d\psi\wedge dh .
\]
The coefficient varies with the free angle of the line in the plane, so its derivative in that direction is generically nonzero. Rank zero would give at most a one-dimensional family of planes. This completes the calculation in all cases.

\subsection{Applying the area identity to a whole incidence}\label{sec:AREA:4}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:reduce}]
To apply the area calculation to the reflection, we pull the exterior distribution back by the intervening algebraic symplectic map \(F\) to the input ray space at \(M\), as in \S\ref{sec:FOLDS:5}. Let \(I\) use just the position and normal locus of \(M\) and a free direction through the mark. Denote the incident ray by \(U\) and the ordinarily reflected ray by \(V\). Both are submersions near an ordinary tangent, since the position projection is submersive and reflection in the given tangent plane is invertible. The tangent flags admit a local section over \(U\) by the same transversality as in \S\ref{sec:RECONSTRUCT:6}. It may be chosen algebraically in étale coordinates. On it \(V=U\).

Condition 2 of Lemma~\ref{lem:area} follows on the entire fiber by \S\ref{sec:FOLDS:5}. In type H differentiate tangency to each of the finitely many exterior leaves to obtain annihilation by their span. At L lift algebraic arcs in every étale fiber direction. Their exterior markings and jets are algebraic motions on the fixed leaf. The first-jet lifts of \S\ref{sec:RECONSTRUCT:6} justify both arguments at arbitrary nearby marks.

If the distribution has dimension below two, the initial velocity obstruction of \S\ref{sec:FOLDS:5} already applies. Otherwise \S\S\ref{sec:AREA:2}--\ref{sec:AREA:3} give a symplectic rank-two subbundle with \(d\Omega\ne0\). To check assumption 3 at a transverse mark, fix the recentered \(M\)-graph and use its two position and two direction derivatives. These give a four-plane on the first-jet incidence. Both differentials are invertible there and their comparison is symplectic by the specular law. The four-plane need only exist, so its dependence on second derivatives of the fixed graph poses no restriction on first-jet variations.

We can now use \eqref{eq:AREA:A6} to constrain the reflected velocity. At tangency a mark sliding infinitesimally along \(u\), with its graph derivatives varied by the graph rule, gives a reflected velocity equal to a nonzero multiple of the characteristic of \(M\), as in \eqref{eq:FOLDS:8}. It must belong to the single algebraic line \(\ker d\Omega\). At a varying \(M\)-normal this is impossible by the span of these velocities on a generic component, since all the finite ray sheets have been fixed.

At an algebraic \(M\)-normal it identifies that characteristic with \(\ker d\Omega\) on the local tangent sheet of \(M\). The entire image of each algebraic fiber arc under \(V\) is now tangent to this line field by \eqref{eq:AREA:A6}. Choosing one with the nonzero initial velocity just described gives a forbidden algebraic characteristic curve, by \S\ref{sec:FOLDS:5}. Thus the two small tangent spans are excluded.

Only the ordinary reflection enters this form calculation. The derivation of that reflection from a switch that may change physical velocity type is exactly where the simultaneous discriminants of \S\ref{sec:FOLDS:3} are used.
Thus no nonalgebraic block survives in a minimal list, and \S\ref{sec:INCIDENCE:1} brings us back to real algebraic sheets.
\end{proof}

\begin{remark}[A graph with algebraic normal]\label{rem:exp}
For example, take \(z=\exp x\) extended freely in \(y\). On its position cover the normal is proportional to \((-z,0,1)\). The algebraic motions span precisely \(\partial_y\) by \eqref{eq:FOLDS:6}. Write \(u=(p,t,zp)\), \(p=(1-t^2)^{1/2}/(1+z^2)^{1/2}\). Then
\[
\fitformula{.98}{
\omega=p_z\,dz\wedge dx+
            dt\wedge\big(dy+p_t(dx+z\,dz)\big),\quad
 \Omega=p_z\,dz\wedge dx,\quad
 d\Omega=\frac{zt p}{(1+z^2)(1-t^2)}dt\wedge dz\wedge dx .
}
\]
The resulting line is exactly \(\partial_y\), although the characteristic of this graph moves the mark along \(u\). This calculation illustrates the extra restriction imposed on a full arc, beyond prescribing its initial tangent.
\end{remark}

\subsection{Scope for smooth walls}\label{sec:FOLDS:6}
This proves Lemma~\ref{lem:Reduction} for unrestricted derivative fields. The positive-excess algebraic list is excluded in \S\ref{sec:INTERLEAVED}. For the measure passage see \S\ref{sec:NULLITY:1}, and for identification of the boundary coefficients see \S\S\ref{sec:SPECTRUM:1}--\ref{sec:SPECTRUM:3}.
\clearpage
\part{The fields of a word and the simultaneous induction}
We are left with a finite algebraic itinerary. A nonzero constant excess would recover the orientation from the exterior data and the total scaled impulse. To prove that the field containing these data cannot supply the requisite square root, we must specify which intermediate roots it records.
\section{Plane laws, recorded observations and square classes}\label{sec:ANGLES}
Each comparison takes place on a linear word in one of its two orientations. Even radicals useful for studying a permutation group can change the square-class kernel. Remark~\ref{rem:disjoint} exhibits the difficulty for a linearly disjoint extension. We begin with the plane laws, which can change a direction between successive nonlinear marks.

\subsection{The field of the plane laws}\label{sec:ANGLES:1}

For the plane \(\nu\cdot X=c\), \(\nu^2=1\), use
\begin{equation}
\fitformula{.83}{
\alpha=\nu\cdot p,\qquad q=p+(\beta-\alpha)\nu,\qquad
 \beta^2=\alpha^2+\Delta,\quad \Delta=N'-N,\qquad A=c(\alpha-\beta).
}\tag{\thesection.A1}\label{eq:ANGLES:A1}
\end{equation}
Here \(p^2=N,q^2=N'\). The input and output affine lines are specified by their offsets \(P,X\) modulo their respective momenta. On the two-dimensional direction surface the derivative satisfies
\[
X\cdot dq=P\cdot dp-dA .
\]
Thus the offset map for a whole gap is an affine isomorphism at a generic direction, and the hyperplane \(n\cdot P=b\), \(n\perp p\), maps to \((dq\,n)\cdot X=b-dA(n)\). The identity holds for the sum of the actions. Indeed one can take each representative at its own hit and change it freely along the line in this formula. Between positive end levels one can even use auxiliary zero or negative intermediate levels in \eqref{eq:ANGLES:A1}, with the unscaled momentum at a zero level. The affine shells, including the punctured complex null cone, are irreducible and each law is dominant with finite fibers both ways. All \textbf{actual} contacts use positive levels.

Write \(K\) for the rational four-parameter input line field in momentum ratios. The union \(L\) is obtained by retaining for every finite sequence \eqref{eq:ANGLES:A1} and every choice of roots the components of its momenta relative to one input component \(p_*\). This includes all real unit axes and squared jumps, including auxiliary ones. The actions divided by \(p_*\) and their derivatives require no extension.

The field consists of direction coefficients extended by the same two free offsets. Each finite subset lies in a finite normal 2-extension. Indeed conjugates of a succession of quadratic choices still lie in one tower of such choices. A gap can be reversed, so \(L\) at its two ends is the \textbf{same field} on the identified coordinates, by concatenation. The Jacobian and all common ratios are supplied.

Near the generic projective null use \(V=p/p_*,\ \tau=1/p_*^2,\ V^2=N\tau\). The parameter \(\tau\) has order one. A generic null \(v\) has nonzero pairing with each fixed real axis and hence with all the finitely many axes needed after orthogonal changes. Every sheet of a gap reduces to an isometry of affine lines. Moving each such isometry to the later labels gives the aligned formula
\begin{equation}
V\longmapsto V+\nu(\nu\cdot V)
 \left(\sqrt{1+\tau\Delta/(\nu\cdot V)^2}-1\right) ,
\tag{\thesection.A2}\label{eq:ANGLES:A2}
\end{equation}
using the square root with constant term 1. Its scaled action is \(-c\) times the added component. The other sign in \eqref{eq:ANGLES:A1} gives just this same formula followed by reflection in the affine plane, whose action in the new coordinates must be included. There is a common embedding of every finite layer in integer Laurent series over the complex function field of the null conic with the free offsets. For example take a rational formal transverse lift of the generic direction by solving one smooth equation, then all the actual quadratic choices have two distinct residues. The other conjugates also split there. In particular \(\sqrt{\tau}\notin L\).

Complex conjugation of the \textbf{coefficients} in this presentation fixes every expression \eqref{eq:ANGLES:A1} in ratios, including the chosen negative branches. The real projective conic is geometrically integral even though it has no real points. Its real function field does not contain \(\mathrm i\). Thus conjugation is defined on the whole angular field by restriction, independently of the choice of null sheet.

It fixes the rational input and offset variables. Moving the input across any gap gives the same involution, since all generators for the reversed presentation and for any further gap are fixed. This is the \emph{preferred conjugation} below. At an ordinary real line it need not act like numerical conjugation on auxiliary jumps.

A useful pole bound follows by expanding \eqref{eq:ANGLES:A2} on the punctured null cone before projectivizing. The first difference, of order \(\tau^j\), of two aligned laws (momenta and actions) is intrinsic on this cone, homogeneous of degree \(-(2j-1)\). For the momentum coefficient \(H\),
\[
\fitformula{.98}{
v\cdot H=\begin{cases}
  (N'_1-N'_2)/2 & j=1,\\
  0& j>1.
 \end{cases}
}
\]
The only possible poles are at \(v\cdot\nu=0\), of order at most \(2j-1\) in regular charts. Indeed prior to choosing a lift, a monomial of order \(j\) in an increment has total denominator degree \(2j-1\) in real linear pairings. Substituting earlier increments adds the denominator of a derivative and that of the increment, exactly preserving the count. A regular lift can increase a pole by at most one per additional order.

Different real axes have disjoint pairs of zeros on the null conic. At order one the momentum increment is \(\sum_\nu\Delta_\nu\nu/(2v\cdot\nu)\), with parallel jumps combined. If it vanishes, every \(\Delta_\nu=0\), so all pure single-axis momentum terms vanish by composition. At the first higher momentum difference from the identity the individual pole bound then improves to \(2j-2\). This last improvement concerns momentum, with no claim about separated plane constants in the action.

\subsection{Cylinders and real data on shorter intervals}\label{sec:ANGLES:2}

The span \(U\) of the normals of a nonlinear surface is either all of space or a plane. In the latter case the surface is a cylinder in direction \(Z=U^\perp\), since the constant vector in \(Z\) differentiates the irreducible equation to zero. A law passive for this cylinder acts by
\[
p=(x,z)\longmapsto(x,S(z)),\qquad
       S^2=z^2+\Delta,\qquad A=J(z).
\]
On choosing the same active position, the new passive position is \((P_Z-J')/S'\), by the differential formula. Since \(z/S'=S\), propagation by the affine time \(t\) is carried to propagation by \(t\). Thus a passive law commutes with the cylinder, including on either side of a conversion. In aligned coordinates the passive group of a full-span actor is trivial, including its action.

The field of all passive changes \(\mathcal B_Z\), adjoined on \(K\), has the simple description by independent radicals \(\sqrt{z^2+c}/z\) for real \(c\), in passive scale. Zero \(c\) needs no radical. To extract the passive part of an aligned gap, keep just its steps along \(Z\), with the same constants. This rule is intrinsic to the gap law on a fixed shell. To see it, in \eqref{eq:ANGLES:A2} hold the scaled passive coordinate fixed, and on the affine active conic let \(x_+\to\infty\) or \(x_-\to\infty\), with \(x_\pm=x_1\pm\mathrm i x_2\) and \(x_+x_-=N\tau-z^2\).

At each order a step with nonzero active projection has leading pairing of order a simple pole in this limit, since its active projection is real. Its increment tends to zero. Passive steps have bounded coefficients and limit to precisely those of the passive subword. This proves intrinsic extraction also for the action. It proves that a first difference from this subword has a pole on a nonpassive wall, by regularity on the affine conic and vanishing at both ends otherwise. A projection of the difference works as well.

In oriented coordinates the part of \(L\) algebraic over \(\mathbb C(z)\) is contained in the extension formed by the passive radicals. Indeed expand at either active infinity at fixed generic \(z\). Unfold successive leading reflections before each expansion. Nonpassive increments are of order \(1/x_+\) on the first chart, while the passive ones take ordinary simple roots of the limiting passive squares. The coefficients belong to the indicated extension.

Any element algebraic over the constant field has a constant Laurent expansion. The statement with passive scale uses simultaneous reversal of all momenta, or the same computation in \(x_\pm/z\). In particular a residual passive coefficient becoming square on \(L\) was already square in the passive extension. In the ratio argument, if an oriented constant root is used first, the reversal that changes all the elementary momenta to their negatives fixes every ratio, so the obtained root is in the fixed passive field.

Choose the charts successively on the actual path, identifying the same \(\mathcal B_Z\) on the two sides of a cylinder and all angular charts across a plane gap. This is possible since the active shell over a free passive coordinate is geometrically integral, and every chosen embedding of the passive field extends to the full angular field. No condition around the exterior return is imposed on auxiliary roots. The argument is on a linear interval, before testing its two ends.

A cylinder family is readable through consecutive passive gaps in its aligned frame. Distinct nonlinear active spaces cannot be perpendicular in dimension three. The only nested families are full, with the identity gap, so one incoming gap suffices for the visible list. A displayed determinant is recovered from the active data in that chart, through the projected cylinder point or the transported generator, with the same momentum scale. Before an initial gap this recovery uses its angular coefficients.
\subsection{Recorded fields at a cut}\label{sec:FIELDS}\label{sec:FIELDS:1}
Take an oriented, regular realization of the algebraic list on a free chart of lines before imposing any exterior relation. In the fields use projective direction ratios with one common scale \(p_*\), a specified component of one momentum. At a cylinder require a nonzero projected component if choosing the scale there. All positions are affine and do not get divided by \(p_*\).

The inverse square \(p_*^{-2}\) is recovered from any complete velocity and its level. A simultaneous negative multiplies the signed momenta and the actions by \(-1\) before division, with no effect on the ratios. Reversal, including the simultaneous minus on the reversed momenta, and fixed similarities therefore have rational scale rules. The actions of the fixed similarities are included by the translation rule in \S\ref{sec:SMOOTH:1}.
\begingroup\small
\renewcommand{\arraystretch}{1.14}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}p{.72\linewidth}@{}}
\caption{Field conventions for a linear word. All fields contain the complex constants.}\label{tab:fields}\\
\toprule
Cut or condition & Generators and conventions\\
\midrule
\endfirsthead
\toprule Cut or condition & Generators and conventions (continued)\\\midrule
\endhead
Bare base & \(K\) is the complete incoming line immediately adjacent to the first nonlinear mark, with two offsets and two projective directions. A leading plane gap is transported separately on \(L\). At a cylinder adjoin only its passive field on both sides for \(K_0,E_0\). At full span \(K_0=K\).\\
\addlinespace
Recorded field \(E\) & Keep the complete initial line and at each nonlinear contact the affine active point and both active momenta divided by \(p_*\). Full span gives both complete rays. A cylinder gives both projected rays. Retain no unobserved plane root or separate internal plane action.\\
\addlinespace
Terminal observation & Retain nothing, a projected affine ray with scaled momentum for the next actor or probe, or the full final ray with scaled momentum. Only with the full final ray may the total physical impulse divided by \(p_*\) also be retained. A probe selects no extra height or normal.\\
\addlinespace
Opposite probes \(E_*\) & Use the two projected incident ends and intervening active data. An interior full actor supplies a complete chart. Without one, both complete ends may be used subject to inherited reality conditions. A supplied root is the already recorded incidence in its transported chart.\\
\addlinespace
Tangential half & Retain the point, common scaled tangent and inverse square of the scale, with passive data at a cylinder. On the departing side adjoin the departing normal and continuation. The arriving normal is a separate extension. Split the contraction into its two signed position pairings.\\
\addlinespace
Designated cone & On \(K(e)\) keep one projective generator in the motion plane. For the transported cut \(B^0\) intersect it with the nearer line and forget the normal. The continuation keeps radial choices and actual outgoing data, omitting the incoming normal. See \S\ref{sec:NESTED:4}. Neither marked base receives arbitrary angles.\\
\addlinespace
Terminal reality & Active data are real. In an interval containing a full actor, terminal observations in a one-sided comparison must be real in a real active scale. Auxiliary unobserved passive components may be nonreal. Without a full actor no separate terminal test is imposed unless inherited.\\
\addlinespace
Tail reality & If the total is retained, every tail from either side of every full actor to the final ray must be real in physical units. Apply both reality rules in each orientation used. A suffix inherits them even when only cylinders and planes remain.\\
\bottomrule
\end{longtable}
\endgroup
The physical word meets both reality conditions. Differentiating a separable minimal polynomial recovers all derivatives in the same simple extension. In particular algebraic graph jets and the inverse Jacobian between complete regular charts add no plane choices.
Given the initial line and active data, recover the outgoing full ray. At a cylinder, affine time to the active mark gives the passive foot and axial momentum is unchanged. The same formulas recover the scale ratio and work in reverse. Subtract the first active contraction and rescale to recover a retained shorter total. Addition proves the converse. This field equality also holds for grouped readable signs. Across a leading gap it holds after supplying the angular coefficients, by \eqref{eq:ANGLES:A1}. A switch fixing a retained far test need not fix the total separately.

\subsection{Changes of display}\label{sec:FIELDS:2}

All passive rearrangements on a single cylinder family keep the entire projected path. By \S\ref{sec:ANGLES:2}, passive transport commutes with the actual intersection and preserves the cylinder impulse. Its own action depends only on the unchanged \(z\). The same is true after a passive retraction of a gap. When one must redistribute levels, put a sufficiently large positive squared jump along the passive axis before the displayed run and its inverse after it.

The finitely many partial levels are then positive. The augmented field at that cylinder is unchanged since for the adjusted \(z'\), each \(((z')^2+c)^{1/2}/z'\) is the quotient of two of the original radicals after shifting \(c\). No active magnitude or real projected point changes. The calculations comparing the two ends of such a run take place over the common passive field.

We use the generator transport of \S\ref{sec:NESTED:1} across centered spheres, including converting spheres, only for pure cone reflections and aligned identity gaps. For distinct confocal members Proposition~\ref{prop:advance} preserves the signs, both exterior rays and action, using projected data at a cylinder.

Thus in a display with no deletions the same data are recoverable in either description, with a passive field included if the initial chart was changed. At a full actor such a passive change is trivial. In particular the terminal observations survive, and the real-tail requirement is preserved at any surviving full actor. At a full actor moved through a sphere the new internal tails differ from the old external tails by real contractions. The same argument applies to full confocal interchanges.

Inserting a passive change and its inverse within the word leaves every tail from an unchanged full cut unchanged. At a shortening one preserves the endpoint action and rays with the appropriate fixed similarity, and starts the field comparison anew on the shortened list. A real centered spherical compression as in \S\ref{sec:CIRCLE:2} has real signed pairings on the new chart since the unchanged angular momentum squared is below each retained squared optical radius. All resulting levels are positive. A pure cancellation or combined jump between identical marks likewise keeps the required active reality.

One can therefore take a representative with the fewest nonlinear occurrences after all these operations and with arbitrary admissible plane sequences. The tag ``reduced'' in the field proofs means only that no permitted change of display, also inside any subinterval, allows such a shortening. Further choices of passive chart for that subinterval can be absorbed into the adjacent plane gaps. A shorter replacement in it, with its fixed endpoint similarity, would shorten the original representative by conjugating the subsequent labels. The proof does not assume a unique reduced display.

\subsection{Two different kernel assertions}\label{sec:ANGLES:3}

In additive notation for square classes we write \(\mathcal K(F,T)=\ker(F^*/F^{*2}\to T^*/T^{*2})\). At the first nonlinear actor of space \(U\), set
\[
K_0=K\mathcal B_{U^\perp},\qquad E_0=E\mathcal B_{U^\perp}.
\]
This is the trivial extension when \(U\) is full. The known list \(V\) consists of the readable \textbf{ordinary or shifted quadratic pairings} of \S\ref{sec:QUADRICS}, \S\S\ref{sec:RANK3:1}--\ref{sec:RANK3:2} and \S\ref{sec:NESTED}. In particular a high first actor has no own pairing, though a high cone can have the compatible centered spheres. The two assertions required at an ordinary line are
\begin{equation}
\mathcal K(K_0,E_0)=V,\qquad
      \mathcal K(L,LE_0)=V\big|_L .
\tag{\thesection.A3}\label{eq:ANGLES:A3}
\end{equation}
A plane-only initial gap transports the second assertion, since the angular fields at its ends coincide. For an initial designation of a conical generator the field on the designation is used without angular enlargement. Before a supplied converter there are only its concentric spheres with identity aligned gaps.

For either assertion the listed classes retain private simple offset primes after every angular extension. Indeed over algebraically closed direction coefficients the rank-three homogeneous offset quadric is irreducible. A parabolic cylinder has one finite factor. The remaining rank-two forms have two distinct finite lines. The members in a common confocal family cannot share a factor, by the distinct parameters of the compressed pencil, and distinct round pairings have different shifted radii. At a centered cone and sphere the cone lines are homogeneous in the offset whereas the sphere has nonzero constant term. This proves independence.

Consequently the first assertion implies
\begin{equation}
E_0\perp_{K_0}L.
\tag{\thesection.A4}\label{eq:ANGLES:A4}
\end{equation}
For any finite normal sublayer a nontrivial intersection would contain a quadratic subfield by the index-two subgroup property. Its class would be a direction class in the first kernel, impossible by the offset orders. The normality then gives linear disjointness. The same reasoning applies after adding \(\sqrt\tau\) to the angular extension, still a 2-extension of direction coefficients. In particular the \textbf{first} assertion suffices to exclude orientation on the whole field with any initial plane gap. To prove that assertion inductively one needs the \textbf{second} on the shorter suffix, since the initial direction at the next actor can be changed by a gap. Linear disjointness alone does not imply the second assertion.

\subsection{A reason for two kernel assertions}\label{sec:INDUCTION:1}
\begin{remark}[A disjoint extension with a larger kernel]\label{rem:disjoint}
Write \(W(K,E)\) for the square classes on \(K\) killed in \(E\). Even knowing this kernel and linear disjointness from a directional \(L/K\) need not determine \(W(L,LE)\).

For the exchange relevant to a circular cone take independent direction \(x\) and offset \(y\), with
\[
\fitformula{.98}{
K=\mathbb C(x,y),\quad L=K(r),\quad r^2=x,\quad
 a^2=y+r,\quad b^2=y-r,\quad E=K(a+b).
}
\]
Then
\begin{equation}
W(K,E)=\langle[y^2-x]\rangle,\qquad
        W(L,LE)=\langle[y+r],[y-r]\rangle.
\tag{\thesection.D1}\label{eq:INDUCTION:D1}
\end{equation}
Indeed the last two classes are independent by the simple offset orders. The full group on \(a,b\) consists of the eight signed permutations, and \(E\) is fixed by the ordinary swap. The only subgroup of index two containing that swap is the kernel of the product of the two signs. Thus \(E\) has just the one quadratic subfield, generated by \(ab\). The subgroup of \(L\) consists of the four sign changes and has trivial intersection with the swap subgroup. This gives \(LE=\mathbb C(a,b)\) and linear disjointness over \(K\). Explicitly
\[
\fitformula{.98}{
(a+b)^2=2(y+ab),\qquad
       N_{K(ab)/K}\big(2(y+ab)\big)=4x,\qquad a-b=2r/(a+b).
}
\]
A norm after adjoining one offset root may thus represent a nontrivial direction class surviving on \(E\). Sections~\ref{sec:CIRCLE:3}--\ref{sec:CIRCLE:9} exclude this in optics, even at an arriving half.
\end{remark}
\subsection{The real-direction exception and the order of the conjugation argument}\label{sec:ANGLES:4}

For the rotational paraboloid \(2z=x^2\), use an outgoing momentum \((u,v)\) and set
\[
\fitformula{.98}{
h=x\cdot u-v,\quad \ell^2=x^2u^2-(x\cdot u)^2,\quad
  H=N+h^2+\ell^2,\quad D=H^2-4Nh^2.
}
\]
The other point is \(x'=x-2hu/u^2\). \(h\) in the outgoing convention and the transverse bivector are preserved. Since \((1+(x')^2)(N-v^2)=H-2hv\),
\begin{equation}
v'=\frac{Hv-2Nh}{H-2hv},\qquad
   N-(v')^2=(N-v^2)\frac{D}{(H-2hv)^2}.
\tag{\thesection.A5}\label{eq:ANGLES:A5}
\end{equation}
The opposite order changes \(h\) to \(-h\). Thus the class
\(\chi=[(N-v^2)/p_*^2]\) is invariant under \textbf{every even power}. The difference for an odd power is \([D/p_*^4]\), which is nonzero even on the oriented incidence. In fact
\[
D=(N-v^2)((1+x^2)(H-2hv)-4h^2).
\]
At \(N=v=1,\ u=(1,\mathrm i),\ x=(2,0)\) the first factor has simple order and the last factor is \(-24\). The other point is allowed at infinity in this specialization.

On the following actual interval starting at this real full line, assume preferred conjugation extends to the compositum with \(L\) fixing the recorded real generators. A square root of the displayed representative of \(\chi\) in the interval field would be real by positivity in the ordered formal phase field. But in \(L\) both roots are negated by preferred conjugation, being \(\pm\mathrm i\) times the ratio root of the axial jump \(-N\). The contradiction uses the shorter field before any auxiliary terminal angular choice, which might destroy reality.
The extension of conjugation to the next length is Lemma~\ref{lem:preferred}. The numerical argument above is used only on a shorter recorded field, before making arbitrary auxiliary terminal choices.
\subsection{Passive coefficients for a cylinder}\label{sec:PASSIVE}\label{sec:PASSIVE:1}
Let \(M\) be a cylinder on an irreducible real plane curve, \(Z\) a unit axis direction, \(p=(u,z)\), \(p^2=N\). At a generic ray use scale \(z\), put \(\eta=1/z^2\), and write
\[
B=\mathbb C(\eta)(\sqrt{1+d\eta}:d\in\mathbb R),\qquad
        U_N=N\eta-1 .
\]
Thus \(B\) contains \(\sqrt{U_N}\), not \(\sqrt{\eta}\). The latter has odd order at the Laurent place \(\eta=0\), where every finite part of \(B\) splits. With the extension of \S\ref{sec:ANGLES:2} the projected line is an active oriented unit direction \(w=u/(z\sqrt{U_N})\), a free active offset, and an independent passive position at a given active affine section.

At a change from \(N\) to \(N'\) the field \(B\) is the same on both sides. A passive rearrangement before or after this cut gives the same field by concatenation. If \(z\) is replaced by \(z'\) with \((z')^2=z^2+d_0\), every defining ratio for \(z'\) is a quotient of two of the displayed ratios. This explains why an auxiliary change of level in a comparison does not supply full orientation.
\clearpage
\section{Signed advances, diagonal germs and conic orbits}\label{sec:ADVANCES}
The norm calculation compares switches at opposite ends of an ordered piece. To compose them we need their actions on a common model, including when the piece ends at a conversion. We first examine how a change of intersection interacts with the other advances.
\subsection{Why a choice of intersection commutes with the other advances}\label{sec:ADVANCES:1}

We use homogeneous columns with last entry zero on vectors and one on points, and write \(G=\operatorname{diag}(1,1,1,0)\). Let \(B_t\) be the symmetric forms obtained by inverting \(B_0^{-1}+tG\) on the quotient by the common vertex and pulling back. In rank four no quotient is needed. In rank three the metric on the dual of the quotient is the restriction of the displayed contravariant form. Work with all finite regular members. Then
\[
\partial_t B_t=-B_t G B_t,\qquad B_t-B_b=-(t-b)B_t G B_b .
\]
For a line with unit direction \(u\) through \(X\) put
\[
d_t=(u^t B_t X)^2-(u^t B_tu)(X^tB_tX).
\]
The expression is independent of slide. A sign \(s_t^2=d_t\) specifies the contact \(P=X+\ell u\) by \(u^t B_t P=s_t\), a linear solution on the generic chart. Let \(F_t\) reflect there, keeping the scalar \(s_t\) as the reference on the output. At that point reflection changes the actual sign, so the carried sign on the new line designates its other point. Thus the opposite choice gives the inverse.

\begin{proposition}[Signed interchange and action]\label{prop:advance}
Distinct regular members of the inverse confocal pencil commute with the chosen signs carried forward. Both orders preserve all reference determinants and give the same exterior lines and total scaled contraction. Negating the reference reverses its advance.
\end{proposition}
\begin{proof}
All \(d_t\) are preserved by each advance. In fact at a \(B_b\)-contact \(P\) put \(n=B_bP,\ C=B_t\). Then \(CP=n-(t-b)CGn\), \(P^tCP=-(t-b)P^tCGn\), giving
\[
(CP P^t C-(P^tCP)C)Gn=(P^t CGn)n .
\]
The discriminant quadratic on directions thus has the reflecting normal as an eigenvector. This allows each other numerical sign to be carried unchanged. A nonunit momentum with fixed norm works by common scaling.

We check commutation with exactly these signs. Let \(\omega=d(u\cdot dX)\) on unit lines. Using a different point on the line adds an exact differential to the primitive. On the family with variable \(t\), evaluate both primitives at the contact. Differentiating the contact equation gives
\[
2(B_tP)^t dP=(B_tP)^tG(B_tP)\,dt,\qquad
                  (u'-u)\cdot dP=-s_t\,dt .
\]
Consequently a fixed \(F_t\) is symplectic and
\[
\omega(\partial_t F_t,dF_t\,Y)=d_{\mathrm{line}}s_t(Y).
\]
On the image line the transported branch has \(s_t\circ F_t=s_t\). Thus the right side is the differential of that branch on the image applied to \(dF_t\,Y\). Both \(F_bF_t\) and \(F_tF_b\) now solve the same first-order equation in \(t\), since \(F_b\) is symplectic and preserves the carried value of \(s_t\). The outputs at \(t=b\) agree for \emph{both} choices of the moving sign. There \(F_t\) is either the fixed advance or its inverse, and the value of the transported moving sign is the same in both orders. The ordinary local uniqueness assertion also follows by solving successively for Taylor coefficients at \(b\).

For a generic input the \(s_t\) at \(b\) are nonzero. This verifies each rational identity over the two formal simple branches at \(b\). Every component of the parameter double cover meets this chart, since its generic algebra over the rational parameter injects after extension to Laurent series and factorization into the two linear factors. Thus the identity holds algebraically, including at any prescribed distinct nonsingular member where both expressions are defined.

The two tangent determinants for distinct labels have independent square classes on the input by their distinct reduced tangent divisors. The prescribed two signs therefore give generic data on either ordering. This proves \eqref{eq:QUADRICS:Q2} for full, cylindrical and conical pencils. Reversing the order and using the negative references proves rational invertibility, already in a common direction scale.

The action is identical in the two orders. Their difference is constant by the endpoint differential and the line equality. A nonzero constant, after dividing by a common momentum component, would supply orientation on the field of the two marked roots. Each direction-scaled determinant has only its own simple tangent prime as odd divisor. Indeed on the Grassmannian it is a quadratic Plücker section, the singular locus of the quadric is at most a point, and lines through a fixed point have codimension two.

At generic tangency the fold is simple and the tangent incidence dominates an irreducible divisor. Trivializing the section changes orders only by even integers. Therefore the two signs cannot generate the direction norm, whose generic null order is odd. This proof compares the \emph{full scaled contraction}, so no convention for absolute travel lengths after an interchange is needed.
\end{proof}

For a tangential half cut the signed normal is changed at the same marked point by reflecting there and negating that reference, as in \eqref{eq:QUADRICS:Q3}. In particular the terminal switch is conjugated by the interior advances. On a single reference write \(D\) for sign change at fixed line and \(F\) for advance. The identities \(D^2=1,\ DFD=F^{-1}\) give
\[
\fitformula{.98}{
F^{-k} D F^{e_+} F^k = D F^{2k+e_+},\qquad
      (D F^{e_-})(D F^{2k+e_+})= F^{2k+e_+-e_-},
}
\]
with \(e_\pm=0\) at an absent half. Switches of different indices commute. The relative exponent may be odd. In particular a two-shift parity argument that allowed only even relative exponents would omit half cuts.

\subsection{Ordered coordinates and the fixed diagonal}\label{sec:ADVANCES:2}

For one acting form \(B\) write \((X,P)=X^tBP,\ K=GB,\ D=(P,KP),\ E=(KP,KP)\). On the field of the ordered intersections \((X,P)\) the advance is
\begin{equation}
\fitformula{.83}{
T(X,P)=(P,Y),\qquad
     Y=X-\frac{2(X,P)}D KP+
              \left(\frac{2E(X,P)}{D^2}-\frac{2(X,KP)}D\right)P .
}\tag{\thesection.A6}\label{eq:ADVANCES:A6}
\end{equation}
Reflection gives the first two terms as a point of the reflected line. The coefficient of \(P\) puts it on the quadric. At fixed \(P\) this linear map on \(X\) is an involution preserving \(B\) and reversing \((X,P)\), by expansion using \((P,P)=0\). It is regular even at infinity when \(D\ne0\). The inverse of \(T\) is obtained by interchanging the two positions before and after the advance. For rank three \eqref{eq:ADVANCES:A6} projects to the same formula on the active quotient and is invertible on the passive lifts where the active denominator is nonzero.

\begin{lemma}[Unipotent diagonal criterion]\label{lem:diagonal}
Through a smooth diagonal point with \(D\ne0\), any prime divisor periodic under strict transform by \(T\) is fixed by \(T\). A prime of odd order in a power-invariant class through this point is such a divisor.
\end{lemma}
\begin{proof}
On the smooth diagonal with \(D\ne0\), \(T\) fixes the point and its differential is
\[
(x,p)\longmapsto(p,2p-x).
\]
For fixed \(P\) the image of \(X=P\) is \(-P\) homogeneously and the derivative on tangent variations modulo \(P\) is minus identity. Together with the diagonal identity this gives the formula. A prime divisor through any such point with finite orbit of strict transforms is fixed by one step. All iterates are local isomorphisms there. On every finite jet quotient the pullback is unipotent by the filtration by order. It is a polynomial in any prescribed positive power of itself, by the finite binomial expansion for a root with eigenvalue one. An ideal stable by a power is thus stable in every quotient. Krull intersection gives the local equality, hence equality of the prime divisors.

These observations have two uses. If a class pulled back from the line is invariant under a nonzero power, each odd prime with a two-sided orbit of local isomorphisms has finite orbit, by finite support on the fixed model. If a norm has the form in \eqref{eq:RANK3:R1}, the total parity on any such infinite orbit must be even.

On \((X,P)\ne0\) the projection is the finite étale ordered intersection chart, so an odd divisor from the line can have no extra contribution there from a contracted exceptional divisor. This chart condition is preserved generically by \eqref{eq:ADVANCES:A6} along the regular orbits in question. In the norm case one groups the orbit for the actual nonzero power used in \eqref{eq:RANK3:R1}. A singleton occurrence even on the larger one-step orbit is therefore excluded.
\end{proof}

\subsection{Dynamics in the active projective plane}\label{sec:ADVANCES:3}

A rank-three actor gives a nonsingular conic on its projective quotient. In a cylinder the active metric is Euclidean and in a cone it is spherical. The relevant quadratic form is the direction square \(I=a^2+b^2\) for Euclidean line coordinates \([a:b:c]\) and the squared norm \(I\) of the great-circle normal for a spherical line. In either case the dual conic \(D_B\) divided by \(I\) is invariant. This follows from the determinant of \(B\) on two spanning columns and the tangent-plane isometry preserving the metric determinant. In the affine case equivalently use the discriminant on a unit direction.

Let \((p,q)\) be rational parameters on the conic for the ordered ends. The chord map is the symmetric quotient of bidegree \((1,1)\) since a line cuts out a binary quadratic on the conic. Its diagonal gives the tangent and the dual equation pulls back to a scalar times the squared homogeneous bracket \([p,q]^2\). At fixed \(q\) reflection switches the two roots of the level equation, since it preserves the level and is nontrivial at a generic chord through that point.

\begin{proposition}[Varying conic level]\label{prop:degree}
There is no periodic point with nonconstant line image on the normalized geometric generic level. For a transverse pencil the degrees of consecutive contacts on a complete parameter curve satisfy \eqref{eq:ADVANCES:A7} with \(d=\deg\lambda\).
\end{proposition}
\begin{proof}
For a real Euclidean conic other than a circle or parabola the two isotropic points at infinity are off the conic and infinity is transverse. Its dual intersects \(I=0\) in four distinct simple points. For a spherical conic with distinct eigenvalues the same follows in a real orthogonal eigenbasis, by solving the two diagonal equations for the three squared coordinates. In either case the three coefficients in the binary variable \(q\) of
\[
[p,q]^2-\lambda I(p,q)
\]
have no common zero on the \((p,\lambda)\) product, with \(\lambda\) homogenized. Otherwise the restriction of \(I\) to the dual line of chords through \(p\) is zero or proportional to the square with double root on the diagonal. The former requires an isotropic point of the Euclidean conic at infinity, and the latter a common tangent of the two dual sections at an intersection. Both are excluded.

On any smooth complete curve of ordered data with varying level of degree \(d>0\) write \(e_j\) for the degrees of the successive contact parameters. The map to unordered neighboring roots at the \(j\)-th step therefore has degree both \(2e_j+d\), from its coefficients without a base point, and \(e_{j-1}+e_{j+1}\) from the product of the linear factors. Hence
\begin{equation}
e_{j+1}+e_{j-1}=2e_j+d .
\tag{\thesection.A7}\label{eq:ADVANCES:A7}
\end{equation}
This calculation also describes the continuation on the normalized generic level. Even at an exceptional value of one contact, the complementary root of the nonzero binary quadratic is defined as an unordered-pair subtraction, extending the generic advance on that curve. A periodic point with nonconstant line image on the geometric generic level would give a periodic sequence over a finite extension of the level field, contradicting \eqref{eq:ADVANCES:A7} on its complete parameter curve.

For a circle or a repeated spherical eigenvalue normalize the conic in affine null coordinates to \((p,1/p)\). For the chord \(X+pqY=p+q\) the dual pencil fixes the unordered pair \(q/p,p/q\), so the nontrivial exchange gives \(p_j=p^{1-j}q^j\). At generic level this is multiplication by a nontorsion variable. The two exceptions with coordinate zero or infinity have constant line image. For a parabola \((p,p^2)\) the level \((p-q)^2/(1+(p+q)^2)\) can be replaced by
\[
\fitformula{.98}{
k=\frac{2(1+2p^2+2q^2)}{1+4pq},\qquad
       p^2+q^2-kpq=(k-2)/4,\qquad p_{j+1}=k p_j-p_{j-1}.
}
\]
The two eigenvalues are reciprocal and nontorsion on the variable level. The zero vector is absent and the two points at infinity have constant chord image. Thus the same nonperiodicity holds on the normalized generic level in all cases.
\end{proof}

\subsection{Curves in the ordered product}\label{sec:ADVANCES:4}

In the active plane a smooth conic different from the dual of the actor gives a reduced divisor of bidegree \((2,2)\) on ordered pairs. If it splits both components have bidegree \((1,1)\), since a ruling maps to a line and the generic chord map has degree two. A conic contained in a single pencil level is a member of the same confocal family, apart from the metric itself which has no ordinary real conic here.
\begin{corollary}[Regular strict transforms]\label{cor:orbits}
On a varying level no nonzero shift joins two split components of bidegree \((1,1)\). An irreducible component of bidegree \((2,2)\) has infinite orbit. All fixed forward and backward iterates are regular at the generic points in these tests.
\end{corollary}
\begin{proof}
A split component whose level varies has degree one in both coordinates, and every shift has nonconstant coordinates. No nonzero shift gives another pair of degree one. In the transverse case start \eqref{eq:ADVANCES:A7} with \(e_0=e_1=1\). In the circle case \(q\) is a Möbius function of \(p\). At least one of its zero and pole has no like cancellation with \(p\), since \(q/p\) varies. Thus \(e_j\ge j\) for \(j\ge2\). In the parabola case at an unshared pole of \(q\) the parameter \(k\) has a pole and the same lower bound follows by the recurrence.

If shared, \(q=a p+b\) and the common pole stays simple with leading coefficient \(a^j\) relative to \(p\). The nonconstant \(k\) has a further pole with \(4pq=-1\) and finite coordinates, which contributes at least \(j-1\) for \(j\ge2\). Reverse the order for negative indices. Consequently every fixed iterate is regular at the generic point also in the full ordered product, since a nonconstant active coordinate avoids the finite exceptional set. The inverse is regular by the same reasoning. This gives the full orbit used for the split norm test.

For an irreducible \((2,2)\) component with varying level, \eqref{eq:ADVANCES:A7} again suffices in the transverse case, starting with \(e_0=e_1=2\). Otherwise the exchange involution preserves the component and exchanges \(p_j,p_{1-j}\). If one is constant both have the same constant value. In the circle case this is impossible by the varying ratio. In the parabolic case the two entries are finite generically.

With the variable \(k\) and two prescribed equal entries separated by \(m\ge1\), all entries are determined since the coefficient of the next entry after the first in the formula for the last is monic of degree \(m-1\) in \(k\). Reflection of the sequence about their midpoint then forces \(p=q\), impossible. Thus every iterate again lifts regularly at the generic point.

Finite orbit of the component would give a periodic point on the normalized geometric generic level after a further power, since the intersection there is finite. This proves the ordinary invariance obstruction for a conic with other factors present. For a test pulled back wholly from the active plane, one can instead use finite odd support directly on the normalized generic level, since the remaining position parameters are purely transcendental.
\end{proof}

For the lifts along a vertex the remaining coordinates are free and the advance is invertible there by \eqref{eq:ADVANCES:A6}. On the ordered product exchange reverses the advance. Hence a shift joining two exchange-invariant curves would make the first periodic under twice that shift.
In particular a link between two nonvertical projected ordered curves which are both invariant by exchange is impossible, by reversal. A link between an invariant one and a split lift would give a link of twice the length between two split lifts. Here a split lift means one of two components mapping birationally to the line curve over \textbf{projective} directions. When the oriented residue splits but the projective residue does not, we must use the exchange-invariant alternative.
\subsection{Split sections on the rank-four product}\label{sec:Segre}
Suppose a split prime comes from a smooth plane conic section of the dual quadric and meets the diagonal where \(D\ne0\).

In rank four the two lifted split primes have equations \(h(u,v')=0,\ h(u',v)=0\) on the ordered product in Segre coordinates, where \(h\) is the bilinear section corresponding to the dual conic by polarity. Indeed the two tangent planes containing a general chord are the tangent planes at the two opposite corners of its coordinate rectangle. Both primes meet the ordinary diagonal along that section.

At the diagonal the section has both partial derivatives nonzero generically. The derivative of the ordered action at index \(k\) uses the pair of variations \((1-k)x+k y,(1-k-1)x+(k+1)y\). No common index shift except zero can preserve or exchange the two assignments of consecutive indices to the two coordinate variables. A different section has a different diagonal trace. The orbit is infinite with no second occurrence of a lifted selected prime.
Indeed the differential in Lemma~\ref{lem:diagonal} gives the two indices after each shift. Every finite string of shifts is regular near the good point, and the nonzero generic pairing, negated in \eqref{eq:ADVANCES:A6}, excludes contraction to a chord contained in the surface. Thus strict transforms give an orbit with just one selected prime, prohibited by \eqref{eq:RANK3:R1}.
\subsection{Directions on a cylindrical slice}\label{sec:CYLNORM:3}
On a complete curve of ordered data write \(r_i>0\) for the degrees of the successive \textbf{projective directions} of the lines, and \(e_i>0\) for the degrees of the successive parameters of the conic contacts, with line \(i\) joining parameters \(t_i,t_{i+1}\). The degrees of a nonconstant rational function are the sums of its positive orders. They multiply by a common factor on further finite covers. In null coordinates write \(\eta_i\) for the direction slope and \(m_i\) for the tangent slope at \(t_i\). Then
\begin{equation}
\eta_{i-1}\eta_i=m_i^2.
\tag{\thesection.Y2}\label{eq:CYLNORM:Y2}
\end{equation}
This follows by interchanging the two null axes under reflection, or by multiplying the two unit-angle parameters.

The sequence \(r_i\) is convex.

\begin{itemize}
\item For a central noncircle the tangent slope is a degree-two function of the parameter, since the two linear forms of the normal in homogeneous conic coordinates have no common zero. The chord map is of bidegree \((1,1)\), using the binary quadratic of intersection. Thus \(4e_i\le r_{i-1}+r_i\) by \eqref{eq:CYLNORM:Y2} and \(r_i\le e_i+e_{i+1}\). Adding consecutive inequalities gives \(r_{i-1}+r_{i+1}\ge2r_i\).
\item For a parabola the tangent slope has degree one, so \(2e_i\le r_{i-1}+r_i\). In coordinates \((ct^2,2ct)\) mark an oriented velocity of angle \(\alpha\) by the reference \(\delta=\cos\alpha-t\sin\alpha\) on incidence. This is kept at the next incidence by reflection and switching the root. With \(W=\tan(\alpha/2)\) the step sends \(W\) to \(W(1+\delta)/(1-\delta)\) by solving the equation at the same mark with \(-\delta\) and excluding pure reversal. Its degree is convex under iteration, by summing absolute orders of the form \(|a+i b|\) over the common curve. The projective direction has twice this degree on the oriented cover.
\item On a circle in null coordinates take points \((t,1/t)\) up to scale. Reflection makes \(\xi=t_{i+1}/t_i\) independent of \(i\). Up to a Möbius choice the projective direction is \(s_i=t_i t_{i+1}=s_0\xi^{2i}\), again giving convexity.
\end{itemize}
This convexity concerns directions on a common finite cover. Periodicity of the projected curve at a varying level is already excluded by Proposition~\ref{prop:degree}. For a passive gap the curves are ordinary dual conics and Corollary~\ref{cor:orbits} applies directly. The spherical noncircular period calculation in \S\ref{sec:PHASE:4.1} and the additive axial displacement in \eqref{eq:RANK3:R3} will be needed in addition to these degree tests.
\clearpage
\section{Height groups and descent on a marked sheet}\label{sec:HIGH}
On a generic line a quadric has two intersections, exchanged by a single switch. A wall of higher degree admits several other choices, whereas the word singles out one intersection at a time. We use the permutation group of the heights to decide which information from all the sheets can descend to the marked one.
\subsection{High walls and the single-mirror tests}\label{sec:HIGH:1}
A high wall is an irreducible real algebraic wall of degree \(e\ge3\). This includes ruled and conical patches, repeated labels and arbitrary circular leading forms. We use two geometric tests for high contacts. Their proofs involve no induction on words.
\begin{itemize}
\item \textbf{Scalar transfer.} For high \(M,A\) and a generic mark \(P\) of \(L\) on \(M\), the reflected height discriminant \([\delta_A(R_P L)]\) on \(K(P)\) cannot come from \(K=K(L)\), even for \(A=M\). It is real with rank-one conormal on its odd support and contains the simple tangent by \S\ref{sec:DEGREES:1}. By \S\S\ref{sec:ORDINARY:1}--\ref{sec:ORDINARY:3} and \S\ref{sec:PHASE} the nonsymmetric alternative forces quadrics. In \S\ref{sec:ORDINARY:3.2} one wall admits all rotations around each generic tangent flat of the other.

A point gives a sphere. Distinct parallel lines generate all transverse translations, forcing a plane. Nonparallel axes generate all rotational linear parts. The translation kernel is invariant under these rotations, hence zero since no surface admits every translation. Writing the Lie algebra as \(X\mapsto u\times X+B u\), the bracket gives \(B(u\times v)=u\times Bv-v\times Bu=(\operatorname{tr}B\,I-B^t)(u\times v)\). Thus \(\operatorname{tr}B=0\) by tracing, and \(B\) is skew. This gives a common center and again a sphere.
\item \textbf{Own sign tests.} With \(\delta=\delta_M\), on a cubic
\[
[N_{K(P)/K}\delta(R_P L)]\ne0,
\]
and on a quartic, for distinct roots \(P,Q\),
\begin{equation}
\fitformula{.83}{
[\delta(L)\,\delta(R_P L)\,\delta(R_Q L)]\ne0
                      \quad\text{in }K(P,Q).
}\tag{\thesection.H1}\label{eq:HIGH:1}
\end{equation}
Both assertions follow from Proposition~\ref{prop:own}. Only the ordinary line is used, with no additional angular base change.
\end{itemize}
\subsection{The group of a generic height}\label{sec:DEGREES:1}
\begin{lemma}[Generic height symmetry]\label{lem:height}
On a bare line the generic height group of a high wall is \(S_e\). Its ordinary tangent gives a private transposition over generic direction. The group persists over the plane field, and after specifying one root the residual group is its point stabilizer.
\end{lemma}
\begin{proof}
Write \(P_i\) for the individual intersections. Let \(K\) be the complex rational field of a bare spatial line and \(T/K\) the splitting field of a degree-\(e\) intersection polynomial. To see that its group is \(S_e\) for \(e\ge3\), we first consider ordered pairs. A pair of distinct points on the irreducible surface gives the line joining them. Conversely ordered distinct heights on a generic line give such pairs. The pair incidence is irreducible and dominates, since a generic line has \(e\) distinct finite intersections by a generic direction and separability. This gives double transitivity.

A generic tangent line at a generic point has ordinary quadratic contact there. Its second form is nonzero on a general tangent direction since the surface is nonlinear. A smooth real patch is available even if an original formal center was singular for the polynomial. Indeed the function field of the real component embeds in ordered real formal fractions. Real closed field transfer yields real points satisfying any finite list of generic nonvanishings, in particular the smooth graph minor. The resulting real open piece is Zariski dense.

Represent a line by \(P,v\) modulo sliding along the line and scaling the direction. The tangent incidence is immersive at ordinary tangency. Its conormal at the line is \(n\cdot dP\), where \(n\) is a normal at the mark. A second ordinary tangency at \(P+t v\) dominating this same hypersurface would have proportional conormal \(m\cdot(dP+t\,dv)\), forcing \(m\parallel n\) and \(t=0\). Tangencies of higher order at general positions have smaller incidence dimension.

An incidence at a nongeneric position on a fixed curve or smaller set cannot coincide generically either. A three-dimensional family on a curve has a free direction there and a rank-one line conormal marking that same point. A mark at infinity imposes a direction condition whereas the first conormal has nonzero offset component. This also excludes additional singular heights. Thus the generic tangent prime gives a single transposition. Double transitivity proves the group assertion.

Here and below rank refers to the two columns for transverse offset and direction variations. The line hypersurfaces of incidence with a curve have rank one, since at fixed point they contain its pencil of all nearby lines. Directions at infinity have zero offset column. More generally the odd support of the sign discriminant \(\delta\) consists of the ordinary tangent and possibly such further primes. Indeed away from a singular intersection or repeated root the height cover is étale, using projective coordinates at infinity. In particular two distinct ordinary tangents cannot represent the same divisor. Their conormals would recover the very same generic position and tangent plane.

It remains to check that extending the direction field does not remove the transposition. At the ordinary tangent prime the offset part of the conormal is nonzero, so the prime dominates direction space. A finite normal angular layer is unramified there, whereas the sign extension is ramified by simple tangency. Any nontrivial common quotient of \(S_e\) and a finite \(2\)-group would have a quotient of order two, necessarily the sign on \(S_e\). This proves disjointness, first for each such layer and then for the plane field. The same argument applies to the passive layer. Specifying a root now gives the point stabilizer.
\end{proof}

\subsection{Larger fields for lower bounds on groups}\label{sec:FIELDS:3}

From one retained complete line restore all others in both directions by Table~\ref{tab:fields}. Every gap and finite set of auxiliary angles costs a quadratic tower. Adjoining conjugates successively gives a normal \(2\)-extension since each relative group embeds in a product of groups of order two. This is over the recorded field, which already contains all active nonlinear observations.

For opposite high probes use \(E_*\) from the opposite-probe row of Table~\ref{tab:fields}, in a real active scale. Its height equations use active affine time. A supplied root uses the projected point at a cylinder or the transported generator across centered spheres. An internal full actor gives a complete chart, so supplying either complete outside line gives a one-sided field with the opposite real projected observation. Shorter single-probe symmetry over those fields implies symmetry over \(E_*\). Without an internal full actor take both full ends when allowed by the table. With planes only use the entire angular field by Lemma~\ref{lem:height}.

Write \(d_1,d_2\) for the two unknown counts. A subgroup of \(S_{d_1}\times S_{d_2}\) projecting onto both factors contains the product of their independent alternating groups unless it gives a common nonabelian quotient. Indeed the elements paired with the identity in the other factor form normal subgroups with canonically isomorphic quotients. An abelian quotient kills the alternating group.

A nonabelian one retains the sign since every proper normal subgroup of \(S_d\) for \(d\ge3\) lies in \(A_d\) (including the Klein subgroup for \(d=4\)). Its only nontrivial character of order two pulls back to the sign. Therefore failure forces equality of the two discriminant classes on \(E_*\), hence on the indicated one-sided field. Removing a supplied root changes the discriminant by a square. A sign equality by itself need not give a common nonabelian quotient.

Once the joint alternating bound is proved, it persists under the enlarged fields just described. Restriction to any normal 2-extension has 2-group quotient and each alternating subgroup is generated by elements of order three. For a nonnormal subextension pass to its normal closure. With infinitely many auxiliary choices this applies to each finite obstruction. The same arguments apply after beginning on a passive subfield, or after retaining all the initial angles solely for the single-probe degree bound.

\subsection{Two field comparisons}\label{sec:HIGH:3}
\begin{lemma}[One-sheet square-class descent]\label{lem:sheet}
Let \(T/K\) have group \(S_d\) on \(d\ge3\) roots \(x_i\), and \(E/K\) be a tower with the same full group over \(E\). Suppose the classes of \(T\) killed over \(TE\) admit a filtration with trivial successive \(A_d\)-modules. If \(a_i\in K(x_i)^*\) and \(b\in E^*\) have equal class on \(E(x_i)\), their common class comes from \(K\), in the sense that \(a_i\) agrees with it already on \(K(x_i)\), and \(b\) on \(E\).
\end{lemma}
\begin{proof}
In fact choose \(w_i^2=a_i b\) in \(E(x_i)\) and conjugate equivariantly. The classes of \(a_i/a_j\) in \(T\) are killed by the tower after adjoining \(E\). The pair differences span a module with no nonzero trivial quotient, since the unordered pairs form one orbit and the three differences in a triangle sum to zero. Thus \(w_i/w_j\in T\). Choose \(k\) with \(w=\sum_i x_i^k w_i\ne0\) by the Vandermonde determinant. Then \(w\in E\), \(w_i/w\in K(x_i)\) by the stabilizer, and \(w^2/b=a_i/(w_i/w)^2\) lies in \(T\cap E=K\).
\end{proof}

Let \(S\) split the near high height over its starting base. Assume full symmetry on the unknown roots survives on the one-sided field \(E\). Restore the cuts to obtain \(F\supset E\) by adjoining the actual plane roots, marks and normals in order, then any terminal angles. This tower includes any terminal observation or total. For a supplied root start on its incidence, carrying it by quadratic steps through the passive or radial segment to its supplier.

Even after adjoining \(S\), each further high mark retains the alternating lower bound by the joint prefix assertion. The supplier blocks further identical transport. A natural sheet on at least three letters kills no class by odd degree for three and primitivity (double transitivity) thereafter. A quadratic or unknown pair kills at most one dimension, a known root none. A prescribed \(\sqrt\beta\) in a later kernel may be adjoined at every stage. It preserves the alternating bounds and already belongs to the final recorded field.

Filter the classes of \(S\) killed in \(SF\) by the first stage at which they are killed. The alternating group of the near height acts on all these fields fixing all the added data, since it survives over \(F\). Every successive quotient embeds in a kernel of dimension at most one over \(\mathbb F_2\), so has trivial action. Restrict this filtration to classes killed already in \(SE\). This proves the filtration hypothesis needed by Lemma~\ref{lem:sheet} on the \emph{smaller} field. The lemma uses full symmetry only for the final equivariant sum on the smaller field. The filtration needs only the alternating group, even on three letters. No sign assertion on two arbitrarily augmented ends is required.
\begin{lemma}[Ordered-pair descent and the quartic exception]\label{lem:pair}
For an \(S_e\) height field with \(e\ge4\), suppose a class \(a(P)\) on one sheet equals \(b(Q)\) on the ordered-pair field with \(P\ne Q\). Assume \(a\) has even order at the tangent section. Then \(a\) descends to the line, or \(e=4\) and
\begin{equation}
\fitformula{.83}{
[a(P)]+[a(Q)]=[\delta_M(L)],\qquad
             [b(Q)]=[a(Q)]+[\delta_M(L)].
}\tag{\thesection.H2}\label{eq:HIGH:2}
\end{equation}
The first equality is on the ordered pair, the second on the single sheet. The parity applies to any rational function of the incident or reflected line by simple fold ramification and the reflection involution on the marking.
\end{lemma}
\begin{proof}
We give the ordered-pair calculation. Choose equivariant \(w_{ij}^2=a_i b_j\) in the ordered-pair fields. For \(r_{ij}=w_{ij}/w_{ji}\) all triangle products are the same sign by equivariance. Adjust all \(r_{ij}\) by that sign, so triangle products equal one. An equivariant system with this property and \(r_{ij}r_{ji}=1\) is \(c_i/c_j\), using \(c_i=\sum_j r_{ij} x_j^k\), \(r_{ii}=1\), with \(k\) chosen by Vandermonde.

Hence \(a_i/b_i=H c_i^2,\ H\in K\). Equivariant roots of \(H b_i b_j\) now exist on ordered pairs. Multiplying around a triangle and dividing by \(H b_i b_j b_k\) gives \(\sqrt H\) in the height splitting field. Thus \([H]=0\) or \([\delta_M]\). In the latter case two indices outside a triple would give a transposition fixing this square root, impossible. This gives \eqref{eq:HIGH:2} only for \(e=4\).

In the former case there are equivariant \(u_{ij}^2=b_i b_j\). The \(b_i\) have even order at the tangent section. At the exceptional divisor of the diagonal blowup of a pair of smooth positions, the chord's tangency parameter has order one by ordinary quadratic contact. Interchange of the marks negates a transverse parameter to first order and fixes the residue. Since \(u_{ij}\) has even order, \(u_{ji}/u_{ij}=1\). Now \(u_{ij}/b_j\) has inverse under interchange, with triangle products constant signs. The same ratio argument now gives descent of \([b]\) and hence of \([a]\).
\end{proof}

\subsection{Recovering a sign on the original side}\label{sec:FIELDS:4}

At the first nonlinear step we work with \(K_0=K\mathcal B_{U^\perp}\), \(E_0=E\mathcal B_{U^\perp}\), with trivial passive field in full span. For a shorter single probe, sign loss requires its discriminant in the kernel. After initial angular extension the shorter kernel consists of readable quadratic pairings. Each geometric component of the ordinary high tangent still has odd order by simple transposition and offset étaleness.

None matches a quadratic component through the initial gap by (M). The sign survives also for a residual polynomial, since the known linear factor contributes a squared nonzero resultant. Thus every one-sided prefix retains full symmetry even for two unknown roots. Only the alternating bound used the complete prefix.

For equal opposite high signs pass the initial gap to the first nonlinear actor. Over its line \(K_b\) take the angular extension \(L\) and the shorter one-sided field \(D\) with this actor, projected far probe and acting passive coefficients. Write \(w^2=a/b\) in \(LD\) for near and far representatives \(a\in L,b\in D\). Each \(\sigma\) over \(K_b\) on \(L\) fixes \(D\) by shorter disjointness. Thus \(LD\) kills \([\sigma a/a]\).

By (M) no private offset of the shorter list occurs in either high discriminant, even at singular finite branches, so the shorter enlarged kernel gives \([\sigma a/a]=0\) on \(L\). Choose a finite normal layer \(L_0\) containing \(a\) and the coefficients of \(w\). Then \(\sigma w/w\in L\cap L_0D=L_0\). Disjointness and nondegeneracy of trace give \(c\in L_0\) with \(u=\operatorname{Tr}_{L_0D/D}(cw)\ne0\). Now \(u/w\in L^*\), so
\[
f=u^2 b\in L\cap D=K_b .
\]
It agrees with the near sign over \(L\) and the far sign over \(D\). This explains the use of the shorter enlarged assertion before the test on an ordinary marked incidence. If the near sign itself is killed in this comparison the same argument works with \(b=1\).

\subsubsection{Supplied roots and further restrictions}\label{sec:FIELDS:4.1}

Before relabeling an immediate identical supplier, give it its full single incidence. For \(e\ge4\), equality of classes \([a(P)]=[b(Q)]\) on the ordered pair implies equality of all the \([b(Q)]\) on the splitting field. For any two candidate indices for \(Q\) use a third index for \(P\), with the full permutation group. Thus a nonempty product of the forward critical and shifted radial classes at a change is excluded by \S\ref{sec:DEGREES:2} and \S\ref{sec:NESTED:3}, or \S\ref{sec:PASSIVE:2}.

Only the \emph{failure of equality of all} such classes is used here. For \(e=3\) the residual comparison first takes the product over the two remaining roots of \(a\). Its norm on the single \(Q\)-incidence is square. A nonempty forward product is excluded there by the stronger norm tests of \S\ref{sec:HIGH:2}, \S\ref{sec:PASSIVE:2} and \S\ref{sec:NESTED:3}.

\subsection{A residual cubic trace}\label{sec:QUADRICS:5.2}\label{sec:HIGH:4.2}
Let \(P,Q,P'\) be the three roots on \(L_1\), with \(Q\) supplied and \(P,P'\) residual. Write \(K_i\) for the line bases, including any common passive coefficients. At a reflecting supplier let \(L_2\) be the next line, \(R\) the continuation, \(E_U=E_R(Q)\), \(V(R)=\mathcal K(K_2,E_R)\).
\begin{lemma}[Residual cubic trace]\label{lem:cubicTrace}
Suppose \(a(P)\) on the single sheet agrees in class with \(b\in E_R^*\) over \(E_U(P)\), and the residual pair is conjugate over \(E_U\). Assume full symmetry at \(Q\) over \(E_R\), the prefix filtration above, and the prohibition of own-sign transfer. If the residual product comes from \(V(R)\) by reflection at \(Q\), then it is square already on \(K_1(Q)\), and \([a(P)]\) descends to \(K_1\).
\end{lemma}
\begin{proof}
Norming the equality over the residual pair shows that
\[
u(Q)=N_{K_1(P)/K_1}(a)/a(Q)
\]
is square in \(E_U\), with square norm down to \(K_1\). Suppose
\[
0\ne[u(Q)]=[\beta(L_2)],\qquad
                            0\ne\beta\in V(R).
\]
Put \(K'=K_2(\sqrt\beta)\subset E_R\). Over \(E_U\) take \(w^2=a(P)b\) and the conjugate \(w'\) for the other residual root \(P'\). Then
\[
\fitformula{.98}{
(w+w')^2=b\,T_0,\qquad
       T_0=a(P)+a(P')+2ww'/b\in K'(Q),\qquad
       (ww'/b)^2=u(Q).
}
\]
The two \(a\)-values differ, or by \(S_3\) they would come from the line, making \(u\) square. Thus \(T_0\ne0\). The height of \(Q\) on \(L_2\) has group \(S_3\) over \(E_R\) by the single probe, and hence over \(K'\). We use the one-sheet comparison over \(K'\) with tower \(E_R\). To keep the prescribed quadratic subfield throughout, we adjoin \(\sqrt\beta\) to every stage of the prefix tower. It is already present at the end, and no alternating lower bound can be lost to this quadratic change. This gives a class on \(K'\) agreeing with \(T_0\) on \(K'(Q)\), even if \(R\) does not start with an elementary piece.

Taking the norm to \(K_2(Q)\) now makes \((a(P)-a(P'))^2\) a class from \(K_2\). Indeed the conjugation fixes \(Q\) and negates \(ww'/b\), which is not already on the single sheet. But this difference square has class \(\delta_M(L_1)\) on \(K_1(Q)=K_2(Q)\) by the residual transposition. This would transfer the own sign through reflection, a contradiction. Thus \(u\) was square already on \(K_1(Q)\). Relabeling shows that \([a(P)]\) agrees with the line norm of \(a\) on its single sheet.
\end{proof}

\subsection{Cancellation at a quartic supplier}\label{sec:HIGH:4.3}
Let \(f\) be the external sign on the near line, \(b\) the far sign. At a reflection \(P\) write \(a(P)=f(R_P L_1)\). Let \(U\) start at the distinct supplier \(Q\), with outgoing line \(L_2\) and remainder \(R\). Assume the shorter comparison at \(Q\). Suppose the residual comparison has given equality with a class at \(Q\) agreeing with \(b\) in \(E_U\). The order of \(a\) at the tangent is even. If Lemma~\ref{lem:pair} gives descent, we have ordinary transfer. Otherwise \eqref{eq:HIGH:2} gives
\begin{equation}
\fitformula{.83}{
[\delta_M(L_1)f(R_Q L_1)]=[b]\quad\text{in }E_U.
}\tag{\thesection.H4}\label{eq:HIGH:4}
\end{equation}
Here \(b\in E_R\) even if \(R\) is empty, because it is a function of the final line.

If \(Q\) changes level, the shorter comparison at \(Q\) gives invariance of the left side under reflection at \(Q\), on its incoming marking. Equivalently \([(\delta_M f)(R_Q L_1)]=[(\delta_M f)(L_1)]\). Relabel and add this identity for \(P,Q\) on the ordered pair. The first relation in \eqref{eq:HIGH:2} then contradicts \eqref{eq:HIGH:1}.
If \(Q\) reflects, \eqref{eq:HIGH:4} compares \([\delta_M(R_Q L_2) f(L_2)]\) to the far test. In the same single-sheet or residual comparison at \(Q\), descent would transfer the own reflected sign, which is impossible. A further ordered-pair exception gives \eqref{eq:HIGH:1} with equality to zero, since the two factors from the line \(L_2\) cancel. The parity hypothesis at this second use holds for both factors. This proves the cancellation.
\subsection{Restoring the inverse normal}\label{sec:INTERLEAVED:6.2}
Write \(H_i=K_i^b(P)=B(\sqrt{d_i})\) for the two incidences of a changing high contact, with the common tangential base and normal representatives of \S\ref{sec:HIGH:2}. Let \(F\) be the outgoing marked continuation containing \(H_1\).
\begin{lemma}[Inverse-normal comparison]\label{lem:inverse}
Suppose the reflection-invariant part of \(\mathcal K(H_1,F)\) consists precisely of compatible centered spherical terms. Then \(d_0\) is new over \(F\). A class on \(H_0\) agreeing over \(FH_0\) with a class on \(F\) descends to \(B\). The incoming marked kernel consists of the forward critical and the compatible post-change terms. Its restriction from the bare incoming line is zero.
\end{lemma}
\begin{proof}
At a change \(H_i=B(\sqrt{d_i})\) on common tangential data \(B\) including the passive field. Here use the \emph{normal component} representatives of \S\ref{sec:HIGH:2}, not a line tangency discriminant. The class of \(d_0\) on \(H_1\) is invariant and nonzero. It cannot be any of the compatible products, by the simple phase zeros at their spherical primes as in \S\ref{sec:NESTED:6.2}. Thus it is new over \(F\).

For a compared class \(a\) on \(H_0\) agreeing with one from \(F\) over \(F H_0\), the norm \(N_{H_0/B}(a)\) is killed on \(F\). Its image on \(H_1\) is invariant and so is a compatible product. Since this image is a norm also over \(H_1\), the same nonsplit spherical primes exclude a nonempty product. On \(B\) the norm class can now only be zero or \([d_1]\), and the latter is excluded by the nonsplitting of \(d_0\) at the opposite normal graph in \S\ref{sec:HIGH:2} or \S\ref{sec:PASSIVE:2}. Hence \([a]\) descends to \(B\) by the quadratic trace formula. This is the arbitrary-right comparison used in \S\ref{sec:INTERLEAVED:4}.
Explicitly, when \(N(a)=c^2\), one of \(\operatorname{Tr}(a)\pm2c\) is nonzero and its product with \(a\) equals \((a\pm c)^2\). Thus the comparison gives invariance under the incoming tangent reflection.

For a killed \(a\), the resulting class on \(B\) is killed over \(F(\sqrt{d_0})\). After subtracting \([d_0]\) if necessary, it is killed over \(F\) and its restriction to \(H_1\) is a compatible product. These compatible signs are already represented on \(B\) by the post-change radial graphs. After subtracting them only \([d_1]\) can remain. Thus on the incoming marked field the list consists precisely of the forward critical and the post-change compatible products. No nonempty one is a bare incoming line class by the different-root tests just used, including the shifted graphs at a cone. A change therefore transmits none of these terms to the unmarked line.
\end{proof}

\subsection{Extending the real presentation}\label{sec:FIELDS:5}
The preferred conjugation on each angular field fixes the elementary momentum ratios of plane laws on the chosen sheet. Indeed one can realize any finite collection by the common null expansion of \S\ref{sec:ANGLES:1} over the real function field of the projective null conic. The initial ray variables are fixed and every radicand has two nonzero opposite \emph{real rational} leading square roots there, including all signs obtained by prior alignments.

Both solutions are fixed as series for coefficient conjugation. Reversing gaps identifies the involutions by the same generating formulas. The passive field consists of ratios with real rational leading roots as well. At a cylinder the active \textbf{unit} normalization contains an additional constant \(i\) if written as \(\sqrt{N\eta-1}\). It is the original scaled data that are fixed.
On the shorter field following a real full cut, Table~\ref{tab:fields} identifies the restricted involution with numerical conjugation of the recorded generators, even if all further actors are cylinders. Thus the obstruction of \S\ref{sec:ANGLES:4} applies there.
\begin{lemma}[Preferred conjugation]\label{lem:preferred}
Given the shorter involution, the current height and inverse-normal degrees, the shorter enlarged list and the current smaller kernel with private orders, the preferred involution extends over the recorded field with initial angles, fixing the actual recorded generators in real scales.
\end{lemma}
\begin{proof}
We extend the involution from the outgoing side. This order lets us use the shorter enlarged kernel to tell which of the new quadratic choices are already prescribed.
\begin{enumerate}
\item On the outgoing side keep the shorter recorded field with the present passive coefficients and its preferred conjugation. Across any leading gap we first work on the full shorter angular extension. We may then restrict because the presentation fixes the prescribed generators.
\item Fix each supplied height, or the chosen root of its remaining irreducible real polynomial. At a quadratic actor there are one or two signed contractions. By the shorter enlarged kernel each factor of a relation matches individually at its private offset. The single-match test identifies its active frame, and the projected point and velocities supply the signed contraction. The ratios are real since rescaling an equation enters the determinant as a square, sphere radii agree in optical units and shifted cylinders have the same active squared expression. Fix the remaining independent quadratic choices.
\item At a nonround conversion the current inverse-degree comparison makes the inverse normal new. In the quadratic departing kernel the pre-change graph differs from each departing graph by \eqref{eq:QUADRICS:Q1}, from extra spherical graphs by free radial order, and at a cylinder by the passive tangential test. Fix this real quadratic root. Recover active data, starting line and any total by Table~\ref{tab:fields}. The passive coefficients agree at both cuts.
\item By \eqref{eq:ANGLES:A4} and agreement on \(K_0\), the involutions extend by tensor product and localization. Across a leading plane gap we concatenate the angular fields.
\end{enumerate}
\end{proof}

\clearpage
\section{Elementary comparison at line and tangential cuts}\label{sec:QUADRICS}
For a quadratic wall the two intersections are distinguished by a sign. Along a string of reflections we can compare these signs on the lines at either end. At a change of level on a nonround quadric we must also compare the two normal choices over the same tangential data. Cutting at the conversion separates these two calculations.
\subsection{The two elementary presentations}\label{sec:QUADRICS:1}
For one ordinary rank-four family we shall use the following coordinates. The comparisons apply also on the quotient by a rank-three vertex and on the passive field of a cylinder. Reduction preserves the exterior comparison and its action. We do not identify a shortened field with a redundant marking field.
\subsection{Quadratic pieces and end coordinates}\label{sec:QUADRICS:2}

The two bases are the line cut \(K\) and, at a change on a nonround quadric \(a\), the tangential cut
\[
B_a=\mathbb C(P,[t],s),\qquad p_{\mathrm{tan}}=t/\sqrt{s}
\]
with one component of \(t\) normalized. Here \(s\) is the orientation class on the cut. On a line write \(s=v^2/N\) in a chosen normalization \(p=v/\sqrt{s}\), \(p^2=N\). We split a nonround change into an arriving and departing half at \(B_a\). In the elementary switch calculation each half counts as one step. The induction in \S\ref{sec:INDUCTION:2} counts positions instead. A word can start or end at either kind of cut. Ordinary reflections, high changes and round changes each count as one step. Two adjacent halves on opposite sides of a tangential cut have different levels. The rule in reverse order is the same after reversing momenta.

\subsubsection{Nonround pieces}\label{sec:QUADRICS:2.1}

We collect consecutive pure contacts of one confocal family at a fixed level, including a departing half at its start and an arriving half at its end if present and from this family. A single half is permitted. Stop at a tangential cut. With \(G=\operatorname{diag}(1,1,1,0)\) the inverse forms on this pencil satisfy
\[
Q_j^{-1}=Q_a^{-1}+(j-a)G.
\]
We normalize the forms together, using only nonsingular members. Let \(A\) be the spatial block of \(Q_a\), \(n\) the spatial part of \(Q_a(P,1)^t\), \(T\) the orthogonal compression of \(A\) to \(n^\perp\). We also denote by \(P\) its homogeneous lift in pairings with \(Q_j\). For the compression calculation set
\[
W_j=(1+(j-a)A)^{-1},\quad b_j=n^tW_j n,\quad
 C_j=(1+(j-a)T)^{-1}.
\]
The line pairing sign on \(j\) has square
\[
d_j(v,P)=(v^t Q_j P)^2-(P^t Q_j P)(v^t Q_j v),
\]
with direction lifted with last component zero. The representative in the tangential coordinates at \(a\), up to squares, is
\begin{equation}
d_{j,N}=b_j(Ns-t^tC_j t).
\tag{\thesection.Q1}\label{eq:QUADRICS:Q1}
\end{equation}
Indeed \(Q_jP\) has spatial part \(W_j n\), \(P^tQ_jP=-(j-a)b_j\), and the spatial block of \(Q_j\) is \(AW_j\). Consequently in any tangent-normal decomposition the determinant equals \(b_j\) times the squared direction minus the compressed quadratic \(b_j\,t^t C_jt\). This uses the operator \(W_j-W_jnn^tW_j/b_j\), zero on \(n\) and equal to \(C_j\) on its perpendicular after projection. The role of the pairing depends on the cut. At the member itself the pairing recovers the marked position by a linear equation on the given line, and at a half it recovers the remaining normal.

The determinants of distinct members are independent on a line by their simple distinct tangent divisors. At \(B_a\), \eqref{eq:QUADRICS:Q1} has a simple graph \(s=t^t C_jt/N\) different for each pair \((j,N)\). To check the latter, the projective normal varies dominantly on a nonsingular projective quadric. Indeed its dual is another smooth quadric, and the projection of its dual point to the three spatial coefficients is dominant.

The tangent compression has at least one moving eigenvalue. For example its trace is \(\operatorname{tr}A-n^tAn/n^2\), nonconstant unless \(A\) is scalar, the spherical case. Hence proportionality \(C_j/N=C_l/N'\) forces \(N=N'\) and \(j=l\). The compression is generically invertible for every indicated \(1+(j-a)T\) by the cofactor along \(n\) and invertibility of \(1+(j-a)A\). These same primes exclude \(s\) from the span.

The advances of Proposition~\ref{prop:advance} act on the multiquadratic field of the signs \(p^t Q_jP_j\). Let \(D_j\) negate reference \(j\) at fixed line. Then
\begin{equation}
F_i F_j=F_j F_i,\quad D_i F_j=F_jD_i\ (i\ne j),
                   \qquad D_j F_j D_j=F_j^{-1}.
\tag{\thesection.Q2}\label{eq:QUADRICS:Q2}
\end{equation}
These identities descend under simultaneous momentum and pairing negation. The actual field \(C\) over each cut is elementary multiquadratic on the distinct independent pairings. At a half \eqref{eq:QUADRICS:Q1} includes the normal. Advances recover all marks, and contacts recover each signed pairing in the common scale. Thus inactive signs can be carried along.

Let \(k_j\) be the signed number of full advances, counting uses of the reference with plus and opposite uses with minus. If a half at \(j\) uses sign \(e_\pm\in\{1,-1\}\) at the starting or terminal end, respectively, put
\begin{equation}
\fitformula{.83}{
m_j=2k_j-\mathbf{1}_{\text{start at }j}e_-+
                   \mathbf{1}_{\text{end at }j}e_+.
}\tag{\thesection.Q3}\label{eq:QUADRICS:Q3}
\end{equation}
Let \(I_j\) and \(J_j\) be the two deck switches, fixing the initial and terminal cut, respectively. In initial line coordinates, \(I_j=D_j\) unless the start is a half at \(j\), when the opposite departure first reflects at that same position then negates the reference. This is \(D_j F_j^{e_-}\). In final line coordinates the analogous switch is \(D_j F_j^{e_+}\) at the final half. Pulling the latter through the product of full advances gives \(D_j F_j^{2k_j+\mathbf{1}_{\mathrm{end}}e_+}\) in initial line coordinates. Thus \(I_i J_j=J_j I_i\) for \(i\ne j\), and the relative product at \(j\) acts by \(F_j^{\pm m_j}\). These formulas use the interior line and retain the signs even at a half or when there is no full advance. Call \(j\) active if \(m_j\ne0\).

\subsubsection{Spherical pieces}\label{sec:QUADRICS:2.2}

Collect each whole consecutive run at a common center \(O\), including all changes. Its two ends are line cuts. At each side of a contact of radius \(R\) use \(c=(X-O)\cdot p\) and set \(\sigma=R\sqrt{N}\), \(h^2=((X-O)\times p)^2\). The angular momentum vector about \(O\) is unchanged and \(c^2=\sigma^2-h^2\). In ratios at each end these are precisely the independent pairing classes of spheres of radii \(\sigma/\sqrt N\) there. One recovers the contact along a line by \(c\), and the outgoing momentum by the new radial pairing. The signs generate the whole piece field over either line, with no angular extension required.

In the motion plane put the frame at the perpendicular foot from \(O\) with first axis radial and second axis \(p/\sqrt N\). With a fixed determination of \(h\), the signed angle from first axis to the radius of the contact has cosine \(h/\sigma\) and sine \(c/\sigma\). Hence the frame change is the difference of the incoming and outgoing angles, and the action about \(O\) the difference of their \(c\)'s. For each \(\sigma\) add the signed occurrences on the incoming side and subtract them on the outgoing side, using signs relative to one fixed root, to get \(m_\sigma\).

The two switches commute at distinct labels and their relative product is rotation through \(\pm 2m_\sigma\) times the reference angle. At an ordinary reflection the two angles are opposite. Thus the relative product is the ordinary signed sphere advance to power \(\pm m_\sigma\) on the corresponding end line. This argument used the motion plane to verify an identity of rational operations on the marked line field. The signs corresponding to one optical radius on the two cuts agree in that field up to the change of common momentum scale.

\subsubsection{Reduction and subintervals}\label{sec:QUADRICS:2.3}

If there were a positive-excess example take one with the fewest steps in this class, allowing all signed regular determinations on free ray charts, in either direction, and either sign of internal flight parameters. Endpoints are bare lines and the exterior comparison is a fixed positive similarity. All changes below are identities on that actual sheet. A consecutive high pair with identical position combines into a single jump or the identity, since the normals agree and the common tangential momentum determines the law. For distinct equations a common generic position is impossible.

No consecutive elementary piece, including a subinterval of a piece, is totally inactive. In fact the following reductions would shorten.

\begin{itemize}
\item In a nonround piece between lines all exponents zero gives the identical line map with its oriented momentum by \eqref{eq:QUADRICS:Q2}. In a spherical piece it gives the similarity about \(O\) of ratio \(\sqrt{N_{\mathrm{start}}/N_{\mathrm{end}}}\). Its action about \(O\) is zero by the signed sum. Conjugate later walls by the inverse similarity, transforming levels by the inverse squared length factor. This preserves rank, absence of cones, and positive excess. For a similarity \(X\mapsto kOX+c,\ p\mapsto Op/k\), its impulse is \(-c\cdot p_{\mathrm{out}}\). This formula both composes and gives the conjugation rule by telescoping.
\item Just one half gives an odd exponent. With two halves, total inactivity requires halves of the same label. If their signs agree the net interior product is the identity. If opposite, the sole net advance is \(F_a^{e_-}\), so it reflects at the starting position and the other half uses that very position. Both give identical position and tangential momentum at the cuts. Replace the piece and the two adjacent exterior halves by a single contact, or remove the contact as well if there is no jump.
\end{itemize}

For the nonround reductions the signed action between identical cuts is zero. Assign a departing half the action \(-p\cdot X\) and an arriving half \(p\cdot X\). Their edge derivatives at a tangential cut are respectively \(-p_{\mathrm{tan}}\cdot dX\) and \(p_{\mathrm{tan}}\cdot dX\), after cancellation along interior flights. At bare cuts they are the usual \(X\cdot dp\) and \(-X\cdot dp\).

Thus in the two cancellation cases the total is constant. A nonzero constant would orient the field of the individual piece, excluded by the independent simple primes of \S\ref{sec:QUADRICS:2.1}. All suffixes of the original minimal example retain the no-inactivity and no-adjacent-coincidence properties. The proof needs no uniqueness of the reduced form.

\subsection{The elementary comparison theorem}\label{sec:QUADRICS:4}
Our aim is to determine which classes at the initial cut can become squares after the continuation is adjoined. For this purpose we need to recover both endpoint scales and to extend the terminal switches to the compositum while fixing the continuation.

Let \(K_-\subset C\supset K_+\) be the actual full pairing field of a piece, elementary multiquadratic over each cut, with deck bases \(I_i,J_i\) respectively. Assume \(I_iJ_j=J_jI_i\) for \(i\ne j\), and \(C\perp_{K_+}E'\) for the actual continuation \(E'\). Thus the terminal switches act on \(CE'\) while fixing \(E'\). The endpoint scales are recovered from the signs. We use the notation \(W=\mathcal K(K_+,E')\) and, for an active index \(j\), write \(C_j=K_+(\sqrt{d_{j,+}})\).
\begin{theorem}[Elementary comparison]\label{thm:elementary}
Suppose the following six conditions hold on these fields.
\begin{enumerate}
\item The indicated pairing classes at either end are independent, with private odd orders. The terminal ones are independent modulo \(W\). Listed nonangular continuation terms have private odd orders away from the acting signs.
\item Inactive signs have \(I_i=J_i\). Forgetting them on either side gives the same active field \(C^o\), and restoring them uses their individual signed pairings. With no active signs the cuts agree after transport.
\item At a selected odd prime of a candidate terminal norm in \(W\), all active extensions are unramified. Retain a candidate only if each of these extensions splits there.
\item For each surviving nonzero candidate, some active index violates the orbit parity required by \eqref{eq:RANK3:R1}, or the single-cover norm identity is otherwise excluded. Include any purely directional candidate in this test.
\item A member of \(W\) whose restriction is invariant by a nonzero power of a missing active advance consists only of compatible terms, individually transported to the initial cut. At a half one may use the corresponding invariance test on the full active field. Transport compares the representatives up to squares on \(C^o\).
\item At a private simple prime of each such compatible term the entire active extension has full residual degree and is unramified.
\end{enumerate}
If \(f\in K_-^*\) agrees in class over \(CE'\) with a class from \(E'\), its inactive adjustment \(a\) satisfies \eqref{eq:QUADRICS:Q6}. For a killed \(f\), the kernel consists exactly of the initial signs and individually transported continuation terms. With no active signs use the continuing kernel on the common projection.
\end{theorem}
\begin{proof}
Let \(f\in K_-^*\) agree in \(CE'\) with a class from \(E'\), possibly zero. Pass first to \(C^o\), the fixed field of all inactive switches \(I_i=J_i\). Over either end this retains just the active signs. By the elementary quadratic kernel on adding the omitted signs we may multiply \(f\) by a product of inactive \textbf{initial} signs to make the comparison hold already on \(C^o E'\). Call the adjusted class \(a\) on \(C^o\). On this field take
\[
\prod_{i\in S}(1+J_i)a
\]
for nonempty subsets \(S\) of the active signs, in additive notation. All these classes vanish in \(C^o E'\), since the \(J_i\) act fixing \(E'\).
If there are no active signs, the common projection and the elementary kernel give the assertion. Otherwise the full difference is the restriction of \(\gamma=[N_{C^o/K_+} f]\), now using \(f\) for the adjusted representative. It belongs to \(W\) by the even degree and disjointness. At any selected prime an inert active sign would force even norm order by factoring the norm through its quadratic extension. For each active \(j\), put \(\beta=\gamma\) and, for the next display only, write \(C\) for \(C^o\).
\begin{equation}
\fitformula{.83}{
g=N_{C/C_j}f,\qquad I_j g=g,\qquad
        [\beta]=[g]+[J_j I_jg]\quad\text{on }C_j.
}\tag{\thesection.R1}\label{eq:RANK3:R1}
\end{equation}
This holds because \(I_j\) commutes with the other terminal switches and fixes \(f\). In a two-sided infinite orbit of prime divisors where all the indicated birational maps are local isomorphisms at the generic points, a rational function on a fixed finite-type model has only finitely many nonzero orders. The parity sum of the right side over that orbit is therefore even. The corresponding assertion holds for the phase points on a one-dimensional torus after an angular base change, with coefficients carried by an automorphism. We will use \eqref{eq:RANK3:R1} also when the relative exponent is odd, a case that does not follow just by quoting an even power norm. Conditions 3 and 4 now force \(\gamma=0\).

Among the nonempty differences that remain nonzero on \(C^o\), if any, choose one with inclusion-maximal set \(S\). This set misses some active \(j\). Its class is invariant under all \(J_i\), by maximality and \((1+J_i)^2=0\), and under \(I_j\) by commutation.
We use an elementary descent. If a class \([v]\) on \(C^o\) is invariant under all \(J_i\) and killed on \(C^o E'\), choose \(w^2=v\) there. Every \(Jw/w\) belongs to \(C^o\) by invariance, for \(J\) in the terminal group. By separability and linear disjointness we can arrange that \(b=\operatorname{Tr}_{C^o E'/E'}(cw)\ne0\) for some \(c\in C^o\). Dividing the trace by the chosen root gives \(b/w\in C^o\), and squaring the trace gives \(b^2\in E'\cap C^o=K_+\). Thus the class comes from \(W\).
Let \(\beta\) be the resulting class of \(W\). On \(C_j\) the discrepancy
\[
(1+I_j)[\beta]
\]
is a sum of the other terminal signs, since it vanishes on \(C^o\). Applying \(1+J_j\) to it is not needed. Instead, each of those other signs is invariant under \(I_j\) on \(C_j\). Indeed its square root in \(C^o\) has quotient under \(I_j\) fixed by all \(J_i\) for \(i\ne j\), by commutation, hence in \(C_j\). The signs are also invariant under \(J_j\). Therefore \([\beta]\) is invariant under the \textbf{square} of the relative product \(I_jJ_j\) on \(C_j\).

On a tangential projection one can keep the full cover of the interior line, as in \eqref{eq:QUADRICS:Q3}. By condition 5 only compatible terms remain. If one occurs, its private valuation has a unique prolongation, fixed by every \(J_i\), by condition 6. The maximal difference itself has the form \((1+J_i)a'\) for \(i\in S\), so it has even order there. This contradicts the selected odd order and proves
\begin{equation}
\fitformula{.83}{
(1+J_j)a=0
                            \quad\text{for all active }j.
}\tag{\thesection.Q6}\label{eq:QUADRICS:Q6}
\end{equation}
If \(f\) is killed, trace down \(a\) itself. It too is invariant at every initial switch. Subtract the compatible terms given by condition 5 on the original field, since each passes separately. The adjusted class now vanishes on \(C^o\), leaving precisely the active signs on \(K_-\). Restore the inactive signs. Conversely the listed roots are read in the actual field.
\end{proof}

\begin{corollary}[Far tests]\label{cor:power}
At an initial line, a compared far test is invariant on each initial one-sign cover under some nonzero relative power.
\end{corollary}
\begin{proof}
The discrepancy argument applies with \(I,J\) interchanged in \eqref{eq:QUADRICS:Q6}. Even after forgetting other signs the doubled power suffices. The inactive initial factors are invariant under that power by the same root quotients on the full field, or by preservation of the confocal determinants.
\end{proof}

\subsection{Verification for distinct rank-four families}\label{sec:QUADRICS:3}
We first check the ordinary case with no nested terms or plane changes. Here the stronger inertness test below suffices for conditions 3 and 4. In the other ranks we use both conditions, including for odd exponents.
Fix an initial elementary piece as large as possible from its given starting cut, and let \(K_-,K_+\) denote its initial and terminal fields. The following candidates on \(K_+\) constitute the \emph{next list}.

\begin{itemize}
\item At a line use all the pairing classes of the next elementary piece, or no classes if the continuation is empty or starts with a high contact. The next piece, if present, has a different confocal family or a different sphere center.
\item At \(B_a\) use the signs of the following piece at its differing level \(N'\), or no signs if the word stops. It begins with departure from \(a\).
\end{itemize}

They are independent of the terminal signs of the current piece on \(K_+\) by \S\ref{sec:QUADRICS:2}. We require two tests for a nonempty product \(\beta\) of next-list signs and any active \(j\).

\begin{enumerate}
\item The terminal sign for \(j\) is nonsquare in the residue at an odd prime of \(\beta\), where it has order zero.
\item On the single cover for \(j\) of the terminal cut, the class of \(\beta\) is not invariant under \(I_j\). This is well defined since \(I_j\) commutes with the other \(J_i\).
\end{enumerate}

The first test at a line follows directly from projective rank four. At a generic tangent to a distinct smooth projective quadric \(D\), choose the tangent point \(Y\) and the hyperplane \(H_Y\). They satisfy \(Q_j(Y)\ne0\) and \(Q_j|_{H_Y}\) has rank three. Indeed generic tangency of this hyperplane also to \(Q_j\) would make the two irreducible dual surfaces equal. The pairing determinant on lines through \(Y\) in \(H_Y\) has rank \(3-1=2\) by orthogonal projection off \(Y\). A rank-two binary form is nonsquare even over algebraically closed position data. Use the prime of any selected \(D\).

For test 2 take an ordinary tangent prime in the finite odd support of \([f(L)]\), away from the acting determinant. Invariance under \(F_j^m\), \(m\ne0\), makes the lift periodic. Lemma~\ref{lem:diagonal} and \S\S\ref{sec:ORDINARY:2}--\ref{sec:ORDINARY:3} force confocality or rotational symmetry. The acting rank-four wall has point tangent flats. Rotations about moving points cannot preserve a surface, and axes preserving a sphere must all pass through its center. The other wall would then be a cone by radial tangency, excluded here.

This proves test 2 and also excludes a high discriminant at a bare line. Use the relative product of \S\ref{sec:QUADRICS:2}, since \(J_j\) fixes the line. At either end of a spherical run divide optical radius by the local slowness.

\subsubsection{The first test at a tangential cut, including a rank drop}\label{sec:QUADRICS:3.1}

Select any factor \(d_{l,N'}\) of \(\beta\). By \eqref{eq:QUADRICS:Q1} the class for \(j\) on its simple graph is represented by
\begin{equation}
b_j\,t^t(\rho C_l-C_j)t,\qquad \rho=N/N'\ne1.
\tag{\thesection.Q4}\label{eq:QUADRICS:Q4}
\end{equation}
For a moving eigenvalue \(\tau\) of \(T\), the value
\[
f(\tau)=\rho/(1+(l-a)\tau)-1/(1+(j-a)\tau)
\]
is nonzero. If the displayed form has rank two we are done. For rank one, \(A\) must have two equal eigenvalues \(\alpha\), with third \(\gamma\ne\alpha\), and \(f(\alpha)=0\). To see this, a fixed eigenvalue of a generic compression of a real symmetric matrix must occur at least twice, by considering the three coordinate normals and the cofactor characteristic polynomial. The compression has generically distinct eigenvalues, by the same coordinate test. Here \(\alpha\ne0\) since \(f(0)\ne0\), and \(j\ne l\).

In the rank-one case it suffices to find one nonzero value that is nonsquare in the position field. In an eigenframe write the spatial normal components \(n_x,n_y,n_z\), with \(r=n_x^2+n_y^2,\ v=n_z^2\), and set \(d=j-a,\ h=l-a\). For the tangent \(t=(-n_z n_x,-n_z n_y,r)\) we have
\[
t^2=r(r+v),\quad \tau=\frac{\gamma r+\alpha v}{r+v},\qquad
 b_j=\frac{r}{1+d\alpha}+\frac{v}{1+d\gamma}.
\]
On this tangent \eqref{eq:QUADRICS:Q4} reduces, modulo nonzero constant squares, to
\begin{equation}
\frac{(r+v)^2 r^2}{(1+h\gamma)r+(1+h\alpha)v}.
\tag{\thesection.Q5}\label{eq:QUADRICS:Q5}
\end{equation}
Here we used \(f(\alpha)=0\) in the numerator of \(f(\tau)\). The specialization at a nonzero value is legitimate since in rank one every value is this one times a rational square. If \(\gamma=0\), the wall is a paraboloid of revolution after translation, \(v\) is a nonzero constant and \(n_x,n_y\) are free. The denominator then has simple zeros. In the remaining case \(r/\alpha+v/\gamma=c\ne0\) on the translated central wall, with position field \(\mathbb C(n_z,n_x+i n_y)\). The denominator becomes an affine polynomial in \(n_z^2\) with nonzero constant and nonzero linear coefficient \(1-\alpha/\gamma\). Thus it is nonsquare also in this case. This proves the first test.

\subsubsection{The second test at a tangential cut}\label{sec:QUADRICS:3.2}

Restrict to a coordinate meridian of the family, taking two different eigenvalues in the central case and the axis and one transverse eigendirection for a paraboloid. Translate and rotate first. The restricted family is a nonsingular confocal conic pencil. Parameters may be changed by a common affine rule. Explicitly, for a central family use the denominators \(A-j,B-j\) in the two-plane.

For the parabolic one complete squares transversely and shift along the axis to put the chosen member into the model below. Inverting its homogeneous matrix and adding a scalar times the spatial metric gives the displayed common focus pencil. All used members remain nonsingular since the two selected denominator factors are among the invertibility conditions on the spatial family.

If the equality of classes in test 2 held, it would hold on the generic meridian with all pairing signs retained. The pairing covers are étale at the generic restricted data. Every elementary advance restricts to an invertible rational operation on those data, so all finitely many displayed functions and their inverses are regular at the generic restriction. A rational square root of a unit in the local normal ring is itself a unit. Invariance under \(I_j\) and \(J_j\) implies invariance under the nonzero power \(F_j^{m_j}\) there, with terminal tangential projection using one prescribed signed pairing at \(a\).

We give the level argument. Orient at the acting level \(N\), use \(u^2=1\) and \(H=Xu_y-Yu_x\) on a line. Its conserved confocal parameter and a position function at \(a\) are
\[
\fitformula{.98}{
\begin{array}{c|c|c}
 \text{curve }j&\lambda&\chi(P),\ P\text{ on }a\\ \hline
 X^2/(A-j)+Y^2/(B-j)=1&
 A u_y^2+B u_x^2-H^2&A+B-a-X^2-Y^2\\
 Y^2=4(c-j)(X-j)&c u_x^2+u_y H&
 c+(c-a)z^2,\quad P=(a+(c-a)z^2,2(c-a)z).
\end{array}
}
\]
The pairing squares on unit directions are nonzero constant multiples of \(\lambda-j\). At the marked point let \(r\) be the square of the physical tangential momentum. Substitution gives \(\lambda=\chi-(\chi-a)r/N\). On fixing generic \(\lambda\) and adjoining algebraically closed level coefficients, a sign \(d_{l,N'}\) thus restricts up to squares to
\[
\chi-\gamma_l,\qquad
       \gamma_l=\frac{\mu l-\lambda}{\mu-1},\qquad \mu=N'/N\ne1 .
\]
All pairing choices for the acting member and the other included members are constants on this oriented level, after passing to the common physical scale.

Each \(\chi-\gamma_l\) has simple zeros and no shared zero with another indicated factor. Indeed \(\chi\) is nonconstant on the position conic and its critical values are constants. The value \(\gamma_l\) is nonconstant in \(\lambda\) and differs generically from \(a,\lambda\). Above such a point one obtains the velocity by the fixed signed normal pairing and a choice of the nonzero tangential component on the unit circle. This is étale, giving simple zeros on the oriented level. In the parabolic case these are at finite position and off the punctures \(u_y=0\), since the level is generic and \(H\) is finite.

In the central case the completed oriented level \(H^2=A u_y^2+B u_x^2-\lambda\) has genus one by four simple branch points on the unit direction conic. Each \(F_j\) has infinite order, since finite order generically would descend on forgetting orientation to a rational identity on ordered intersections, contrary to the unipotent derivative \((x,y)\mapsto(y,2y-x)\) of Lemma~\ref{lem:diagonal}.

It is thus nontorsion translation by finiteness of the origin stabilizer and surjectivity of nonzero endomorphisms over algebraically closed fields of characteristic zero. For a parabola the reciprocal eigenvalues of \((p,q)\mapsto(q,kq-p)\) are nontorsion, the zero pair is absent and exceptional points have constant line image by Proposition~\ref{prop:degree}. Neither case permits a power preserving the finite nonempty odd set. This proves test 2.

\subsection{Rank-three quotients and altered radii}\label{sec:RANK3}\label{sec:RANK3:1}
A real rank-three quadric is either a cylinder over an affine conic (vertex at infinity) or a cone over a projective conic (finite vertex). Use the inverse pencil on the quotient by the vertex. In the second case take the origin at the vertex, and use the positive Euclidean contravariant form in the three spatial coordinates. In the first use the two active coordinates and homogenization. Thus \eqref{eq:QUADRICS:Q1}--\eqref{eq:QUADRICS:Q3} and the switches of \S\ref{sec:QUADRICS:2} apply in the same way, including the zero compression eigenvalue in the ruling direction.

In the conical case the other eigenvalue is nonzero generically, since the second form has rank one. It may be constant. The zero and nonzero eigenvalues together distinguish all graphs \((j,N)\). An ordinary confocal piece on a circular \textbf{cone} uses these rules. For a noncircular \textbf{cylinder} restrict to a normal plane to the axis in the marked-cut test of \S\ref{sec:QUADRICS:3.2}. Its tangent compression has a moving eigenvalue besides the passive zero, so \eqref{eq:QUADRICS:Q4} is nonsquare without the rank-one exception.
Collect consecutive concentric coaxial circular cylinders, including changes, into one piece between lines. The additional sign below requires testing the joint action on the angle and axial foot.
\subsection{Circular cylinders and the altered sign}\label{sec:RANK3:2}

Write a point as \((x,z)\in\mathbb R^2\oplus\mathbb R\) about the axis, momentum as \((u,q)\), and \(U_j=N_j-q^2\) at a level \(N_j\). The axial momentum \(q\) and the signed planar angular momentum are conserved. With \(h^2=|x\wedge u|^2\), a pairing at radius \(R_j\) satisfies
\[
c_j^2=R_j^2 U_j-h^2,\qquad c_j=x\cdot u .
\]
Label signs by \((R_j,N_j)\). At a line of level \(N\) in ordinary direction ratios \((v,w)\), the corresponding quadratic is
\begin{equation}
\fitformula{.83}{
\mathcal A_P(v,w)=\alpha v^2+\beta w^2-|x\wedge v|^2,\qquad
 \alpha=R_j^2 N_j/N,\quad\beta=R_j^2(N_j/N-1).
}\tag{\thesection.R2}\label{eq:RANK3:R2}
\end{equation}
Here \(\alpha>0\) and \(\alpha-\beta>0\). We recover the ordinary cylinder sign for \(\beta=0\) and call the sign \emph{altered} otherwise. To distinguish the altered sign from an ordinary tangent we consider its direction matrix
\[
L(P)=\operatorname{diag}((\alpha-x^2)I_2+xx^t,\ \beta),\qquad
                       \det L=\alpha\beta(\alpha-x^2).
\]
For this test we allow the position to vary freely on the line. The rank at a generic point and the absence of a factor depending only on position give a reduced irreducible prime. The projection from pointed lines is a projective-line bundle on ordinary charts. The complement of lines meeting the affine space has codimension two. This prime differs from an ordinary tangent by its rank-two conormal.

At \(x=(r,0), v=(a,b)\) the half-derivative columns in the radial and axial rows have determinant \(-rb^2\beta w\) at generic zero. The determinant, or just the direction matrix, identifies the cylinder family and its two parameters. In particular the signs at a line are independent, and none of their products represents orientation since all have private odd offset primes.

The piece reconstruction of \S\ref{sec:QUADRICS:2.2} now works with the passive \(q\). The frame at the active foot has angle contribution with \((\cos\gamma_j,\sin\gamma_j)=(h,c_j)/(R_j\sqrt{U_j})\). The axial difference from that foot is \(q c_j/U_j\). Changes of frame angle and axial foot are the differences of these contributions at a contact. Action about the axis origin is the difference of the pairings. Thus the relative motion corresponding to a signed count \(m_j\), with the same convention as for spheres, is
\begin{equation}
(\pm2m_j\gamma_j,\ \pm 2m_j q c_j/U_j).
\tag{\thesection.R3}\label{eq:RANK3:R3}
\end{equation}
The signs are correlated. These identities verify the elementary group rules on the common scale field. With zero counts the two levels are equal by parity of contributions at each level. The frames and feet agree, and the action is zero. With actual real branches the active squared speeds are nonzero generically, and the identities then extend algebraically.

If the \textbf{acting sign} at a line is altered, fix the angular momentum, \(q\), and the individual signs in algebraically closed coefficients. The remaining variables are the transverse frame angle in \(\mathbb G_m\) and the axial foot in \(\mathbb A^1\). Every nonzero power in \eqref{eq:RANK3:R3} generates a Zariski dense subgroup of translations.

The multiplicative coordinate is nonconstant in the angular momentum and nontorsion, while the additive increment is nonzero. More explicitly an identity on the cyclic orbit of a Laurent polynomial would be a sum of polynomials in the exponent times distinct exponentials. Applying successive difference operators proves their independence. A finite union of divisors stable by the motion on this generic fiber must be empty.

An odd prime of a tested product or a high discriminant which dominates these coefficients would leave a nonempty reduced odd divisor on the geometric generic fiber, by separability. Different primes stay disjoint as divisor components. A prime not dominating the parameters is invariant under both translations by dimension on these product charts. The charts are valid on a generic ordinary tangent, since a nonlinear real surface has tangent directions with nonzero transverse speed, nonzero axial speed, and nonzero projected area.

Failure of the latter for every tangent would force the surface to be a radial plane. For an altered prime use its full-rank direction form and dominance in direction. Thus invariance forces the tested tangent or altered prime to be preserved by ordinary cylinder reflection of that family, which acts by such a pair of translations on those fibers. For an ordinary tangent, invariance under the joint translations gives invariance of the tangent divisor under axial translations and rotations about the axis. The conormal recovers its generic mark as in Lemma~\ref{lem:height}. The surface thus contains the two-dimensional orbit of a generic real mark and is the coaxial circular cylinder through it. See also \S\ref{sec:PHASE:3}. For an altered prime the single-factor eigenvector test in \S\ref{sec:RANK3:3.2} below forces the same cylinder family. This establishes the needed exclusion for an altered acting sign.

\subsection{A test involving an altered prime of another family}\label{sec:RANK3:3}

\subsubsection{Splitting}\label{sec:RANK3:3.1}

We work in three coordinates. If one of two distinct signs, one altered and the other altered or an ordinary determinant, is square at the other prime, then for their matrices \(L,H\) on a generic pencil of directions
\begin{equation}
\operatorname{rank}(H-\lambda L)\le1
\tag{\thesection.R4}\label{eq:RANK3:R4}
\end{equation}
for a nonzero rational scalar. To see this, keep a generic point on the line and extend the position coefficients algebraically. On a smooth conic of directions a quadratic section with a rational square root in the degree-one bundle is the square of a linear form. Indeed no pole is possible and the global sections are the restrictions of linear forms. On two distinct lines choose the signs of the two linear roots to agree at the common point and glue. Components inherit the square by using the whole pointed incidence. Both matrices have rank at least two, and \(L\) has rank three, so uniqueness makes the proportionality scalar rational.

For two altered signs \(\lambda\) is constant. Its reduced numerator and denominator squared divide the respective determinants, by the double factor in \(\det(H-tL)\) and Gauss's lemma, whereas the determinants are square-free. The leading position terms are the outer squares of rank-two skew maps applied to the position, up to sign. Their difference having rank at most one makes these images proportional for all positions. By comparison on sums of vectors the maps are proportional, so the axes are parallel.

In transverse coordinates \(Jx=(-x_2,x_1)\), compare a center shift \(c\). If \(\lambda=1\) and \(c\ne0\) the linear part in \(x\) has rank two at a transverse choice. If \(\lambda\ne1\), complete the square in \(Jx\). One obtains a nonzero multiple of the outer square of a varying transverse vector plus a fixed matrix. Rank at most one for every vector forces that fixed matrix to vanish. Its transverse block is scalar plus a nonzero multiple of \(Jc(Jc)^t\), giving \(c=0\). Thus a split requires the same family.

For an ordinary determinant note
\begin{equation}
L^{-1}=\operatorname{diag}\left(\frac{1-xx^t/\alpha}{\alpha-x^2},
                                    \frac1\beta\right).
\tag{\thesection.R5}\label{eq:RANK3:R5}
\end{equation}
In homogeneous rank four the ordinary matrix has inverse proportional to
\(A-bP^t-Pb^t+cPP^t\), by restricting its inverse homogeneous form to \((\xi,-P\cdot\xi)\). Invert \eqref{eq:RANK3:R4}. At fixed \(x\) the scalar in the inverse comparison is independent of \(z\) by the finite choices from the transverse block determinant. If \(c\ne0\), complete the square about a center \(C\). The transverse block in the difference must have range along \(x-C_x\) by the mixed columns. The quadratic coefficient in \(z\) in the rank-one condition then makes that block exactly \(c(x-C_x)(x-C_x)^t\).

This would make a fixed matrix projectively equal to the varying transverse part of \eqref{eq:RANK3:R5}. For \(c=0,\ b_x\ne0\), a nonzero transverse block would require a quadratic axial term by the mixed columns, impossible. For \(b_x=0\) the mixed columns are independent of \(z\), whereas the axial entry varies linearly since \(b_z\ne0\). A zero transverse block forces zero mixed columns and again impossible fixed proportionality.

In rank three let \(w\) be the projected vertex direction, the kernel of \(H(P)\). Then \(w^tLw\ne0\), since otherwise the rank-one remainder kills \(w\) and \(Lw\ne0\). Taking the Schur complement shows that the inverse ordinary form on the quotient is proportional to \eqref{eq:RANK3:R5} on \(w^\perp\). For a finite vertex, \(w=P-C\), the former is the restriction of a fixed form. At fixed \(x\) the scalar is fixed on the transverse line perpendicular to \(x-C_x\), where \eqref{eq:RANK3:R5} is generically nonzero.

As \(z\) varies the union of the planes \(w^\perp\) is dense, again impossible. At an infinite vertex \(w\) is constant. On the quotient the inverse ordinary form is \(A-bP^t-Pb^t+cPP^t\) in projected coordinates. If the axis of the altered cylinder projects nontrivially, changing \(z\) would vary this form only by a scalar. The leading quadratic coefficient has rank one if \(c\ne0\).

If \(c=0\) its constant nonzero derivative would have to span the entire affine family although its linear part has dimension two. Thus the axes agree. Comparing the transverse polynomial with \(1-xx^t/\alpha\) gives constant proportionality by coprimality of entries and degree, hence a concentric circular cylinder. This proves that different families do not split in any case involving an altered sign.

\subsubsection{Invariance at an ordinary reflection}\label{sec:RANK3:3.2}

Suppose an ordinary reflection outside this family preserves an altered prime. On generic pencils at its contact points the matrices before and after reflection are proportional. The same argument applies to a product of signs of one cylinder family. The ordinary factors of that family have rank two on generic pencils, while the altered ones have rank three, so the latter can be permuted only among themselves. The three eigenvalues are
\[
\alpha,\quad \alpha-x^2,\quad\beta .
\]
The transverse radius square is nonconstant on any acting surface except a coaxial circular cylinder. Since \(\alpha,\beta\) are distinct and nonzero, proportionality of unordered triples forces the nonconstant entries to match, the scalar to be constant and then one by the slope in \(x^2\). Thus the two parameters match, and the reflecting normal is an eigenvector of the matrix itself. A radial normal forces a circular cylinder, an axial normal forces a plane and an azimuthal normal forces a radial plane by constancy of the azimuth. None occurs here. This proves the single-factor assertion in \S\ref{sec:RANK3:2}.

For a high actor an equality of such a product with a reflected line class implies invariance by \S\ref{sec:ORDINARY:1}. The other class is conjugation-invariant since restriction to one high sheet is injective. The argument on generic pencils uses the reduced support calculation of \S\ref{sec:ORDINARY:1}. If the product is additionally multiplied by the own high discriminant, invariance is already impossible because the resulting reduced polynomial integral would contain the own tangent divisor. Its exclusion in \S\S\ref{sec:ORDINARY:1}--\ref{sec:ORDINARY:3} precedes and does not use the rank-one conormal test on the other components. This is the required modification in the high comparison.

\subsubsection{From an ordered power to a single reflection}\label{sec:RANK3:3.3}

We apply the diagonal method of \S\ref{sec:ADVANCES:2}. Let \(B\) be the homogeneous form of an ordinary acting quadric outside the altered cylinder family, \(F(P,Q)\) the altered Plücker form on an ordered chord of \(B\), and \(D(P)=(BP)^tG(BP)\). Off \(B(P,Q)=0\) the cover of lines is étale. By \S\ref{sec:RANK3:3.1} the altered prime lifts there to one irreducible prime. If the class of a product containing this factor is invariant under a nonzero ordered power, and the closure of this prime meets a diagonal point with \(D(P)\ne0\), the ordinary advance preserves the prime. This is Lemma~\ref{lem:diagonal}. Projection then gives the prohibited reflection of \S\ref{sec:RANK3:3.2}.

For reference we justify the good-diagonal qualification. Suppose no such point exists. On the tangent plane of a generic \(P\) every zero direction of the altered quadratic must satisfy \(B(v,v)=0\), or the resulting ordinary double contact could be approached by two distinct intersections of an altered line. This last deformation follows by the simple fold of the ordered map at an ordinary double root and density of the non-tangent part of the altered divisor. If the restrictions are proportional, on \(B\times B\) one has
\begin{equation}
F(P,Q)=B(P,Q)H(P,Q)
\tag{\thesection.R6}\label{eq:RANK3:R6}
\end{equation}
for a symmetric bilinear form \(H\). Indeed in projective rank four \(B(P,Q)=0\) consists of the two ruling relations, each of multiplicity one, and \(F\) vanishes on both. In rank three it is twice the relation of a common generator. The vanishing is double since the tangent quadratic on the ruling has a double root along the ruling. In detail for fixed \(P\) any point on that generator is \(Q=P+t w\) in an affine chart.

Its tangent plane agrees with the one at \(P\), and the first variation in \(Q\) of the quadratic chord vanishes on that tangent plane because \(w\) is in the kernel of the restricted form. The quotient extends by normality on the product, with bidegree \((1,1)\). The identically proportional case \(H\propto B\) would make the altered prime the ordinary determinant, impossible. Thus \(H(P,P)\) is nonzero generically, and every zero on the smooth locus must satisfy \(D(P)=0\). Otherwise the irreducible chord prime approaches such a diagonal point, since neither ruling relation nor common generator relation divides \(H\) without identical diagonal vanishing.

Here is the short divisor check needed for \eqref{eq:RANK3:R6}. A real quadratic section on \(B\) whose support is contained in the section \(D\) is proportional there either to \(D\) or to a linear square. In rank three this can be checked on the quotient conic. At fixed active lift with \(D\ne0\) the polynomial in the free vertex coordinate has no zero and hence is constant. On the real conic the degree-four section \(D\) has at most one real zero, of even order, by positive semidefiniteness with corank at most one on the quotient.

The other points occur in conjugate pairs, giving the assertion by degree. For rank four use bidegrees \((2,2)\) on the Segre surface. If conjugation exchanges the rulings, every orbit sum has equal indices. The only redistribution of multiplicities can double a \((1,1)\) divisor. If conjugation fixes the rulings, real ruling lines cannot be components of \(D=0\), since \(D\) has at most one real zero in projective space. A nonreal pair costs \((2,0)\) or \((0,2)\), fixing the complementary pair. Without such lines the only possible redistribution again doubles a \((1,1)\) divisor.

For \(H\) in the span of \(B,BGB\), the right side of \eqref{eq:RANK3:R6} is the restriction of a linear combination of the ordinary line determinant and its derivative in the inverse confocal pencil. This follows by differentiating the determinant with \(P,Q\) on \(B\). Both are preserved by ordinary reflection, by \eqref{eq:QUADRICS:Q2} or the confocal pairing identity, contrary to \S\ref{sec:RANK3:3.2}. For \(H=cB+\eta\,h h^t\) with \(c\ne0\), expanding the ordinary determinant of \(B+\eta h h^t/(2c)\) on chords yields \eqref{eq:RANK3:R6} up to scalar.

This too is impossible since the altered form has rank three on a generic pencil with determinant vanishing simply on the cylinder. An ordinary determinant of rank-four homogeneous form on a pointed pencil has determinant a constant times the square of that form at the point, by the Schur complement, and lower homogeneous rank gives pencil rank at most two. For \(c=0\) the polarized determinant with \(hh^t\) has rank at most one on the pencil at any point of \(h^\perp\). The altered matrix has rank three at a generic point of every finite hyperplane. At infinity, on a second column \((u,q,t)\) its equation is \((\alpha x^2+\beta z^2)t^2-|x\wedge u|^2\) of generic rank two. These contradictions handle \eqref{eq:RANK3:R6}.

For completeness the remaining option is rank four, with just \textbf{one} of the ruling directions giving a double zero in the altered tangent restriction. Since the selected ruling family is intrinsic and real, we can test the double zero along generic affine generators \(P+t w\) in that family. Let \(A\) denote the spatial block of \(B\) and \(b\) its spatial-linear column. The two vector polynomials in \(t\)
\[
L(P+t w)w,\qquad A(P+t w)+b
\]
are proportional since the ruling direction is in the kernel of the tangent restriction. Both are affine in \(t\), the first by the constant transverse wedge with \(w\). The second has two independent coefficient vectors for a generic generator. For a central quadric this follows directly after translating its center. For a paraboloid the axial normal component is nonzero constant and its linear variation is nonzero along a generic ruling. Hence the proportionality factor is constant on the line.

The axial component of the first vector (axis of the altered cylinder) is constant. Thus \(e_z^t A w=0\) for every generic generator direction. For a central quadric these directions fill a smooth conic at infinity spanning three-space, impossible. For a paraboloid they fill one of the two lines at infinity, a totally isotropic two-plane for \(A\). The image of that plane under \(A\) is a fixed line. The leading coefficient of the first vector is \(-(x\wedge w_x)Jw_x\) in the transverse plane.

It is nonzero because \(Aw\ne0\). Consequently the transverse projections of all those generators are parallel. After rotating coordinates each generator has first coordinate constant, say \(X\), and \(w=(0,w_y,w_z)\). The parameter \(X\) varies and the ratio \(w_z/w_y\) is rational in \(X\). Indeed the parallel planes of this pencil contain a unique generic affine generator, the remaining line of the plane section being at infinity. Equivalently the homogeneous quadratic part in the other two variables vanishes, so the equation at fixed \(X\) is linear. Yet \eqref{eq:RANK3:R2} would require \((w_z/w_y)^2=(X^2-\alpha)/\beta\), impossible by its simple zeros. This completes the ordered-power test.

\subsection{Ordinary signs at a bare cut}\label{sec:RANK3:4}

For test 2 allow arbitrary accompanying factors with ordinary quadratic tangents, but use a high discriminant alone, projected if the wall descends to the active plane. In the classification of \S\ref{sec:ADVANCES}, \S\S\ref{sec:ORDINARY:1}--\ref{sec:ORDINARY:3} and \S\ref{sec:PHASE}, the rotational exception gives a sphere and cone as in \S\ref{sec:QUADRICS:3}. A common projected confocal pencil is already one piece. For altered factors use \S\ref{sec:RANK3:3}.

For the norm assertion with all signs ordinary, a split at a different-family prime of a real quadric \(D\) is restricted by the rank test of \S\S\ref{sec:ADVANCES:2}--\ref{sec:ADVANCES:4}. We give the argument relevant to \eqref{eq:RANK3:R1}, since the relative power can be odd. At a generic \(Y\) of \(D\) its tangent hyperplane \(H_Y\) gives rank \(\operatorname{rank}(B|_{H_Y})-1\) on the directions of tangent lines through \(Y\).

For a split this must be at most one. If \(B\) has rank four, every such hyperplane is tangent to \(B\), and the dual of \(D\) is a smooth plane conic section of the dual of \(B\), unless \(D=B\) which is excluded. If \(B\) has rank three, \(H_Y\) must contain the vertex of \(B\), so \(D\) descends to the same conic quotient.
In rank four the two lifts have the mixed Segre equations of \S\ref{sec:Segre}. Their ordinary diagonal points give the required infinite orbit. In rank three a vertical conic belongs to the same confocal family, excluded here. Otherwise Corollary~\ref{cor:orbits} gives a regular infinite orbit of the split lift with no second selected prime. This contradicts \eqref{eq:RANK3:R1} even for odd relative powers.

\subsection{A conical tangential cut}\label{sec:RANK3:5}

In this section the incoming piece is in a confocal pencil of cones and ends at the tangential marking on \(b\). Translate the vertex to zero. For a check on oriented data fix the plane of motion, the marked unit generator \(e\), a unit direction \(w_0\) in that plane perpendicular to \(e\), and the nonzero angular momentum magnitude \(h\). Let
\[
p=\sqrt N(-\cos\phi\, e+\sin\phi\, w_0),\qquad
       P=\frac{h}{\sqrt N\sin\phi}e .
\]
This is a torus coordinate, with the sign choices for the angular incidence made over its coefficient field. Let \(w_T\) denote the link-tangent component of \(w_0\). On passing to the oriented scale the signs at the acting index, divided by their common square scale, are functions of the angular data and \(h\) alone. Indeed the tangent compression on the radial line is zero and \(b_j(P)\) is the square of the radius times \(b_j(e)\). The other-level signs of \eqref{eq:QUADRICS:Q1}, up to units in the algebraic closure of the angular coefficients and up to squares, become
\begin{equation}
\sin^2\phi+\frac{N'-N}{N(1-w_T^t C_l^{\mathrm{link}} w_T)}.
\tag{\thesection.R7}\label{eq:RANK3:R7}
\end{equation}
The link-tangent matrices are scalars on that direction. They are distinct and nonzero. The link curvature eigenvalue is nonzero at a general point. Varying \(w_0\) makes \(w_T^2\) free. The zeros in \eqref{eq:RANK3:R7} are nonempty, simple, and disjoint between distinct \(l\)'s.

An ordinary ordered advance acts on the angular data independently of \(\phi\), and shifts \(\phi\) by the angular displacement to the transported marked generator modulo \(\pi\). This follows by expressing the velocity in the new radial frame before reflection. Reflection preserves the radial pairing and angular speed there. We recall why the shift for a nonzero power is not constant torsion. Work at unit speed near generic simple grazing at \(Q=P+\tau u\) on the acting \(j\), \(u=p/\sqrt N\), and use \(s_j=u\cdot n_j\) with \(n_j=Q_j Q\) in spatial notation. At \(j\ne b\) the carried \(b\) marking is transverse there. To first order in \(s_j\),
\begin{equation}
\fitformula{.83}{
\delta u=-2s_j n_j/n_j^2,\qquad
   \delta P=-\tau\delta u+\tau u\,\frac{n_b\cdot\delta u}{n_b\cdot u},
   \qquad
   \delta(P\cdot u)=-\frac{2\tau^2s_j}{(j-b)n_j^2}.
}\tag{\thesection.R8}\label{eq:RANK3:R8}
\end{equation}
Use \(P\cdot n_j=0\) at grazing and \(n_b\cdot n_j=\tau(n_b\cdot u)/(j-b)\) from the inverse pencil. For \(j=b\) the next reference mark advances by \(2s_j/((u')^t Q_j u')\) along the reflected line, and the radial pairing at the marked point is unchanged by reflection. Both coefficients are nonzero. Iteration multiplies the first-order coefficient by the power since the map limits to the identity with the carried signs and retains \(s_j\). The quantity \(P\cdot u\) is a fixed nonzero multiple of \(-\cot\phi\). Thus even twice the displacement cannot be a constant torsion angle.

For invariance of a nonempty product compare the finite odd sets of \eqref{eq:RANK3:R7} at the original and transformed angular data. Each is symmetric under negation of its own phase. Equality after translation would make the first set invariant under the translation by twice the shift, from the two symmetries. This contradicts \eqref{eq:RANK3:R8}. The assertion holds with all acting pairings retained.

For the norm, \eqref{eq:QUADRICS:Q4} at these graphs has a nonzero radial coefficient and a nonzero second coefficient unless the link eigenvalue is constant and killed by \(f\) there. A constant link eigenvalue forces a round cone. Indeed for inverse spatial forms in an eigenbasis, the unit normal squares \(h_i\) satisfy \(\sum h_i=1,\ \sum h_i/\alpha_i=0\). Conversely all generic values with these constraints occur over complex constants. The second compression eigenvalue is \(\operatorname{tr}A-\sum h_i\alpha_i\). If three distinct \(\alpha_i\) gave a constant, they would solve one common quadratic equation with leading coefficient one. This is impossible.

\subsubsection{The genuine split on a round cone}\label{sec:RANK3:5.1}

Write the inverse form at \(b\) with transverse diagonal \(D\), axial diagonal \(E\), and \(t_i=(D+i-b)/(D-E)\in(0,1)\). These are squared sines of the real semiangles. The second eigenvalue is \(1/D\), so a split in \eqref{eq:QUADRICS:Q4} requires
\begin{equation}
N t_j=N't_l.
\tag{\thesection.R9}\label{eq:RANK3:R9}
\end{equation}
Because every active sign must split at every selected prime, there is only one active \(j\) and one selected \(l\). Let \(\lambda\) be the squared axial component of angular momentum divided by \(h^2\), a free parameter. Then \(w_T^2=\lambda/t_b\) and \(C_l^{\mathrm{link}}=t_b/t_l\), so \eqref{eq:RANK3:R7} is
\begin{equation}
\sin^2\phi-\frac{t_l-t_j}{t_l-\lambda}.
\tag{\thesection.R10}\label{eq:RANK3:R10}
\end{equation}
On the angular great circle the axial coordinate at angle \(\varphi\) is \(\sqrt{1-\lambda}\cos(\varphi-\gamma)\) for a frame angle \(\gamma\). At \(j\) put \(\theta_j=\varphi_j-\gamma\). Then \(\tan^2\theta_j=(t_j-\lambda)/(1-t_j)\), with the signed tangent determined by the carried pairing divided by \(h\), proportional to \((1-\lambda)\sin\theta_j\cos\theta_j\). Reflection reverses the derivative of the axial coordinate and keeps its value, shifting the angle \(\gamma\) by \(2\theta_j\) modulo \(\pi\). The \(b\) projection has its sign carried too, so the relative shift in \eqref{eq:RANK3:R1} is a nonzero integral multiple of \(2\theta_j\).

Set \(x=\tan\theta_j\). The two zeros of \eqref{eq:RANK3:R10} modulo \(\pi\) are distinct. No nonzero translate by \(2n\theta_j\) can return to the same zero by nontorsion. A match to its negative would give
\[
\fitformula{.98}{
\frac{t_l-t_j}{(1-t_j)x^2}
             =\tan^2(n\arctan x)\quad\text{or}\quad
                      \cot^2(n\arctan x).
}
\]
Only the second right side has a pole. The first two terms of
\(\tan(n\arctan x)=nx+n(n^2-1)x^3/3+O(x^5)\) force \(|n|=1\) and then \(t_l=1\). Thus the zeros lie in different infinite orbits. This prevents \eqref{eq:RANK3:R1} even over the lifted angular field. More explicitly take phase divisors of \(g\) after adjoining angular coefficients, and carry coefficients by the advance. It fixes \(\lambda\), the signed tangent data and \(h\).

In translating \eqref{eq:RANK3:R10} the same root set therefore recurs, independent of the remaining frame data. The orbit of any selected zero meets the support on the left just once, while the two summands on the right have even total parity on it. The function on the phase torus has finite divisor and only finitely many choices of carried discrete signs. This proves the required norm exclusion.

\subsection{Passive tangential cuts}\label{sec:PASSIVE:4}

For a nonround cylindrical conic at a tangential cut the active tangent has dimension one. With a local rational nonzero vector as in \S\ref{sec:PASSIVE:2}, the pairing graph takes the form
\[
d_{j,N}=b_j(U_N-C_j y^2).
\]
The positions and constants \(b_j,C_j\) refer to the active curve at the cut. For \(j\ne l\), \(C_j/C_l\) is nonconstant in that position. Indeed in the compression formula of \S\ref{sec:QUADRICS:2} it is a ratio of two distinct affine functions of the moving compression eigenvalue. A constant eigenvalue on the planar affine conic would force a circle. At the other graph \(U_{N'}-C_l y^2=0\), the residual factor is \(b_j(U_N-U_{N'} C_j/C_l)\).

For \(j\ne l\) the ratio \(U_N/U_{N'}\) varies freely with the passive parameter. Its inverse image under the nonconstant rational function on the position curve is generically nonempty and reduced, away from zeros and poles of the other coefficients. The two lifts in \(y\) are étale there. This proves nonsplitting even on fixing algebraically closed generic passive parameters. For \(j=l\) use instead the simple order of \(b_j(N-N')\eta\) at \(\eta=0\), exactly as in \eqref{eq:PASSIVE:P1}.

The invariance test at that cut is \S\ref{sec:QUADRICS:3.2} with the planar levels \(N-z^2,N'-z^2\). We may choose the passive value generically with both levels positive and distinct. The level identity and simple moving points hold after this independent coefficient extension. A passive position is a free additive coordinate and the tested classes are independent of it. In a circular cylindrical run the active angle and passive foot translate together as in \eqref{eq:RANK3:R3}, with the common \(z\) and its passive radicals fixed while computing the run.

The altered signs use the same shifts relative to that run's input frame. If the planes were originally interleaved, move each passive interval out before making these computations, retaining its law and its inverse on the passive field as in \S\ref{sec:ANGLES}. For a zero count of \textbf{all} signs, equality of the initial and final active levels follows by parity at each level. The simultaneous cancellation of angle, foot and impulse thus shortens the displayed run. Cancellation of spherical contributions in \S\ref{sec:CIRCLE:2} is not an available separate reduction for a cylindrical contact.

\clearpage
\section{Conical markings and compatible spherical intervals}\label{sec:NESTED}
The rotational exception leaves a cone and spheres centered at its vertex. Here a spherical step may move the intersection with the cone while preserving the generator on which it lies. We must distinguish the part of a conical marking that survives a radial interval from the position that has to be recovered at the other end.
\subsection{The projective generator}\label{sec:NESTED:1}
Conversely, a change on the cone itself alters the subsequent radial data.
The rotational alternatives in \S\ref{sec:HIGH:1} and \S\ref{sec:ORDINARY:3} leave one additional compatibility. Two active spaces of dimension at least two cannot be perpendicular in three dimensions. Below, angular and radial denote a cone and sphere with common vertex and center \(O=0\).

All radial steps, including conversions, preserve the two-plane of \(X,p\) and the angular momentum \(X\wedge p\). Thus the intersection problem of any angular label with the line is transported projectively. To do this, keep its generator in that plane and intersect it with the new ray. All roots and their permutation actions are identified. The discriminant classes agree, since the change of binary parameter has even discriminant weight. On a quadratic cone the determinant represents the squared pairing with its homogeneous form, a function of the bivector in the common momentum scale.

Move a pure angular reflection across a radial step by reflecting the spherical contact in the angular tangent plane through zero and retaining the generator. This rational bijection inverts by reversal. It preserves exterior rays and action by orthogonality, zero angular impulse about zero and unchanged radial pairing. The motion plane is generic and the velocity argument free for fixed generator and angular momentum magnitude. Thus neither tangency nor incidence at infinity is forced. Signed times on real generic charts allow transported positions beyond first hits.

In contrast an angular \textbf{change} at time \(\tau\), in the parametrization \(X+t p\), changes the squared radius at \(t\) by \(\Delta(t-\tau)^2\), \(\Delta=N'-N\), because its radial pairing at the contact is unchanged. We never interchange such a change with a sphere. Take a minimal list as in \S\ref{sec:QUADRICS:2.3}, allowing all the pure moves just proved before reductions. Every subinterval in every permitted display is reduced under the same rules. This uses only shortening operations applicable inside the list, not uniqueness of a normal form.

\subsection{The fields and the lists of signs}\label{sec:NESTED:2}

At a bare line the kernel to a reduced word will be generated by the following list.

\begin{enumerate}
\item For ordinary families outside a compatible cone--sphere pair take the same initial list as in \S\ref{sec:QUADRICS} and \S\S\ref{sec:RANK3:1}--\ref{sec:RANK3:2}, empty for a high mark. A spherical family is collected across intervening pure angular contacts at its center, but stops \textbf{before} a converting cone. Keep all optical pairings of that run.
\item A quadratic conical family is collected across intervening concentric radial contacts whether or not they change level. Take the visible pure pairings and the incident pairing at its first change, if reached. Stop at another angular family or an incompatible step. A high cone contributes no line signs. A generator probe on a high cone is supplied by the first occurrence of that label if all the preceding steps are radial at its vertex. A nonconical high probe is supplied only by the immediate equal label. The supplied position is read on the probe line by the generator rule, and the single-probe group acts on the remaining roots.
\item The two lists in a compatible prefix can coexist. There is at most one angular family contributing line signs and one radial family. A family tested later can be visible only across earlier steps through which its data pass by \S\ref{sec:NESTED:1}. In particular a spherical family starting \textbf{after} a conical change does not automatically give any sign on the incoming bare line. The separate tangent primes, or altered-cylinder primes outside this pair, give independence.
\end{enumerate}

A terminal tangential cut of a quadratic change uses the starting list computed at its \textbf{departing} index, including its own departing sign. Collect pure advances in its family up to the next incident half as usual. At a conical cut include also the sphere signs visible across the outgoing angular piece as in 1. To compute them, write \(X=r e\) and \(v'=a e+b\ell+c\nu\) in the orthonormal frame of the generator, link tangent and cone normal. We use a common scale with \(v^2=Ns\) and \((v')^2=N's\) for the arriving and departing momenta. The cone cut retains \(a,b\), and the departing shell determines \(c^2\). Thus the \emph{squared} angular momentum
\[
 |X\times v'|^2=r^2(b^2+c^2)=r^2(N's-a^2)
\]
belongs to the tangential field without adjoining the departing normal root. Indeed \(r^2a^2=(X\cdot v')^2\) uses only the common tangential momentum. Projecting \(v'\) onto the cone tangent plane before taking the cross product would give only \(r^2b^2\). The spherical sign at squared optical radius \(D'\) is represented by \(D's-r^2(N's-a^2)\). Since the radial component is unchanged, the departing angular momentum square differs from the arriving one by \((N'-N)sr^2\), as in \eqref{eq:NESTED:N2}.

Only one supplementary field is needed. For a converting cone \(G\) immediately after a nonempty string of radial events at its center, mark the input line of that string by the actual generator \(e\) of \(G\) on its motion plane. Write \(H=K(e)\), with \(e\) projective. This is the position field of one actual sheet, not the splitting field. Call the marking separated. For the word consisting of the radial string, this cone change, and the rest, the kernel on \(H\) is just the radial string's classes.

If the string is empty, on the immediately incoming marked incidence take instead the opposite normal and all outgoing signs that pass by the common tangential data. These are the outgoing spherical signs, and at a quadratic cone also its own outgoing-family signs. The sign for its opposite normal is included only once. Nothing else passes. At a high change these statements will follow from the high comparisons. At a quadratic change the outgoing tangential comparison gives them.

We need the following related version for a quadratic cone. On the near side of a separating radial string, intersect the known generator with the line and forget the normal there. This gives a transported tangential cut \(B^0\) at the current level, as if the generator were used for an angular step here. Retain the outgoing data at the actual converter, and the scalar choices of the radial string, omitting the incoming normal. On this continuing field the kernel of \(B^0\) is just the intervening spherical list. This is used to end an elementary angular piece at a remote conversion. Its proof is in \S\ref{sec:NESTED:4}.

\subsection{Coordinates and the immediate marked classes}\label{sec:NESTED:3}

Write \(\Pi\) for the motion plane. Over its function field choose a rational nonzero representative of the bivector of \(\Pi\). Rescale the momentum to \(v\) so that \(X\wedge v\) is that representative, with square \(m^2\). Then \(v\) is a free two-vector in \(\Pi\) and determines the affine line there. The square \(s=v^2/N\) is the inverse squared physical scale. A spherical sign of squared optical radius \(D\) in this chart is
\[
S_D=D s-m^2.
\]
It has a simple prime even over algebraically closed angular coefficients, by rank three of the homogenized binary form. Through a radial event the same scale is available. For angular computations it is legitimate to enlarge the angular coefficients algebraically, since we prove that specific classes remain nonsquare even after that enlargement. We use the original field for all positive statements of descent.

Mark a unit generator \(e\), a unit perpendicular \(w_0\) in \(\Pi\), and put
\[
\fitformula{.98}{
v=a e+c w_0,\quad X=(m/c)e,\quad
 w_T=\operatorname{proj}_{T_e G\cap e^\perp} w_0,\qquad
               t=a/c,\qquad N s=a^2+c^2.
}
\]
Choose the sign of \(m\) consistently. At fixed generator the plane pencil varies freely, so \(w_T^2\) is nonconstant. Use \(\rho=N'/N\ne1\) at the change. The opposite-normal class, and also the other quadratic signs of a departing confocal family when \(G\) is quadratic, have representatives, up to angular coefficients and squares,
\begin{equation}
A_l=(\rho-1)a^2+(\rho-\kappa_l)c^2,
        \qquad \kappa_l=w_T^t C_l^{\mathrm{link}}w_T .
\tag{\thesection.N1}\label{eq:NESTED:N1}
\end{equation}
For the opposite normal alone set \(C_l^{\mathrm{link}}=1\). These follow directly from \eqref{eq:QUADRICS:Q1}, since the radial component of the compression is zero. Their phase zeros in \(t\) are simple, disjoint, and finite, with \(1+t^2\ne0\). The departing spherical sign at squared optical radius \(D'\) is
\begin{equation}
B_{D'}=D's-m^2\big(1+(\rho-1)(1+t^2)\big).
\tag{\thesection.N2}\label{eq:NESTED:N2}
\end{equation}
Indeed the scaled angular momentum square increases by \((N'-N)s|X|^2\). In the phase and size coordinates \((t,c)\), this gives
\[
c^2=\frac{N m^2}{D'}\,\frac{\rho+(\rho-1)t^2}{1+t^2}.
\]
This is an irreducible simple prime even over algebraically closed angular coefficients, since the two quadratics have disjoint simple zeros. It is different for every optical radius, and separate from the fixed-phase and unshifted sphere primes.

At a high cone the values of any nonempty product of \eqref{eq:NESTED:N1} and \eqref{eq:NESTED:N2} are not all equal on the splitting field of the generators. For terms involving \eqref{eq:NESTED:N2}, different generators give different rotated phase origins. In the plane take an oriented unit velocity and measure its angle from the generator. The graph in \(s\) is proportional to \(1+(\rho-1)/\sin^2\phi\). Two such functions can be proportional only if their double poles agree, hence only for the same projective generator.

Then \(D'\) agrees as well. In the original two-vector coordinates the same test is made with the irreducible \(c^2\) equation above. Thus each shifted occurrence gives its own private prime, absent from any pure phase test. For the normal alone use \S\ref{sec:DEGREES:2}. In degree three the norm of a product of these classes down to the line has one of these private orders if any \eqref{eq:NESTED:N2} is present. For the normal alone use Lemma~\ref{lem:cubicCritical}. None of these nonempty products has square norm in that cubic calculation.

\subsection{The spherical interval with a separated marking}\label{sec:NESTED:4}
\begin{proposition}[Transported generator comparison]\label{prop:generator}
Across a nonempty radial interval before a cone conversion, assume the immediate marked and departing assertions at the shorter converter. On the separated field \(H\) the kernel is exactly the intervening radial list. For a quadratic cone the same list gives the kernel on \(B^0\) into the fixed continuation \(E^\circ\) omitting the incoming normal.
\end{proposition}
\begin{proof}
On either marked field the motion plane \(\Pi\) identifies the generator. The spherical run remains elementary with unchanged switches and relative powers. Its simple primes in \S\ref{sec:NESTED:3} give independent signs disjoint from the immediate list \eqref{eq:NESTED:N1} and \eqref{eq:NESTED:N2} at the shorter converter. The signs and marked line recover the run in either direction.

Apply the field argument of \S\ref{sec:QUADRICS:4}. We verify the two required tests for the terminal list here. Put \(v=\sqrt{Ns}(-\cos\phi\,e+\sin\phi\,w_0)\), so \(t=-\cot\phi\). At any fixed-phase prime of \eqref{eq:NESTED:N1} the size variable \(c\) is free. Each \(S_D\) restricts to a nonconstant multiple of \(c^2\) minus the nonzero \(m^2\), so is nonsquare. At the prime of \eqref{eq:NESTED:N2} the restriction of \(S_D\), up to the nonzero angular square, is
\begin{equation}
\frac{D}{D'}\big(\rho+(\rho-1)t^2\big)-1 .
\tag{\thesection.N3}\label{eq:NESTED:N3}
\end{equation}
Test this over the quadratic extension in \(c\) displayed after \eqref{eq:NESTED:N2}. Unless \(D'=\rho D\), \eqref{eq:NESTED:N3} has two simple zeros in \(t\), so it is not square over the rational \(t\)-field. Nor can it equal the class of the quadratic extension, which has four separate simple points of odd order. This proves nonsplitting except at \(D'=\rho D\).

As every selected factor of a nonzero norm would require every active sign to split, only one \(D,D'\) can remain. Set \(x=\tan\theta\), where \(\theta\) is the spherical angle of the acting pairing, so \(Ds/m^2=1+x^2\). The selected zero is then
\begin{equation}
\tan^2\phi=\frac{\rho-1}{\rho x^2}.
\tag{\thesection.N4}\label{eq:NESTED:N4}
\end{equation}
The relative switch translates the phase by \(2k\theta\) for a nonzero integer \(k\), preserving \(s,\Pi,e\) and the signed angular data. As in \S\ref{sec:RANK3:5.1}, a nonzero iterate cannot carry a zero to itself, and a match to its negative would require a cotangent square with the same pole at \(x=0\) and vanishing constant coefficient. This forces the multiplier in \(\cot^2(n\arctan x)\) to have \(|n|=1\), then \((\rho-1)/\rho=1\), impossible. Hence \eqref{eq:RANK3:R1} again excludes the norm by parity.

Invariance of a nonempty product of \eqref{eq:NESTED:N1} and \eqref{eq:NESTED:N2} under a nonzero power of the spherical relative switch is impossible. Over algebraically closed size and angular coefficients their union of odd phase points is nonempty and finite. The \eqref{eq:NESTED:N1} points are fixed independently of \(s\), whereas those in \eqref{eq:NESTED:N2} move with \(s\), are simple, and differ for different \(D'\). The translation by a nonzero multiple of the spherical angle is nontorsion over the generic size. Thus the separated kernel on \(H\) is precisely the spherical list. This proof does not erase the mark.

For the omitted-normal version of \S\ref{sec:NESTED:2}, write \(H^0,B^0\) before the run and \(H^1,B^1\) at the actual converter, where \(B\) forgets just the incoming normal and \(H\) retains it. On the marked spherical run the incoming-normal switch acts at \textbf{both} ends. Indeed reflect in the fixed tangent plane along the generator. This fixes the generator, acts orthogonally on the entire radial run, and preserves every signed scalar radial pairing.

The switch has order two and negates the transverse component of the cone velocity. It commutes with the spherical sign changes. Its fixed field on the run is generated over either \(B^i\) by the radial signs alone. For instance choose the common scale with one nonzero component of the angular momentum projected onto the bivector of the generator and the link tangent. This projection is invariant under reflection, remains constant on the run, and is nonzero generically. In that scale the normal squares at the two ends represent the \textbf{same} class on the fixed field, since the normal component of \(X\wedge v\) paired with \(e\wedge n\) is constant.

The immediate outgoing data together with \(B^1\), without its incoming normal, form the departing tangential word field. By the shorter tangential kernel the incoming normal is new there. Adding radial signs does not kill that normal. Indeed on \(H^1\) the radial signs are independent modulo the immediate marked kernel by \S\ref{sec:NESTED:3} and the private primes in this section. Any dependence involving also the normal on \(B^1\) would restrict to a radial dependence after adding the normal, or make the normal square before adding the signs.

Thus the simultaneous normal switch extends while fixing the outgoing data and the radial signs. On its fixed field \(E^\circ\), the kernel over \(B^0\) is precisely the radial list. The radial roots are retained in the stated scale. For exhaustion use the separated result on \(H^0\), since a killed class from \(B^0\) can differ from that list only by the incoming normal, which is still new over \(E^\circ\).
\end{proof}

\subsection{Conical pieces and angular changes across the run}\label{sec:NESTED:5}

Consecutive pure angular steps may be placed before all the radial steps in a compatible prefix, keeping the order of the angular steps. For a spherical-first comparison they may instead be put after the radial steps. A converting angular step always stops the radial prefix. These are the only reorderings across different families required. A nonround confocal pencil is treated as in \S\ref{sec:QUADRICS}, stopping at a change.

If a quadratic angular piece reaches a converting member of the same family after a nonempty intervening radial string, end it at the transported \(B^0\) of \S\ref{sec:NESTED:4} with the sign of the incident angular pairing. The continuing field is \(E^\circ\) of that section. Their compositum reconstructs the real selected path, since the terminal sign of the angular piece restores the omitted normal, giving the true line into the radial string, all its intersections, and the actual converter position.

Conversely these data recover the transported contact and its tangential covector. This comparison uses the shorter complete word starting with the radial string. If there is no angular step at all before the separated converter, begin with the radial piece itself and use the bare comparison below instead of a transported half.

The cut in this construction is attached to the nearer line with its actual level. Its tangential determinant is \eqref{eq:QUADRICS:Q1}. The angular sign only used the projected generator and bivector. One cannot put the two adjacent indices of the \textbf{physical} converter on that near line. The index on it is the one before the intervening radial changes.

There is a special inactive case. Two coincident halves at the same generator with zero net angular exponents need not cancel as physical contacts if a radial interval separates them. Their \textbf{transported} tangential projections agree by the calculation of \S\ref{sec:QUADRICS:2.3}. At this common projection take the kernel of \(E^\circ\) from \S\ref{sec:NESTED:4} and adjoin the inactive signs.

All are independent on the cut, and the elementary square kernel gives exactly their sum. There is no nonzero-motion test in that case. A piece with one half has a nonzero exponent, and an all-inactive pure interval really can be removed as before. A transported comparison beginning at a departing half counts at least that step before the shorter radial interval. Thus this special case does not require a claim at the same length.

\subsubsection{Tests for an angular piece with terminal tangential cut}\label{sec:NESTED:5.1}

If the following cone change is immediate, use the actual \(B^1\) and its departing word as continuation. In addition to \eqref{eq:NESTED:N1}, \eqref{eq:NESTED:N2} may now occur in the next list. If it is separated, the list on \(B^0\) consists only of unshifted radial signs by \S\ref{sec:NESTED:4}. We verify the modifications to \S\ref{sec:QUADRICS:4}.

On lifting to the ordered acting line and adjoining angular coefficients, each shifted sphere prime \eqref{eq:NESTED:N2} has the angular parameters free. More precisely the incoming angular data are the generator, motion plane and carried link signs. Before adjoining the latter, the shifted sphere equation is a quadratic in the size with nonsquare right side even over algebraically closed angular coefficients, as in \S\ref{sec:NESTED:3}.

Equivalently on the tangential cut choose \(P=r e\), link-tangent momentum scaled by \(r\), and a common nonzero tangential scale. The acting signs divided by that scale depend only on the generator and the ratio of link-tangent to total angular momentum. At a sphere prime the remaining radial phase is free after solving the size equation. We give an explicit nonsplitting check to avoid inferring a square obstruction only on the cover where a pairing is already present.

Normalize the link-tangent velocity component to one. Write \(v_{\mathrm{tan}}=a e+l\), \(l\) unit link tangent, and use \(s\) for the same squared scale as before. In these coordinates on \(B\),
\[
d_{j,N}\sim b_j(e)(Ns-a^2-C_j^{\mathrm{link}}),\qquad
  S_{D',N'}=D's-r^2(N's-a^2).
\]
The notation \(\sim\) suppresses only the factor \(r^2\). On the sphere prime, with \(N'=N\) in the unshifted case, we have generically \(s=r^2a^2/(N'r^2-D')\). The acting signs have simple zeros in \(a\) given by
\[
\left(\frac{Nr^2}{N'r^2-D'}-1\right)a^2=C_j^{\mathrm{link}}.
\]
They are distinct and nonzero over algebraically closed generator and \(r\) coefficients. Thus even the \textbf{whole} acting list has full residual degree there. This also proves mutual independence on the original cut. At \eqref{eq:NESTED:N1} use the calculations including the exceptional split in \S\ref{sec:RANK3:5}.

An unshifted radial sign passes individually through every pure angular advance, since the magnitude of the angular momentum and the speed are unchanged. At a shifted prime on the angular phase chart of \S\ref{sec:RANK3:5} the zeros of \eqref{eq:NESTED:N2} depend nontrivially on \(m^2/s\), the physical angular momentum square, and are simple and symmetric under phase negation. The \eqref{eq:NESTED:N1} zeros do not depend on this free size.

Power shifts transport the angular coefficients independently of size and preserve the size itself. The whole shifted subset must therefore match separately. Its two phase symmetries would force torsion of the double displacement, excluded by \eqref{eq:RANK3:R8}. This is just the same argument for \eqref{eq:NESTED:N1} with the additional independent size. We conclude that only unshifted radial terms can be invariant here.

\subsubsection{A bare cut and the modified elementary descent}\label{sec:NESTED:5.2}

At a bare terminal line the shorter kernel can include an angular list and a spherical list simultaneously. If testing a spherical piece, collect its whole visible radial interval first. If testing a conical piece, collect the whole visible confocal interval across radial steps as just described. The only terms of the shorter kernel allowed by invariance are a conical list at the acting sphere's center or a spherical list at the acting cone's vertex.

They pass separately by the bivector. This follows from the scalar power and interchange tests and the altered-cylinder tests of \S\S\ref{sec:RANK3:2}--\ref{sec:RANK3:3}. A different-family ordinary split prime still obeys the orbit argument of \S\ref{sec:RANK3:4}. In fact the cited orbit computation excludes \emph{every} second possible selected split quadric in the orbit, not just another prime from its own family.

For an allowed angular term at a spherical piece, all the spherical signs remain independent at its simple prime since the motion plane is constrained but \(s\) varies freely in the two velocity coordinates. The generic plane of a real angular tangency is nondegenerate, and \(m^2\ne0\). In the other order, at a spherical prime, the motion plane is free and the remaining velocity conic \(v^2=\text{nonzero constant}\cdot m^2\) is geometrically integral over the plane field. Hence the angular signs stay independent by their distinct dual conic tangencies on the projective plane of bivectors. The same reasoning applies to the tangent discriminant of a high cone when it genuinely travels across a radial interval.

These are the residual degrees required by Theorem~\ref{thm:elementary}. The transported terms agree up to squares already on the active field, by the common angular bivector or spherical magnitude. The scale ratio is fixed by inactive switches, since zero count leaves both line velocities unchanged by \eqref{eq:QUADRICS:Q2}--\eqref{eq:QUADRICS:Q3} and the round frame formula. At a half take a tangential component as scale.
\subsubsection{Restoring the normal at an immediately designated cone}\label{sec:NESTED:5.3}

Restoring an independent normal may enlarge a kernel. We use a second norm and separate phase roots by orders at a single coefficient place, including cancellation of the initial halves.
\begin{proposition}[Immediate marked base change]\label{prop:marked}
Let \(B\) be the tangential field at the converting quadratic cone \(a\), with levels \(N\) in and \(M\ne N\) out. In this paragraph \(T\) denotes the actual departing field, beginning with the departing half at \(a\), and \(V=\ker(B^*/B^{*2}\to T^*/T^{*2})\) is the departing list computed by \S\S\ref{sec:NESTED:5.1}--\ref{sec:NESTED:5.2}. Put \(d=d_{a,N}\), so \([d]\notin V\) by its graph in \eqref{eq:QUADRICS:Q1}. We claim
\begin{equation}
\fitformula{.83}{
\ker\big((B(\sqrt d))^*/(B(\sqrt d))^{*2}\to
              (T(\sqrt d))^*/(T(\sqrt d))^{*2}\big)
             =\operatorname{res}_{B(\sqrt d)/B}V .
}\tag{\thesection.N5}\label{eq:NESTED:N5}
\end{equation}
\end{proposition}
\begin{proof}
The inclusion from right to left is immediate. If \(g=x+y\sqrt d\) is killed, its norm class \(\beta=[x^2-dy^2]\) belongs to \(V\). When this is zero the class of \(g\) is invariant under the sign switch, so the weighted trace in \S\ref{sec:QUADRICS:4} gives the required descent. For nonzero \(\beta\), every selected private graph must split in \(B(\sqrt d)\), by the norm. \S\ref{sec:NESTED:5.1} applied with acting sign \(a,N\) excludes all radial graphs. By \S\ref{sec:RANK3:5}, the only remaining case is a circular cone and
\begin{equation}
\beta=[d_{b,M}],\qquad Nt_a=Mt_b,\qquad b\ne a .
\tag{\thesection.N6}\label{eq:NESTED:N6}
\end{equation}
The squared sines \(t_i\) distinguish the members, so there is at most one such \(b\).

Write \(\sqrt g=u+v\sqrt d\) with \(u,v\in T\). Then \(y=2uv\ne0\) and
\begin{equation}
\fitformula{.83}{
r=u^2-dv^2,\quad r^2=x^2-dy^2,\quad z=2(x+r)=4u^2,\qquad
                     N_{B(r)/B}z=4dy^2.
}\tag{\thesection.N7}\label{eq:NESTED:N7}
\end{equation}
In the departing elementary field \(B(r)\) is the single initial pairing at \(b\). The class of \(z\) dies on \(T\). Its only nonzero initial difference is
\[
(1+I_b)[z]=[d].
\]
If that sign were inactive, \(I_b=J_b\) would extend fixing the continuing field by the terminal disjointness of the departing calculation. This would kill \([d]\) on \(T\), impossible. Drop the other inactive signs as in \S\ref{sec:QUADRICS:4}, multiplying \(z\) by inactive initial representatives to have it killed on \(CE'\), where \(C\) is the active elementary field over either cut and \(E'\) the continuation. This does not change the differences. It uses the independence of \textbf{all} recorded signs at the opposite cut, including the inactive ones.

Let \(\gamma=[N_{C/K_+} z]\) on the terminal field \(K_+\). It is killed on \(E'\). If some active label \(j\ne b\) is present, form the intermediate norm to the terminal \(j\)-field. Its class is fixed by \(I_j\), since \(I_j\) commutes with all the other terminal switches. It is also killed after adjoining \(E'\) by taking the same norm of a square root. Hence the ordinary one-sign test \eqref{eq:RANK3:R1} gives \(\gamma=0\) on \(K_+\), using \S\S\ref{sec:NESTED:5.1}--\ref{sec:NESTED:5.2} for these pieces. In the extension with plane gaps this is the ordinary test of \S\ref{sec:INTERLEAVED:5} at \(j\), using the killed intermediate norm for \S\ref{sec:CIRCLE:7}. It does not require initial invariance at \(b\).

If \(b\) alone is active, \eqref{eq:QUADRICS:Q3} forces the terminal cut to be another half at \(a\), with \(m_a=0\), \(m_b=2k_b\ne0\). At a transported end all radial terms are inert by \S\ref{sec:NESTED:5.1}. At an immediate end the same tests leave at most one nonzero possibility
\begin{equation}
\gamma=[d_{l,L}],\quad Lt_l=Mt_b,\quad L\ne M .
\tag{\thesection.N8}\label{eq:NESTED:N8}
\end{equation}
Here there is no assertion of the uncorrected \eqref{eq:RANK3:R1} at \(b\).

For the contradiction fix generic squared angular momentum and generic \(\lambda\) as in \S\ref{sec:RANK3:5.1}, with the azimuth free. In the motion plane measure the initial phase \(\psi\) of the velocity from the projected generator at \(a\). In the oriented frame of \S\ref{sec:CIRCLE:8} the absolute velocity angle changes by \(-2\theta_i\) at a full positive step and by the opposite amount at its inverse.

Subtracting the signed generator angles at the cuts gives terminal phase \(\psi-\sum_i m_i\theta_i\), using absolute phase at a bare end. Here \(\cos^2\theta_i=(1-t_i)/(1-\lambda)\). On a fixed geometric sheet denote the pullback translations from switching signs at fixed terminal cut by \(\tau_i\), with phase shifts \(\pm2m_i\theta_i\). They also translate the azimuth independently of phase. This chart is used only \textbf{after} taking the norm on the given fields.

Take parity of orders in the torus \(x_0=\exp(\mathrm i\psi)\) at points constant over the azimuth, with algebraically closed invariant coefficients. Let \(Z,A,\Gamma\) be the finite parity vectors for \(z,d,\gamma\). For a subset of switched signs the value on the initial sheet first acquires the difference \(A\) if \(b\) was switched, and the arguments translate by the subset sum. Thus
\begin{equation}
\Gamma=\prod_i(1+\tau_i)Z+
                      \tau_b\prod_{i\ne b}(1+\tau_i)A .
\tag{\thesection.N9}\label{eq:NESTED:N9}
\end{equation}
Other divisors stay nonconstant over the azimuth under these translations. The phase multipliers are independent modulo torsion, by continuation reversing one sine at a time around \(\lambda=t_i\). In particular each \(1+\tau_i\), \(i\ne b\), is injective on finite parity vectors of \(\tau_b\)-orbits.

By the reversed \eqref{eq:RANK3:R7} and \eqref{eq:NESTED:N6}, the simple points of \(A\) satisfy
\[
\sin^2\psi=\frac{t_a-t_b}{t_a-\lambda}.
\]
For \(Y=x_0^2\) and right side \(f\), the polynomial is \(Y^2+(4f-2)Y+1=0\). At the place \(\lambda=t_a\) the roots have opposite nonzero orders. Every angle multiplier and its inverse is integral there, since \(t_a<1\). Thus opposite roots cannot meet under shifts, and two lifts of one root cannot meet by nontorsion. The image of \(A\) on the set of \(\tau_b\)-orbits is nonzero. Summing \eqref{eq:NESTED:N9} there is impossible if \(\Gamma=0\).

In \eqref{eq:NESTED:N8} the terminal squared sine is \((t_l-t_b)/(t_l-\lambda)\). If \(l\ne a\) both terminal roots are units at the same place. If \(l=a\), the relative shift from initial to terminal is \(2k_b\theta_b\) modulo \(4k_b\theta_b\), up to sign. It is always a nonzero multiple, so the same orders and nontorsion again separate the sets. Thus even in \eqref{eq:NESTED:N8} the requisite initial orbit has zero terminal contribution. This contradicts \eqref{eq:NESTED:N9} and proves \eqref{eq:NESTED:N5}. No marked assertion at the current length was used to compute \(V\). The calculation uses the departing half and its shorter continuation first, and only then restores the incoming normal.
\end{proof}

\subsection{Coordinate checks for the transported cut}\label{sec:NESTED:8}

To justify the separate calculations of the sign change at fixed initial data and the shift of arguments in \eqref{eq:NESTED:N9} and \eqref{eq:CIRCLE:C15}, we follow the moving frame through a reflection. In the oriented coordinates of \S\ref{sec:CIRCLE:8} let \(u=m/h\), \(n=(e-\alpha u)/b_0\), \(w=u\times n\), where \(e\) here denotes the \textbf{axis}. Write \(F=c n+d w\) for the generator, \(c^2+d^2=1\), \(e\cdot F=b_0 c\), and choose its axial sign once. Let \(R\) be reflection with normal \(Z=e-(e\cdot F)F\). The identities \(u\cdot Z=\alpha\) and \(Z\cdot e=Z^2\) give \(u_1=-Ru,\ (u_1)_e=\alpha\), where the minus sign comes from the cross product. In the new frame
\[
F\cdot n_1=c,\qquad F\cdot w_1=-d .
\]
For the second equation use \((u_1\times e)\cdot F=-(u\times e)\cdot F\), since \(Z\) lies in the span of \(e,F\). The determinant of \(R\) on the two oriented motion planes is \(+1\), again by \(u_1=-Ru\). Thus the new argument of the reflected velocity is exactly the old argument minus \(2\arg(c+\mathrm i d)\). Its argument measured from \(F\) is unchanged. At fixed tangential data the two normal choices are precisely this pair. The azimuth change depends only on \(\alpha,c,d\), since the reflection formula is equivariant under all rotations about \(e\).

For a sphere hit let \(P\) be its position, \(d_0,d_1\) the two radial contractions. Its new velocity is \(q=p+(d_1-d_0)P/P^2\). Under the two generator choices the entire hit changes by \(R\), keeping both contractions. The later intersection with the same generator is
\[
\frac{h F}{(F\times q)\cdot u}.
\]
The denominator is unchanged when \(q,u\) are replaced by \(Rq,-Ru\) since \(RF=F\). This proves that even the \emph{point} computed at this later intersection and the projection of \(q\) there are unchanged under the omitted normal. It does not identify the later point with the earlier one. The identity iterates through the string, and the action differences \(d_0-d_1\) do not distinguish the two choices. This also verifies the fixed-field construction in \S\ref{sec:NESTED:4} with a retained total, after taking the full contraction at the later converter. The conical contraction itself is zero about the chosen vertex. A translation of origin changes the total only by a term read from the two exterior momenta.

Consequently at a half one can parametrize an initial geometric sheet by the azimuth and the argument relative to the designated generator. Switching at fixed initial data keeps that argument, and any azimuth translation leaves the set of phase divisors constant over the azimuth unchanged. Switching at fixed terminal data instead changes the initial argument by twice the affected signed displacement.

Successive switches on different signs have additive displacements since the coefficient data of all the other signs are preserved. On each sheet this proves the subset rule of \eqref{eq:NESTED:N9}, including for an inactive starting sign and an active intermediate sign. Specializing the two conserved coefficients to numerical values \emph{before} the argument could introduce additional torsion.

\subsection{High contacts in a radial family}\label{sec:NESTED:6}
\subsubsection{The first high marking and the incoming change}\label{sec:NESTED:6.2}

Without supply use Lemma~\ref{lem:sheet} on the outgoing line \(L_1\) with suffix \(U\). If a genuine radial prefix supplies the same generator \(P=Q\), both contacts change, since otherwise pure transport allows shortening. The outgoing marked field is then the separated one and its kernel is exactly the intervening spherical list. The two spatial positions need not coincide.

The inverse critical is new even in its presence. In fact at any compatible spherical prime \(S_D=0\) in the marked field the critical \eqref{eq:NESTED:N1} has simple phase zeros and cannot be a square. The variable \(s\) there is fixed over angular data and the remaining oriented velocity circle can be used for this check. The two roots of \((\rho-1)t^2+\rho-\kappa_l\) avoid \(t=\pm i\) generically, hence lift simply. No nonzero product of compatible sphere signs can be a norm from the inverse-normal extension of this marked field, by inertness at a selected prime.
Lemma~\ref{lem:inverse} therefore applies. The shifted signs \eqref{eq:NESTED:N2} are killed by the actual outgoing spherical pairings and the normal. A pure high step transmits the compatible list. A changing one blocks it.
\subsubsection{Distinct supplied high roots}\label{sec:NESTED:6.3}

For a distinct transported \(Q\) move a pure supplier to the front. At a separated converter \(H_Q=K_1(Q)\to E_U\) kills only intervening spherical signs from \(K_1\). In degree three the square norm of \(N(a)/a(Q)\) excludes them by odd degree. For \(e\ge4\) residual one-sheet descent on the ordered pair gives a line class. Subtract it and use the absence of a quadratic subfield over one marking.

For a far test move a first pure reflection across the entire radial interval first. The new first sphere either transports the external probe (\S\ref{sec:NESTED:6.1}) or excludes agreement by elementary comparison. A first change needs only the outgoing kernel for Lemma~\ref{lem:inverse}. This avoids assuming any transfer across a remote quartic.
For an immediate supplier there are two additional checks.
\begin{itemize}
\item A changing \(Q\) has incoming kernel generated by its forward critical and the shifted compatible signs of \S\ref{sec:NESTED:3}. In degree three the norm of any nonempty product is nonsquare as proved there. In higher degree a comparison on an ordered pair with such a product at \(Q\ne P\) is impossible because relabeling would make all its single-root classes equal on the splitting field.
\item A pure \(Q\) followed by a further supply of its own family has, besides possible own-sign exceptions, only compatible sphere terms in its ordinary list, since another angular family would block the supply. These terms already come from the line. The norm of an own reflected cubic sign is independent of size modulo squares. It is the sign norm on the plane of generators because each angular reflection acts orthogonally and the line-plane projection has a free two-vector fiber.

Its nonsquareness from Proposition~\ref{prop:own} is separate from the private radial primes. Hence no product with sphere terms can make this cubic norm square. An own quartic exception with a reflected correction in the shorter outgoing bound, pulled back to the incoming line at \(Q\), differs from the own reflected sign by a \textbf{line} class. Subtracting such terms in the ordered-pair difference leaves precisely the prohibited quartic relation \eqref{eq:HIGH:1}.
\item Without further supply, Lemma~\ref{lem:cubicTrace} applies with the prescribed root inserted throughout. For a simultaneous radial and angular list one may explicitly put visible spheres first, up to the first changing cone, then the visible pure advances and possible arriving half. The angular configuration passes through the radial run, so their signs may be given first in any order. In higher degree descent through \(Q\) permits only compatible spherical factors apart from the quartic alternative of \eqref{eq:INTERLEAVED:I1}.
\end{itemize}
For the opposite comparison with a far test at an immediate pure supplier the ordered-pair cancellation in \S\ref{sec:HIGH:4.3} still uses just the own quartic relation. If its second reflection now has a separated further supplier, move that reflection across the radial string when possible, or use the following observation. In the residual ordered-pair comparison for \(\delta_M(R_Q L_2)f(L_2)\) the exceptional relation itself contradicts the own quartic test. The residual comparison needed for that statement uses only one-sheet descent over the specified next root, and its tower filtration, from \S\ref{sec:FIELDS:3}. Thus separation of that further root is harmless.
\clearpage
\section{The kernel theorem for arbitrary plane gaps}\label{sec:INTERLEAVED}\label{sec:INDUCTION}
We now allow an arbitrary sequence of plane laws between successive nonlinear contacts. The difficulty is that an initial direction for a shorter word need no longer be the direction at the preceding cut. We therefore prove the kernel statements before and after adjoining directions in the same induction.
\subsection{The algebraic implication}\label{sec:INTERLEAVED:1}
Three questions recur at a cut. Which finite branches can match across the gap (M)? Which classes can pass through the next reflection or ordered advance (T)? Which of the remaining candidates can satisfy the norm conditions (N)? The geometric verifications are independent of the induction. In particular we assume no dynamical exclusion for shorter words.
\subsection{Local geometric inputs}\label{sec:INTERLEAVED:2}

We state the needed local assertions to delimit the remaining geometric checks. All concern a single plane sequence between given labels, a single incidence or a single ordered advance. An active space \(U\) is the span of the normals. A passive law fixes the active data and acts only in \(U^\perp\) as in \S\ref{sec:ANGLES}. At full span require the aligned identity including zero action.

When comparing a gap with labels of active spaces \(U,W\) on the left and right, respectively, a passive factorization means a law passive for \(U\) followed chronologically by one passive for \(W\), in the common unfolded coordinates. With equal active spaces the composition is itself passive. In dimension three the surviving compatibilities are only equal families or spheres and cones at one center, hence equal active spaces.

\begin{itemize}
\item \textbf{Single mirrors.} Use Lemma~\ref{lem:height}, Proposition~\ref{prop:advance}, the critical and own-sign tests of \S\ref{sec:DEGREES} and the ordered motions of \S\ref{sec:ADVANCES} on real algebraic walls with a smooth real arc or patch. For a separated generator use Proposition~\ref{prop:generator}.
\item \textbf{Offset matching (M).} Across a plane gap on common angles no ordinary or altered quadratic branch matches an ordinary or finite singular branch of a high height. A quadratic match identifies the member in a passive frame, including its optical or shifted radius. High-to-high matching requires the complete finite offset branch sets of a common nonabelian quotient, with all ordinary transpositions detected. This includes \(S_4/V_4\) and the nonimmersed branches of a high directrix. The conclusion is equality of active equations in a passive frame.
\item \textbf{Ordinary transfer (T).} At the actor use \(K_b=K\mathcal B_{U^\perp}\) without further angles. On \(L\), \([f]\) from \(K_b\) agrees across one initial gap with a visible ordinary or altered product or one high discriminant. Require agreement after reflection on a high actor's single generic marking with a class on the opposite \(K_b\), or invariance on an elementary actor's single ordered cover by a nonzero power of its signed advance, including any altered passive foot motion.

The nonangular part factors passively and each label is compatible. An elementary test may include its own family unless collected. A high test passes only a sphere about its cone vertex. A high actor passes quadratic terms only for a cone with concentric spheres. Adding its own discriminant to such a product precludes transfer even before factorization, by own tangency at a reduced reflection integral without assuming rank one for the other conormals. See Parts~III--IV, with real representatives and units checked in \S\ref{sec:INTERLEAVED:3}.
\item \textbf{Ordinary line norm (N).} A product as above from the next quadratic list, with no current family member still available in the current frame, cannot have a nonangular odd prime if it passes \textbf{both} the residue split and orbit tests of \eqref{eq:RANK3:R1} and \S\ref{sec:RANK3:4} at the active signs of the collected block. The tests on the ordinary or passive base concern the actual class, allowing additional direction primes.

The proof of (N) depends on the ranks of the two quadrics. After the restrictions of \S\ref{sec:LOWRANK:1}, two cylinders are compared in \S\S\ref{sec:CYLNORM:1}--\ref{sec:CYLNORM:6} and the remaining mixed and conical cases in \S\S\ref{sec:LOWRANK:2}--\ref{sec:LOWRANK:6}. Full affine pairs are treated in \S\ref{sec:AFFINE}. The corrected test with a circular cone in \S\ref{sec:CIRCLE} has a separate proof. When it contains a spherical sign use (N) at that sign, where the correction is zero. The same uncorrected test for a circular acting cone follows from \S\S\ref{sec:CIRCLE:5}--\ref{sec:CIRCLE:6} by taking the correction zero.
\end{itemize}
We verify the directional part of (T) next. An exclusively directional residue in (N) is treated in \S\ref{sec:INTERLEAVED:5}.
\subsection{Directional characters and reality before testing support}\label{sec:INTERLEAVED:3}

A class with root on \(L\) over \(K_b\) is directional since on a finite normal part with the two offsets free, its character restricts from the same extension of direction coefficients. This reasoning is for a class already over \(K_b\), with \(B=\mathbb C\) in the full case. Work first without adjoining any additional angle outside the passive data. Here are their three-dimensional details and hypotheses.

At a high actor a transferred directional class gives a reduced polynomial reflection integral by the projected-pencil argument of \S\ref{sec:PHASE:1} and \S\ref{sec:ORDINARY:1}. We project the \textbf{union} of odd primes, using all sheets of a finite passive cover, which is unchanged by the reflection and is étale on the open chart at generic projected primes. An own tangent does not occur in a directional test. The active reflections generate a Zariski dense subgroup of rotations in the active space after taking even products.

In two dimensions this follows from variation of the tangent. In three dimensions the rotation algebra contains \(n\times dn\) for the unit normals \(n\), by differentiating products of two nearby reflections. Unless these vectors span at least two dimensions, a single nonzero common axis is perpendicular to every nearby normal, contradicting full span. Two independent vectors and their cross product span, using real normals. Hence no odd divisor at a nonisotropic active direction is possible since the complex rotations act transitively there. The same conclusion applies to an individual projected prime preserved under one specular step.

Away from \(v^t A v=0\) any direction divisor at a full ordered quadric meets a good diagonal. In \(v^\perp\) take a normal nonisotropic for the metric and inverse form at a central actor, requiring also nonzero axial component for a paraboloid. For a cone use an inverse-null normal. Both choices can be metric-null only for proportional binary restrictions, hence finitely many projective directions by the determinant and factor test on the difference of the two constant ternary forms.

For \(v^t A v=0,\ v^t A^2v\ne0\), approach \((v,0)\) with nonisotropic normal \(Av\) by chords to other marks. Lemma~\ref{lem:diagonal} fixes a periodic lift after one step, with both orders by exchange if distinct, using the same ordinary chart at generic iterates. For invertible nonscalar \(A\), \(A,A^2\) share no component. For a paraboloid sharing requires equal nonzero eigenvalues. At a sphere the phase circle at generic angular momentum translates by a nontorsion multiple of the foot angle. A direction curve other than the null conic meets a general motion plane in non-null directions, giving a forbidden finite nonempty phase set.

At a cylinder, use the active unit line with generic passive momentum as in \S\ref{sec:PASSIVE:1}. A circle, also for an altered sign, has nontorsion rotation for generic angular momentum. A nonround plane conic has the ordered motion of \S\ref{sec:ADVANCES:3} on varying pencil levels. A fixed nonaxis direction cuts such a level in moving simple points since the level varies with active offset, quadratically for central conics and linearly for the parabola away from its axis.

The ordinary ordered lift has no finite orbit there. The passive position can be discarded by pure transcendence for a direction test. Thus the only possible finite active angular exceptions are at a parabolic axis. In passive scale write \(x=x_1+\mathrm i x_2,\ x_1-\mathrm i x_2=U_N/x\). The exceptions have \(x^2=c U_N\) for a fixed nonzero constant \(c\). At \(\eta=0\) these roots are distinct and nonzero while \(x\) varies freely. A class with angular root has square leading unit on every passive determination there by \S\ref{sec:ANGLES:1}. Neither of these simple orders nor an odd order at \(x=0\) is possible. Any residual passive coefficient has its root already over \(B\) by \S\ref{sec:ANGLES:2}.

For a full actor a direction class supported just on the null conic is trivial by its even order and factorization on the rational projective plane. At a rotational paraboloid the only possible additional factors are the two transverse linear factors of \(p_\perp^2\). Even homogeneous degree forces them both or neither. In the exceptional case use the actual-field condition of \S\ref{sec:ANGLES:4}, as follows.

\begin{itemize}
\item In an ordinary kernel comparison \([f]\) on the outgoing line is killed in the actual shorter field \(E_R\) with the actor's passive extension. At full span there is no such passive extension. The generators of \(E_R\), starting on this real full line, are real and the shorter preferred conjugation applies. A directional remainder satisfying the test cannot be \([p_\perp^2/p_*^2]\) by \S\ref{sec:ANGLES:4}. This includes any remainder after subtracting compatible factors separately recovered in \(E_R\).
\item Before the transfer in (T) a full-actor class need not have a real representative given in advance. The sum \([f]+[\overline f]\) has angular root since its specified product is fixed under the preferred conjugation. It passes the same transfer or ordered test by conjugation, and is killed on \(E_R\). The preceding directional argument makes this sum zero. In the opposite-probe comparison the sum is killed on the actual middle, by reality of the far discriminant, so disjointness for that shorter middle suffices.

On a rational line field a fixed class has a real representative by multiplying its monic odd irreducible factors, which conjugation permutes. The required null unit condition holds on the actual angular embedding because the prescribed product agrees there in square classes. Orders and leading units agree modulo squares in its unchanged Laurent residue field. At an own tangent one may instead use a reduced union with conjugates, with no parity inference from that union.
\end{itemize}

After (T) in a kernel calculation subtract \textbf{only} the factors individually recoverable in the smaller field. The two surviving nested possibilities have aligned identity gap, so each spherical or conical contraction in that visible list is available there by \S\ref{sec:ANGLES:2}. Any remaining class has a root on \(L\) and passes the same transfer or ordered test, because those individual terms transfer. The preceding argument excludes it. A test against an external high probe requires just the geometric necessity in (T).
\subsection{The geometric inputs}\label{sec:INDUCTION:4}

The following table locates the geometric inputs to the kernel lemma. The active polynomial-integrability input in \S\ref{sec:PHASE:1} and \S\ref{sec:ORDINARY:1.4} is proved directly in \S\ref{sec:DUAL}.

\begingroup\small\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.41\linewidth}>{\raggedright\arraybackslash}p{0.54\linewidth}@{}}
\toprule
\textbf{Test used in \S\ref{sec:INTERLEAVED}} & \textbf{Where it is derived} \\
\midrule
\endhead
Generic symmetric group and critical classes & \S\S\ref{sec:DEGREES:1},~\ref{sec:DEGREES:2}, \S\ref{sec:HIGH:2}, \S\S\ref{sec:PASSIVE:1},~\ref{sec:PASSIVE:2}, \S\ref{sec:NESTED:3} \\
\addlinespace[3pt]
Single-sheet, pair and own discriminant tests & \S\ref{sec:HIGH:3}, Proposition~\ref{prop:own}, \S\ref{sec:PASSIVE:3}, \S\S\ref{sec:FIELDS:3}--\ref{sec:FIELDS:4} \\
\addlinespace[3pt]
Signed motion, powers and tangential cuts & \S\ref{sec:ADVANCES}, \S\ref{sec:QUADRICS:2} and \S\S\ref{sec:QUADRICS:3.1}--\ref{sec:QUADRICS:3.2}, \S\S\ref{sec:RANK3:2},~\ref{sec:RANK3:5}, \S\ref{sec:PASSIVE:4} \\
\addlinespace[3pt]
(M), including the full set of finite cylindrical branch values & \S\ref{sec:BRANCHES}, \S\ref{sec:MATCH} \\
\addlinespace[3pt]
(T), real representatives and directional terms & \S\ref{sec:INTERLEAVED:3}, \S\ref{sec:ANGLES:4}, Lemma~\ref{lem:preferred} \\
\addlinespace[3pt]
(T), high incidence and identity gap & \S\S\ref{sec:ORDINARY:1}--\ref{sec:ORDINARY:3} \\
\addlinespace[3pt]
(T), cylinders, cones, spheres and cylindrical targets & \S\ref{sec:DUAL}, \S\S\ref{sec:PHASE:2}--\ref{sec:PHASE:5}, \S\S\ref{sec:TRANSVERSE:1}--\ref{sec:TRANSVERSE:3}, \S\ref{sec:CYLNORM} \\
\addlinespace[3pt]
(T), other full-span pairs with a nonidentity gap & \S\ref{sec:WALLS}, \S\S\ref{sec:PARABOLIC:1}--\ref{sec:PARABOLIC:4} \\
\addlinespace[3pt]
(N), two full affine members & \S\ref{sec:AFFINE}, \S\ref{sec:LOWRANK:5} \\
\addlinespace[3pt]
(N), other pairs and changed circular signs & \S\ref{sec:LOWRANK:1}, \S\S\ref{sec:CYLNORM:1}--\ref{sec:CYLNORM:6}, \S\S\ref{sec:LOWRANK:2}--\ref{sec:LOWRANK:6}, \S\S\ref{sec:CIRCLE:4}--\ref{sec:CIRCLE:6} \\
\addlinespace[3pt]
Marked and enlarged exceptions & \S\ref{sec:NESTED}, \S\S\ref{sec:CIRCLE:1}--\ref{sec:CIRCLE:9} \\
\bottomrule
\end{longtable}
\endgroup
\subsection{Dependencies at one length}\label{sec:INDUCTION:2}\label{sec:HIGH:4}\label{sec:INDUCTION:3}\label{sec:QUADRICS:5}
The local tests concern one incidence, one plane gap or one ordered advance. To apply them to a whole word we must also control the information supplied by its two ends. We begin with the probes in A and B, which record lines without making further choices of heights.
We work in either orientation of a linear word of positive squared levels. Each nonlinear mark is transverse on a real patch with nonisotropic normal and real active determination. We allow signed affine times and take a reduced representative as in \S\ref{sec:FIELDS:2}, with radial shortenings as in \S\ref{sec:CIRCLE:2}. Leading isometries are carried through the remaining labels. Move passive gaps only in their own cylinder frame. Reduction is required on all subintervals, without minimality of the attached probes.
A probe observes the incident active line of a high wall without choosing a mark or normal. Of the \(e\) heights remove just the first supplied root, at the same label immediately in passive coordinates or, for a cone, after spheres at its vertex with identity gaps. The assertion that later occurrences cannot supply additional roots follows from the group bound.

The induction size \(n\) counts each nonlinear position once, including probes. The two half-steps of \S\ref{sec:QUADRICS:2} at a single conversion thus contribute one to \(n\). This convention explains the order of the comparisons at a nonround conversion. We treat the departing half before restoring the arriving normal. Temporary terminal halves use only the single-family calculation followed by a departing comparison. There is no assumption on arbitrary data at both ends of a partial word.

The departing comparison in C makes it possible to prove the two line assertions of \eqref{eq:ANGLES:A3} in succession. At high contacts alone Lemma H below asserts injectivity on the entire marked field. In the presence of quadratic contacts D allows visible signs, E controls the kernel after adjoining directions, and F supplies a real structure for the next length. Each row uses only earlier rows at this length.
\begingroup\small\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\linewidth}>{\raggedright\arraybackslash}p{0.43\linewidth}>{\raggedright\arraybackslash}p{0.4\linewidth}@{}}
\toprule
\textbf{Stage} & \textbf{Assertion} & \textbf{Largest other assertion used} \\
\midrule
\endhead
A & For two probes, their joint permutation group contains the product of the two independent alternating groups on the unknown roots, except for identical configurations under the permitted transport. & Single-probe groups of size \(n-1\). After transporting a probe across the first sphere, drop that sphere and use \(A_{n-1}\). Kernel and one-sheet comparisons inside the middle of size at most \(n-2\). \\
\addlinespace[3pt]
B & For one probe, the group on the unknown roots is the full symmetric group. The one-sheet filtration holds with a specified root deleted when required. & A through size \(n\) and the enlarged line kernel through size \(n-1\). \\
\addlinespace[3pt]
C & Starting at the departing half of a nonround quadratic conversion, the tangential kernel is the departing list. At a quadratic cone the immediate marked assertion after adjoining the arriving normal holds too. & Shorter line assertions. If the next conversion is in the same family, its departing calculation is at a later position. The immediate marked assertion at the current position uses the just-proved departing result. \\
\addlinespace[3pt]
D & For a line starting at a nonlinear mark, the smaller kernel is precisely the readable list. Also prove the comparison with a far test in the forms of \S\S\ref{sec:INTERLEAVED:5}--\ref{sec:INTERLEAVED:6}, the inverse-normal degree, and the indicated marked kernels at a high contact. & B through the current size, C at the current size, shorter line, marked and conjugation assertions. \\
\addlinespace[3pt]
E & The recorded field with the initial passive field is linearly disjoint from the initial angular extension. Over that angular extension the kernel consists of the \emph{same} list. & D at the current size, C when the collected block ends at a conversion, the shorter enlarged result otherwise. \\
\addlinespace[3pt]
F & The preferred coefficient conjugation extends fixing the actual recorded generators in real scales. A leading plane gap transports the enlarged assertion. & B--E at the current size and F on the shorter tail. \\
\bottomrule
\end{longtable}
\endgroup
For C and D use the exact lists of \S\ref{sec:NESTED:2}, including the departing normal at a half, with the stopping rules of \S\ref{sec:ANGLES:2}. No angular enlargement on a designated or tangential field is asserted.
\subsection{The enlargement step}\label{sec:INTERLEAVED:7}
\begin{proposition}[Angular enlargement]\label{prop:enlarge}
Assume the first equality of \eqref{eq:ANGLES:A3} with the actual signed roots. Assume the shorter enlarged assertions, the departing calculation at the current length and the local norm and transfer tests. Then the second equality holds on the ordinary incoming line.
\end{proposition}
The proof in \S\ref{sec:CIRCLE} descends a fixed class modulo the known span. Only a circular cone can exchange private components. Its combined block starts with the readable spheres, followed by the pure angular advances and a possible arriving half. No changing cone is crossed. The resulting norm has a correction, and the half requires \eqref{eq:CIRCLE:C17} and a final trace. The marked base change \eqref{eq:NESTED:N5} is separate.
\begin{theorem}[Simultaneous kernel theorem]\label{thm:simultaneous}
Under the local tests of \S\ref{sec:INTERLEAVED:2}, the assertions A--F of \S\ref{sec:INDUCTION:2} hold at every finite length with the observations of Table~\ref{tab:fields}. In particular Lemma~\ref{lem:Kernel} holds in either orientation.
\end{theorem}
\begin{proof}
At size zero there are no nonlinear occurrences. The retained exterior lines and scaled impulse of any initial plane string lie in the angular field, which is unchanged by reversing the string. Thus the enlarged kernel is zero, and the real Laurent presentation gives the conjugation.
 The single probe at size one has group \(S_e\) even on angular extension by its ordinary transposition prime. In A and B the active observations at the probes include the scales required for their polynomials. An opposite-end middle containing a full actor uses the smaller common field of \S\ref{sec:FIELDS:3}, containing that actor's complete line.
\subsection{A and B. Opposite and single probes}\label{sec:INTERLEAVED:4}\label{sec:QUADRICS:5.1}\label{sec:NESTED:6.1}
We first compare the high probes at the two ends of \(A I C\), where \(|I|=n-2\). We retain both real projected rays. By the shorter assertions each group on the unknown roots is symmetric on the common field \(E_*\) of Table~\ref{tab:fields}. The exception in A concerns identification of entire configurations by the specified transport.
A failure gives a common nonabelian quotient by \S\ref{sec:FIELDS:3}, so both unknown counts are at least three and
\begin{equation}
\fitformula{.83}{
[\delta_A(L_{\mathrm{in}})]=[\delta_C(L_{\mathrm{out}})]
                                \quad\text{on }E_* .
}\tag{\thesection.H3}\label{eq:HIGH:3}
\end{equation}
If \(I\) has only planes, extend over all angular choices. Both groups over this extension remain full because a generic ordinary tangent transposition survives. The correlation persists, since the new subgroup still lies in the same fiber product and projects onto both factors. Every finite offset branch of the resulting common quotient is then shared, so (M) gives precisely the allowed identification.
Otherwise take the first nonlinear actor \(M\) after the initial gap \(g\), with input \(L_0\). The weighted trace of \S\ref{sec:FIELDS:4} applied to \(a=\delta_A(g^{-1}L_0)\) and the far test \(b\) gives a class \(f\) on \(K_0\) agreeing with \(a\) over \(L\) and with \(b\) over \(E_0\). Both disjointness and the enlarged assertion here are at length at most \(n-2\).

We can therefore use the shorter initial comparison for \(f\). At a changing high \(M\), Lemma~\ref{lem:inverse} gives reflection invariance. At a high reflection use transfer through the first marking, including an equal supplier by Lemma~\ref{lem:cubicTrace} or \S\ref{sec:HIGH:4.3}. Removing a second reflected step leaves \(f\) on the new line, with unchanged passive field at a repeated cylinder. At an elementary start Corollary~\ref{cor:power} gives ordered power invariance. The far test is independent of any total action.
For an elementary piece take first a step obstructing transport if possible. By (T) the only possible compatibility is a high cone at a sphere's center with identity gap. The far test is retained on \(E^\circ\) at a transported half since the omitted normal precedes the change. A pure first reflection may cross separating spheres by \S\ref{sec:NESTED:6.3}.

If an initial high probe \(A\) is transported across the first step of the middle \(I\), then in dimension three that step is a sphere and \(A\) a cone at its center. Removing the sphere leaves a two-probe comparison of size \(n-1\). The unknown root counts do not change. The only possible new supplying label at the far end from adding this step would be the sphere itself, which is not high. Adjoining the spherical position and its normal costs at most two quadratic steps.

The independent alternating groups persist, since they are generated by elements of order three, and a subgroup of index two contains every such element. The transported splitting fields are identified by the preserved plane. This proves the comparison, with the exception that the two high labels agree and the entire middle is radial for them. Then the two root configurations are identified, as required.
\subsubsection{Restoring the sign}\label{sec:HIGH:4.1}
For a single probe at length \(n\) adjoin the remaining positions in order, using the just-proved joint assertion along each prefix. It gives the independent alternating subgroup when one new root is adjoined, except where transport identifies the two configurations and gives the usual stabilizer of a single actual root. Plane and normal adjunctions cost only quadratic towers. The full discriminant sign survives after angular enlargement by the shorter enlarged kernel and (M).

This promotes the alternating bound to the full symmetric group also with two unknown roots. The filtration needed by Lemma~\ref{lem:sheet} now follows for all current one-marking comparisons from exactly these prefix tests and \S\ref{sec:FIELDS:3}. With a prescribed quadratic subfield already in the continuation, use Lemma~\ref{lem:cubicTrace}, adjoining it to each stage. One need not suppose that the continuation begins with an elementary event.
\subsection{C and D. Elementary starts}\label{sec:INTERLEAVED:5}
For the maximal confocal, spherical or circular cylinder piece in the given chart we retain the acting passive field at both cuts, even if the next actor has a different space. At a line \(K_+\) the actual continuation \(E'\) is shorter. On adjoining terminal angles the shorter enlarged assertion describes its entire odd offset support. Maximality and (M) exclude each collected sign. At a terminal half use the departing result with distinct normal graphs, including \S\ref{sec:PASSIVE:4} at a cylinder. At a transported half use Proposition~\ref{prop:generator}. Thus no acting product dies in \(E'\). Any nontrivial intersection with the multiquadratic piece would contain such a quadratic subfield, proving disjointness.

To apply Theorem~\ref{thm:elementary} on these cuts we need both the switch and the recovery conditions. These follow from \S\ref{sec:QUADRICS:2} and \S\ref{sec:RANK3:2}. For inactive transported halves use the common projection of \S\ref{sec:NESTED:5}. With active signs, write \(x=[f]\) for the adjusted class and use \(\gamma,g,C_j\) of the terminal norm calculation. We verify the norm conditions on the actual continuation.
\begin{itemize}
\item At an ordinary line the nonangular part is excluded by (N). At a terminal half use \S\ref{sec:QUADRICS:3.1}, \S\ref{sec:RANK3:5}, \S\ref{sec:NESTED:5.1} and \S\ref{sec:PASSIVE:4}, including the genuine round cone split. Their tests are over the indicated tangential base. In particular no fictitious angular freedom on the link of a full round cone is assumed.
\item If the line norm has only direction factors, it has a root in the angular field by the shorter enlarged result and privacy. If \(x\) is killed, or there are two or more active signs, \(g\) is killed on \(C_j E'\) by the even multiplicity argument, or directly for a killed \(x\). Use \S\ref{sec:CIRCLE:7}. In the remaining case of one active sign and an arbitrary far-line comparison, a nontrivial \(\gamma\) would make the acting sign a norm from \(K_+(\sqrt\gamma)\) by writing \(\gamma=a^2-d_j b^2\) and solving for \(d_j\).

Its private prime remains inert there unless the two components are exchanged by that direction character. The list of \S\ref{sec:CIRCLE:1} leaves only the full round cone and the precise class \eqref{eq:CIRCLE:C1}. This comparison begins and ends on a line, so \(|m_j|\ge2\) is even. In phase the points of \eqref{eq:CIRCLE:C1} have odd parity on separate orbits under the shift \(2m_j\theta_j\), contradicting \eqref{eq:RANK3:R1}.
\end{itemize}
For the power test use (T) and \S\ref{sec:INTERLEAVED:3} with the shorter real presentation at a line, or the direct marked tests at a tangency. Only radial and angular terms can survive. Their full residual degree and scale compatibility are proved in \S\S\ref{sec:NESTED:5.1}--\ref{sec:NESTED:5.2}. This proves the smaller list and gives Corollary~\ref{cor:power} for a far test.
At a cone conversion we must distinguish two comparisons at the current position. In particular, a calculation on the outgoing side cannot yet use the assertion with the arriving normal restored.

\begin{enumerate}
\item We first compute the departing kernel. The ordinary comparisons concern a strictly shorter suffix, and any next arriving half belongs to a later conversion. A separated converter uses a shorter immediate marking through identity gaps. Its inverse switch fixes the outgoing data in Proposition~\ref{prop:generator}.
\item With the departing kernel known we can apply Proposition~\ref{prop:marked} without angular extension. Its second norm at the inverse sign, including the round exception, gives more than quadratic disjointness. For an unmarked line one can use the arriving half directly with the departing kernel.
\end{enumerate}

Thus the same-length departing comparison has one fewer half. A new designation beyond a radial interval costs at least one whole contact.
\subsection{D. High contacts}\label{sec:INTERLEAVED:6}
At a high contact we first compare the kernel at the outgoing marking with that of the remaining word. Let \(L_0,L_1\) be the lines on either side of the step \(M\), let \(P\) be the chosen position, and let \(R\) denote all that follows it. We write \(K_i^b=K_i\mathcal B_{U^\perp}\) and
\[
H_i=K_i^b(P),\qquad T_R=E_R\mathcal B_{U^\perp},\qquad
 F=T_R(P),\qquad V_R=\mathcal K(K_1^b,T_R).
\]
All observations are retained in the sense of Table~\ref{tab:fields}. A passive law before the next equal cylinder can be put after that cylinder, so \(P,Q\) in the comparison below are then actual positions on one active line. The ambient axial foot of that line is a free field coordinate.

\subsubsection{Kernel at the outgoing marking}\label{sec:INTERLEAVED:6.1}

If no label supplies a height, the one-sheet comparison of \S\ref{sec:INTERLEAVED:4} gives exactly the restriction of \(V_R\) on \(H_1\). We invoke equality with the list of \S\ref{sec:INTERLEAVED:2} only \textbf{on the angular extension}. This is enough to apply \S\ref{sec:INTERLEAVED:3} and (T) to its invariant part.
For a supplier across a genuine radial interval apply Proposition~\ref{prop:generator} on the shorter word and \S\S\ref{sec:NESTED:6.2}--\ref{sec:NESTED:6.3}. This includes coincidence of transported generators at two changes and moving a pure occurrence through the spheres.
For an immediate identical supplier use \(L_2\) for the next line and \(R'\) for the rest after the supplier. The actual roots \(P,Q\) are different by reduction. On the ordinary subfield the possible additions, modulo the compatible spherical terms, have the form
\begin{equation}
\fitformula{.83}{
\begin{array}{c|l}
 3 & [\delta_M(L_1)]\\
 4 & [\delta_M(L_1)]+[\beta(R_P L_1)],\qquad
    \beta\in\mathcal K(K_2^b,E_{R'}\mathcal B_{U^\perp}),\, Q\text{ reflects}\\
 >4 & \text{none}.
 \end{array}
}\tag{\thesection.I1}\label{eq:INTERLEAVED:I1}
\end{equation}
The upper bound in the second row does not assert occurrence. For full actors use \(K_i^b=K_i\). We detail why the bounds apply with the stated smaller fields.

\begin{itemize}
\item In degree three take the residual norm \(u(Q)=N(a)/a(Q)\) for a compared \(a(P)\) as in \S\ref{sec:QUADRICS:5.2}. Its norm on the initial degree-three field is square. With a change at \(Q\), the incoming kernel at that shorter step is the critical and any post-change spherical terms at that generator. Their nonempty products have nonsquare norm by \S\ref{sec:HIGH:2}, \S\ref{sec:NESTED:3} and \S\ref{sec:PASSIVE:2}. With a reflection and further supply of the same label there can be only compatible sphere terms and the own reflected sign.

Its norm survives by the cubic test of Proposition~\ref{prop:own} or \S\ref{sec:PASSIVE:3}, with private radial terms separate by \S\ref{sec:NESTED:6.3}. If \(Q\) reflects without a further supplier, \(u(Q)\) is the reflected image of a killed \(\beta\) on the line \(L_2\), on the smaller field. Lemma~\ref{lem:cubicTrace} excludes a nonzero \(\beta\) on that field. Thus \([a]\) descends to the line. For a killed test the residual extension has character \(\delta_M(L_1)\), which gives the first row. The same calculation transfers an external sign because its far class is still present after \(Q\).
\item In degree at least four, Lemma~\ref{lem:sheet} over the known \(Q\) equates \(a(P)\) on the pair with a class at \(Q\), in the shorter marked kernel for a killed test. A change is covered by \S\ref{sec:FIELDS:4.1}. At reflection ordinary line terms have even tangent order, also with passive coefficients. We may thus apply Lemma~\ref{lem:pair}, placing the reflected class first.

An own-sign correction \([\delta_M(R_Q L_1)]+[\beta^{\prime}(L_1)]\) at the next mark violates own transfer under descent and the quartic test after removing line factors in the exceptional case (see also \S\ref{sec:PASSIVE:3}). Otherwise descent transfers a shorter killed class on \(K_2^b\). By \S\ref{sec:INTERLEAVED:3} and (T) the compatible terms come from the line. The exception is precisely row two of \eqref{eq:INTERLEAVED:I1}. From the single sheet to the pair the residual natural action on at least three letters has no quadratic intermediate field.
\item For a nonzero far test the ordered-pair exception in degree four is removed by the separate calculation of \S\ref{sec:HIGH:4.3}. It uses the incoming comparison at a changing \(Q\) or one more residual single-sheet comparison at a reflecting \(Q\), applied to the product of the own reflected discriminant and the external line class. Both factors have even tangent order. The line correction cancels on the ordered pair. The presence of a further separated supplier changes no part of this difference, as in \S\ref{sec:NESTED:6.3}. These uses are strictly inside the middle of the opposite comparison.
\end{itemize}

In particular the \textbf{reflection-invariant part} of the outgoing kernel on \(H_1\) is exactly the restriction of the compatible line terms. In the absence of supply use \S\ref{sec:INTERLEAVED:3} and (T) on \(V_R\). In \eqref{eq:INTERLEAVED:I1} an invariant own sign is prohibited. In the quartic row invariance would also make the product of the own line sign and \(\beta\) invariant, by moving the reflected factor to the other side. Its own tangent order cannot be canceled by any of the quadratic terms by (M), and the own-tangent test in (T) applies. In three dimensions the compatible terms are only centered spherical terms for a high cone.
At a change apply Lemma~\ref{lem:inverse}, with the nonsplit spherical primes checked in \S\ref{sec:NESTED:6.2}. This proves both the comparison against an arbitrary continuing class and the immediate marked list.

At a reflection take the reflected copy of the outgoing kernel. A line restriction of an ordinary outgoing term is a transfer and \S\ref{sec:INTERLEAVED:3} applies. In \eqref{eq:INTERLEAVED:I1} subtract a line factor first if present, leaving the prohibited own reflected sign. Injection on classes of the line into a single high sheet follows from its symmetric group. This proves the first assertion in \eqref{eq:ANGLES:A3} for a high actor. It also proves the immediately marked assertion used in the separated calculation at larger length.
\subsection{E and F. Completing the induction}\label{sec:completion}
The private orders in D give \eqref{eq:ANGLES:A4}. For the enlargement in Proposition~\ref{prop:enlarge} we use C at a terminal half, possibly at the current length, and the strictly shorter assertion at a line. With E established, Lemma~\ref{lem:preferred} gives F. We transport a preceding gap last, using concatenation of the angular fields and the invertible affine offset map.
\end{proof}

\begin{corollary}[Algebraic exclusion]\label{cor:algebraic}
Under the local tests, an interval of finitely many algebraic specular or converting contacts with positive squared levels and arbitrary intervening planes cannot have a positive constant excess and exterior similarity on a free four-parameter line. This permits either normal determination at a change, and either sign of an internal affine flight. There is no genericity assumption on the elastic moduli apart from the strict physical hypotheses in \S\ref{sec:INTRO}.
\end{corollary}
\begin{proof}
At a cylinder the contraction is active. At a half use the two signed position pairings. Pure conical transport has zero contraction about the vertex and preserves the spherical contribution. Changes of origin telescope. Thus the scale and subtraction rules of \S\ref{sec:FIELDS:1} apply to the total, even for signed internal flights. The initial gap supplies its own scaled impulse on \(L\). The private orders now give the contradiction of \S\ref{sec:ACTION:3} on the recorded field.
\end{proof}

\subsection{Four consequences for prescribed families}\label{sec:families}\label{sec:QUADRICS:6}\label{sec:RANK3:6}\label{sec:NESTED:7}
For Lemma H use only high walls as in \S\ref{sec:HIGH:1}, allowing arbitrary positive levels and repeats with distinct adjacent positions on each common line. Require transverse local branches with both lines free in four coordinates. Either orientation is allowed. Equal levels give specular reflection. Unfold plane reflections by rigid isometries on later labels and the final comparison. Exclude plane changes and quadrics.
\begin{highlemma}\phantomsection\label{named:H}
For every such word, the map on square classes from the initial projective line field \(K\) into its actual marked ratio field \(E\) is injective. In particular \(E\) misses orientation. No positive-excess similarity occurs. For physical cycles the fixed set of each such history is null. These conclusions also apply to the complementary-arc and one-deletion tests of \S\ref{sec:ACTION:1}, with separate classes of words allowed on the two arcs.
\end{highlemma}
\begin{proof}
Unfolding adds no radical. Distinct adjacent positions exclude high-only shortening. The recorded data recover the marked ratio field, since from a complete line the active affine time gives the passive foot with unchanged axial momentum at each cylinder.

For clarity, on the original line bases the stronger marked calculation reads as follows. Write \(W=MU\), \(H_i=K(L_i)(P)\) at its first marking and \(F=E_U(P)\). Without a supplier the outgoing marked kernel is zero. With a distinct immediate supplier its only possible generator is \(\delta_M(L_1)\) in degree three.

The quartic row of \eqref{eq:INTERLEAVED:I1} has no nonzero correction because the following line list is empty, and the residual group on three letters has no quadratic subfield on a single sheet. In degree three the character really dies, since the two distinct recorded roots give the third. At reflection take the reflected copy. At a change the inverse normal is new, \(E_W=F H_0\), and the incoming marked kernel is generated by the forward critical class by Lemma~\ref{lem:inverse}.

These statements hold also before adjoining passive coefficients. One can take the trivial passive layer throughout A--D on this subcategory. There are no plane choices to transport, every complete line is already recorded, and every probe has the ordinary group of Lemma~\ref{lem:height}. With the bare critical and own-sign tests of \S\ref{sec:HIGH:1} and \S\ref{sec:HIGH:2}, the filtration of \S\ref{sec:FIELDS:3} then uses only positions and individual normals.

In particular no class is discarded as a passive unit. The reflected own sign cannot restrict to the incoming line by scalar transfer, and the critical class cannot do so by variation of its height. The single-sheet inclusion itself kills no line class by the symmetric point stabilizer. This gives injectivity on \(K\). Lemma~\ref{lem:Orientation}, Corollary~\ref{cor:arcs} and \S\ref{sec:NULLITY:1} give the assertions for physical returns.
\end{proof}
Allow now arbitrary rank-four projective quadrics and high walls other than cones, including high cylinders, repetitions, conversions and positive levels. A high top form divisible by \(X\cdot X\) is allowed, since translation of a cone to its vertex makes it homogeneous. Continue to unfold plane reflections, with no plane changes.
\begin{quadlemma}\phantomsection\label{named:Q}
In this class a positive-excess similarity of regular algebraic germs is impossible. Consequently the regular fixed sets on this class have measure zero for every word, for clamped and free boundary conditions.
\end{quadlemma}
\begin{proof}
After reduction with action the only line generators are the first ordinary determinants. Since Test~1 in \S\ref{sec:QUADRICS:3} gives inertness at a different family, Corollary~\ref{cor:algebraic} applies without any identification of the fields before and after shortening. An empty word has zero excess. Examples include a ball with disjoint smooth toroidal and ellipsoidal holes of unrelated orientations. More generally the nullity conclusion applies to regions covered up to a boundary null set by regular pieces of this class. At each fixed regular hit its excluded subset pulls back to a null set by the local section diffeomorphism.
\end{proof}
Also allow rank-three quadrics and high cones, subject to either no cones of any degree or no spherical surfaces.
\begin{ranklemma}\phantomsection\label{named:R}
Within this enlarged class the conclusion of Lemma Q holds.
\end{ranklemma}
\begin{proof}
Here the list includes the shifted cylinder signs of \eqref{eq:RANK3:R2} and the ordinary quotient determinants. We need both the split and the orbit tests of \eqref{eq:RANK3:R1}. Since the two restrictions on the families rule out nested generators, the same corollary applies.
\end{proof}
\begin{nestedlemma}\phantomsection\label{named:N}
On every finite word of algebraic Taylor walls in Euclidean three-space, with no change at a plane, a positive-excess similarity is impossible. The assertion concerns the regular free-line realization of \S\ref{sec:ACTION:1}. Thus the signed return measures restricted to these algebraic words vanish.
\end{nestedlemma}
\begin{proof}
The immediate and separated comparisons of Propositions~\ref{prop:marked} and~\ref{prop:generator} apply to both lists in \S\ref{sec:NESTED:2}. The radial run stops before a changing cone, while a second angular family blocks the first. Thus the same exclusion and the fixed-set argument of \S\ref{sec:NULLITY:1} apply.
\end{proof}
\clearpage
\part{Local geometry of critical classes, matching and transfer}
The simultaneous induction reduces the problem for words of arbitrary length to comparisons at a single marking, across one plane gap or along one ordered advance. We now prove the local assertions about critical classes, matching and transfer used in that reduction. The norm conditions will be treated in Part~V.
\section{Critical classes and the two own-sign tests}\label{sec:DEGREES}
At a change of level, can the critical class be the same at every intersection with a high wall? The argument in \S\ref{sec:HIGH} requires us to rule this out even after adjoining all the heights. We work on an irreducible high wall with a regular real patch, in the splitting field \(T\) of Lemma~\ref{lem:height} with roots \(P_i\).
\subsection{Variation of the critical class with the chosen height}\label{sec:DEGREES:2}

Let \(\rho=N'/N>0,\ \rho\ne1\) and write \(s=v^2\) in a scale in which one component of \(v\) is fixed. For any rational nonzero normal \(n_i\) at \(P_i\), the new normal extension is obtained by adjoining a square root of
\[
D_i=(n_i\cdot v)^2+(\rho-1)n_i^2s .
\]
\begin{proposition}[Variation at a change]\label{prop:variation}
The \(D_i\) are not all equal as square classes in \(T\).
\end{proposition}
\begin{proof}

At a generic point use a local unit normal \(n\), shape operator \(S=-dn\) and second form \(h\). On the marked line incidence \(D_i=0\) gives an irreducible reduced divisor over a generic position, since in projective directions the fiber is a nonsingular conic. The projection to lines is locally invertible at its general point by transversality. Normalize \(v^2=1\), write \(v=y+c n,\ c^2=1-\rho,\ y\perp n,\ y^2=\rho\). The conormal of the projected divisor has columns
\begin{equation}
-Sy+\frac{Sy\cdot y}{c}n,\qquad n-cv .
\tag{\thesection.D2}\label{eq:DEGREES:2}
\end{equation}
Indeed an offset variation \(a\) moves the mark by \(a-(n\cdot a)v/c\), and differentiation of \(n\cdot v=c\) gives the stated columns. The two columns are generically independent unless \(S\) is scalar everywhere. In the latter case differentiating \(dn=-\kappa\,dP\) gives a plane or sphere, impossible. Thus the image differs from all branch, singular, infinity or exceptional position divisors of \S\ref{sec:DEGREES:1}. On the splitting field the generic place over it is unramified, with every height finite and regular and all normal squares nonzero, using local primitive representatives. In particular at a place with \(D_i\) of order one, equality of all classes would force \emph{every} other height to be critical.

It suffices to rule out persistent criticality at the other nearby root. Let \(r(t)\) be a complexified surface geodesic with initial tangent \(y\), now varying near a generic nonzero null tangent. We consider both conjugate null directions, at which reality and the nonscalar shape give \(H=h(y,y)\ne0\). To compare the two ends of a short chord, set
\[
\fitformula{.98}{
C=\frac{r(u)-r(-u)}{2u},\qquad B=\frac{n(r(u))+n(r(-u))}{2},
   \qquad \Lambda=\frac1{1-\rho},\quad g=y^2 .
}
\]
At \(u=0\) the initial point and \((y,u)\) give local coordinates on the incidence \((r(-u),C)\) with a vector direction. Indeed at \(u=0\) the position and tangent variations give the full tangent-vector bundle and the extra derivative of \(n(r(-u))\cdot C\) in \(u\) is \(H\). Impose \(C^2=\Lambda(n(r(-u))\cdot C)^2\), solving for one component of \(y\) since \(d_y g\ne0\). This describes a neighborhood in the critical incidence. If the nearby second hit is also always critical, we have \(C\cdot B=0\), because the two normal pairings have equal squares and opposite leading coefficients \(\pm H u\).

Primes denote derivatives along an individual geodesic. With \(D=(Sy)^2\) at its midpoint, \(r''=Hn,\ n'=-Sy\) give
\begin{equation}
\fitformula{.83}{
\begin{aligned}
 C^2&=g-u^2H^2/3+O(u^4), & n(r(-u))\cdot C&=uH+O(u^2),\\
 C\cdot B&=-u^2 H'/3+
   u^4(-H'''-2H'D+4HD')/30+O(u^6).
 \end{aligned}
}\tag{\thesection.D3}\label{eq:DEGREES:3}
\end{equation}
For example take the terms \(y,u^2r'''/6,u^4r^{(5)}/120\) in \(C\) and \(n,u^2n''/2,u^4n^{(4)}/24\) in \(B\).

The second-order coefficient forces the cubic \(H'\) to vanish on both null directions, hence to be divisible by \(g\). Codazzi symmetry and polarization give a one-form \(\ell\) on the patch satisfying
\[
(\nabla_X h)(Y,Z)=\ell(X)\langle Y,Z\rangle+
        \ell(Y)\langle X,Z\rangle+\ell(Z)\langle X,Y\rangle .
\]
Consequently \(H'=3g\ell(y)\), \(H'''=3g(\ell(y))''\) and \(D'=4\ell(y)H+2g\ell(Sy)\). The critical equation gives \(g=u^2 H^2(\Lambda+1/3)+O(u^3)\). The fourth coefficient after substitution is
\[
H^2\ell(y)(1/5-\Lambda)
                  =H^2\ell(y)\frac{\rho+4}{5(\rho-1)}
\]
at the null tangent. Both null directions therefore annihilate \(\ell\) for the physical ratios. Thus \(\nabla h=0\). The principal curvatures are constant and the curvature endomorphism commutes with the parallel shape. Gauss gives \(k_1 k_2(k_1-k_2)=0\). In the nonumbilic case the zero eigendirection is constant in ambient space by parallelism. Integrating \(dn=-\kappa\,dP\) in its perpendicular projection gives a round cylinder. Plane, sphere and round cylinder all contradict \(e\ge3\). This proves the claimed variation. It also excludes the possibility that the nearby root is identically critical in just one of the two conjugate charts, because the data and \(\rho\) are real.
\end{proof}

\subsection{The two extra roots at a change}\label{sec:HIGH:2}

At a marked contact \(P\) let \(H_i=K(L_i)(P)\) for the incoming and outgoing lines \(i=0,1\), in momentum ratios. Let \(B\) retain \(P\), the common tangential momentum \(u\) in a scale fixed by one nonzero tangential component, and the common inverse square of this scale, \(s\). Thus over \(\mathbb C(P)\) it is a rational field in the remaining tangential ratio and \(s\), by free incidence. With a rational normal \(n\) to the surface the two normal coefficients in the decomposition \(u+z_i n\) satisfy
\[
H_i=B(\sqrt{d_i}),\qquad d_i=\frac{N_i s-u^2}{n^2}.
\]
This uses one and the same scale on both sides. On \(H_i\) the nontrivial switch over \(B\) is ordinary reflection at the mark. When \(N_0\ne N_1\) the classes \(d_0,d_1\) are independent on \(B\). Neither is a norm up to squares from the other extension. At \(N_1s=u^2\), \(d_0\) is a nonzero constant times \(u^2/n^2\), nonsquare even over the algebraic closure of the position coefficients because the binary tangent form is nondegenerate. This divisor is unramified and inert in \(H_0\), so orders of norms are even there. Reverse the roles for the other assertion.

On \(H_i\), the other class is the critical \(D\) of \S\ref{sec:DEGREES:2} with ratio \(N_{1-i}/N_i\), up to a square by orthogonal decomposition. It does not come from the line field, since its different height values are not all equal as square classes in the full splitting field. We also use the following cubic observation.

\begin{lemma}[Cubic critical norm]\label{lem:cubicCritical}
For a high cubic the line norm of a single critical class is nonsquare.
\end{lemma}
\begin{proof}

To see this, use the rank-two projected critical divisor of \S\ref{sec:DEGREES:2}. The height splitting field is unramified there. We show that exactly one root is critical at its general point. Here a direct cubic argument suffices.

Approach a generic null tangent \(V\) at \(P\) inside the critical pencil. Its second form value \(h(V,V)\) is nonzero. The ordinary double contact splits into two nearby roots. The second cannot be identically critical by the chord calculation of \S\ref{sec:DEGREES:2}. In applying that calculation, generic criticality at the nearby root along just one null component would imply it also along its conjugate by reality. The nearby root is uniquely determined after removing \(P\), and the chord parametrization covers the generic formal neighborhood. Equivalently work throughout with the real generic base point and conjugate null tangent directions.

For the third root, \(V\) has generic projective null direction and \(P\cdot V\) is transcendental over that direction field, after one component of \(V\) is normalized. Indeed one solves the tangency constraint \(n\cdot dV=(S\,dP)\cdot V\) by varying \(P\) along \(V\), and at fixed \(V\) the functional \(V\cdot dP\) does not vanish on \(dP\perp n,SV\), since \((SV)\cdot V\ne0\) and \(V^2=0\).

If the cubic top form is not divisible by the absolute quadric \(Q\), the third root is finite and distinct. In fact the limiting polynomial on \(P+tV\) is \(t^2(A+Bt)\) with \(A\ne0\) by \(h(V,V)\ne0\) and \(B\ne0\) by generic null direction. At \(-A/B\) the polynomial derivative is nonzero, so the polynomial normal there pairs nontrivially with the null direction. The critical expression is its nonzero squared pairing, which excludes criticality on that branch.

Otherwise the cubic is \(Q\ell+F_2+F_1+F_0\) with homogeneous pieces as indicated and \(\ell\) linear. Use the equation \(G=Q+H+J=0\), where \(H=F_2/\ell\) has degree one and \(J=(F_1+F_0)/\ell\) is bounded at infinity in the generic direction. For \(X=P+tv\) tending to the third intersection, \(x=v^2\to0\),
\[
\fitformula{.98}{
tx\longrightarrow -2P\cdot V-H(V)\ne0,\qquad
   n_X=\nabla G(X)/2,\qquad n_X^2=O(1),\quad n_X\cdot v=tx/2+o(1).
}
\]
The first formula follows from the coefficient of \(t\) after dividing the equation by \(t\). The third uses \(X\cdot\nabla H=H\) and \(Q(X)+H(X)=O(1)\). The same homogeneity gives the last formula, which rules out criticality at this root. At the generic projected critical prime there is therefore one simple critical value and no other. The product has odd order, proving the lemma.
\end{proof}

\subsection{The cubic and quartic tests at the acting wall}\label{sec:OWN}
\begin{proposition}[Cubic and quartic own signs]\label{prop:own}
A line \(L\) here is projective, \(K\) is its complex function field and \(P,Q\) denote distinct marked intersections with the same irreducible real surface \(M\), with irreducible complexification and a smooth real piece. Write \(\delta\) for the discriminant square class of its intersection and \(R_P L\) for ordinary reflection. The required nonsquares are
\[
\fitformula{.98}{
N_{K(P)/K}\delta(R_P L)\quad(\deg M=3),\qquad
       \delta(L)\delta(R_P L)\delta(R_Q L)\ \text{on }K(P,Q)
                                                        \quad(\deg M=4).
}
\]
\end{proposition}
\begin{proof}
We first isolate a cluster of three roots.
\subsection{The cluster calculation}\label{sec:OWN:1}

At a smooth ordinary contact of order three with nonisotropic normal, take the tangential direction as first coordinate and measure height in the normal direction. Use the slice in \S\ref{sec:ORDINARY:1.1}, with cubic coefficient one. For slope \(\epsilon^2 a\) and intercept \(\epsilon^3 b\) the cluster roots are \(\epsilon t_i+O(\epsilon^2)\), \(t_i^3-at_i-b=0\). The local discriminant of the cluster has leading part \(\epsilon^6(4a^3-27b^2)\). A remaining simple sheet in degree four contributes only a unit and squares.

By the reflection calculation there, the new leading slope and intercept are \(a'=6t^2-a,\ b'=t^3-a't\). A real immersive projective plane flex for the sphere metric admits the same calculation because in an affine chart through the point, the projective pencil involution is regular, fixes the tangent and has derivative \(-1\) there. The same holds for the Euclidean metric at an infinite real branch with finite tangent line, by reflecting offsets of parallel lines at the limit.

The remaining Euclidean case with infinite tangent line uses \S\ref{sec:PASSIVE:3}. At a real immersive flex write \(s=Y/X,\ z=Z/X=s^3+O(s^4)\) in coordinates with flex \([1:0:0]\). Reflection of the affine line \(b_0X+a_0Y=1\) in the moving tangent gives the leading \(a'=3at^2/(2a-3t^2)\). The identity
\[
4(a')^3-27(t^3-a't)^2=(3t^2-a')^2(4a'-3t^2)
\]
therefore gives the two possibilities, modulo squares and constants,
\[
21t^2-4a,\qquad (2a+3t^2)(2a-3t^2).
\]
The cubic norms are the two nonsquare products calculated in \S\ref{sec:PASSIVE:3}. For the quartic mark two of the three near roots with parameters \(\epsilon p,\epsilon q\). Thus \(a=p^2+pq+q^2\) to leading order and the third leading root is \(-p-q\). The initial incoming discriminant is square on these parameters. The reflected residual products are, respectively,
\[
\fitformula{.98}{
\begin{gathered}
                 (21p^2-4a)(21q^2-4a),\\
                 (2a+3p^2)(2a+3q^2)(2a-3p^2)(2a-3q^2).
 \end{gathered}
}
\]
In each row the binary factors have simple pairwise disjoint projective roots, giving the contradiction.

For the specialization involved here, the sign of a finite separable local algebra can be computed in any basis since the discriminants differ by the square of the determinant of the basis change. Use the normalized local branches and the Weierstrass polynomial for the cluster. This also covers an immersive plane branch at a singularity with another simple branch. The unramified sheet is a separate factor in the normalized algebra. For the cubic take the norm of the basis change on the three permuted sheets before removing that square.

Away from the infinite-tangent exception the discriminant products with the local bases are holomorphic, and a meromorphic square root must then be holomorphic by normality. The line chart is smooth. For the two near marks use the two graph parameters and the remaining transverse line coordinates, solving by the divided difference for the slope. These give a smooth chart whose generic point is an actual pair.

Thus a square identity would restrict to a square on the displayed slice, whose nonzero leading form would also be square. At the infinite-tangent exception the two independent line coordinates or the two independent local branch parameters embed into Laurent series by the indicated scaling. The same leading-form argument applies there, since all discarded units have constant nonzero leading coefficients.

\subsection{Three-dimensional reduction}\label{sec:OWN:2}

For normal rank two, \S\ref{sec:ORDINARY:1.1} gives an ordinary cubic contact by the rank-two graph calculation. The asymptotic direction may be complex or isotropic. The calculation only needs a nonisotropic surface normal and a nonzero first direction component. In degree four the fourth intersection is simple, possibly at infinity.

For normal rank one and a nonplanar dual use the ordinary bitangent of \S\ref{sec:ORDINARY:1.3}. In degree three it is impossible by degree. In degree four the two folds exhaust the intersections. With one mark on each write \(x=a^2,y=b^2\) for the two transverse local discriminants on the marked chart. The sign is \(xy\) up to a unit and squares. At the first reflection these factors have leading terms \(a^2\) and \(C a\) with \(C\ne0\), and at the other they have leading terms \(C' b,b^2\). The quartic product therefore starts with a nonzero constant times \(a^5 b^5\), nonsquare.

For a planar dual the active curve is a real algebraic curve of the same degree in the Euclidean or spherical projective plane. In the cylinder case project parallel to the axis. In the cone case project the linear plane of the ray through the vertex to its projective line of generators. The full projective line is a graph over this active two-space with arbitrary linear map into the one-dimensional kernel. Consequently the added variables are purely transcendental. Heights correspond to intersections with the active curve and reflection projects to the indicated active reflection. Norms and ordered classes pull back without losing nonsquareness.

\subsection{Real plane curves}\label{sec:OWN:3}

For a nonsingular cubic, a point is a flex precisely when three times its divisor represents the hyperplane bundle. The degree-three system on the genus-one curve has dimension three in sections and is cut out by lines. Multiplication by three on the complex torus has nine preimages of a point. This odd set has a real member by conjugation. For a singular cubic projection from its double point is birational.

With the two nodal preimages at \(0,\infty\), the sections through the point span \(t,t^2\) and the third can be normalized to \(1+t^3\) over \(\mathbb C\). At a cusp with parameter infinity the sections span \(1,t,t^3\) after translation. The tangent residual parameter is \(-1/t^2\) and \(-2t\), respectively, from product or sum of roots. Thus there are respectively three and one smooth flexes, again giving a real one. All these contacts have order three.

For an irreducible quartic let \(X\) be its normalization, \(g\) the genus and \(m_t\) the branch multiplicities. Suppose the ordered sign product were square. The tangent map is generically one-to-one because the marked point is recovered from the line and its derivative. The degree \(k\) of the dual satisfies
\[
k=6+2g-\sum_t(m_t-1)
\]
by the three entries of \(X(t)\times dX(t)\) in a homogeneous lift. They are sections of the squared hyperplane bundle tensored with the canonical bundle and have common order \(m_t-1\). The odd support of the sign consists of this dual and the pencils through singularities with odd sum of \(m_t-1\) there. Indeed a general line through the singularity has one cycle of length \(m_t\) for each branch under transverse variation, and a general tangent has one transposition. This projective argument includes infinity.

At a generic tangent with parameter \(t\) the two residual points are simple and give an unramified ordered pair. Since \(\delta(L)\) has odd order there, exactly one of the two reflected signs has odd order. Thus the pair splits into two rationally distinguished self-maps \(P(t),Q(t)\) of \(X\), defined over the reals. Otherwise swapping the two residual points over the generic tangent, or conjugating coefficients, could not respect the distinction. The pencil involution is regular at a general real mark for either metric, and neither map is constant since the tangents do not form a pencil. Their positive degrees satisfy
\[
p+q=k-2 .
\]
In fact the pencil through a general point cuts the dual with multiplicity two at that point's tangent and all other intersections are simple, counted by the two maps.

A singularity of multiplicity two with one nonimmersed branch gives an odd pencil with two simple residual points. Projection from the singularity is a connected degree-two cover, so the same parity distinction is impossible. At multiplicity three, a branch of multiplicity two with another of multiplicity one also gives an odd pencil. Projection from this point is birational. Put the preimages at \(0,\infty\), respectively. The sections through it span \(t^2,t^3\) and the remaining one becomes \(1+b t+t^4\) by subtraction and scaling. The tangent at \(t\) leaves the residual equation
\[
t^3 u^2+(b t+2)u+t=0 .
\]
Its discriminant is \(-(2t^2-bt-2)(2t^2+bt+2)\). The factors are coprime and their discriminants \(b^2+16,b^2-16\) cannot both vanish, contradicting splitting. A unibranch triple point must be real by Bézout, since there cannot be two triple points. Projection gives a real rational parameter and, with the preimage at infinity, a representation \((1,t,f_4(t))\) with real polynomial of degree four. At large real \(t\) scale the tangent intersection parameter by \(t\) and remove the double root. The limiting residual equation \(z^2+2z+3=0\) has no real roots. This contradicts both real maps for all sufficiently large ordinary \(t\).

All remaining branches are immersive, including at a multiple point with distinct immersive branches. Now \(p+q=4+2g\). For \(g\ge2\) Riemann--Hurwitz would force \(p=q=1\). For \(g=1\) choose a real origin and lift each map to the complex torus. Its derivative is constant by periodicity and real because it preserves real tangent lines. The real scalar preserves the lattice so is an integer. The two positive square degrees cannot sum to six.

For \(g=0\) we have the real projective line since there is a real smooth point. A fixed point of a residual map gives contact at least three. At order \(j=3,4\), moving to a graph with leading term \(x^j\) shows that the multiplier is a root of
\[
\frac{z^j-1-j(z-1)}{(z-1)^2}.
\]
These values are \(-2\) and \(-1\pm\mathrm i\sqrt2\), all of modulus greater than one. No nonidentity Möbius map has this property at all fixed points, and the identity is impossible. Hence \(p=q=2\). A real degree-two rational map has a real fixed point by its homogeneous cubic fixed-point equation. The real multiplier there forces ordinary triple contact. \S\ref{sec:OWN:1} now contradicts the proposed square, completing both tests.
\end{proof}

\subsection{The inverse normal and distinct critical marks on a high cylinder}\label{sec:PASSIVE:2}

We compare the normal classes before choosing a spatial orientation, so that the residual order at a critical prime remains visible. Let \(T(P)\) be a nonzero rational active tangent vector at a contact and \(n(P)\) its planar right-angle rotation. Let \(y\) be the coefficient of the active tangential momentum in passive scale. Then over the common cut with \(y,\eta\) free before passive extension, the two normal squares are
\begin{equation}
d_N=\frac{U_N-y^2 T^2}{n^2},\qquad
           d_{N'}=\frac{U_{N'}-y^2 T^2}{n^2}.
\tag{\thesection.P1}\label{eq:PASSIVE:P1}
\end{equation}
At either component of \(U_{N'}-y^2 T^2=0\) the other residual square is \((N-N')\eta/n^2\). Its order at the Laurent place just described is one, since \(T^2,n^2\) are nonzero at a generic position and the equation in \(y\) has two simple roots at \(\eta=0\) over algebraic position coefficients. Each component thus has a place with this order. Both normal classes have simple private divisors, neither is a square norm from the other extension, and the critical prime on the marking is fixed by its normal switch. The same argument interchanges levels. This is a ratio computation. Fixing an orientation in three-space first could lose the obstruction.

Here is a direct distinct-root test specific to a cylinder. On the active unit line let
\[
c_P^2=(n(P)\cdot w)^2/n(P)^2 .
\]
These squared angle functions at different heights of a high cylinder are pairwise different. Otherwise double transitivity of the height group makes them all equal. On any chord sufficiently close to a generic tangency the values at the two endpoints would then agree. On a unit-speed directrix \(X(s)\), write signed curvature as \(k(s)\). For the short chord with difference \(D=X(s+\epsilon)-X(s)\) and unit normal \(n\),
\[
\fitformula{.98}{
\begin{aligned}
 n(s)\cdot D&=k\epsilon^2/2+k'\epsilon^3/6+O(\epsilon^4),\\
 n(s+\epsilon)\cdot D&=-k\epsilon^2/2-k'\epsilon^3/3+O(\epsilon^4).
 \end{aligned}
}
\]
The second follows by Taylor expansion backwards at the second endpoint. Equality of squares forces \(k k'=0\). A regular analytic plane arc of constant curvature lies on a circle or line, incompatible with irreducible degree at least three.

The forward critical on the \(N\)-marking is represented up to a common normalization by
\begin{equation}
((N'-N)\eta+U_N c_P^2)/n(P)^2 .
\tag{\thesection.P2}\label{eq:PASSIVE:P2}
\end{equation}
At fixed generic ordered active data the numerator has a simple zero at
\(\eta=c_P^2/(N'-N+N c_P^2)\).
This varies with the incident angle and is therefore not any constant branch place of the passive radicals. All the other heights give nonzero values there, since this fractional linear function is injective for \(N'\ne N\). This proves independence of the different critical classes on the full splitting field with passive coefficients, and in particular nonsquareness of the cubic norm. The argument uses a finite layer for each purported square. It neither chooses an order of infinitely many radicals nor assumes regularity at an original physical critical angle.

\subsection{The own sign and the residual comparison}\label{sec:PASSIVE:3}

For an ordinary rational class \(a(P)\) on one high sheet, any transfer to a class on \(K B\) after passive extension descends to \(K\). Indeed on a finite Galois passive layer \(L/K\), its image class \([f]\) from \(L\) is fixed by the angular automorphisms because \(L\to L(P)\) is injective on square classes, by the full symmetric group. Thus for \(w^2=a/f\) the ratios \(\sigma w/w\) belong to \(L\), and a weighted trace gives \(u\in K(P)\) with \(u/w\in L^*\). Consequently \(u^2/a\in L\cap K(P)=K\). This excludes an own reflected sign by the ordinary single-mirror result of \S\ref{sec:HIGH:1}.

The own quartic obstruction there also persists. Otherwise its rational pair expression would be a character of the passive layer on the ordinary ordered-pair field, by disjointness from the splitting field. Relabel the roots on the \textbf{ordinary} splitting field. On summing three pair identities on a triangle each marked term occurs twice, and the discriminant is square.

Thus that character is already trivial on the splitting field. Disjointness shows it was trivial on the line. This contradicts the original ordered-pair obstruction. For the ordered-pair descent itself the coalescing height gives the same simple fold as before. The passive choices are generically étale there and the exchanged roots do not change them. In particular even order of a reflected line class at that fold is preserved.

The ordinary cubic reflected-sign norm must also survive the active orientation. We recall the flex calculation of \S\ref{sec:OWN:3} to check this point. A real irreducible cubic has a real smooth flex. For a smooth complex cubic the flex divisor consists of nine distinct points by the multiplication-by-three map on the elliptic curve, hence one is real. For a singular cubic the two complex normal forms can be taken as \(X^3+Y^3=XYZ\) (node) and \(Y^2 Z=X^3\) (cusp). Their smooth flex sets have odd cardinalities three and one respectively, by the Hessian or parametrization, so again a real one exists.

Use the ordinary contact coordinates and weights of \S\ref{sec:OWN:1}, with \(t^3-at-b=0\) for the three leading roots. The germ of the line discriminant has weight six with leading polynomial \(4a^3-27b^2\) times a constant square. For a flex with affine tangent line the reflected slope at the contact is \(a'=6t^2-a\) at the given weight. This follows from the derivative \(-1\) of the pencil involution at the tangent, also at a flex point at infinity if the tangent is affine.

The resulting cubic sign, after squares, has leading factor \(21t^2-4a\). If the tangent itself is at infinity take the coordinates \(s=Y/X,\ z_0=Z/X,\ z_0=s^3+O(s^4)\) of \S\ref{sec:OWN:1}. The affine incident normal is \((\epsilon^3 b,\epsilon^2 a)\), and the tangent normal at \(s=\epsilon t+O(\epsilon^2)\) begins \((-2\epsilon^3 t^3,3\epsilon^2 t^2)\). Reflection of the normal \(l\) in the line \(n\cdot X=1\) gives \((l-2\rho n)/(1-2\rho)\) with \(\rho=l\cdot n/n^2\). This gives \(a'=3a t^2/(2a-3t^2)\). In both cases we can now compute the sign and its norm from
\[
\fitformula{.98}{
4(a')^3-27(t^3-a't)^2=(3t^2-a')^2(4a'-3t^2),\quad
    N(Ut^2+Va)=U^3 b^2+V(U+V)^2a^3.
}
\]
The second identity is the determinant of multiplication. The cubic norms have leading square classes represented respectively by
\[
9261 b^2-1156a^3,\qquad
            (27b^2+50a^3)(2a^3-27b^2).
\]
They have simple private factors. The weights are obtained by substituting two independent slope and intercept variables, so a true square would give a Laurent square. The flex at an affine tangent has nonisotropic real tangent and the orientation root is unramified with constant leading term up to scale. At the line at infinity the squared length of the incident normal begins \(\epsilon^4 a^2\). Neither orientation choice alters the nonsquare leading class. The calculation is on the active oriented plane with independent passive coefficients. Hence the obstruction survives on the field in \S\ref{sec:PASSIVE:1}.
\clearpage
\section{Finite offset branches under plane laws}\label{sec:BRANCHES}
The astroid in Remark~\ref{rem:astroid} explains why (M) for high walls concerns the full finite branch set. A nonpassive change can preserve a generic tangent while failing to match the pencils through the singularities. We prove (M) using the pole bounds of \S\ref{sec:ANGLES:1}, together with a Puiseux trace at full Gauss rank and the conjugate offsets at central nonround cylinders.
\begin{proposition}[Finite branch matching]\label{prop:matching}
Under the hypotheses of (M) in \S\ref{sec:INTERLEAVED:2}, a common quadratic factor determines the effective label in its passive frame and cannot be a branch of a high height. For two high heights the full finite branch set of the common nonabelian quotient determines the active equation in that frame.
\end{proposition}
\begin{proof}
We first identify the finite ramification data forced by the comparison.
\subsection{Which sets must agree}\label{sec:BRANCHES:1}

Take a generic direction, over an angular extension, with the two affine offsets free. The relevant finite branches of a height polynomial of degree \(e\) are the codimension-one ramification loci of the generic projection along the direction. Its leading coefficient is nonzero and independent of offset. Away from multiple intersections all roots are regular. A multiple intersection is an ordinary tangency or lies in a singular stratum.

The only singular strata contributing divisors here are curves. It suffices to \emph{allow} the incidences with those curves, as some have no inertia. The generic ordinary tangent is simple with transposition inertia, by \S\ref{sec:DEGREES:1}. It survives in every nonabelian quotient of \(S_e\), including \(S_4/V_4\). All the tests are at generic points of components, so intersections of such loci can be omitted.

At an ordinary tangent take the contact point \(P\) with normal \(n\) perpendicular to \(p\). Its line-space conormal is the functional \(n\cdot\delta P\) evaluated at that point of the line. At a singular-curve incidence the corresponding \(n\) annihilates both the direction and the tangent of the curve. Call such conormals point conormals. Their finite point is unique on an ordinary direction chart.

Indeed moving a mark by \(t p\) adds \(t n\cdot\delta p\), and the latter functional for \(t=1\) is nonzero. At a generic tangency an identified ordinary line-space conormal therefore determines the contact, even when the individual offset component was taken on a finite angular cover. The incidence projects dominantly to the position data before this cover by finiteness over generic directions.

There is a useful geometric distinction in the offset plane.

\begin{itemize}
\item With two-dimensional projective normal image, write the homogeneous dual support as \(h=H(n)\) on any algebraic branch. Its derivative is the marked point, \(P=\nabla H\). The normals satisfying \(n\cdot p=0\) vary on each generic tangent component, so no component in offsets is a straight line. Indeed over a fixed normal a general position is finite, and a generic pencil in the normal plane sees only the finite-fiber open set apart from finitely many parameters. A positive-dimensional exceptional fiber over a \emph{single} normal cannot occur on a generic pencil, since there are at most finitely many such normals in the generically finite surface map.
\item With a normal curve \(C\), the position over its generic parameter lies in the intersection of the tangent plane and its derivative. This is a straight ruling. Its projection is a straight offset line for each choice of \(n\in C\cap p^\perp\). An irreducible singular curve projecting to a line for a generic direction must itself be a line, by projecting its affine span. Its normal choices then lie in a fixed projective line. The same is true for cylindrical tangencies and their altered circular versions.
\item A gap map at a generic oriented momentum \(p\) has invertible affine offset part. The offset hyperplane \(n\cdot P=h\) goes to the hyperplane with coefficients \(dq_p(n), h-dA_p(n)\), by \S\ref{sec:ANGLES:1}. In the aligned generic-null chart the linear part tends to the identity. Consequently the projective normal curves on the two sides of a matched hyperplane must coincide in aligned coordinates.

For this conclusion the limiting normals must sweep a dense subset of the input curve. They do, since the fixed equation \(n\cdot v=0\) at a generic projective null \(v\) cannot have even one constant projective solution as \(v\) varies. For a nonlinear real normal curve the generic pencil at \(v\) is transverse by projective duality, since only the absolute conic is dual to the absolute conic. The latter has no real point.
\end{itemize}

This separates the cases below. A full-span normal curve has degree at least two. It can match only another such curve. An altered circular branch is treated with the cylinders. In particular it cannot match an ordinary tangent with full Gauss rank.

\subsection{The first variation of a point conormal}\label{sec:BRANCHES:2}

Use the scaled momentum maps \(V\mapsto Q\) with scaled action \(G\) of \S\ref{sec:ANGLES}. Let \(u_i\) be two local shell coordinates lifted regularly from the punctured null cone. Subscripts are derivatives. For a tangent vector \(m\) in these coordinates with \(V_m=n\), keep its coefficients fixed when taking a second derivative at that point. If the image conormal is a point conormal, choose its finite mark \(X\). Then
\begin{equation}
P\cdot V_i=X\cdot Q_i+G_i,\qquad
     P\cdot V_{mi}=X\cdot Q_{mi}+G_{mi}.
\tag{\thesection.B1}\label{eq:BRANCHES:B1}
\end{equation}
The first equalities are the offset law. Differentiate the equality for \(m\) and use equality of point conormals, normalized by the offset differentials, to obtain the second ones. No restriction on angular variations is taken in this differentiation.

Suppose the first aligned difference of the pair from the identity is \(\tau^j(W,-K)\) of homogeneous degree \(-k,\ k=2j-1\). We use this calculation for a full-span input with nonisotropic generic normal. At generic \(v^2=0\) on its tangent pencil, \(n\) is nonradial. Equation \eqref{eq:BRANCHES:B1} gives \(X=P+O(\tau^j)\) first modulo \(Q\), then in all coordinates by \(Q\cdot Q_{mi}=-Q_m\cdot Q_i\) and nonradiality. In the second equation choose the remaining direction radial at order zero, using two independent linear coordinates on the null cone and a regular lift. Then \(V_{mi}\) has zero constant term by homogeneity. The coefficient at \(j\), by Euler differentiation of the degree \(-k\) discrepancy, gives
\begin{equation}
P\cdot dW_v(n)=dK_v(n).
\tag{\thesection.B2}\label{eq:BRANCHES:B2}
\end{equation}
This conclusion also follows by differentiating the pulled-back dual support if both branches are ordinary tangents of the same surface. The derivation from \eqref{eq:BRANCHES:B1} covers an attempted match to a singular incidence. For any actual generic position with nonisotropic normal the two null choices in its tangent plane are conjugate over real data. A chosen component can be lifted to a generic such flag by finiteness of the plane choices, and the aligned coefficients are real rational functions. Thus an identity at one choice holds at both on varying the real position. All position identities below may be read over those generic real data and complexified.

In null coordinates use a parametrization \(v(a)\) satisfying \(v(a)\cdot v(b)=(a-b)^2\), for instance \((1,a,a^2)\) with the complex bilinear pairing \(X_1Y_3+X_3Y_1-2X_2Y_2\). Up to scale a generic normal is
\[
n=v(a)+s v'(a)=v(b)-s v'(b),\qquad s=(b-a)/2 .
\]
Writing \(Y\) for a discrepancy and \(Y(a)=Y(v(a))\) for its restriction, we find that its differential in \eqref{eq:BRANCHES:B2} equals \(-kY(a)+sY'(a)\). A different projective chart for the null conic uses the corresponding quadratic lift.

\subsection{Full Gauss rank}\label{sec:BRANCHES:3}

Assume the input has full Gauss rank. We show that \eqref{eq:BRANCHES:B2} forces the aligned gap to be the identity including its action. If \(W=0\), variation of \(n\in v^\perp\) forces \(K=0\) by homogeneity. Otherwise use \(h(a,b)=H(n(a,b))\), homogeneous of degree one before the substitution. We repeatedly use the following regularity observation.

When the two equations in the two orderings, together with Euler's equation, solve for the derivatives as \(dh=\alpha h+\beta\) with regular coefficients at a general divisor, an algebraic solution is regular and has integer exponents in a uniformizer there, over algebraic residue coefficients. A negative leading power or a first nonintegral power would have a nonzero derivative of smaller order than the corresponding part on the right. Ordinary uniqueness then applies to initial data there.

\subsubsection{A first-order momentum difference}\label{sec:BRANCHES:3.1}

At \(k=1\), write \(W=\sum d_i\nu_i/(\nu_i\cdot v)\) with nonparallel real axes and \(d_i\ne0\). The action coefficient \(K\) has the analogous scalar expression, possibly with more or fewer axes. Consider a zero \(v_0=v(a_0)\) of \(\nu\cdot v\) for a selected axis. If \(v_0\cdot dW_{v(b)}(n(a_0,b))\) vanishes identically, \(v_0\cdot W(b)\) vanishes.

Indeed a nonzero solution of \(-kY+(a_0-b)Y'/2=0\) has a pole of order \(2k\), while the bound is \(k\). The disjoint poles of the other axes then leave just the one axis \(\nu\). Comparing \eqref{eq:BRANCHES:B2} in both orders excludes a pole of \(K\) on any other axis, by taking \(a\) there with \(b\) generic and dividing by the differential of \(1/(\nu\cdot v)\). This would force \(P\cdot\nu\) constant, impossible.

Otherwise the differential vector at \(b\) is transverse to \(X=v_0\cdot n=0\) along its generic point. The vector at \(a\), multiplied by \((\nu\cdot v(a))^2\), is there a nonzero multiple of \(\nu\), tangent to this plane and independent of the radial \(n\). Thus the solved system is regular there. Choose linear coordinates \(X,Y=\nu\cdot n,Z\) with \(Z\) perpendicular to \(\nu\). On isolating the polar summand in the first equation, its coefficient is proportional to \(\nu\cdot n\), a unit generically. The other terms are regular before multiplication by \((\nu\cdot v(a))^2\). Since \(X\) has a simple zero at \(a=a_0\) for generic \(b\), this gives
\[
H_Y=c_0+O(X^2)
\]
with \(c_0\) constant. Homogeneity implies \(H|_{X=0}=c_0Y+c_1 Z\), and \(H_X|_{X=0}\) is constant too, being independent of \(Y\) and of degree zero. Thus the gradient is a fixed \(P_0\) there. At \(b\) the same scalar pole bound now makes \(P_0\cdot W-K\) identically zero. The linear functional \(P_0\cdot n\) solves both equations with the same initial data. Uniqueness contradicts full Gauss rank.

\subsubsection{Higher differences}\label{sec:BRANCHES:3.2}

Now \(v\cdot W=0\), so write \(W=A v+B v'\) with rational functions of \(a\). In the coordinates \(a,s\), \eqref{eq:BRANCHES:B2} is
\begin{equation}
\fitformula{.83}{
B h_a+(-kA+sA')h+
    (-(k+1)B+s((k+1)A+B')-s^2A')h_s=-kK+sK'.
}\tag{\thesection.B3}\label{eq:BRANCHES:B3}
\end{equation}
This follows from \(P\cdot v=h-s h_s,\ P\cdot v'=h_s,\ s P\cdot v''=h_a-h_s\).
If \(B\ne0\), the two equations in \(a,b\) have derivative rows \(B(1,-2k-1)\) and \(B(-2k-1,1)\) on the generic diagonal. They give a regular system there. The exchanged solution has the same diagonal data, so \(h(a,s)=h(a+2s,-s)\). Put \(h_0=h(a,0)\). Then \(h_s(a,0)=h_0'\) and \(K=A h_0+B h_0'\). Substitution in \eqref{eq:BRANCHES:B3} and uniqueness along this noncharacteristic initial curve give \(h=h_0+s h_0'\). Symmetry at order three forces \(h_0'''=0\), precisely a linear functional on \(n\).

If \(B=0\), \(A\ne0\), take the normalized field trace of the algebraic \(h\) to the rational field in \(a,b\). The trace solves both equations since differentiation commutes with it. The first equation has particular solution \(h_0+s h_0'\) with \(h_0=K/A\). A homogeneous difference \(g\) satisfies
\begin{equation}
g^{k+1}=D(a)s^k((k+1)A-sA') .
\tag{\thesection.B4}\label{eq:BRANCHES:B4}
\end{equation}
This follows by logarithmic differentiation. No nonzero rational difference is possible by the order at \(s=0\). Thus the rational solution must be that particular solution, and likewise for the swapped equation. The same symmetry forces linearity. If \(h\) differs from the trace, apply \eqref{eq:BRANCHES:B4} to that homogeneous difference in both orders. With \(J=-A'/((k+1)A)\) we obtain
\[
F(a)(1+sJ(a))=G(b)(1-sJ(b)).
\]
The two sides are affine in the opposite variable. Hence \(FJ\) and \(F-aFJ/2\) are affine in \(a\) by taking two derivatives there, and \(F\) is polynomial of degree at most two. The same reasoning applies to \(G\). Setting \(a=b\) and differentiating gives \(F=G,\ F'=FJ\), whence \(A F^{k+1}\) is a nonzero constant. A nonzero homogeneous quadratic section has a zero, possibly at infinity where the lift is \(\widetilde v=a^{-2}v\) and \(\widetilde A=a^{2k+2}A\). This gives a pole of \(W\) of order at least \(k+1\), impossible.

This proves the stated rigidity. The unique point in the conormal now identifies the two ordinary labels, and excludes an incidence with a singular curve in place of the second label.

\subsection{A nonlinear projective curve of normals}\label{sec:BRANCHES:4}

The following argument actually needs only the angular match
\[
n\in C,\quad n\perp p,\qquad [dq_p(n)]\in C'
\]
on one generic incidence component, where \(C,C'\) are real irreducible nonlinear projective curves of normals of real patches. They coincide after alignment by \S\ref{sec:BRANCHES:1}. Take the first discrepancy \(W\) of the \textbf{momentum alone}. The projected vector \(dW_v(n)\) is tangent to \(C\) at \(n\). This follows by comparing the two curve equations with a common varying \(n\) before taking the first difference. Both orders of the null pair apply as in \S\ref{sec:BRANCHES:2}.

Let \(j_0=\deg C\ge2\). The ordered lift on \(\mathbb P^1\times\mathbb P^1\) is a divisor of bidegree \((j_0,j_0)\), with one component or two exchanged by the swap, and \(j_0\) distinct points over general \(a\) by the transversality in \S\ref{sec:BRANCHES:1}. The real normal locus is dense. If there are two components they are exchanged also by the real structure since the two nulls of the perpendicular of a real normal are conjugate. Use coordinates as before and
\[
\fitformula{.98}{
W=A v+B v'+D(0,0,1),\qquad D=v\cdot W,\qquad (k-1)D=0,\quad x=(b-a)^{-1}.
}
\]
The coefficients of the projected vector in \(a,x\), by expansion along \(n,n_a,n_x\), are
\[
U=B-kDx,\qquad V=2(k+1)Bx^2-2kDx^3-((k+1)A+B')x+A'/2 .
\]
With \(T=v(b)\cdot W(a)\) and \(F=x^2T=A-2Bx+Dx^2\), one has \(F_x=-2U,\ V=F_a/2-(k+1)xF\), at fixed \(x\). Tangency gives on the normalization
\begin{equation}
\fitformula{.83}{
dF=2(k+1)xF\,da,\qquad
       I=F(a,b)F(b,a)(b-a)^{2k+2}=\text{constant}.
}\tag{\thesection.B5}\label{eq:BRANCHES:B5}
\end{equation}
Indeed the vector has slope \(db/da\) on the curve, or both components vanish and the differential formula holds directly. Use the swapped formula for the product. The constant is the same on both ordered components by symmetry. It is unchanged by quadratic changes of lift associated to a fractional linear chart, since \(I=T(a,b)T(b,a)(b-a)^{2k-2}\) and \(v(a)\cdot v(b)=(a-b)^2\). If \(I=0\), both factors vanish identically by conjugation on real normals. When \(D=0\) this is impossible since \(F=A-2Bx\) cannot vanish at \(j_0\) distinct values for general \(a\) unless \(W=0\).

\subsubsection{Higher orders}\label{sec:BRANCHES:4.1}

For \(k>1\), \(D=0\) and \(I\ne0\). Take a place of the ordered curve on the diagonal, which exists by its bidegree. In a finite chart with \(a=b=0\) there, write \(e,f,l\) for the positive orders of \(a,b,b-a\). The improved momentum pole bound in \S\ref{sec:ANGLES:1} gives orders at least \(-(k-1)e-l\) and \(-(k-1)f-l\) for \(F(a,b),F(b,a)\). If \(e=f\), then \(l\ge e\), and \(I\) has positive order. If \(e>f\), then \(l=f\) and \(da/(b-a)\) is regular there. The first equation in \eqref{eq:BRANCHES:B5} makes \(F(a,b)\) a unit, and the other bound again gives positive order of \(I\). Exchange for \(e<f\). This excludes every such discrepancy.

\subsubsection{First-order poles}\label{sec:BRANCHES:4.2}

Let \(k=1\). Write \(\ell_i(a)=\nu_i\cdot v(a)\) for the distinct real axes of the momentum residues \(d_i\ne0\). Then
\begin{equation}
\fitformula{.83}{
D=\sum_i d_i,\quad T=\sum_i d_i\frac{\ell_i(b)}{\ell_i(a)},
       \qquad d\log T=2\,\frac{da+db}{b-a}\quad (I\ne0).
}\tag{\thesection.B6}\label{eq:BRANCHES:B6}
\end{equation}
With a single axis put its poles at \(0,\infty\). The logarithmic identity for \(T=d_i b/a\) gives \(a+b=0\) or \(ab=\text{constant}\). Each describes a line in the normal plane, impossible. With two axes and \(I\ne0\), expand \(T(a,b)T(b,a)\). The ratio of the two summands is constant on each component since its sum with its inverse is constant. Thus \eqref{eq:BRANCHES:B6} reduces to the same one-axis calculation.

For each axis choose its poles as \(0,\infty\). Over \(a=0\) one must have \(b=0,\infty\), since otherwise \(T\) has a pole while the right side of \eqref{eq:BRANCHES:B6} is regular, or \(T=0\) is violated. At \((0,\infty)\) use a different chart finite at both entries. If \(I\ne0\) both factors are units by \eqref{eq:BRANCHES:B6}, and if \(I=0\) both vanish. The two orders of approach must be equal or one term has an unmatched pole.

The symmetric square map is étale at the pair, which represents \([\nu_i]\). Its intersection multiplicity with the line \(n\cdot v(0)=0\) there is exactly the multiplicity of \(C\) at \([\nu_i]\), since on each normalized branch the order of the first parameter already equals the minimum order of both. This multiplicity is less than \(j_0\), since a plane curve of degree \(j_0\) with a point of multiplicity \(j_0\) is a union of lines. Thus there is a diagonal place above each pole.

At a diagonal place over zero the orders of \(a,b\) are again equal. If \(\operatorname{ord} a>\operatorname{ord} b\), the term \(d_i b/a\) has a pole while the residue on the right of \eqref{eq:BRANCHES:B6} is twice the positive order of \(b\). This argument also excludes \(T=0\), and interchanging the two variables rules out the reverse inequality. We may therefore compare their leading coefficients by setting \(u=b/a\). For \(I\ne0\) both factors have finite limits, hence are units. The right side of \eqref{eq:BRANCHES:B6} forces \(u(0)=-1\), including exclusion of \(u(0)=1\) where it would have a higher pole. Thus \(I=(D-2d_i)^2\) for each axis. For \(I=0\), \(D\ne0\), and the two zero limits
\[
D-d_i+d_i u(0)=D-d_i+d_i/u(0)=0
\]
give \(u(0)=-1,\ d_i=D/2\) for every axis. This leaves just two equal weights.

Suppose \(I\ne0\) and there are at least three axes. Put \(H(a,u)=T(a,au)\). This is regular near \((0,-1)\) with \(H(0,u)=D-d_i+d_i u\), and
\[
a((u-1)H_u-2H)u'=2(1+u)H-a(u-1)H_a .
\]
If two Puiseux solutions first differ at order \(\gamma>0\), subtraction of the first varying coefficient gives \(-(D-d_i)\gamma=D-2d_i\). At least two axes admit no positive \(\gamma\). If \(D=0\) none do. Otherwise the ratios \(d_i/D\) take at most two complementary real values by the constant square of the residue. A positive \(\gamma\) needs a ratio strictly between \(1/2\) and \(1\). Its complement is positive too, so at most one ratio is that large since their total is one.

At two distinct axes the diagonal branch is therefore unique and unramified in \(a\), including its Puiseux conjugates in the comparison. By the intersection count just made, the multiplicity of \(C\) at each of these two distinct axes equals \(j_0-1\). The line joining them gives \(2(j_0-1)\le j_0\), thus \(j_0=2\). The ordered diagonal intersection number would be four, whereas the axes give at least six distinct points. This is impossible.

\subsubsection{Two equal weights and a vanishing invariant}\label{sec:BRANCHES:4.3}

For the two remaining axes we can express the constraint in terms of their scalar product. With \(c=\nu_1\cdot\nu_2\), the identity \(T=0\) becomes
\[
n^t M n=0,\qquad M=(\nu_1\nu_2^t+\nu_2\nu_1^t)/2-c\,I_3 .
\]
Indeed the formula follows by writing the projection onto \(n^\perp\) as the matrix
\((v(a)v(b)^t+v(b)v(a)^t)/(v(a)\cdot v(b))\).
For \(c=0\) this gives lines. Otherwise \(M\) has three distinct nonzero real eigenvalues \((1-c)/2,(-1-c)/2,-c\), so \(C\) is this conic. To decide whether this conic can occur we need the actual match at finite directions. Equation \eqref{eq:BRANCHES:B5} alone does not suffice.

The two normal points in \(p^\perp\) have discriminant \(p^t M^{-1}p\) up to squares and constants. They remain conjugate over the entire angular field, even on oriented directions. Indeed its leading scaled value on null \(v\) has four simple zeros. A multiple intersection with the null conic would require a null eigenvector, impossible for these eigenvalues. \S\ref{sec:ANGLES:1} shows that a square would have square leading value. Thus the angular map takes both points to the corresponding output points, as does any conjugate sheet over the oriented input.

Follow the inverse of one sheet by another. This is a plane sequence with equal levels preserving the normal conic. Its limiting orthogonal map preserves the conic by \S\ref{sec:BRANCHES:1}. After alignment, \(D=0\), so \S\S\ref{sec:BRANCHES:4.1}--\ref{sec:BRANCHES:4.2} already force the entire momentum to be unchanged. It follows that conjugates of \(q\) differ by fixed orthogonal maps preserving \(M\) itself, by its nonzero trace.

In a real eigenbasis \(q_i^2\) is consequently rational on the affine input sphere and integral there by \eqref{eq:ANGLES:A1}, hence polynomial. The aligned bound \(q_i^2-p_i^2=O(1)\) at generic null infinity makes this difference constant. To see this, reduce the degree by the shell equation whenever the leading part vanishes on the null cone. Then the first momentum poles can occur only along eigenaxes. But \(M\nu_1=(\nu_2-c\nu_1)/2\) is nonzero and perpendicular to \(\nu_1\), a contradiction.

This proves angular rigidity for a full-span normal curve. With \(q=p\), fix a generic normal and vary \(p\) in its perpendicular circle. The supporting offsets on either dual curve over that normal have only finitely many values. Their difference \(dG(n)\) is therefore constant in this variation, and zero by the aligned null limit. The corresponding tangent planes agree, identifying the dual curves and hence the surfaces by biduality. If a first nonzero action discrepancy remained, \(-kK(a)+(b-a)K'(a)/2=0\) would hold at all \(j_0\ge2\) choices of \(b\) over general \(a\). This forces \(K=0\). Thus the aligned action vanishes as well.

\subsection{Cylinders}\label{sec:BRANCHES:5}

Identify the common active plane by \S\ref{sec:BRANCHES:1}. Let \(p=(\rho u,z)\), \(u=(\cos\theta,\sin\theta)\), and \(u_\theta=Ju\), with \(\rho^2=N-z^2\). A finite tangent branch has equation \(P\cdot Ju=H(\theta)\), with its algebraic intercept over the oriented direction. For the shifted circular pair replace this by
\[
H=O\cdot Ju\ \pm R\sqrt{1+\Delta/\rho^2}.
\]
Here \(\Delta\) is the shift of active squared speed. A singular line incidence has the corresponding pencil \(O\cdot Ju\). The normal \(q_\theta\) of the transported offset lies in the active plane, so \(q_Z=S(z)\) is algebraic over the passive coordinate alone. Express the output as
\begin{equation}
\fitformula{.83}{
q=(\rho' u(\phi),S(z)),\quad S^2=z^2+\delta,\qquad
              (\rho')^2=\rho^2+\eta,\quad \delta+\eta=N'-N.
}\tag{\thesection.B7}\label{eq:BRANCHES:B7}
\end{equation}
To see the assertion for \(S\), go to an active angular end \(\exp(\mathrm i\theta)=0,\infty\) keeping generic oriented \(z\) fixed. At each step unfold the leading real reflection if necessary. Every nonpassive real axis has a nonzero leading pairing there. Its momentum increment is \(O(1/\rho_{\mathrm{big}})\), where \(\rho_{\mathrm{big}}\) is the large active component. The passive subword has bounded components and limiting passive square \(z^2+\delta\) by addition of its jumps.

The resulting leading orthogonal map preserves the active plane, since \(q_Z\) is bounded and the real and imaginary parts of the leading null span the plane. This proves \eqref{eq:BRANCHES:B7} on the given sheet. It also gives, putting \(w=\exp(\mathrm i\theta), w'=\exp(\mathrm i\phi)\), equal absolute orders of the two variables at the angular ends. Their leading active coefficients differ by one of finitely many constant isometries. There are no other zeros or poles, by the integrality of the finite laws in both directions.

On the angular sheet the hyperplane intercept formula is
\begin{equation}
\rho H(\theta)=\rho' \widehat H(\phi)\phi_\theta
                                       + A_\theta .
\tag{\thesection.B8}\label{eq:BRANCHES:B8}
\end{equation}
As \(\rho\to\infty\), \(z/\rho\to\pm\mathrm i\) at a fixed generic angle, choose \(\rho'\) with ratio tending to one. In aligned coordinates \eqref{eq:BRANCHES:B8} identifies the limiting ordinary dual curves and hence the directrices. The shifted pair has the ordinary limiting circle. In particular a finite singular pencil cannot be mistaken for an ordinary tangent, since the pencil gives a line in the dual plane. Two different ordinary degrees cannot match. This reasoning also handles the singular incidence in \S\ref{sec:BRANCHES:1} if only one finite branch of the high surface was selected.

\subsubsection{A conic requires only one matched branch}\label{sec:BRANCHES:5.1}

For a round cylinder, shifted or ordinary, first center the now identified limiting circles at zero. If the common directrix is parabolic instead, put it in focus coordinates \(Y^2=4cX\). At fixed generic \(z\), the differential \(\rho H\,d\theta\) in \eqref{eq:BRANCHES:B8} is a nonzero constant multiple of
\[
\fitformula{.98}{
d\log w\quad\text{or}\quad
            d\log\big((w-1)/(w+1)\big)
}
\]
respectively. For the latter use the tangent intercept proportional to \(1/\sin\theta\). Changes of origins add only differentials of algebraic functions. On the normalization of the joint angular curve these forms and their output counterparts have only simple poles. Their difference is exact by \eqref{eq:BRANCHES:B8}, hence zero, since a derivative of a rational function with a pole has order at least two there.

The ratio of the two logarithmic derivatives is therefore a constant in the angular parameter. Its absolute divisor multiplier is one, since the degrees of \(w,w'\) agree by their ends, and fractional linear changes preserve degree. For the first pair \(w'=K w^{\pm1}\). For the second pair the two fractional linear expressions of the angles are proportional up to inversion. Their end values are each \(1\) or \(-1\), so their proportionality is \(1\) or \(-1\), and again \(w'=K w^{\pm1}\).

At the two angular ends the leading scalings \(\rho' K/\rho\) and \(\rho'/(\rho K)\) are each chosen from a finite set of constants by \eqref{eq:BRANCHES:B7} and its proof, after interchanging ends if necessary. Hence \(\eta=0\), \(K\) constant. The generic-null alignment gives \(q_E=p_E\), where \(E\) denotes the active plane. Returning to \eqref{eq:BRANCHES:B8}, equality of the centered forms gives equality of the shifts in the circular case. The remaining derivative \(A_\theta\) is zero. One obtains precisely a passive law.

For a nonround central conic a shorter two-branch argument is available. Its offsets relative to the center have difference
\[
G(\theta)=2\sqrt{A\sin^2\theta+B\cos^2\theta},
                       \quad AB(A-B)\ne0.
\]
They remain conjugate after adjoining the full angular field and the orientation. The binary splitting character in \S\ref{sec:CIRCLE:1} has four simple zeros in its leading value on the projective null conic. Thus a matched branch forces a match also of the other, with the same gap law. Subtracting \eqref{eq:BRANCHES:B8} gives \eqref{eq:BRANCHES:B9} below. At a nonisotropic angular value \(G\) has order zero or \(1/2\), never one. On the oriented \(w\)-line it is not rational, by its four simple zeros. The two tests following \eqref{eq:BRANCHES:B9} thus force \(q_E=p_E\). Then \eqref{eq:BRANCHES:B8} gives \(A_\theta=0\). This proof needs no period argument on an elliptic curve.

\subsubsection{The whole branch set for higher degree}\label{sec:BRANCHES:5.2}

Assume degree \(e\ge3\). On the normalization of the active projective curve all finite branch values of generic projection are ordinary tangent intercepts or pencils from nonimmersed finite branches. Infinity stays over infinity for generic projection. At \(e\ge5\) a common nonabelian quotient detects all nontrivial inertia, since the only such quotient of \(S_e\) is itself. For \(e=3,4\) the only additional quotient to check is \(S_4/V_4\).

A finite singularity has total multiplicity at most \(e-1\) and hence at most one nonimmersed branch for \(e\le4\). Its inertia is a transposition or a three-cycle, detected in the quotient. Ordinary tangencies are simple. Thus in this case the common quotient gives equality of the \textbf{complete finite lists} over a shared direction sheet. The entries have distinct limits for generic active angle in the aligned null comparison. Consequently, for every difference \(G\ne0\) of two entries, the corresponding algebraic branches in a neighborhood of this limit satisfy
\begin{equation}
\rho G(\theta)=\rho'G(\phi)\phi_\theta .
\tag{\thesection.B9}\label{eq:BRANCHES:B9}
\end{equation}
Each pencil here means one entry even if the point has several branches.

We give the two width facts needed below.

\begin{enumerate}
\item There are at least two entries, and at least three if both isotropic points at infinity lie on the curve. Indeed the normalization has finite total ramification \(2g-2+e+b\) by Riemann--Hurwitz, where \(g\) is its genus and \(b\) the number of distinct poles of the position. There is a simple ordinary tangent. Each single pencil accounts for at most \(e-2\) since its total position multiplicity is at most \(e-1\). Use \(b\ge1\) and \(b\ge2\), respectively.
\item At any prescribed nonisotropic direction the minimum order of the nonzero differences in the direction variable cannot be one. To see this, choose affine coordinates for which projection is \(Y-\xi X\) at \(\xi=0\), ignoring a common angular unit. If every difference has positive order, all entries have the same limit, finite or infinite. Every finite branch value of \(Y\) is a limit by the critical equation or a fixed pencil.

Every pole of \(X\) lost by \(Y\) also contributes a limit, since for a pole of order \(p\) and \(Y-Y_*\) of order \(l>0\), \(dY/dX\) has order \(p+l\) with intercept tending to \(Y_*\). If the common limit is infinite there are thus no finite branch values of \(Y\) or lost poles. Then \(Y\) has degree one by Riemann--Hurwitz and \(X\) is a polynomial of degree \(e\) in \(Y\). Its \(e-1\) divergent tangent intercepts have distinct leading coefficients of order \(-1/(e-1)\), impossible.

For a common finite limit translate it to zero. A map branched only over zero and infinity has the form \(Y=t^m\) on a rational normalization, by the same formula forcing a single point over each, including \(m=1\). The only poles of \(X\) can be at zero and infinity. At infinity the order is at most \(m\), or a tangent intercept would diverge. If \(X\) has a pole of order \(p\) at zero, the approaching slope and intercept have orders \(p+m,m\).

The conjugate leading coefficients of the latter are not all equal since \(p+m\) does not divide \(m\). Thus a difference has order less than one. Otherwise subtract a multiple of \(Y\) and a constant from \(X\) to leave a polynomial starting at degree \(k_0\) between \(1\) and \(m-1\), since the curve is not a line. This shear and translation preserve orders of differences at the specified direction. All approaching slopes have order \(m-k_0\) at zero with intercepts of order \(m\). The only other possible entry is the zero pencil. There are no additional critical points with slope tending to zero since \(dY\) vanishes only at zero in the finite \(t\)-line. All differences have order greater than one.
\end{enumerate}

Now expand \(\phi-\theta=\rho^{-2}h+\cdots\) at aligned null infinity. No first-order axis with both passive and active components has nonzero net squared jump, since its passive component in \(W\) would have a private pole on the active unit circle at fixed limiting \(z/\rho\), contradicting \eqref{eq:BRANCHES:B7}. The poles are distinct by the two disjoint real-axis null points in \S\ref{sec:ANGLES:1}. Thus \(h\) is a sum of terms \(d_i\,\nu_i\cdot Ju/(\nu_i\cdot u)\) from active axes. Each nonzero term has a private simple pole at a nonisotropic direction. Equation \eqref{eq:BRANCHES:B9} gives
\[
(hG)'+(\eta/2)G=0 .
\]
At such a pole the logarithmic derivative of \(hG\) is regular, forcing order one for every difference, impossible. This proves \(h=0,\ \eta=0\).

If an active discrepancy now first occurs with relative power \(\rho^{-k-1}\), \(k>1\), it is \(h(\theta)Ju\) in scaled momentum with rational nonzero \(h\) on the oriented angular circle. Then \((hG)'=0\) for every difference. This already excludes the central nonround conic of \S\ref{sec:BRANCHES:5.1}. In higher degree the mean of the entries is rational in the oriented angular variable, by the symmetry of the list, so every entry is rational there. There are at most two tangent entries, since the ordinary tangent cover is transitive over the projective direction by irreducibility of the dual curve, and the oriented circle has degree two over it.

At least one nonzero difference has growth at most linear at \textbf{both} angular ends. If the curve avoids the two isotropic points at infinity, an intercept for a regular projective lift cannot have a pole at either corresponding direction. In fact a divergent tangent intercept requires a position tending to infinity in that direction, by differentiating its leading polar position. The unit angular normalization costs at most a simple pole. Two pencils also give the asserted bound.

Otherwise reality gives both isotropic points on the curve, and the count leaves only the case of two tangent entries and one pencil. The two tangents are conjugate over the projective direction. Their differences from the pencil, written in the same regular projective lift, have constant ratio by \((hG)'=0\). The interchange makes this ratio \(-1\), since \(+1\) would give identical entries. By biduality the directrix is centrally symmetric about the pencil point. Yet the pencil contributes at least \(e-2\) by the ramification count, so the point has multiplicity \(e-1\). A general line through it has just one other simple point, impossible for that symmetry.

For such a difference use the regular null lift \(w(u,\zeta)\), \(w=\exp(\mathrm i\theta)\to0,\ \zeta=\pm\mathrm i\). A component of \(Ju\) has a simple pole, and \(hG\) is nonzero constant in angle. By homogeneity the first discrepancy in the lift, \(w^{-k}hJu\), has a component of pole order at least \(k\). But every active correction in \eqref{eq:ANGLES:A2} uses at least one nonpassive linear denominator, a unit on this arc. Passive pairings have simple zeros.

The total denominator degree bound in \S\ref{sec:ANGLES:1} gives order at most \(k-1\). To see that the lift preserves this saving, take \(w(u,\sqrt{-1+N\tau/w^2})\) only for the leading comparison and use a regular shell lift for the actual coefficient, for example keeping the large active null component and the passive component fixed and solving for the other active component.

Terms from earlier orders evaluated on that lift have initial degree at most \(2j'-1\) for \(j'<j\) and gain at most \(j-j'\) additional poles. The leading coefficient is independent of this change since the preceding active discrepancies vanish. This contradiction proves \(q_E=p_E\). The remaining intercept translation in \eqref{eq:BRANCHES:B8} preserves a finite set, hence is zero. This gives the required passive law.

\end{proof}

\begin{remark}[The astroid and its singular pencils]\label{rem:astroid}
The use of the whole list cannot be replaced here by preserving one generic tangent of a higher-degree directrix. For instance the two perpendicular squared jumps \(c,-c\) through zero keep the active speed, change the two squared components by \(c,-c\), and have zero action. A tangent of the astroid \(P=(-2\cos^3\theta,2\sin^3\theta)\) has \(H=2\sin\theta\cos\theta\). Its form \(H\,d\theta=d(\sin^2\theta)\) is preserved at constant active speed through this nonpassive change. The singular pencils fail to match.
\end{remark}

\subsection{From a branch match to a transfer test}\label{sec:BRANCHES:6}

This establishes (M), including the shared \(S_3\) alternative and shifted radii. The comparison is for actual common offset branches in an angular chart. It does not by itself prove that preserving a square class after a reflection forces an identification of its branches through a plane gap. That is the distinct transfer issue (T).
\subsection{Affine conics, metric polarization and passive limits}\label{sec:MATCH}
\begin{corollary}[A single full affine match]\label{cor:affine}
Suppose the full affine quadrics \(A,B\) have invertible homogeneous \(4\)-by-\(4\) matrices. On a sheet of a gap, at generic direction, assume their tangent offset conics are identified by the affine offset map. After unfolding the limiting affine isometry, the two labels agree and the aligned momentum and action laws are the identity and zero. In particular the levels agree. A sphere here is the effective sphere of its given squared optical radius at the comparison level.
\end{corollary}
\begin{proof}
These are full Gauss rank labels, so Proposition~\ref{prop:matching} applies on the matching sheet, also for the relative law of two conjugates. The active space is full. Hence the only passive law is the identity with zero action.
\end{proof}

\subsubsection{Dual coordinates}\label{sec:MATCH:1}
A tangent offset conic is nonsingular over geometric generic directions. In dual coordinates \((n,b)\) for \(n\cdot X=b\), its equation is the restriction to \(n\perp p\) of the inverse homogeneous form of the surface. Indeed these are the tangent planes containing a line of the prescribed direction, or one can use the inverse of the Schur complement after eliminating the velocity coordinate. The two dual restrictions are proportional under
\[
(n,b)\mapsto(dq\,n,b-dG(n)) ,
\]
where \(G\) is the action in \eqref{eq:ANGLES:A1}, summed over the gap. In the scaled chart the same formula uses the differential of \(Q=q/p_*\) and of the scaled action at fixed scale. It has identity limit at generic null by \eqref{eq:ANGLES:A2}.

The \(b^2\) term distinguishes a central type from a parabolic type, so the two types agree. For the central case normalize this term to \(-1\). The proportionality is one. For the parabolic case the cross rows \(e_A\cdot n,e_B\cdot n\) are nonzero. At generic null \(v\) their restrictions to \(v^\perp\) are proportional. Thus \(v\cdot(e_A\times e_B)=0\) on the whole conic, so the rows are proportional in space.

Normalize them to agree. The limiting proportionality is now one in both cases. The limiting difference of the two constant dual quadratics vanishes on infinitely many hyperplanes \(n\perp v\). It vanishes identically. This reasoning uses the dual polynomial identities before taking limits and does not require nonsingularity of a limiting primal offset conic.
\subsubsection{Polarization on the null cone}\label{sec:MATCH:2}
For a central form \(n^tDn-b^2\) equality of cross terms gives \(dG=0\). Aligned decay forces \(G=0\), leaving
\[
(dq\,n)^tD(dq\,n)=n^tD n,\qquad n\perp p.
\]
If the first momentum difference is \(\tau^j W\), \(k=2j-1\), its linearization on the punctured null cone gives \(n\cdot D\,dW_v(n)=0\) on \(v^\perp\). For later use put \(Y=DW\). The following argument does not require \(D\) invertible until its last step. Evaluate on \(v\) and use homogeneity to get \(v\cdot Y=0\). Differentiate this identity on the null cone and polarize the linearization with \(v\). This gives
\[
n\cdot Y+v\cdot dY(n)=0,\qquad -k n\cdot Y+v\cdot dY(n)=0 .
\]
Hence \(Y=fv\), and then \(0=n\cdot dY(n)=f n^2\) forces \(Y=0\). Thus the conclusion \(DW=0\) remains available even for singular \(D\).
\subsubsection{The two active ends}\label{sec:MATCH:3}
Only the end expansion below is needed on a passive slice. It requires no matching of quadrics. Write \(p=(x,z)\), \(q=(y,Z)\) and assume that \(Z\) is algebraic over the axial field. This hypothesis holds, for instance, when the parabolic dual restrictions match. Indeed, for the dual form
\[
n_\perp^tD n_\perp+2b\,n_z
\]
with invertible transverse \(D\), comparison of the cross rows gives \(dZ=\rho\,dz\) for the proportionality factor \(\rho\), so differentiation along the other independent variable gives this algebraicity.
We give the needed aligned expansion at transverse infinity. In \(x_\pm=x_1\pm\mathrm i x_2\) put
\[
z=1/u,\qquad x_+=1/(u b_0),\qquad x_-=(Nu^2-1)b_0/u .
\]
The scaled vector \(u b_0p\) has components \((1,(Nu^2-1)b_0^2,b_0)\) in this basis. The factors of two in the ordinary Euclidean components are fixed by this definition. Expand the scaled law at \(u=0\) for generic \(b_0\). Nonaxial steps have unit leading pairings also at \(b_0=0\) because their transverse real normals are nonzero. Their scaled increments are divisible by \(u^2 b_0^2\) in the joint power series. An axial step has pairing \(b_0\) times a unit and increment divisible by \(u^2 b_0\). These conclusions iterate by the binomial expansion with constant term 1. The same series at \(b_0=0\) over the \(u\) coefficient field gives the active-infinity limit on this sheet. Thus in physical coordinates
\[
y=x+O(1/x_+),\qquad
     Z\longrightarrow\sqrt{z^2+\kappa},
\]
for the sum \(\kappa\) of axial squared jumps, with the positive leading choice at \(z=\infty\). Since \(Z\) is algebraic over the constant field in the transverse parameter, it equals this limit.

For the rest of this calculation suppose that the parabolic dual restrictions match with proportionality factor \(\rho\). The cross row now gives \(\rho=z/Z\). Put \(t=x_+\), \(Y=y_+\). For the tangent \(n\) obtained by varying \(t\) at fixed \(z\), both \(n_z\) and \(dZ(n)\) vanish. The terms involving the action therefore drop out of the dual identity, leaving
\begin{equation}
dy^t D\,dy=\rho\,dx^tD\,dx .
\tag{\thesection.M1}\label{eq:MATCH:M1}
\end{equation}
For nonscalar \(D\) the leading coefficients at infinity are equal and nonzero before multiplication by \(\rho\), since \(D\) is real symmetric. Thus \(\rho=1,\ Z=z\). For scalar \(D\) compare the logarithmic metrics \(-(N-z^2)(dx_+/x_+)^2\) and \(-(N'-Z^2)(dy_+/y_+)^2\). The leading terms give
\[
\frac zZ=\frac{N'-Z^2}{N-z^2}.
\]
Using \(Z^2=z^2+\kappa\) forces \(\kappa=0\), since squaring the equation otherwise gives a simple zero on one side at \(z^2=-\kappa\) and even order on the other. Then \(Z=z,\ N'=N\), and \eqref{eq:MATCH:M1} gives \(dY/Y=\pm dt/t\) at fixed \(z\). The limit \(Y/t\to1\) selects the plus sign and gives \(Y=t\).
For later comparisons we record the differential identity for the nonscalar metric. Its form is
\[
\big(A+B (N-z^2)t^{-2}+C (N-z^2)^2t^{-4}\big)\,dt^2 ,
       \qquad AC\ne0,
\]
with the same coefficients on the output and \(N'\) in place of \(N\). Normalize \(r=t/\sqrt{N-z^2}\), \(s=Y/\sqrt{N'-z^2}\) over algebraic coefficients. On choosing a sign \eqref{eq:MATCH:M1} says
\[
\fitformula{.98}{
f(s)\partial_r s=c(z) f(r),\quad
    f(r)=\sqrt{A+B/r^2+C/r^4},\quad c(z)^2=(N-z^2)/(N'-z^2).
}
\]
The derivations \(\partial_r,\partial_z\) on the independent variables commute also on the finite separable fields used here. Differentiation at fixed \(r\) gives
\begin{equation}
\partial_r(f(s)\partial_z s)=c'(z) f(r).
\tag{\thesection.M2}\label{eq:MATCH:M2}
\end{equation}
If \(c'\ne0\), normalized trace gives a rational primitive of \(w\,dr/r^2\) on \(w^2=A r^4+B r^2+C\) over the algebraic closure of the \(z\) field. The quartic has simple roots since \(AC\ne0\) and \(B^2-4AC\ne0\), the latter by the invertible transverse form. The odd part of a primitive is \(wR(r)\). It can have only simple poles at zero and infinity and no others. In particular \(R\) has no poles at a finite quartic root, since the pole would have order at least two before multiplication by \(w\). The bounds at zero and infinity give \(R=c_0/r\). But
\[
d(w/r)=\frac{A r^4-C}{w r^2}\,dr
\]
is not proportional to \(w\,dr/r^2\), by comparison of leading and constant coefficients. Hence \(c'=0\), so \(N=N'\).
This trace test requires algebraicity. Local analytic reparametrizations alone can change the scale of a nonsingular metric.
\clearpage
\section{Polynomial integrals and transfer through a reflection}\label{sec:DUAL}
Once the finite branches have been identified, we must decide when they can persist under reflection. We give the local argument for Glutsyuk's classification in the form needed here. One root sum detects the exponent at each branch, but this exponent alone need not distinguish a smooth branch from a ramified one. A second root sum separates the two.
\subsection{A dual curve and its tangent pencils}\label{sec:DUAL:1}
\begin{proposition}[Reflection on a real open arc]\label{prop:integral}
Suppose a smooth real open arc of the mirror lies on an irreducible complex projective plane curve \(C\) of degree at least three. For the unit sphere use the projectivization of the position. In the plane a polynomial in position and unit velocity constant along oriented lines and invariant under ordinary reflection on the arc is constant. On the sphere a polynomial in the unit great-circle momentum, invariant under ordinary reflection on the arc, is constant. Complex coefficients are allowed.
\end{proposition}
\begin{proof}

For the plane replace position \(X\) by \((X\cdot Ju)Ju\) at velocity \(u\), with \(J\) a quarter turn. This gives a polynomial on oriented lines with coordinates \(Y=(Ju,-X\cdot Ju)\) and \(Q(Y)=Y_1^2+Y_2^2=1\). For the sphere use \(Y=X\times u\) and \(Q(Y)=Y\cdot Y=1\). In both cases the unoriented geodesics are projective lines, with \(Y\) their dual coordinates. Separate velocity parity, square a nonconstant odd part if needed and homogenize the even polynomial by powers of \(Q\). A nonconstant integral yields a nonconstant rational function \(\Psi/Q^k\), with \(\Psi\) homogeneous of degree \(2k\). A nonzero odd part has nonconstant square since the real unit shell is connected.

Let \(\Gamma=C^*\) be the curve of tangent lines. For a generic contact \(P\), the pencil through \(P\) is the tangent line of \(\Gamma\) at its mark \(l\), the tangent line of \(C\) at \(P\). Indeed \(l(P)=l'(P)=0\) by differentiation of incidence along \(C\), where the prime differentiates the line alone. This also gives biduality at general points. In particular \(\Gamma\) is nonlinear, has a real arc off \(Q=0\), and cannot be a conic since a smooth conic has conic dual.

On this pencil reflection fixes the line \(l\) and the line normal to the arc, corresponding respectively to \(l\) and its \(Q\)-orthogonal direction in the pencil. The restricted \(Q\) is nondegenerate at real ordinary marks. Thus projectively, writing \(Q(\ ,\ )\) for the polar inner product,
\[
R_lY=2l Q(l,Y)/Q(l)-Y.
\]
One can also check this by identifying the pencil with velocities at \(P\) by the linear maps above. The rational integral is invariant under this action, from the real reflection identity on an open set of directions. At \(l\) its derivative in the pencil vanishes because the involution acts by \(-1\) on the tangent there. Hence it is constant along \(\Gamma\). Subtract the corresponding multiple of \(Q^k\) from \(\Psi\). The result \(F\) is nonzero homogeneous of even degree \(M=2k\), vanishes on \(\Gamma\) and satisfies
\[
\fitformula{.98}{
F(R_lY)=F(Y)\qquad(Y\text{ on the tangent pencil at }l).
}
\]
The identity continues algebraically to generic complex marks by irreducibility. This step uses preservation of \(Q\) on the lifts. It is important that the identity includes every other factor of \(F\) as well.

\subsection{The finite roots at a branch}\label{sec:DUAL:2}

To read reflection invariance from the roots on a moving tangent, we choose a parameter in which reflection acts by an affine involution. At any branch of \(\Gamma\) take affine coordinates centered at its point with tangent \(y=0\). We choose the \(x\)-projection generically among those transverse to this branch, avoiding vertical components of \(F\) through the point. After scaling we have a Puiseux expansion
\[
y=f(x)=x^r+\cdots,\qquad r=p/q>1,\quad (p,q)=1.
\]
The branch multiplicity \(s\) can be a multiple of \(q\). In the homogeneous lift \(l(t)=(t,f(t),1)\), with \(Q\) written in the same basis, the translation term of the involution is determined by the logarithmic derivative
\[
\tau(t)=t\,\frac{d}{dt}\log Q(l(t)),\qquad \tau=\operatorname{ord}_t Q(l(t)).
\]
The logarithmic derivative is a Puiseux series tending to \(\tau\). Indeed, if we parametrize the moving tangent by \(L_t(u)=u l(t)+t l'(t)\), the contact is at \(u=\infty\) and reflection takes the form
\begin{equation}
R_{l(t)}L_t(u)=-L_t(-u-\tau(t)).
\tag{\thesection.U1}\label{eq:DUAL:U1}
\end{equation}
Consequently \(F(L_t(u))\) is invariant under \(u\mapsto-u-\tau(t)\). Dividing by the least power of \(t\) and passing to the limit preserves this symmetry, with \(\tau\) in place of \(\tau(t)\).

The lowest part of \(F(X,Y,1)\) in weights \(1,r\) has the form
\[
c X^A Y^B\prod_{\lambda\in\Lambda}(X^p-\lambda Y^q)^{m_\lambda},
 \quad c\ne0,\quad \Lambda\subset\mathbb C^*,\quad 1\in\Lambda.
\]
Indeed the differences of exponent pairs are multiples of \((p,-q)\), and the lowest part must vanish at \((1,1)\). Let \(h=|\Lambda|\). Substituting the two affine coordinates of \(L_t(u)\), namely \(t(1+1/u),f(t)+t f'(t)/u\), we obtain the limiting polynomial
\begin{equation}
\fitformula{.83}{
c u^{M-A-B-p\sum m_\lambda}(u+1)^A(u+r)^B
 \prod_{\lambda\in\Lambda}P_\lambda(u)^{m_\lambda},
 \qquad P_\lambda(u)=(u+1)^p-\lambda u^{p-q}(u+r)^q.
}\tag{\thesection.U2}\label{eq:DUAL:U2}
\end{equation}
The power of \(u\) in front is nonnegative by the ordinary degree bound on the term with highest \(X\)-power. No \(P_\lambda\) is identically zero. In particular no higher weight enters the limit.

The \(P_\lambda\) have pairwise disjoint finite root sets excluding \(0,-1,-r\). Each root is simple, since
\[
u(u+1)(u+r)\left(\frac p{u+1}-\frac{p-q}u-\frac q{u+r}\right)=-(p-q)r .
\]
For \(\lambda\ne1\) there are \(p\) roots with sum \(-p\). For \(\lambda=1\) the two highest coefficients cancel, the next is \(p(r-1)/2\), and the sum over the \(p-2\) roots is
\[
-p+\tfrac23(r+1).
\]
These follow from the binomial coefficients of orders one through three, with empty sum for \(p=2\).

Let \(\alpha,\beta,\gamma\) indicate occurrence of \(-1,-r,0\), respectively. Count each \textbf{distinct} finite root once, regardless of its multiplicity. There are \(N=hp-2+\alpha+\beta+\gamma\). By \eqref{eq:DUAL:U1} their sum is \(-\tau N/2\), even if \(N=0\). Summing \eqref{eq:DUAL:U2} gives
\begin{equation}
(1-\tau/2)N=\tfrac23(r-2)-(r-1)\beta+\gamma .
\tag{\thesection.U3}\label{eq:DUAL:U3}
\end{equation}

\begin{itemize}
\item Off the absolute \(Q=0\) we have \(\tau=0\), so the identity reduces to \(hp+\alpha+r\beta=2(r+1)/3\). The inequalities \(p\ge2\) and \(p\ge r\) now give \(p=r=2\).
\item At a smooth point transverse to the absolute, \(\tau=1\) and \(\alpha=\gamma\) by \eqref{eq:DUAL:U1}. Thus \(3hp+2+(6r-3)\beta=4r\). This forces \(h=q=1,\ \beta=0,\ p=2\).
\item If \(\tau=2\), \eqref{eq:DUAL:U3} gives \(2(r-2)-3(r-1)\beta+3\gamma=0\), which for the four choices of indicators and \(r>1\) requires \(r=2\).
\item If \(\tau=r\), then \(\beta=\gamma\). For \(r\ne2\) this would give \(N/2+2/3=\beta\), impossible for integral \(N,\beta\).
\item If \(\tau=r+1\), then \(\alpha=\beta\), giving \(3hp(p-q)=(2-3\gamma)(p+q)\). It follows that \(\gamma=0\) and \(3h(p-q)<4\), so \(h=p-q=1\) and substitution gives \(p=2\).
\end{itemize}

These exhaust the possibilities when \(r\ne2\). At a smooth tangency to a nonsingular conic the order is \(\min(2,r)\) unless \(r=2\). At a smooth tangency to a component line it is \(r\). At the vertex of a pair of lines it is \(2\) or \(1+r\), by adding the two line orders. Therefore \textbf{every branch has \(r=2\)}.

\subsection{Roots escaping to the mark}\label{sec:DUAL:3}

Suppose \(s>1\). In a primitive normalization parameter \(x=z^s\), at least one conjugate expansion \(f_j\) differs from \(f\). Their difference has order \(a>2\) in \(x\), since the leading term \(x^2\) agrees. To detect this difference we examine the roots of \(F(L_t(u))\) that escape to infinity, taking the full multiset of those of order \(1-a/2<0\) in \(t\). It is preserved by \eqref{eq:DUAL:U1} since \(\tau(t)\) is bounded.

Although the tangent parameter diverges, the corresponding points in the affine plane all approach the given point. We factor \(F\) locally over the Puiseux series of \(X\) as a unit times factors \(Y-f_j(X)\), including all components through the point with their multiplicities. We use every sheet, fixing the determination of \((1+\Delta/t)^{1/b}\) near 1 for each denominator \(b\). To give the escaping roots a finite nonzero leading term in the new variable, set
\[
T=t^{a/2-1},\quad u=1/(Td),\qquad X=t+\Delta,\quad \Delta=t^{a/2}d,
\]
where \(d\) has nonzero finite limit. The equation of a factor becomes
\[
f(t+\Delta)-f(t)-f'(t)\Delta+(f_j-f)(t+\Delta)=0.
\]
The first three terms have order exactly \(a\) with leading coefficient \(d(0)^2\). Thus only differences of order exactly \(a\) can contribute, including sheets of other components if present. With \(b_j(t)=(f_j-f)(t)/t^a\) and \(C(t)=f''(t)/2\to1\), division by \(t^a\) gives
\begin{equation}
C(t)d^2+b_j(t)+T\,a b_j(0)d+o(T)=0.
\tag{\thesection.U4}\label{eq:DUAL:U4}
\end{equation}
For the Taylor remainder each monomial of \(f\) of exponent \(2+\sigma>2\) contributes \(O(t^\sigma T)\) from order three onwards, and the leading quadratic contributes zero there. The linear term of the difference gives the displayed term of order \(T\). Using \(C(t)\) and \(b_j(t)\) without truncating them retains every intervening fractional power.

There are exactly two simple solutions at this scale per contributing sheet, by simple-root lifting after clearing fractional powers. They have expansions
\[
d_\pm=\pm\sqrt{-b_j(t)/C(t)}-\tfrac12 a b_j(0)T+o(T).
\]
Their corresponding \(u\)-values have sum
\[
\frac{d_++d_-}{T d_+d_-}\longrightarrow -a .
\]
The multiset is nonempty by the chosen conjugate and consists of these pairs with their factor multiplicities. Its exact mean is \(-\tau(t)/2\) and its limiting mean is \(-a/2\). Thus
\begin{equation}
s>1\quad\Longrightarrow\quad \tau=a>2.
\tag{\thesection.U5}\label{eq:DUAL:U5}
\end{equation}
No simplicity of the point of the original curve, of \(F\), or of the limiting polynomial \eqref{eq:DUAL:U2} was assumed.

\subsection{Total ramification}\label{sec:DUAL:4}

Let \(d=\deg\Gamma\), let \(\nu\) normalize it and write \(g_0\) for the genus of the normalization. The determinant of three coordinate sections of \(\nu^*\mathcal O(1)\) and their first and second derivatives is a nonzero section of \((\nu^*\mathcal O(1))^3 K^3\). Indeed a basis change multiplies it by a constant, while a new trivialization and a new parameter act triangularly on the rows, giving the two cubic factors. In coordinates \(1,z^s,z^{2s}+\cdots\) at each branch the determinant has leading term \(2s^3 z^{3s-3}\). Taking degrees gives
\[
\sum(s-1)=d+2g_0-2.
\]
Each of the \(R\) branches with \(s>1\) contributes at least \(2s+1\) to intersection with \(Q\), since the integer order on the normalization is \(s\tau\). By \eqref{eq:DUAL:U5} and Bézout,
\[
2d\ge 2\sum(s-1)+3R,\qquad 4g_0+3R\le4 .
\]
If \(d>2\), the sum is positive. Hence \(g_0=0,\ R=1\), and the unique ramified branch has \(s=d-1\). Its tangent line alone has order \(2s>d\), impossible for an irreducible nonlinear curve of degree \(d\). This forces \(d=2\), the desired contradiction.
\end{proof}

\subsection{Scope}\label{sec:DUAL:5}
This argument uses the elementary complex plane curve facts of local Puiseux factorization, normalization, Bézout and \(\deg K=2g_0-2\). The polynomial-integrability conclusion in this application is a special case of the polynomial billiard theorem of Glutsyuk~\cite[Theorem~1.25]{Glutsyuk}. No classification of nonalgebraic mirrors is needed for this step. The reduction from a smooth three-dimensional return to the algebraic problem is separate.
\subsection{The three-dimensional reflection test}\label{sec:ORDINARY}
We first derive the polynomial integral at a single high incidence, allowing directional discrepancies. This does not use the periodic-set conclusion.
\subsection{From a high incidence to a polynomial integral}\label{sec:ORDINARY:1}

Take an irreducible real surface \(M\) of degree at least three, with irreducible complexification and a real smooth patch. Suppose reduced real polynomial line sections \(F,G\) have their odd pencil divisors exchanged by reflection at a generic mark \(P\) of \(M\). A section is polynomial in the representative \(P\) and velocity \(u\), homogeneous in \(u\) and constant along the line. Take the product of the distinct prime equations of each specified support. The pencil hypothesis is exactly that obtained from a square-class comparison, including the projection of a union of passive lifts as specified in \S\ref{sec:PHASE:1}. In particular no equality of polynomial degrees is presumed.

At generic \(P\) the divisors in its direction pencil are reduced except that the acting tangent complex \(T_M\) supplies the fixed tangent line twice. Indeed the incidence is étale away from tangency, with simple ramification over the general tangent. Lines contained in \(M\) have codimension at least two in this pencil, since the nonzero second form on the tangent plane restricts them to finitely many directions. No divisorial family over general positions can contract on line space.

These facts and separability also show that distinct primes have disjoint residual factors on the generic pencil. Therefore both the union and the common part of the two supports have invariant full pencil divisors. The tangent line removed in forming odd divisors is fixed. The corresponding reduced polynomial products are reflection integrals with scalar one by evaluation at a general tangent direction, using the leading normal term of even order if it vanishes.

We prove that an integral cannot contain \(T_M\). Once this is known, remove the common factors. For the remaining coprime products the pencil identity has equal degrees and reads
\begin{equation}
F(P,u)=c(P)G(P,R_Pu).
\tag{\thesection.O1}\label{eq:ORDINARY:O1}
\end{equation}
We also show that \(F,G\) are separately invariant. For most actors it suffices to prove \(c\) constant. Indeed \(F-cG\) would be anti-invariant, giving odd order on the tangent line of a general pencil unless zero there as a polynomial. Every line section has even order there by the simple fold, and the pencils sweep a dense set of lines. This proves the claim, with both disjoint products necessarily constant.

\subsubsection{A flex on a rank-two patch}\label{sec:ORDINARY:1.1}

At a general point graph \(z=f(x_1,x_2)\), a simple asymptotic direction satisfies \(f''(v,v)=0\) with \(f''v\ne0\). Suppose \(f'''(v,v,v)\ne0\) on a general such family. A nonzero polynomial line integral \(I\) cannot vanish on its ordinary cubic contact flags.

To see this take the direction along \(x_1\) with the tangent plane horizontal at the point, normal coordinate scaled so the cubic coefficient is one. Lines have \(x_2=b'+a'x_1,\ z=b+a x_1\). Holding \(a',b'\) fixed, the slice function has a unique nearby simple inflection at \(t_*\), with tangent slope and intercept \(a_*,b_*\). Use deviations \(A=a-a_*,\ B=b-b_*+t_* A\) of weights 2 and 3.

This filtration is independent of the adapted chart at the flags. The differential of \(B\) there is evaluation of normal displacement at the mark up to scalar, since the hit parameter drops out. Thus a new \(B\) differs from a unit times the old \(B\) only in the square of the flag ideal. A new \(A\) is a unit times the old one modulo \(B\) and that square. The least nonzero weight is consequently defined on a generic patch of the flags.

If \(I\) vanished there, let \(P_0\) be its nonzero leading weighted homogeneous polynomial, of positive weight. Reflect a line at parameter \(\epsilon t\) in the fixed slice with slope \(\epsilon^2 A\) and intercept \(\epsilon^3(t^3-At)+O(\epsilon^4)\). The normal incidence discrepancy is \(\epsilon^2(A-3t^2)+O(\epsilon^3)\), transverse slopes change by \(O(\epsilon^3)\), transverse intercepts by \(O(\epsilon^4)\), and the normalizing direction factor tends to one. The transverse drift does not affect the leading deviations since \(db_*=0,\ t_*=0\) at the original flag and lower weights vanish along the family. Hence
\[
P_0(A,t^3-At)=P_0(6t^2-A,t^3-(6t^2-A)t).
\]
The derivative along \((1,-t)\) vanishes at \((3t^2,-2t^3)\). This is tangent to the cusp, so \(P_0\) vanishes on it by positive weight. Divide out \((4A^3-27B^2)^r\) maximally, \(r>0\), leaving a polynomial of weight \(w\ge0\). On the pencil \(A=3t^2+x,\ B=-2t^3-tx\) the factor is \(x^2(9t^2+4x)\). The remaining factor has logarithmic derivative \(w/(6t^2)\) at \(x=0\), by differentiation on the cusp. Evenness after division by \(x^{2r}\) would give \(4r/9+w/6=0\), a contradiction.

If both distinct asymptotic directions of a rank-two graph fail this test by higher contact, \(f'''\) vanishes on each and is divisible by the binary quadratic \(B=f''\). Write
\[
f_{ijk}=p_i B_{jk}+p_j B_{ik}+p_k B_{ij},\qquad
    A_{ij}=\partial_i p_j-p_i p_j .
\]
By interchanging fourth derivatives
\[
(A_{li}-A_{il})B_{jk}+A_{lj}B_{ik}-A_{ij}B_{lk}
                  +A_{lk}B_{ij}-A_{ik}B_{lj}=0 .
\]
At \(B=I\) by complex congruence, contraction in \(j,k\) gives symmetry and then \(A=bB\) by taking \(l\ne i\) and \(j=k=i\) or \(j=l,k=i\). Thus \(p\) is closed. Solve \(g_i=-p_i g\) locally with \(g\ne0\). Then \(g_{ij}=-bg B_{ij}\), and mixed third derivatives make \(bg\) constant by nonsingularity. Thus \(g=\ell+a f\) with \(\ell\) affine and \(a\) constant. All third derivatives of \(\ell f+a f^2/2\) vanish by the cubic equation, yielding a nontrivial quadratic equation on the graph. This contradicts the high degree.

The flex test thus excludes the own tangent in rank two and proves \eqref{eq:ORDINARY:O1}. On each ordinary asymptotic family \(F/G=c(P)\) at tangency has nonzero numerator and denominator by the same test applied to the product. Move \(P\) infinitesimally along the asymptotic line. The line is fixed to first order as a tangent line, since the second form vanishes in that direction. It follows that \(dc(v)=0\). This proves constancy unless just one family has higher contact.

\subsubsection{One ruled family}\label{sec:ORDINARY:1.2}

In the exceptional rank-two case both asymptotic families are real by conjugation. For the one with higher contact, the field of asymptotic lines is straight. Indeed, differentiating \(B(v,v)=0\) along its field \(v\) and using \(f'''(v,v,v)=0\) gives \(\partial_v v\in\langle v\rangle\) by rank two. The lines thus lift to straight rulings on \(M\).

Along a generic real ruling parametrized by \(t\), the variation of that ruling projected to its orthogonal two-plane is \(A(t)=a+t b\) with \(a,b\) independent. Otherwise the tangent plane would be constant along the ruling, contradicting rank two. The normal space to this one-parameter family in line space has dimension three, with coordinates the binary quadratic
\[
Z(t)=\det(A(t),x+t y)
\]
of an arbitrary infinitesimal transverse displacement \(x+t y\). Its kernel consists precisely of the motion \(A(t)\).

Take leading normal forms \(F_0,G_0\) at this generic line. A displacement through a fixed point \(t\) has form \((T-t)y\) at line parameter \(T\). Its second root \(s\) satisfies \(A(s)\parallel y\). Varying \(s,t\) and scale fills the normal space and so do the reflected displacements. Thus the two leading orders agree and \eqref{eq:ORDINARY:O1} holds for these forms with multiplier \(c(P(t))\). Constant nonzero leading forms are allowed. In the projective null slope coordinate of \(A(t)\) the second root changes by \(s\mapsto t^2/s\). This is just reflection of \(y\) in \(A(t)\) in the transverse real plane.

The zero set of \(F_0G_0\) on the ordered pair of roots is symmetric and invariant under this operation. In the torus its only components can have constant ratio \(s/t\). Indeed the generated shift \((s,t)\mapsto(t,t^2/s)\) has dense orbit in each fiber with nontorsion ratio. A component of varying ratio would force the entire surface. The divisor of \(F_0\) alone is symmetric in the two roots, so the multiplicities at reciprocal ratios agree.

Its boundary multiplicities at zero and infinity match by reality, since conjugation interchanges the null directions. Thus for fixed real generic \(t\) the homogeneous polynomial in \(y\) changes at most by a sign under reflection, by the involution. The same holds for \(G_0\). Now \(F_0/G_0\) depends only on \(t\), and by symmetry it is constant. The reflection sign is locally constant too. Hence \(c\) is constant along this ruling. The other asymptotic direction gives the other derivative as in \S\ref{sec:ORDINARY:1.1}.

\subsubsection{A nonplanar dual curve}\label{sec:ORDINARY:1.3}

In rank one the planes \(H_s:\ n_s\cdot P=h_s\) form a curve in the projective dual. Their contact lines \(D_s\) are the intersections with \(n_s'\cdot P=h_s'\), by differentiation and the dimension of the Gauss fibers. Assume the dual curve is nonplanar. Its generic tangent lines are skew. Otherwise all generic pairs intersect, forcing all the lines coplanar or concurrent. Indeed any line meeting two intersecting lines is in their plane or passes through the intersection. Concurrence gives a line by projecting from that point and differentiating.

Thus a generic line \(H_s\cap H_t\) has two distinct ordinary contacts, each the intersection with the respective ruling. At fixed \(s\) its intersection with \(D_s\) varies with \(t\), since the hyperplanes have no common point. These contacts are generically regular and the line is transverse to each ruling inside the corresponding tangent plane. Normals are nonorthogonal generically by choosing real parameters in one interval. This gives a two-dimensional family of bitangents.

No nonzero polynomial integral can vanish on the family. The local tangent discriminants \(x,y\) are transverse by their two distinct conormal marks. At the first reflection, on its ordinary double cover with remaining coordinates \(z\), the changes have the form
\[
\fitformula{.98}{
x'=x+O(x^{3/2}),\qquad y'=y+C(y,z)\sqrt x+O(x),\qquad
       z'=z+O(\sqrt x),\qquad C(0,z)\ne0 .
}
\]
The normal incidence is a parameter times a unit on the fold. Reflection reverses it, giving the first estimate. The first direction change through the marked point pairs nontrivially with the other conormal by distinctness and nonorthogonality. With weights \(2,1\) on \(x,y\), the lowest part of a vanishing integral would be invariant under a nonzero translation in \(y\) over the field with \(\sqrt x\). It must be a single positive power \(x^a\) times a unit. The reverse weights at the second mark require \(y^b\). The simultaneous inequalities \(2a<b,\ 2b<a\) are impossible. This excludes the own tangent and gives \(c(P)=c(Q)\) in \eqref{eq:ORDINARY:O1} at the two contacts.

To see that \(c\) is constant along the rulings, identify the planes \(H_s\) isometrically by integrating the infinitesimal motion
\[
(h_s'-n_s'\cdot P)n_s+(n_s\cdot P-h_s)n_s'
\]
with real unit normals. Its linear part is skew and it vanishes on \(D_s\). The infinitesimal change of a line in \(H_s\) is a normal direction change about its intersection with \(D_s\). The derivative of the integral \(FG\) is zero there by reflection invariance at the intersection. Thus in fixed plane coordinates the restriction of this product is a fixed nonzero polynomial, nonzero by the bitangent test. Each factor is fixed up to scalar, by finiteness of polynomial divisors and continuous variation.

It follows that \(c(P)=h_0(s)R(\ell)\) for every generic intrinsic line through the image of \(P\in D_s\), for one rational line function \(R\). These moving images of \(D_s\) sweep an open set, since the instantaneous identification velocity vanishes there and the rulings parametrize the patch regularly. Joining pairs of general points gives constancy of \(R\). Hence \(c\) is constant along each ruling and then everywhere by the bitangent equality.

\subsubsection{A planar dual curve}\label{sec:ORDINARY:1.4}

The common point of the planes is at infinity or finite, giving a cylinder or a cone, respectively. A dual line would make the contact ruling fixed and cannot occur. In these two cases the invariant \textbf{union} already suffices in \S\S\ref{sec:PHASE:2},~\ref{sec:PHASE:4.3}. For precision, the stronger separate-integral assertion follows as well.

At a cylinder, on an active shell \(u^2=1\) and fixed passive data, the invariant union is a polynomial in the possible coordinate \(T=X\cdot u+g(b,w)\) of \S\ref{sec:PHASE:2}, or a constant if no such coordinate exists. The only polynomial units on a generic fixed \(T\) fiber are constant multiples of Laurent monomials of \(w\), because the other coordinate \(b\) is free.

Without \(T\) both offset and longitudinal coordinates are free. The real factors of a nonzero constant product on this fiber are constant, since a nonconstant angular monomial cannot be real throughout the real unit circle. Thus the factors are separately preserved. An active tangent factor would make the product vanish for all generic \(T\), since moving the active position along any tangent realizes every \(T\).

At a cone, use the fixed positive Gram matrices in \S\ref{sec:PHASE:4.3}. The union is constant at each such matrix. The same angular monomial argument along rotations about arbitrary axes forces each real factor constant on the frame orbit. A tangent great circle realizes every such Gram matrix, so the active tangent factor is again excluded. These two uses of \S\ref{sec:DUAL} require only the preliminary invariant-union argument of \S\ref{sec:ORDINARY:1}, avoiding dependence on its separate-integral conclusion. We have proved the precise high-actor input used in \S\ref{sec:PHASE} and \S\ref{sec:WALLS}. In particular the own-tangent prohibition does not presuppose a point conormal for the other factors.

\subsection{Ordinary tangencies at an ordered affine actor}\label{sec:ORDINARY:2}

Suppose the aligned gap is identity, the actor is a full nonspherical affine quadric \(B\) and \(A\) is an ordinary real target distinct from it. Both projective surfaces have smooth real open pieces. The class under test can have other factors, including an angular discrepancy, and the hypothesis is preservation on the ordered field under a nonzero power. We need only that \(T_A\) occurs oddly. Its generic ordered lift is unramified because it is distinct from \(T_B\). Our claim is that single reflection in \(B\) preserves \(T_A\). We give the proof of the exceptional case too, since an angular discrepancy need not itself be invariant.

Write \((X,Y)=X^t B Y,\ K=G B,\ G=\operatorname{diag}(1,1,1,0)\), \(D(X)=(X,KX)\). To apply the criterion of \S\ref{sec:TRANSVERSE:1} we seek a double contact on the acting quadric along a line in the target tangent divisor. At a generic real \(Q\in A\) with \((Q,Q)\ne0\) let its projective tangent plane be \(N^{\perp_B}\). It suffices to find
\begin{equation}
P\in W=\{Q,N\}^{\perp_B},\quad
                     (P,P)=0,\quad D(P)\ne0 .
\tag{\thesection.O2}\label{eq:ORDINARY:O2}
\end{equation}
Indeed \(PQ\) then gives a double contact on \(B\) with nonisotropic normal, belongs to \(T_A\) by closure, and is not contained in \(B\).

Suppose \eqref{eq:ORDINARY:O2} fails generically. Normalize \(Q\) to constant \(B\)-square \(1\) or \(-1\) on a real patch. If \(N\) is \(B\)-null it is a candidate for \(P\), and failure would force \(D(N)=0\). Since \(D\) is positive semidefinite on real vectors of corank one, this would give a fixed tangent plane, impossible. Normalize \(N\) to constant nonzero \(B\)-square too. Now \(W\) is a nondegenerate binary space and
\[
D|_W=\lambda B|_W
\]
by vanishing on the two complex nulls. The scalar is nonzero, and \(B|_W\) is definite. In the normalized representatives \(W\) is the tangent space to the \(Q\)-patch and \(dN(v)=S v\in W\) with \(S\) self-adjoint for \(B\). For \(P\in W\) write \(KP=\lambda P+a(P)Q+c(P)N\). Differentiation on a moving \(P\) gives
\[
-2a(P)(P,v)-2c(P)(P,Sv)=d\lambda(v)(P,P).
\]
For each eigenvector \(v\), first take \(P\perp_B v\) and then general \(P\). Thus \(d\lambda=0\) and \(a+\mu c=0\) for both eigenvalues \(\mu\). If \(c\) is nonzero generically, \(dN=\mu\,dQ\) with constant \(\mu\) by mixed derivatives. If \(c\) vanishes identically, \(W\) lies in a fixed proper eigenspace of \(K\). Either way some fixed real linear form \(h\ne0\) is constant on the normalized \(Q\)-patch, with nonzero value since \(A\) is nonlinear. Consequently \(A\) is the quadric, in homogeneous forms,
\begin{equation}
A=B-\eta h^2,\qquad D=\lambda B+h j
\tag{\thesection.O3}\label{eq:ORDINARY:O3}
\end{equation}
for a real \(j\) and \(\eta\ne0\). Indeed \(W=\ker h\cap Q^{\perp_B}\) on this patch, and these varying hyperplanes sweep \(\ker h\). The form \(A\) is nonsingular. Otherwise the rank-one update forces \(h B^{-1}h^t=1/\eta\), so the quotient is \(B|_{\ker h}\), nondegenerate and proportional to the semidefinite restriction of \(D\). There would be no smooth real point.

When \(j\) is proportional to \(h\), write \(D=\lambda B+c_1 h^2\). For an ordered \(B\)-chord \(X,P\), \(L=(X,P)\ne0\), the determinant of \(A\) is \(-L^2+2\eta Lh(X)h(P)\). Substitution of \(K=\lambda I+c_1 B^{-1}h^t h\) in \eqref{eq:ADVANCES:A6} gives \(h(Y)=-h(X)\), \((P,Y)=-L\). Thus the prime is preserved.

When \(h,j\) are independent, their common kernel \(U_0\) is the two-dimensional \(\lambda\)-eigenspace of \(K\), definite for \(B\) by \eqref{eq:ORDINARY:O3} since a null of the real form \(D\) is killed by \(K\). Its orthogonal complement is \(K\)-stable. Take a real projective plane consisting of that complementary vector space and one line of \(U_0\). Both forms restrict nondegenerately since the omitted direction splits off orthogonally in both. The ordered advance preserves this plane by \eqref{eq:ADVANCES:A6}.

For clarity, in the full affine problem the allowed sections here reduce to two elementary types. In coordinates with the symmetry axis last spatial coordinate, the characteristic polynomial of \(K\) is that of its symmetric spatial block times the extra variable. Nonzero eigenvectors lie in the spatial plane at infinity. The repeated eigenvalue \(\lambda\) gives a two-dimensional Euclidean eigenspace there. After an orthogonal change and a translation remove linear terms in these two coordinates.

If the remaining spatial eigenvalue is nonzero, translate that axis to center as well. It is distinct from \(\lambda\), since the \(\lambda\)-eigenspace has dimension exactly two. A section thus gives a real central noncircular conic. If the remaining spatial eigenvalue is zero, nonsingularity gives a nonzero axial linear term, hence a parabola. The restricted \(A\) is outside the dual pencil of the restricted \(B\), since their inverses differ by a nonzero rank-one form, whereas \(G_{\mathrm{sec}}-t B_{\mathrm{sec}}^{-1}\) has rank at least two for every \(t\) in these sections. Indeed every eigenspace of the restricted \(K\) has dimension one, including the zero eigenspace of the parabola.

Take the generic ordered chord in the section tangent to the restricted \(A\). It has two distinct \(B\)-marks. Its irreducible ordered curves have bidegree \((2,2)\) or \((1,1)\) since the chord map is the symmetric quotient, the target is an irreducible conic, and no component is a ruling. Their pencil parameter is nonconstant.

For a central conic \eqref{eq:ADVANCES:A7} gives unbounded degrees in both directions and no constant contacts, starting with equal positive degrees. For the parabola use \(B=x^2-yt\), with the restricted contravariant metric \(\operatorname{diag}(1,1,0)\). Now \(D-B=t(y+t/4)\). Thus \(h\) is proportional to \(t\) or \(4y+t\). In the parameters \((p,p^2,1),(q,q^2,1)\) the equation is \((p-q)^2=\text{const}\) or
\[
(1+4p^2)(1+4q^2)=a(p-q)^2 .
\]
Subtracting \(4(p-q)^2\) gives \((1+4pq)^2\) on the left of the second equation. The ordered components are therefore \((1,1)\) and the pole calculation of \S\ref{sec:ADVANCES:4} gives the same unboundedness and no constant contacts.

For every finite range of steps the general mark on this section avoids the finitely many zeros of \(D\) there. All iterates are local isomorphisms at the generic points used, also on the ambient product. The section curve lies in some dominating prime over \(T_A\) because the chord is transverse to \(B\), so is on the finite étale chord chart. Thus that prime has a regular two-sided orbit and periodicity of the class forces a return by a nonzero power.

Every multiple would then take the section curve into the same tangency equation. The iterates on that curve are birational onto their images by reversal, contradicting the unbounded degrees and fixed bidegree of the equation. This proves the claim in all cases. In particular the argument did not require taking the angular discrepancy off the ordered cover first.

\subsection{Classification after an identity gap}\label{sec:ORDINARY:3}

It remains to identify the possibilities when the acting surface has full span and is neither a sphere nor a cone. Cylindrical output is already excluded by \S\S\ref{sec:TRANSVERSE:1}--\ref{sec:TRANSVERSE:3}. A high actor has the reduced integral of \S\ref{sec:ORDINARY:1}. In the aligned identity chart its nonangular factors are exactly the ordinary ones on the list, since a residual class acquiring a root on the angular field is directional. All its conormals are point conormals, since a directional factor evaluates at infinity, a finite singular-curve incidence at the intersection with the curve, and a tangent at its finite mark. At a quadratic actor apply \S\ref{sec:ORDINARY:2} to each distinct ordinary tangent. The own member is already compatible.

\subsubsection{The optical equation}\label{sec:ORDINARY:3.1}

Fix a general acting mark \(P\in M\) with real unit normal \(n\) and shape map \(S=dn\). A line tangent at \(Q\in A\) to a distinct target has direction \(u=(v,1)\) relative to \(n\) and \(Q=P+t u\). Write \(m=(\alpha,b)\) for the target normal, \(b=-\alpha\cdot v\). The incoming conormal at a variation \(x\in T_PM\), \(w\) of \(v\), is \(m\cdot(x+t w)\). After unfolding by the reflection at the reference point, the outgoing velocity variation is
\[
w+2(v\cdot Sx)n-2Sx .
\]
The outgoing conormal is a point conormal by the pencil identity and generic transversality. Its direction coefficient is nonzero, so its mark differs from \(P\), possibly at infinity. The unfolded normal is proportional to \(m\) by comparing the \(w\)-terms. The \(x\)-terms give
\begin{equation}
S(\alpha+(\alpha\cdot v)v)=\lambda\alpha .
\tag{\thesection.O4}\label{eq:ORDINARY:O4}
\end{equation}
Here \(\alpha\) is normal to the curve of viewed tangent directions in the \(v\)-chart.

All full components of this viewing incidence may be used. Write \(X=M^*,Y=A^*\) for the projective duals. At a general contact the fiber of the Gauss map is open in the flat annihilating the tangent space to the affine dual cone, by differentiation and dimensions. Write \(F_x\) for this flat at a dual point \(x\in X\). Its direction is \(\ker S\). At generic \(P\) the components of \(Y\cap P^\perp\) have generic \(y\in Y\) as \(P\) varies.

A proper fixed stratum of \(Y\) would give smaller dimension, since the patch of \(M\) is not contained in a plane. Choosing \(Q\) on the contact flat of \(y\) then gives a three-dimensional incidence. The generic line has finitely many possible \(Q\)'s since \(P\notin A\), and cannot lie on \(M\) by the finite-direction test of \S\ref{sec:ORDINARY:1}. Thus the line covers the generic tangent divisor and the reflection can be tested there.

\subsubsection{Symmetry and the rank-one case}\label{sec:ORDINARY:3.2}

If \(\lambda=0\) on any component then \(m-bu\in\operatorname{dir}F_x\) and its pairing with \(m\) is \(m^2\ne0\). Hence the target tangent plane cuts \(F_x\) transversely, giving independent generic \(x,Q\) by solving for \(P\in F_x\). Consequently
\begin{equation}
m(Q)\in\operatorname{dir}F_x+\mathbb C(Q-P),\qquad P\in F_x.
\tag{\thesection.O5}\label{eq:ORDINARY:O5}
\end{equation}
This condition does not depend on the choice in the flat. If instead \(b=0\) on every component, the reverse condition holds. Indeed the linear form \((n(P),0)\) vanishes on \(Y\cap P^\perp\). This hyperplane section is reduced in codimension one on the normalization, since fixed exceptional strata are avoided generically in the divisorial section, and tangency at a regular point would put \(P\) on \(A\) by duality. Thus the ratio of the two linear forms has no pole on the projective normalization and is constant there. The difference annihilates \(Y\), and hence belongs to every homogeneous contact flat of \(A\). Dehomogenizing gives \eqref{eq:ORDINARY:O5} reversed.

The left side of \eqref{eq:ORDINARY:O5} is orthogonal to every infinitesimal rotation about \(F_x\). These rotations preserve the irreducible surface by tangency to its equation on a dense patch. If \(F_x\) is a point this makes the preserved surface a sphere. If the flats are parallel lines, distinct axes give translations spanning the perpendicular plane, forcing a plane. Otherwise the Lie algebra of the generated isometries projects onto all of \(\mathfrak{so}(3)\).

Its translation kernel is rotation invariant, so zero. The resulting graph \(u\mapsto (u\times\,\cdot)+B u\) has \(B\) skew by the bracket calculation of \S\ref{sec:HIGH:1}, giving a common center. Thus the preserved surface is again spherical. Its center belongs to every flat, making the other surface a cone by the radial tangent equation. These exhaust the nonlinear possibilities and none has our remaining acting type.

Now suppose \(\operatorname{rank} S=1\) and some component has \(\lambda b\ne0\). Its projected normal \(\alpha\) has fixed direction at fixed \(P\), by \eqref{eq:ORDINARY:O4}. The viewed curve is a line, so its corresponding tangent plane is fixed, and \(\dim Y=1\) by the incidence count. That tangent plane contains \(F_x\), since \(\alpha\) annihilates the kernel of \(S\). If the restrictions of the span of \(Y\) to the generic line \(F_x\) have rank at most one, the span has vector dimension three and contains the entire two-dimensional annihilator of \(F_x\).

Indeed nonlinearity requires dimension at least three, and the restriction kernel has dimension at most two. This puts every \(x\) in the same dual plane, giving a cone or cylinder. Otherwise independent generic \(x,y\) cut varying points on \(F_x\), hence give another full component. There \(y\) does not contain \(F_x\). Since \(\lambda=0\) has been treated, one must have \(b=0\) there. Independent generic normals would all be orthogonal, impossible by full span.

\subsubsection{Rank two}\label{sec:ORDINARY:3.3}

Take a component with \(\lambda b\ne0\). At a generic viewed direction \(\lambda\) cannot equal an eigenvalue of the real-diagonalizable \(S\), since projection in \eqref{eq:ORDINARY:O4} would force \(v\) perpendicular to that eigenspace. The viewed curve would be a line through zero, giving \(b=0\). Therefore
\[
\alpha=(\alpha\cdot v)(\lambda-S)^{-1}S v,\qquad
                  1=v^t(\lambda-S)^{-1}S v .
\]
The derivative in \(\lambda\) of the right side is nonzero since
\(\lambda v^t(\lambda-S)^{-2}S v=m^2/b^2\ne0\).
The partial gradient in \(v\) is proportional to \(\alpha\). Thus \(\lambda\) is constant on this curve at fixed \(P\), and the curve is a nondegenerate conic. Dualizing gives the conic
\begin{equation}
\lambda \alpha^t S^{-1}\alpha=m^2
\tag{\thesection.O6}\label{eq:ORDINARY:O6}
\end{equation}
of planes \(y\) on the tangent plane of \(X\) at \(x\). In particular \(Y\) has dimension two.

Here the ambient dual is already projective three-space. To express the inverse shape operator in dual coordinates, we homogenize a graph equation to obtain a local equation \(F_1\) of \(X\) homogeneous of degree one. With \(B_x=F_1''(x)\) and \(G(y,y)=m^2\), the form \(B_x\) on lifted tangent vectors has radical \(x\) and represents \(S^{-1}\) up to scale. Indeed differentiate \(x_i(P)=0\) with \(x_i\) a parameter derivative of the homogeneous hyperplane with unit normal. This gives \(x_{ij}(P)=-x_i(P_j)\), and the displacement \(P_j\) is \(S^{-1}\) applied to the normal change. Thus on an open branch in \(X\times Y\)
\[
F_1'(x)y=0,\qquad c(x) B_x(y,y)=G(y,y).
\]
The second equation holds locally on the first by dimensions and smoothness in \(x\), since \(B_x(y,\cdot)\ne0\) for \(y\not\parallel x\). Project \(y=v+a x\) to an affine tangent lift \(v\). These projective directions are dominant since the conic \eqref{eq:ORDINARY:O6} avoids \(x\). Differentiate with \(y\) fixed along \(w\) with \(B_x(v,w)=0\). Homogeneity kills the terms involving \(x\) in the third derivative. Thus for \(C=F_1'''(x),\ p=d\log c\),
\[
C(v,v,w)+p(w)B_x(v,v)=0\qquad(B_x(v,w)=0).
\]
In graph coordinates these are its second and third derivatives up to common sign. The covector on the left as a function of \(w\) is a linear polynomial \(q(v)\) times \(B_x(v,\cdot)\), since the two linear components are coprime. Symmetry after polarization gives \(q=-2p\). Hence the cubic has the form of \S\ref{sec:ORDINARY:1.1} with \(-p\), proving that \(X\) is a quadric.

We can now choose a quadratic equation of \(X\), absorbing the scalar into \(c\), so that the Hessian is constant. The same variation at fixed \(y\) now gives \(dc(w)=0\) for every \(w\) perpendicular to a generic \(v\) for that Hessian. Hence \(c\) is constant. By dominance \(Y\) belongs to the pencil of this dual quadric and \(G\). It spans the ambient dual since its conic sections span varying tangent planes of \(X\). It is nondegenerate by biduality since a degenerate quadric could not have a surface as dual in this space. Thus both original mirrors are full quadrics of the same confocal pencil.

\subsection{Result for (T)}\label{sec:ORDINARY:4}

This proves transfer at identity gaps. An added own discriminant cannot transfer, since its ordinary tangent survives (M) independently of the other conormals. For nonidentity gaps use \S\ref{sec:PHASE} and \S\ref{sec:WALLS}. Remove any directional discrepancy only after recovering compatible signs on the smaller field (\S\ref{sec:INTERLEAVED:3}).
\clearpage
\section{Transfer on cylinders, spheres and cones}\label{sec:PHASE}
To apply Proposition~\ref{prop:integral} to (T) we must still account for motion along the fibers. For a high cylinder we must account for a possible time coordinate among the active invariants. On a cone the velocity phase shifts as the generator changes, leading us to study the logarithmic derivative of a product of phase multipliers.
\subsection{What is tested}\label{sec:PHASE:1}

We consider (T) of \S\ref{sec:INTERLEAVED:2} with at least one nonangular factor, retaining any directional discrepancy on the ordinary field or the acting passive layer. Purely directional tests are treated in \S\ref{sec:INTERLEAVED:3}.

At a high actor apply \S\ref{sec:ORDINARY:1} to the real reduced projection of the odd support, adding conjugates if necessary. From a finite passive layer project the union, without degree weights. On the étale direction chart a generic transverse pencil detects every projected odd prime except the even own tangent. Each passive determination remains available at the mark by unramifiedness and is unchanged by reflection. Omit exceptional directions on both pencils. Every other component sweeps its original prime by finite transverse incidence, since contained lines do not form a divisor on the generic pencil of a nonlinear irreducible surface.

The resulting homogeneous polynomial in momentum is invariant by slide and reflection. Remove the null quadratic. Even if projection adds factors, all input nonangular support remains on the generic angular charts, as needed at a high cylinder.

At an elementary actor assume power invariance on its single ordered field. Odd divisors lift with odd order away from the acting tangent, where the motion variable is constant anyway. Divide by projected factors only with the root data of \S\ref{sec:INTERLEAVED}.

We use the following elementary part of the specialization to a generic null \(v\). Each finite ordinary tangency of a selected nonsphere is present in the limiting polynomial, with conormal \(n\cdot(dP+t\,dv)\) at its position \(P+t v\). Indeed \(n\) is nonisotropic at the general contact, and the second form on a tangent null is generically nonzero. Vanishing identically for either of the two conjugate choices at real positions makes the form scalar on that tangent plane, hence gives a sphere or plane by differentiating the normal equation.

The critical point is therefore eliminable at this simple fold, and the finite component is immersed. Directions vary on the null conic, since a fixed null perpendicular to all real normals forces a plane. The same calculation applies to an altered circle with its ordinary radius since the active projection is non-null at a generic null direction. At a sphere the limiting equation is \(((P-O)\cdot v)^2=0\). These assertions are inclusions of zero sets, since the entire ordinary nonangular list is present and its scaled affine offset map tends to the identity. Taking the full reduced product before specializing avoids losing a component when different factors have coinciding limits.

\subsection{An acting cylinder of high degree}\label{sec:PHASE:2}

Let \(X\) be active position, \(Y\) axial position and use null momentum \((u,\mathrm i)\), \(u^2=1\), \(w=u_1+\mathrm i u_2\), \(b=X\cdot Ju\). Work first with polynomials invariant under simultaneous reflection of the active velocity and position at any selected hit, reflecting position by the affine tangent isometry. This is a consequence of reflection of the line integral and constancy along the line, since the axial coordinates are unchanged by this affine isometry.

Coefficients in all passive variables are invariant under the same operation. The derivation \(D=u\cdot\partial_X\) commutes with it since translation along the line keeps the hit. Its kernel among active invariant polynomials on the unit shell is constants, by \S\ref{sec:DUAL:1}. The theorem applies to a smooth real open arc after complexification, as the directrix is irreducible of degree at least three. For the full polynomial formulation replace the position by \((X\cdot Ju)Ju\), separate velocity parity and homogenize by powers of \(u^2\). Thus the hypotheses concern translation-invariant integrals on the full tangent bundle of the plane.

If there are nonconstant such simultaneous invariants, take the penultimate nonzero \(D\)-derivative divided by the last to obtain a polynomial \(T\) with \(DT=1\). Take its real part on real data and then its odd part in \(u\), which still has this derivative by reversal symmetry. The kernel assertion and subtraction of successive powers show that the invariant algebra on this active shell is generated by \(T\). In the Laurent coordinates
\[
T=X\cdot u+g(b,w),\qquad g\in\mathbb C[w,w^{-1}][b] .
\]
The full null integral is thus a constant-coefficient polynomial in \(Y-\mathrm i T\) by line invariance. If \(T\) does not exist the full null integral is constant. The latter is nonzero since the null factor was removed and cannot have the required zeros.

A sphere would force \(g=-O_{\mathrm{act}}\cdot u\) up to a constant by the graph of its null intercept. Reflection at the acting point would then require \(X-O_{\mathrm{act}}\) tangent at every position, giving a straight directrix. For a nonsphere the graph at a generic finite ordinary tangent has conormal on the offsets proportional to \((-\mathrm i(u+t Ju),1)\), \(t=g_b\).

This uses equality on a full two-dimensional graph of null rays parametrized by \(w,b\), since the immersed component has that dimension. In particular the matched normal has nonzero axial component. Nonisotropy gives \(t\ne0\), and reality gives \(1+t^2\ne0\) at a generic position, since a normal with zero active component identically would give a plane. At the same position the other null gives
\begin{equation}
\fitformula{.83}{
t'=-t,\qquad w'=w(1+\mathrm i t)/(1-\mathrm i t),\quad
     u+t Ju=u'-t Ju',\qquad
     (g(b,w)-tb)-(g(b',w')+tb')\in\mathcal C,
}\tag{\thesection.P3}\label{eq:PHASE:P3}
\end{equation}
with \(\mathcal C\) a fixed finite set, by subtracting two values of the graph constant.

If \(\deg_b g=1\), \(t\) is Laurent in \(w\) and \eqref{eq:PHASE:P3} defines a rational involution of the \(w\)-line. A nonconstant \(t\) has poles at both ends by reality on the unit circle. The involution fixes both, hence is multiplication by a constant, forcing constant \(t\) after all. This rules out \(t'=-t\). Since we have already excluded degree zero, it remains to consider degree \(r\ge2\), for which \(w,t\) are independent. A finite nonzero root of the leading coefficient \(g_r\) makes some root of \(g_b=t\) diverge there, as its constant coefficient is generically nonzero.

Then \(g-tb\) has a pole since differentiation in the independent \(t\) gives \(-b\) and cannot introduce a negative power of the local angular parameter in a Puiseux series. But \(w'\) there is finite, nonzero and generic as \(t\) varies. All solutions of the other root equation and their critical values stay bounded. The comparison applies to the divergent root since the generic \(b\)-field over \(w,t\) is transitive, and any solution of the generic comparison conjugates with it. This contradicts \eqref{eq:PHASE:P3}. Hence \(g_r\) is a Laurent unit, a real nonzero constant by reality on the unit circle. Oddness of \(T\) gives odd \(r\ge3\).

On any real unbounded branch of the algebraic directrix the leading vector at infinity is parallel to the limiting tangent, by differentiating its Puiseux expansion. Reflection of generic \(u\) negates \(b\) to highest order there, contradicting the odd leading term \(g_r b^r\). The polynomial identity at fixed position extends to all regular branches by irreducibility. If the real locus is bounded, set
\[
B(X)=\int_0^{2\pi}u\,T(X,u)\,d\theta .
\]
Then \(\operatorname{div}B=2\pi\) and \(B\) is tangent at every regular point by reflection of the integration variable. The real normalization component through the given arc is a circle, with no point over infinity and only finitely many identifications. Its image contains a piecewise smooth simple closed curve by cutting at repeated points. The divergence formula contradicts zero flux along that curve. This proves there is no nonangular transfer at such a cylinder.

\subsection{An acting conic cylinder}\label{sec:PHASE:3}

Fix generic oriented axial momentum \(z\) and active speed \(\rho\), with \(z\rho\ne0\), and give algebraic constants over them. At the current active hit let \(y\) be the actual axial position. It increments by \(z/\rho\) times the signed active chord length in an ordinary conic step. At a generic ordered active pair, a finite nonempty odd set in \(y\) invariant under the stipulated power would give, by taking its mean and multiplying by \(\rho/z\), an algebraic rational function of the ordered data whose difference under that power is the corresponding sum of signed lengths.

At ordinary grazing let \(c=(AX+b)\cdot u\) for directrix \(X^t A X+2b\cdot X+c_0=0\). This parameter is conserved at successive incidences. The next signed chord length is \(2c/((u')^tAu')=\alpha c+O(c^2)\) for reflected unit direction \(u'\), with \(\alpha\ne0\). On the oriented tangency curve the shift to first order is \(\alpha c\) times its unit-speed derivative. These coefficients both multiply by the exponent for a power. Expand a proposed mean in the conserved \(c\).

A first negative-order coefficient must be constant along the curve by comparison one order higher, even for order \(-1\). Subtract that constant times the conserved power and repeat. At order zero the equation now requires a primitive of oriented arclength. This is impossible, since \(u\cdot dX\) differs by an exact differential from \(-X\cdot du\), the nonexact tangent form of \S\ref{sec:CYLNORM:2}. For either circle use the dense joint angle and axial translation of \eqref{eq:RANK3:R3}.

Thus no odd support depends on the free axial position. Nondominating divisors contain the whole free coordinate, and unique factorization removes the variable from the class. On the complete normalized generic level the advance is an automorphism. A remaining finite orbit with nonconstant line image contradicts Proposition~\ref{prop:degree}. Thus only constant pencil levels over the passive coefficients remain.

Translation in the axial position still preserves the limiting null equations, hence every ordinary nonspherical target has normal with zero axial component by \S\ref{sec:PHASE:1}. A sphere is excluded since the generic null has nonzero axial component. Thus the target is a cylinder in the same plane, also for an altered radius. A constant level on the active unit shell has equation
\[
\fitformula{.98}{
(m\cdot(X-O))^2=m^t D m+\lambda,\qquad\text{or}\qquad
           (m\cdot e)(m\cdot(X-O))=\lambda,\qquad m=Ju
}
\]
in the central or parabolic case, including the circle as scalar \(D\). Taking a generic-null limit of the parameter \(\lambda\) in its projective line gives no offset equation at infinity and only a pencil member at finite limit. To justify passage to individual components in the central case, the equations are monic in the affine intercept, integral on the oriented angular circle.

A divergent level has no bounded root even after taking one component. The parabolic equation is linear and its leading coefficient is nonzero at generic angle. Thus each limiting ordinary dual curve is contained in a conic or a degenerate pencil member. An irreducible nonlinear high directrix is excluded by biduality. A surviving quadratic label is in the same ordinary pencil.

Finally at finite generic angles the output tangent normals in the common active plane pull back to active normals by independence of axial position. Thus \(q_Z=S(z)\), and the conjugate comparison of \S\ref{sec:CYLNORM:1} gives \eqref{eq:CYLNORM:Y1}. \S\S\ref{sec:CYLNORM:4}--\ref{sec:CYLNORM:5} exclude verticality of any noncircular or circular member after a nonpassive change. This application uses just the formulas and the respective finite poles, before any ordered split assumption. Therefore the gap must be passive. What remains is precisely the same collected family.

\subsection{An acting sphere or conic cone}\label{sec:PHASE:4}

Translate the center or vertex to zero. Work with oriented \(p^2=N\) and \(m=P\times p\). The nonangular support of a transferred or power-invariant class in these cases must be a union of whole velocity fibers at fixed \(m\). Here and first in the proof take \(m^2\ne0\).

At a sphere the signed radial pairing orders the two hits. The velocity circle in \(m^\perp\) is rotated on that sheet with cosine \(2m^2/(R^2N)-1\), nontorsion for generic \(m\). A finite nonempty invariant odd set on such a fiber is impossible. The acting tangent, if present, already contains the entire fiber.

At a cone order the two generators of its intersection with \(m^\perp\). The angle of the velocity in that plane is a remaining free variable. With \(h^2=m^2\), a unit generator \(E\), and \(w=(m/h)\times E\), use the phase measured from \(E\) towards \(w\). Under reflection \(R\) at \(E\), the new \(m\) is \(-Rm\). The coordinates of velocity in the new frame are unchanged, since the generator is fixed and the second vector is reflected.

Moving to the next generator shifts the phase by the negative of the oriented spherical chord angle \(\sigma\) between the generators. The doubled phase is independent of generator sign. In these data the advance and inverse act on the complete multiplicative phase coordinate over the generic ordered base. This continues through a phase giving an infinite affine contact, since the line itself is recovered modulo \(p\) by \(P=p\times m/N\).

If a finite nonempty odd set on this generic fiber is invariant under the given power, take the product \(G\) of its doubled phase multipliers. This includes angular odd points if present. Distinct odd divisors yield distinct points after separable lifting. The product is rational on the base with the fixed sign choices by symmetry of the set, is nonzero, and is multiplied under the power by the product of the successive \(\exp(-2\mathrm i\sigma)\) to the positive power \(a\) given by the size of the set. One can take a further power to preserve the required finite choices. Work over varying ordered data before specializing the multipliers.

\subsubsection{Spherical chords on a noncircular cone}\label{sec:PHASE:4.1}

Let \(A\) be its spatial equation. The signed quantity \(c=AE\cdot w\) on the incoming frame is conserved, since reflection negates it and the other zero of the same binary quadratic on the circle negates it again. In the outgoing frame with second vector \(w'\),
\[
\tan\sigma=2c/((w')^t A w').
\]
The denominator is generically nonzero at ordinary grazing on the spherical conic. Thus \(\sigma=\alpha c+O(c^2)\), \(\alpha\ne0\), and the shift on its oriented tangency curve has first term \(\alpha c\) times the spherical unit-speed derivative. Divide the Laurent expansion of \(G\) by its leading conserved power of \(c\). Comparing the next term of the multiplier equation gives
\begin{equation}
d\log G_0=-2\mathrm i a\,ds,
\tag{\thesection.P4}\label{eq:PHASE:P4}
\end{equation}
where \(G_0\ne0\) is the leading coefficient, and \(ds\) is the spherical arclength differential on that curve. The power of the advance multiplies both first-order effects equally.

After a real rotation we can parametrize the curve by
\[
\fitformula{.98}{
E(t)=(A_1\cos t,A_2\sin t,1)/\sqrt{R(t)},\qquad
 R=1+A_1^2\cos^2 t+A_2^2\sin^2 t,\qquad A_1>A_2>0.
}
\]
Then \(ds=g\,dt/R\), with \(g^2=A_1^2 A_2^2+A_1^2\sin^2 t+A_2^2\cos^2 t\). This is an algebraic differential in \(\exp(\mathrm i t)\). On the path \(t=\mathrm i y\), \(-Y\le y\le Y\), where
\[
\sinh^2Y=A_2^2(1+A_1^2)/(A_1^2-A_2^2),
\]
\(R\) is positive, and \(g^2\) positive in the interior with simple zeros at the two endpoints. Traverse the segment with the positive branch and return on the negative branch. This closed path has purely imaginary nonzero integral of \(ds\), with \(\sqrt R\) returning unchanged. Its integral in \eqref{eq:PHASE:P4} would be real nonzero, impossible for a logarithmic derivative. Equivalently take the trace of \eqref{eq:PHASE:P4} from any further finite cover. The identity survives with a positive integral multiplier and a logarithmic derivative of a norm.

\subsubsection{Circular cone}\label{sec:PHASE:4.2}

With squared sine \(t\in(0,1)\) and \(\lambda=m_e^2/m^2\) as in \S\ref{sec:CIRCLE}, the spherical chord arc and azimuth increments are twice angles \(\theta,\gamma\) satisfying
\[
\cos^2\theta=(1-t)/(1-\lambda),\quad
         \sin^2\gamma=\sin^2\theta/t,\qquad
                              (d\gamma/d\theta)^2=1/\lambda .
\]
The first two identities follow from the constant latitude and the dot product of adjacent unit generators. The signs are carried by the ordered pairing and axial momentum, so the increments are constant on the generic torus at fixed level. The third identity excludes any nonzero integral combination of the varying angles being constant. The cyclic translations are therefore Zariski dense on the azimuth and phase torus, by linear independence of distinct exponential sequences. There is no proper invariant divisor projecting dominantly to that ordered base.

\subsubsection{Returning to the unmarked line}\label{sec:PHASE:4.3}

For the sphere and cone all odd supports away from the acting tangent thus fail to dominate \(m\), and so fill the velocity fibers above their images by dimension. The ignored tangent has the same property. For \(m\ne0\) isotropic the velocity fiber has two affine lines, distinguished by \(p\times m=\pm\mathrm i\sqrt N\,m\). Reversing the input ray negates \(p,m\) together and exchanges the two choices over \(m,-m\). Since the base \(m^2=0\) is irreducible, an unoriented divisor contains both if either. The set \(m=0\) has codimension two.

For the reduced product of nonangular primes take its real polynomial representative \(F(P,p)\) of direction degree \(j\), primitive with no angular factors. This can be obtained from the homogeneous prime sections of projective line space as in \S\ref{sec:ORDINARY:1}. On \(p^2=N\) it is a polynomial of \(m\) alone. Indeed over a generic fixed \(m\) it has no complex zero on the affine velocity circle. A Laurent polynomial with no such zero is a monomial, and reality on real circles forces the exponent to be zero.

Descent gives a rational function of \(m\). There is no pole divisor since the projection from \(p^2=N,\ p\cdot m=0\) to \(m\) is submersive at every \(m\ne0\) and the line is recovered polynomially. The degree in \(m\) is at most \(j\) by Plücker homogeneity and the parity is that of \(j\). Hence at \(v^2=0\) the limiting equation is homogeneous in \(P\times v\) alone, since the null factor has been removed.

For an acting \textbf{high cone} one can strengthen the conclusion directly. By \S\ref{sec:PHASE:1} use the polynomial line integral. At fixed generic positive definite Gram matrix of \(P,p\) express both in a real orthonormal frame \((e_1,e_2)\) of their motion plane. Its simultaneous orthogonal reflection at a chosen conical generator commutes with rotations of that frame within the plane, since the generator is selected in the same plane. Each Fourier mode in these rotations is invariant.

The zero mode is polynomial in \(e_1\times e_2\) by pairing \(e_1+\mathrm i e_2\) and \(e_1-\mathrm i e_2\). Under reflection the cross product transforms to its negative reflected vector, exactly the spherical billiard law on great-circle momenta. The zero mode is constant by the spherical case of \S\ref{sec:DUAL:1}, since the projective generator curve is neither a line nor a conic. Use parity and homogenization as in \S\ref{sec:PHASE:2}. The modulus square of each mode is itself an invariant zero mode.

A nonzero mode of positive or negative frequency would give a nowhere-vanishing complex function on \(\mathrm{SO}(3)\) with nonzero winding on its frame circle, impossible since \(\pi_1(\mathrm{SO}(3))\) is finite. Thus the integral depends only on the Gram matrix. Translation along the line leaves just \(m^2\) at fixed speed. Polynomiality follows by restriction to the transverse plane at fixed \(p\), where the real rotation invariant polynomial depends on the squared transverse length. Consequently a high conical actor can carry only centered spherical support after the next step.

\subsection{The resulting geometric match}\label{sec:PHASE:5}

At any of these actors the null equation is homogeneous in position. Thus dilations preserve every irreducible component of its support. At any nonspherical finite ordinary target the conormal in \S\ref{sec:PHASE:1} gives \(Y\cdot n(Y)=0\) on that target, so it is a cone at zero by the Euler vector field. At a sphere the limiting affine hyperplane forces its center to be zero. In particular no cylindrical target survives. For the high-cone case the null equation is a power of \((P\times v)^2=-(P\cdot v)^2\), so only centered spheres are possible.

The selected angular conjugates now preserve this centered collection up to orthogonal transformations, by \S\ref{sec:BRANCHES}. A high conical ordinary tangent cannot be exchanged with a singular generator pencil, by its nonlinear projective normal curve. The relative maps preserve the vertex or center and hence the action is zero by the integral polynomial argument of \S\ref{sec:LOWRANK:2}. The offset change is linear. The homogeneous conical factors and the nonhomogeneous spherical factors remain separate at finite direction. Each retains its saturation.

Homogeneity in position makes the conical polynomial of \(m\) in \S\ref{sec:PHASE:4.3} homogeneous. Its restriction and the original agree up to scale at generic null directions. Two generic such perpendicular planes meet at a generic \([m]\) where neither vanishes, so the scale is constant. This ordinary conical match forces identity by \S\ref{sec:BRANCHES:4}.

For a generic \(m\) on each spherical divisor approach infinity in the velocity fiber in \(m^\perp\) toward a generic null. Two fixed distinct nulls would fix \([m]\), leaving dimension at most one. The unique null for \(m^2=0\) also varies. A nonzero limiting minor of \(P\times p=m\) gives \(P=O(1/T)\) at scale \(T\). Since \(G=0\) and the aligned differential tends to identity, the output angular momentum tends to \(m\). The entire input fiber is retained, so \(m^2=N'R^2\) for a selected sphere. Its ordinary match at input radius \(\sqrt{N'/N}\,R\) forces identity by \S\ref{sec:MATCH}.

At identity a sphere carries projective generators and spherical pairings about its center. A conical equation depends on projective \(m\). At a quadratic cone, Proposition~\ref{prop:degree} forces it onto a constant level of the spherical pencil, including the acting tangent. This excludes a high dual curve of degree at least three. Centered sphere signs pass through the conical reflection.

\subsection{A cylindrical target at a full-dimensional surface}\label{sec:TRANSVERSE}
We prove the part of (T) in \S\ref{sec:INTERLEAVED:2} with two active output coordinates and three active acting coordinates. The actors of \S\ref{sec:PHASE} may be omitted, leaving an irreducible high surface or a full Gauss rank nonspherical affine quadric. The data, including the conjugation and null unit, are as in \S\ref{sec:INTERLEAVED:3}.

\subsection{Passage to a polynomial}\label{sec:TRANSVERSE:1}

Use \(P\) for a point on a line, \(V\) for a variable velocity up to scale, and \(v\) for its value at the generic null. Let \(Z\) be the real unit output axis, \(W=Z^\perp,\ X=P_W,\ x=v_W,\ w=Jx\), with \(J\) a right angle in \(W\). In particular \(v\cdot Z\ne0\) generically. All planes have been unfolded to \eqref{eq:ANGLES:A2}. Work with the real reduced product of odd primes of the input class. One can construct it by pulling the class back to \((P,V)\), a purely transcendental extension of the line field.

Its odd polynomial factors are homogeneous in \(V\) and invariant under \(P\mapsto P+tV\). Indeed both connected actions preserve their union and the additive group has no characters. Its total degree in \(V\) is even by scaling the rational representative, and there is no generic null factor by the unit hypothesis. At a high actor the reduced product is a reflection integral by the residual pencil argument of \S\ref{sec:PHASE:1}. The acting tangent cannot be a cylinder factor by \S\ref{sec:BRANCHES}. We justify the corresponding assertion for ordered powers.

Let \(A\) be the nonsingular homogeneous acting matrix and \(A_s\) its spatial block. A dominating lift of an odd prime other than the tangent, meeting a good diagonal, is fixed by Lemma~\ref{lem:diagonal} under power invariance. The chord cover is unramified at the generic transverse chord and exchange brings both lifts to the diagonal, so reflection at either mark preserves the prime. On generic acting pencils the restriction away from the acting tangent is reduced by generic smoothness. Evaluation at a generic tangent direction fixes the scalar in the polynomial identity.

\subsubsection{A projective test for every intercept}\label{sec:TRANSVERSE:1.1}

At general \(V\) each nonangular component over the algebraic direction field is a \textbf{line} in the offset plane modulo \(V\). The output is a cylinder and \eqref{eq:ANGLES:A1} is affine invertible there. Over a local splitting of the direction residue at the generic null, each such intercept line is defined over an unramified extension for the parameter \(\tau=V^2/N\). In fact all the plane laws split by \eqref{eq:ANGLES:A2}.

Ordinary dual intercept roots are finite and simple over the generic projected direction by separability. A singular pencil is already linear, and each shifted circle specializes separately to its ordinary circle with two distinct roots. These lifts require no square root of \(\tau\). The limiting projective offset line has spatial normal \(w\), which is nonzero and not proportional to \(v\). This last assertion uses \(v\cdot Z\ne0\).

The acting apparent contour is a nonsingular conic in the projective quotient by \((V,0)\), also at the generic null, since \(v^tA_s v\ne0\) for the actors in question. This follows by restricting the form to the polar hyperplane of \((V,0)\). Projection identifies this section with the contour. A cylinder intercept is therefore distinct from the contour, although the two meet over the algebraic direction field. We claim \textbf{no intersection at generic direction is a bad contact}.

Suppose the spatial normal \(n\) at such a contact is null. It lies in \(V^\perp\), whose two projective nulls are interchanged by inertia at \(\tau=0\) and both tend to \([v]\). For instance the determinant of the metric on this plane, in a regular frame, is \(V^2\) times a unit. With \(V=(1,\mathrm i\sqrt{1-N\tau},0)\) the two representatives are
\begin{equation}
n_\pm=(-\mathrm i\sqrt{1-N\tau},1,\pm\mathrm i\sqrt{N\tau}).
\tag{\thesection.X1}\label{eq:TRANSVERSE:X1}
\end{equation}
Normalize the normals by a fixed nonzero component. In the central case the tangent hyperplane \((n,-h)\) in centered coordinates satisfies \(h^2=n^t D n\), with \(D\) a nonscalar invertible dual block. Its two roots at \(v\) are finite and distinct. In vertex coordinates for the paraboloid the equation is \(n^t D n+2h(e\cdot n)=0\) up to sign convention, with \(e\) the axis and \(De=0\). Here \(e\cdot v\ne0\), so \(h\) has a unique finite limit. In each case the full projective contact is recovered linearly from \((n,-h)\) by the inverse matrix. It is finite, since its last coordinate is proportional to \(h\) or \(e\cdot n\), respectively.

Inertia fixes our intercept line. It supplies two distinct points of that same line on the contour, with the \textbf{same} residue point since the residual \(h\) is fixed. The limiting line must be tangent to the limiting smooth conic at that point, by restriction of its quadratic equation or by taking the secant limit. The tangent has spatial normal \(v\), contradicting the limiting normal \(w\). This argument tests a bad contact on the moving conic, without requiring the limiting intersections themselves to have nonisotropic normals.

At a good intersection, finite or at infinity, the projective chord is not contained in the acting quadric since \(V^tA_s V\ne0\). The two-root incidence is finite near it and its unique ordered pair at the tangency is diagonal. By properness each dominating lift reaches that pair, so the criterion above applies. Purely directional primes are treated as in \S\ref{sec:INTERLEAVED:3}. In the rotational parabolic exception one may omit the conjugate pair of transverse linear factors together. Their product is a square up to constant on the null conic. Omitting them preserves both even degree and the unit comparison there. This proves the required polynomial assertion also in the ordered case.

\subsection{Null comparison}\label{sec:TRANSVERSE:2}

Denote the resulting reflection-invariant polynomial by \(F\). At null directions we have
\begin{equation}
F(P,v)=H(v)G(w,w\cdot X).
\tag{\thesection.X2}\label{eq:TRANSVERSE:X2}
\end{equation}
Here \(G\) is the product of the ordinary homogeneous dual equations in the active plane and the finite singular pencils selected by a high discriminant. The latter are included once. For quadratic tests keep separate occurrences from different shifts of the same radius. Indeed all generic offset roots are accounted for before taking the limit by the equality of square classes over the angular field. Their reduced product tends to the given product up to a scalar, since the offset law tends to identity and each root is finite.

A projected parabolic dual is kept in its full homogeneous degree even though linear in intercept. The coefficient tuple of \(G(w,w\cdot X)\) has no common zero at any projective null, since \(x\ne0\) and common vanishing at a projective \(w\) would give a fixed angular factor of a binary coefficient list. Thus \(H\) is a regular section on the null conic of degree the difference of the velocity degrees.

The parity of the divisor of \(H\) is symmetric under \(R_Z\), reflection across \(W\). Use either nonvanishing active component to normalize velocity in \eqref{eq:TRANSVERSE:X2}. In these charts the prescribed class at a generic null is computed purely on the active line. For a high sign take the planar height discriminant. For quadratic signs take the determinant for a nonround conic or the ordinary limiting circular equation, since a shift vanishes in this scale.

In the latter case the product is \(G\) up to a nonzero constant and squares. The ratio of representatives to the input is a square at the generic null by \eqref{eq:ANGLES:A2} and order zero. The active normalization is unchanged by \(R_Z\), so the ratio \(H(R_Z v)/H(v)\) is a square. In the quadratic case \(H\) itself has even orders everywhere. Passing between the charts makes no change to these assertions by even degree of the input and, in the quadratic case, of \(G\).

At any multiple zero \(v_0\) of \(H\), consider the reflected directions \(v'=R_n v_0\) on the generic acting surface with unit normal \(n\). Their projective image varies, since constancy would put all normals either in the span of two fixed directions or perpendicular to \(v_0\). The ray map \(P\mapsto(P\bmod v', [v'])\) has rank two. For a stationary line one needs \(dP\) parallel to \(v'\), which is transverse. The image therefore fills a component of the two-dimensional null zero set.

The angular derivative on the marked pencil vanishes there by reflection of the multiple zero. Varying \(P\) then gives vanishing of both offset derivatives since projection along \(v'\) is nonsingular on the tangent space. Consequently some component in \eqref{eq:TRANSVERSE:X2} over generic direction repeats. A high sign has no such component by reducedness and distinctness of the ordinary dual and the selected pencils. It follows that the zero set of \(H\) is \(R_Z\)-invariant in that case.

\subsubsection{Two shifted equations with the same limit}\label{sec:TRANSVERSE:2.1}

In the quadratic case the only possible repetition is a circle of radius \(R>0\) with two different pairings. Center its active position coordinates there. For a zero \(v_0\) the preceding argument applies also to its complex conjugate, with the same real circle. Take \(d\) a real unit vector orthogonal to both original nulls and put \(h=R_n d=(U,h_Z)\).

In normal rank one vary \(P\) on the ruling \(r\) of constant normal. This ruling has direction \(n\times n'\) for a normal parameter, and \(r_W\ne0\) since \(n_Z\ne0\) generically. Tangency for all points on the ruling forces both projected directions to be parallel to \(r_W\). The two conjugate nulls then span the complexification of \(\langle r_W,Z\rangle\). Hence \(d\cdot r=h\cdot r=0\). The projective image of \(n\) modulo \(d\) has zero derivative, putting the normal curve in a fixed plane. This contradicts full span.

In normal rank two \(h\) ranges openly, as \(n\) is determined projectively by \(d-h\). Both projected normals \(w\) of the reflected nulls satisfy
\[
w^2-(w\cdot U)^2=0,\qquad
              (w\cdot X)^2-R^2 w^2=0 .
\]
The first follows by eliminating the axial coordinate from orthogonality and nullity. They are two distinct projective roots for generic \(h\), hence
\[
XX^t-R^2 I=\kappa(I-UU^t).
\]
The eigenlines give \(X=\pm R U\) or \(X\perp U,\ X^2=-R^2 U^2/h_Z^2\). Only the former admits generic real points. Taking the local sign as fixed, normality gives
\[
dP_Z=\pm R\,\frac{(d_W-U)\cdot dU}{h_Z-d_Z}.
\]
Closedness and \(h_Z\,dh_Z=-U\cdot dU\) imply \((U\cdot dU)\wedge(d_W\cdot dU)=0\), so \(d_W=0\). Both exceptional nulls are individually fixed by \(R_Z\). Thus in every case the zero set of \(H\) is \(R_Z\)-invariant.

\subsection{Reflection forces a circular cone}\label{sec:TRANSVERSE:3}

On the generic acting pencil the null zeros of \eqref{eq:TRANSVERSE:X2} are preserved by both \(R_n\) and \(R_Z\). The projected position is generic because \(n_Z\ne0\). There are at least two distinct ordinary tangent directions of the nonlinear projected curve through that position, by a generic line section of its dual. Each has two distinct null lifts. This gives a finite invariant set with at least four points. A power of the rotation \(R_nR_Z\) fixes this set pointwise, hence is identity on the projective null conic. Its order is bounded by the factorial of the section degree on the conic. It follows that the angle of the normal with \(Z\) is constant. Write
\[
n=a l+bZ,\qquad l\in W,\quad l^2=1
\]
with \(a,b\) nonzero real constants and \(l\) varying. This excludes all full Gauss rank actors.

In rank one use the ruling \(P=P_0+\xi(b l-aZ)\). Write \(g>0\) for the intercept degree of \(G\) and \(A_0(w)\) for its leading coefficient. The top power of \(\xi\) in \eqref{eq:TRANSVERSE:X2} gives
\[
H(v) A_0(w)b^g(w\cdot l)^g.
\]
Reflection fixes \(w\cdot l\). The finite zero set of \(H A_0\) would be preserved by every one of the varying reflections. Since each fixed null has varying reflected image by the span argument above, there are no such zeros. Regularity forces both degrees to vanish. The mean of the intercept roots of \(G\) is now \(w\cdot O\) for a fixed \(O\in W\), by homogeneity.

Take \(x=Jl+s l,\ w=-l+s Jl,\ v_Z^2=-1-s^2\). The mean in \(\xi\) is \(w\cdot(O-X_0)/(b\,w\cdot l)\). Reflection changes \(s\) to \(s-2a(as+bv_Z)\) with the coefficient of \(Jl\) in \(x\) unchanged. Equality of means forces \((O-X_0)\cdot Jl=0\). Therefore \(X=O+\rho l\) on the actor and \(a\,d\rho+b\,dP_Z=0\). Its irreducible equation is that of a round cone, impossible for a high actor. This proves the exclusion for the remaining full actors.

\clearpage
\section{Angular descent and critical directions of a gap}\label{sec:WALLS}
Matching controls the finite offset branches but leaves open a discrepancy depending only on direction. Moreover, conjugation can permute the branches. We therefore descend invariant functions of the output direction and examine their possible poles along the walls of the aligned expansion.
\subsection{Descent of angular functions}\label{sec:angularDescent}
An aligned gap sends the oriented input \(p\) to \(q\) and has action \(G\). In the following proposition the finite offset support on the output is preserved as a set by all conjugates over the input. We require the matching hypotheses of Proposition~\ref{prop:matching} for the resulting relative maps. For a high ordinary branch use the point-conormal test of \S\S\ref{sec:BRANCHES:1}--\ref{sec:BRANCHES:4}.
\begin{proposition}[Angular descent]\label{prop:angular}
Use the following three conclusions with the indicated bases.
\begin{enumerate}
\item \emph{Full span.} Relative isometries of the full output form a finite group, orthogonal about a common fixed point. Over the full oriented input, an invariant polynomial in \(q\) of degree \(r\) pulls back to a polynomial of degree at most \(r\) on the shell. With the same fixed point as origin on both sides the action vanishes.
\item \emph{Passive slice.} At generic fixed passive momentum, assume the relative active maps preserve a center or focus and differ otherwise by passive laws. Over algebraically closed passive coefficients, invariant polynomials of degree \(r\) in active momentum pull back to Laurent polynomials of orders at most \(r\) at both ends of the active circle. The centered action is independent of the active angle.
\item \emph{Local polar form.} For the full orthogonal action at a wall \(v\cdot\nu=0\) of the aligned expansion, a nonzero polar part forces the stabilizer of the limiting null vector to contain \(R_\nu\), reflection across \(\nu^\perp\). The polar part is parallel to \(\nu\).
\end{enumerate}
No conclusion about an individual member of a permuted list is implicit in invariance of the list.
\end{proposition}
\begin{proof}
Follow one determination backwards and the other forwards. By matching, the relative law is a real isometry on the specified coordinates. For a full-span ordinary branch even a singular target with point conormal forces the aligned identity by \S\ref{sec:BRANCHES}. Recovered positions sweep a surface, excluding that target. Uniqueness on a free chart and composition of field automorphisms give a finite group. Average an orbit for a fixed point. The invariant functions descend rationally. Since the successive plane equations are monic, they are integral, hence regular on the smooth affine shell.

At full input reduce a polynomial representative modulo \(p^2-N\). If its degree exceeds its growth at generic null infinity, the top part vanishes on the null cone and can be removed by the shell equation. Alignment gives the claimed bound. In particular for an invariant quadratic form \(D\), \(q^tDq-p^tDp\) is constant, since \(q-p=O(1/|p|)\) there in Laurent orders. The centered action has invariant differential by \eqref{eq:ANGLES:A1}, and a nonzero additive constant would give a forbidden constant divided by \(p_*\) in \eqref{eq:ANGLES:A2}. Its aligned decay now gives zero.

On the passive slice use the normal affine conic in \(w=\exp(\mathrm i\theta)\). Its coordinate ring is the Laurent ring. The estimates of \S\ref{sec:MATCH:3} at \(w=0,\infty\) bound the two orders by \(r\). In comparing actions, all derivatives in the active angle agree because the remaining laws are passive. Thus the derivative equals that of the normalized trace, a Laurent polynomial primitive up to an additive constant. The aligned action is bounded at both ends by the same joint expansion. It is constant on the circle. No reality of auxiliary passive roots is used.

To decide which polar terms can occur, we complete strictly at the generic vector on the wall, with parameters \(x=V\cdot\nu,\tau\), \(V=p/p_*\), \(\tau=p_*^{-2}\). The embedding into Laurent series in \(\tau\) over Laurent series in \(x\) selects the aligned place. In a finite normal extension the integral closure is local by Henselianity, with unchanged algebraically closed residue.

The scaled \(Q=q/p_*\) is integral and specializes to the chosen null vector \(v_0\), as seen by first specializing along \(\tau=0\) at generic \(x\). Each local conjugation fixes that vector, hence also its conjugate, and fixes \(\nu^\perp\) pointwise. The only possibilities are therefore \(1,R_\nu\). Normality now gives regularity of both \(Q_{\nu^\perp}\) and \((Q\cdot\nu)^2\), and in the absence of the reflection even \(Q\) would be regular. This proves the polar assertion for every coefficient.
\end{proof}

Only compare a further expansion with a known axial law at a wall where the latter is regular. In particular one must distinguish a single preserved paraboloid (\S\ref{sec:LOWRANK:2}) from a reversed pair (\S\ref{sec:AFFINE:2.1}).
\subsection{The wall assertion}\label{sec:wallStatement}
For (T) at full span we need the degree of the critical image in the spatial dual plane, even when this image is linear.

\begin{proposition}[Double zeros at the absolute]\label{prop:wall}
Suppose that the active spaces of both the acting surface and the output are three-dimensional. Let the input be a real class as in \S\ref{sec:INTERLEAVED:3} agreeing on the angular extension with a high height discriminant or a compatible product of ordinary quadratic signs. Take a real reduced polynomial \(F(P,V)\) of its odd divisors as in \S\ref{sec:TRANSVERSE:1}, now removing any direction-square polynomial \(V^2\) as well.

If the aligned plane gap is nonidentity, there is a real unit vector \(\nu\) such that \(F\) restricted to \(v^2=0\) vanishes to order at least two at both points \(v\cdot\nu=0\), identically in \(P\). For use at a central nonspherical actor one may retain only primes of direction degree strictly greater than position degree. In particular the assertion is about orders in the direction on the null conic, with the position variables free. It does not require that the divisor itself have multiplicity two.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:wall}]
We follow the derivative of the aligned map near a pole on the null conic.
\subsection{A local pole and its derivative}\label{sec:WALLS:1}
The class on input fixes the whole geometric support. The full-span and local polar parts of Proposition~\ref{prop:angular} therefore apply. In the common centered coordinates the offset map is linear.
Use \(V^2=N\tau,\ Q^2=N'\tau,\ Q=\sqrt{\tau}\,q\) with \(N,N'>0\). The scaled data themselves require no square root of \(\tau\). We use affine vector coordinates, with the common scale free. If the first difference
\[
Q-V=\tau^j W(v)+O(\tau^{j+1})
\]
exists, it has a pole by its negative homogeneity on the null cone. If there is no difference, the action calculation gives the identity. By \S\ref{sec:ANGLES:1} each pole is on \(v\cdot\nu=0\) for a real axis \(\nu\).

In particular \(Q_{\nu^\perp}\) and \(f=(Q\cdot\nu)^2\) are regular in the completed two-parameter ring at either point of the pair, and \(R_\nu\) belongs to the group.
For \(j=1\) choose an axis whose nonzero total increment \(\Delta_\nu\) is different from \(N'\). This exists since the increments sum to \(N'-N<N'\). For \(j>1\), \(v\cdot W=0\) makes every pole simple, by its axial principal part. There are at least \(2j\) distinct axes. Indeed multiply \(W\) by the linear forms of all the pole axes. The product restricted to the projective conic is regular and has degree in \(v\) equal to their number minus \(2j-1\). If this is nonpositive the resulting vector is constant, hence zero by orthogonality to all nulls. We may use every axis of \(W\) in this case.

Choose null vectors \(v_0,l\) of \(\nu^\perp\) normalized by \(v_0\cdot l=1\). Locally take \(y=Q\cdot l\) and \(x\) as coordinates at fixed \(\tau\). This is a regular change by reduction modulo \(\tau\). Write
\begin{equation}
\fitformula{.83}{
\begin{gathered}
       b=Q\cdot\nu,\qquad
       Q=U+b\nu,\qquad U=yv_0+\frac{N'\tau-f}{2y}l,\\
       f=b^2=x^2+O(\tau),\qquad J=f_x/2 .
 \end{gathered}
}\tag{\thesection.W1}\label{eq:WALLS:W1}
\end{equation}
The simple zero \(x_*(y,\tau)\) of \(J\) gives
\[
\gamma=f(x_*,y,\tau)=c(y)\tau^j+\cdots,\qquad c(y)\ne0.
\]
Indeed \(f-x^2\) starts with \(2x\,\nu\cdot W\) in order \(j\) at generic \(x\). The coefficient is regular and nonzero at zero by the simple pole, and \(x_*=O(\tau^j)\). For \(j=1\) it gives \(c=\Delta_\nu\). For a pole appearing in a later order on a different wall one still has \(\gamma\ne0\). Otherwise \(f\) is a square of \(x-x_*\) times a unit with square root, inconsistent with a pole in the series for \(b\).

Write the output offset \(X=R l+bS\nu\), subtracting a multiple of \(Q\). By the differential formula of \eqref{eq:ANGLES:A1} at fixed \(\tau\),
\begin{equation}
R=R_0-\tfrac12 f_y S,\qquad JS=\Gamma,\qquad
        R_0=P\cdot V_y,\quad \Gamma=P\cdot V_x.
\tag{\thesection.W2}\label{eq:WALLS:W2}
\end{equation}
These last two are regular offset coordinates, invertible at the wall. At the critical image \(J=0\) put
\[
K=b\nu-\tfrac12\gamma_y l,\qquad u=Q-K .
\]
Here \(K/b\to\nu\), with \(\gamma_y=O(\tau^j)\), improved to \(O(\tau^2)\) for \(j=1\). At the selected axes,
\begin{equation}
u^2=N'\tau-\gamma+y\gamma_y,\qquad
    Q^2K^2-(Q\cdot K)^2=\gamma u^2-y^2\gamma_y^2/4 .
\tag{\thesection.W3}\label{eq:WALLS:W3}
\end{equation}
The linear term of \(u^2\) is nonzero and the Gram determinant has nonzero leading term. The projective direction of \(u\in\nu^\perp\) varies, since its \(v_0\) coefficient is \(y\) and its squared length starts in order one. The image of \(Q\) here is an algebraic projective curve \(B\). Indeed the series are algebraic, the scale is free, and \(U^2=N'\tau-\gamma\) has nonzero linear term. At fixed \(\tau\) the derivative along the critical curve annihilates \(K\) by \eqref{eq:WALLS:W1}. Subtracting \((K\cdot Q)Q/Q^2\) thus gives the spatial normal to \(B\). Its square is nonzero by \eqref{eq:WALLS:W3}, so the line spanned by \(Q,K\) cuts \(B\) transversely. In particular \(Q\times K\) is nonisotropic.

\subsection{The primitive offset polynomial}\label{sec:WALLS:2}

Let \(T(V,P)\) be the primitive polynomial of the ordinary tangent complex of the output, or the product over the selected labels. All statements here also apply to a subproduct invariant up to scalar under \(R_\nu\). Let \(c_0\) be its order in the two axial variables \(V\cdot\nu,P\cdot\nu\) jointly. By the reflection all terms have that total axial degree modulo two. Therefore
\[
b^{-c_0}T(Q,R_0 l+S(b\nu-f_y l/2))
\]
is polynomial in \(R_0,S\) over the regular local ring, using \(b^2=f\). Substitute \(S=\Gamma/J\), and denote the pole order of the entire coefficient tuple along \(J=0\) by \(h\). Then
\begin{equation}
h\ \ge\ D:=\deg_s T(Q,X+sK)\big|_{J=0} .
\tag{\thesection.W4}\label{eq:WALLS:W4}
\end{equation}
In fact \(b\ne0\) there generically, and \(R_0 l\) gives the complementary offset coordinate modulo \(Q,K\). The indicated coefficient of \(S^D\) is nonzero there and there is no cancellation with other powers of \(\Gamma\).

Multiplying by \(J^h\) gives a primitive tuple. Away from \(Jf=0\) the affine change is invertible, and a primitive output tuple has no common divisorial zero on direction space. The angular correspondence is finite both ways by the monic plane equations on both scaled shells. Thus it cannot map a divisor to a locus of codimension two. This dimension test persists in the local completions by flatness, or by taking integral closure after the base change.

On \(f=0\) away from \(J=0\) one sees a generic transverse output direction by the same finiteness. The initial axial form of degree \(c_0\) remains nonzero after division, with \(S\) free. Restriction to \(R l\) loses nothing since change of representative sends the transverse point and \(S\) to \(R l+aU,S+a\). On \(J=0\) use the definition of \(h\), since \(J\) does not divide \(f\). This proves primitivity at every height-one prime of the factorial local ring.

At \(\tau=0\) the resulting polynomial, up to a unit, is
\begin{equation}
x^{h-c_0}T(v,P).
\tag{\thesection.W5}\label{eq:WALLS:W5}
\end{equation}
This follows at generic \(x\) since the offset change is then identity and \(b=J=x\). It is an equality of rational coefficient tuples, so it keeps track of a possible zero or pole of the comparison scalar at \(x=0\). When an entire product of offset factors descends to the input as a union of primes, the two primitive equations agree up to a unit by Gauss's lemma. When only using an included product, its primitive local equation divides the whole primitive input equation by that same lemma. No assumption about separability of the limiting product at the special point is needed.

\subsection{Top position degree, including its drop}\label{sec:WALLS:3}

Write \(\ell=\deg_P T\). The top homogeneous position part has the form
\begin{equation}
T_\ell(V,P)=A_0(V)\Psi(V\times P),
\tag{\thesection.W6}\label{eq:WALLS:W6}
\end{equation}
with \(\Psi\) homogeneous of degree \(\ell\). To verify this, dilate \(P\) and pass to the leading term of the tangent equation. On the reduced locus of every nonangular factor the \(V,P\) gradients remain proportional. This is true for the nearby tangent by its point conormal. At a multiple limit take a Puiseux branch of a transverse coordinate over the other generic coordinates, whose derivatives tend to those of the reduced graph.

Thus on a nonangular factor the \(V\) gradient annihilates \(P\) by position homogeneity. Its derivative along \(V\mapsto V+tP\) vanishes identically since divisible by the same factor of larger \(V\)-degree. Invariance under \(P\mapsto P+tV\) is automatic. Hence the factor depends only on the two-column minors. This can also be seen by choosing a section for the two columns on each nonzero-minor chart and extending across the origin in the space of minors. This proves \eqref{eq:WALLS:W6} with all multiplicities.

For a projective direction curve \(C\) let \(a\) be a normal to its cone at generic \(V\in C\). Let \(e_C\) be its total multiplicity in the highest spatial forms of the output surfaces. Near its general point at infinity use \(z\) for the homogenizing coordinate, \(\eta\) for the transverse coordinate given by the reduced spatial equation of \(C\), and \(y_1\) along \(C\). On the normalized branches write
\[
z=\xi^e,\qquad \eta=c(y_1)\xi^r+\cdots,\qquad r>0 .
\]
We allow \(r=\infty\) for an identically zero function and count each branch once up to change of uniformizer. The sum of the \(e\)'s is \(e_C\), by intersecting the normalized transverse slice with \(z=0\). Put \(d_C=\sum_{r<e}r\), so \(d_C<e_C\) if \(e_C>0\), and zero if \(C\) is absent. The highest position term at this \(V\), \textbf{after specialization}, is up to a nonzero factor of \(V\)
\begin{equation}
\frac{\Psi(V\times P)}{(a\cdot P)^{d_C}},
                       \qquad \deg_P=\ell-d_C .
\tag{\thesection.W7}\label{eq:WALLS:W7}
\end{equation}
In particular the multiplicity of \(\Psi\) at \([a]\) is at least \(d_C\).

Here are details of this degree calculation. In a spatial chart normalize a component of \(V\) to one, choosing general \(P,r_0\) with that component zero. In the fixed affine plane \(r_0+tV+z_1P\) use the ordinary tangent pencil
\[
T(V+\lambda P,r_0+sP).
\]
Its \(s^\ell\) coefficient is exactly \(A_0(V+\lambda P)\Psi(V\times P)\). For varying general \(P,\lambda\) the direction is general. At a generic slope all roots are ordinary tangencies on the affine plane section. Indeed the chosen plane, translated by general \(r_0\), avoids smooth critical points of projection of the surface along its direction space by generic smoothness.

Dominance of that projection follows since a full-span surface is not contained in a plane. At fixed general slope, the offsets range freely on varying \(r_0,s\). Thus generic roots have the simple marking and the offset derivative in direction \(P\) is nonzero at them, by smoothness of the plane section. This applies to individual labels, counting with multiplicities in the product.

If \(s\) escapes as \(\lambda\to0\), the slope relation \(\lambda=dz_1/dt,\ s=z_1-\lambda t\) forces \(t\) to have a pole and \(z_1/t\to0\), by comparing leading Puiseux orders. Thus only the point \([V]\) is relevant. In the projective plane chart near it write \(Y=V+\theta P+z r_0\), so that a line is \(\theta=\lambda+zs\). The transverse equation satisfies
\[
(a\cdot P)\theta+(a\cdot r_0)z+
                    O((\theta,z)^2)=c(y_1)\xi^r+\cdots .
\]
Here \(y_1=y_1(Y)\) varies regularly. The cut through the generic point is transverse to the longitudinal parameter on the normalization, so \(\xi\) remains a uniformizer. Equivalently solve for \(\theta\) by the nonzero linear coefficient, substituting the regular \(y_1\) into the branch. The plane section is generically one-to-one from this branch away from \(z=0\), since the normalization is an isomorphism over smooth points. With \(A=a\cdot P\), we distinguish two cases. For \(r\ge e\) the slope \(s=d\theta/dz\) stays bounded, whereas for \(r<e\) the leading pair is
\begin{equation}
s\sim\frac{r c}{e A}\xi^{r-e},\qquad
      \lambda=\theta-zs\sim\frac{(e-r)c}{e A}\xi^r.
\tag{\thesection.W8}\label{eq:WALLS:W8}
\end{equation}
There are \(r\) escaping roots whose product has leading term a nonzero factor of \(V\) times \(\lambda^{r-e}A^{-e}\).

If \(A_0\) has order \(\gamma\) along \(C\), the leading coefficient above is asymptotic to a nonzero factor of \(V\) times \((\lambda A)^\gamma\Psi(V\times P)\). The product of the bounded monic factors has a finite monic limit. Primitivity at generic \(V\in C\) forces the total \(\lambda\) order to be zero. Consequently \(\gamma=\sum_{r<e}(e-r)\), and the remaining power of \(A\) is \(-d_C\).

This gives \eqref{eq:WALLS:W7} for general \(P\), hence polynomially wherever the quotient is defined. Since all directions in the pencil at \([a]\) are tested by varying \(V\) for a linear \(C\), this also proves the point multiplicity assertion there. For nonlinear \(C\), divisibility on the tangent line alone need not give a point multiplicity. We use the stronger fact below instead.

For every nonlinear \(C\), the plane dual curve \(C^*\) divides \(\Psi\) at least \(e_C\) times. Indeed take a generic spatial line with ordinary tangency to \(C\), varying transversely in the spatial line plane. Lift the two columns to projective three-space by adjoining a last row equal to a small parameter times a generic linear functional nonzero at the contact. The resulting planes of two columns describe projective lines.

At a general contact, after a fractional power of the small parameter there are \(e_C\) graphs tending to \(C\), by the local normalization just used. Each graph gives a nearby tangent by solving incidence and the critical-point equation, whose two pivots are transverse variation of the line and ordinary order-two contact. The roots count with multiplicity in the line equation.

Over generic small nonzero parameter distinct ordinary markings are distinct local factors by the point conormal, even when roots coincide on a slice. After removing the common power of the small parameter the leading equation on this chart is \eqref{eq:WALLS:W6}, by choosing the first spatial column in the kernel of the last row. It may be chosen off the finitely many angular components at a generic spatial tangency. The lifted roots therefore contribute to \(\Psi\) with at least the stated multiplicity.

\subsection{A strict bound for the critical translation}\label{sec:WALLS:4}

We prove \(D>c_0\) at some selected axis in \S\ref{sec:WALLS:1} for the complete ordinary product. At that axis we get \(D\ge c_0+2\) if the absolute conic occurs in the highest spatial form, or if \(T((u,0),(r,s))\) for generic transverse direction \(u\) is divisible by \(s^{c_0+2}\), writing \(s\) for the axial position. In the notation here \((u,0)\) denotes \(u\) with the zero axial coordinate inserted.

First let \(b_\nu\) be the point multiplicity of \(\Psi\) at \([\nu]\). Apply \eqref{eq:WALLS:W7} to the transverse line \(L=\nu^\perp\) of directions. The top surviving position term is divisible by \(s^{c_0}\). It follows that \(b_\nu\ge c_0+d_L\), and the bound increases by two in the extra-divisibility case. Indeed for \(u\) varying in \(L\) the lines \(u^\perp\) are the whole pencil through \([\nu]\).

At a critical curve \(B\) put \(\Lambda=\overline{\{[Q\times K]\}}\) and \(m=\operatorname{ord}_{\Lambda}\Psi\). This is a curve, since a constant cross-product direction would put \(B\) on a line with this normal. In the linear case \(K\) modulo \(Q\) points in the constant normal direction by \eqref{eq:WALLS:W3}, and the cross product varies in its perpendicular plane. Equation \eqref{eq:WALLS:W7}, translated by \(sK\), gives
\begin{equation}
D\ge\ell-m-d_B .
\tag{\thesection.W9}\label{eq:WALLS:W9}
\end{equation}
The line through \([Q\times K]\) and a general \([Q\times X]\) is \(Q^\perp\), transverse to \(\Lambda\) at the general point in question. To check transversality, write \(q\) for \(Q\) normalized to constant nonzero square and \(t\) for a local curve parameter. Then \([q_t]=[Q\times K]\) by the normal calculation of \S\ref{sec:WALLS:1}. The pairing \(q\cdot q_{tt}=-q_t^2\ne0\) proves the assertion. The denominator in \eqref{eq:WALLS:W7} has full \(s\)-degree by transversality to \(B\). Lower position terms cannot cancel the coefficient of the top translated term, since they have different total degree in \(X,s\).

\subsubsection{A nonlinear critical image}\label{sec:WALLS:4.1}

Suppose one selected \(B\) is nonlinear. Its \(\Lambda\) cannot be a line through \([\nu]\). Such a line would have to contain \([v_0]\) by the limit of \(Q\times K/b\), so would be \(v_0^\perp\). This would give \(q_t\cdot v_0=0\), hence \(q\cdot v_0\) constant. But \(Q\cdot v_0=(N'\tau-\gamma)/(2y)\) has order one and \(Q^2=N'\tau\), impossible.

For each irreducible factor of \(\Psi\), its degree minus its multiplicity at \([\nu]\) is nonnegative, and positive unless it is a line through that point. Consequently the contribution to \(\ell-b_\nu-m\) of any factor is nonnegative. Each copy of the dual absolute contributes two since neither \(\nu\) nor the generic \(Q\times K\) is isotropic.

If \(B\) occurs with multiplicity \(e_B>0\) at spatial infinity, \eqref{eq:WALLS:W6}--\eqref{eq:WALLS:W7} and the spatial tangency lift give \(e_B\) copies of its dual curve and of its reflected dual if different. This orbit contributes at least \(e_B\) to \(\ell-b_\nu-m\) even after the subtraction of \(m\). In fact each nonlinear curve contributes at least one before this subtraction per copy, and a reflection-stable nonlinear dual contributes at least two.

Otherwise its projection from \([\nu]\) would be generically one-to-one, forcing each general point to be projectively fixed by \(R_\nu\), impossible. The subtraction costs at most one per orbit copy. Here \(B\) is not the absolute since \(Q^2\ne0\) generically. As \(d_B<e_B\), \eqref{eq:WALLS:W9} gives the strict bound, keeping any extra two just specified. If \(e_B=0\), we obtain the non-strict bound and both enhancements. \S\ref{sec:WALLS:4.3} makes the bound strict in the remaining case.

\subsubsection{Only linear critical images}\label{sec:WALLS:4.2}

If \(B\) is a line, write its normal as \(k\). It pairs to zero with \(v_0\), and both its transverse and axial parts are nonzero by \eqref{eq:WALLS:W1} and \(b\ne0\). Therefore after normalization
\[
k=\nu+\alpha v_0,\qquad \alpha\ne0,\qquad k^2=1.
\]
The transverse pairing with \(Q\) has order one by \S\ref{sec:WALLS:1}. Since \(b\) has order \(j/2\), this requires \(j=2\). We reach this case only when all selected axes have linear images, so there are at least three axes.

Remove the dual absolute factors from \(\Psi\), calling the result \(P_0\) of degree \(a_0\). The removed factors contribute two each to \eqref{eq:WALLS:W9}, with no effect on \(b_\nu\), \(m_\nu=\operatorname{ord}_{k^\perp}P_0\), or the multiplicity at \([k]\). At each axis choose one of the conjugate nulls \(v_0\) and let \(t_\nu=\operatorname{ord}_{v_0^\perp}P_0\), the same for its conjugate. Then
\begin{equation}
a_0-b_\nu-m_\nu-\operatorname{mult}_{[k]}P_0
                       \ \ge\ -t_\nu+\sum_{\mu\ne\nu} t_\mu.
\tag{\thesection.W10}\label{eq:WALLS:W10}
\end{equation}
Indeed the joining line of \([\nu],[k]\) is \(v_0^\perp\). The pair of lines of this axis contributes \(-t_\nu\). Each other conjugate pair misses \([\nu]\), and at most one of the pair contains \([k]\) since the two lines meet at a real point, whereas \([k]\) is nonreal. The line \(k^\perp\) misses both marked points and contributes zero. Each remaining factor contributes nonnegatively by intersection with the joining line.

Summing over the axes, choose one with nonnegative left side, strictly positive if any \(t_\mu>0\). If all \(t_\mu=0\) and equality holds there, the multiplicity at \([k]\) is zero. Indeed \([R_\nu k]\) is a third distinct point of the joining line of the same multiplicity, and the removed line \(k^\perp\) misses it as \(k\cdot R_\nu k=-1\). In fact \(m_\nu=0\) in equality too, since the distinct reflected line \((R_\nu k)^\perp\) misses both original points. Now \(\operatorname{mult}_{[k]}P_0\ge d_B\) by \eqref{eq:WALLS:W7}. Thus \eqref{eq:WALLS:W9} gives both enhancements and the strict bound unless \(d_B=0\).

\subsubsection{No loss in the slope pencil}\label{sec:WALLS:4.3}

For completeness we show the strict bound whenever \(d_B=0\), including equality cases in both calculations. Normalize \(K\cdot\nu=1\) by changing the scale of \(K\) only, writing \(Q=u+\beta_0 K\). In the plane \(r+t u+z_1 K\), \(r\in\nu^\perp\) generic, vary the slope \(\beta\) in \(T(u+\beta K,r+sK)\). As \(u\) varies, \([u+\beta K]\) ranges dominantly by the nonzero axial derivative at \(\beta=0\). The choice of \(K\) after normalization is algebraic over the transverse projective direction on the selected curve.

General nonzero slopes therefore have ordinary tangencies as in \S\ref{sec:WALLS:3}. No intercept escapes at \(\beta_0\). Indeed escape forces \(z_1/t\to\beta_0\) by the slope equation, and at the point \([Q]\) the same transverse calculation as \eqref{eq:WALLS:W8} requires some \(r<e\) in the branch orders. This uses \eqref{eq:WALLS:W3} for the nonzero transverse pivot of \(K\), and contradicts \(d_B=0\). The specialized polynomial is nonzero by primitivity, so its degree equals the generic slope degree.

If that degree were at most \(c_0\), the slope-zero polynomial, divisible by \((P\cdot\nu)^{c_0}\), would become independent of translation by \(K\) after this division. Reflection of the entire product gives independence also along \(R_\nu K\), thus along \(\nu\). This would imply
\begin{equation}
T((u,0),(r,s))=s^{c_0}C(u,r).
\tag{\thesection.W11}\label{eq:WALLS:W11}
\end{equation}
We detail why this fails for a full-span real nonlinear surface. Its projected normal direction varies, so the tangent directions \(u\) to its transverse slices are general on varying the position. At a general point with nonzero axial position, if the slice has nonzero curvature, the fixed-direction contour in offset space is immersed there and has the spatial normal of the surface. The axial component of the normal is nonzero generically. A zero locus independent of the axial offset away from zero cannot contain this contour, even with multiple factors.

If the transverse slices are lines, write \(a(s)\cdot Y=h(s)\) in the transverse plane, with the normal direction varying. Choose a general nonzero \(s_0\) and \(u\) perpendicular to \(a(s_0)\), so \(a'(s_0)\cdot u\ne0\). For arbitrary generic \(r\) choose \(d\) such that \(a(s_0)\cdot(r+d)=h(s_0)\). The points \(Y=r+d+t u\) at \(s_0\) are on this line. The spatial vectors
\[
\left(u+d/t,\ -\frac{a(s_0)\cdot d}
                {t\,(a'(s_0)\cdot Y-h'(s_0))}\right)
\]
are tangent there. Their axial component is \(O(t^{-2})\). Moving back by time \(t\) on these lines and taking \(t\to\infty\) gives limiting offset \((r,s_0)\) at direction \((u,0)\). Since \(r\) was arbitrary and \(u\) varies generally, this again contradicts \eqref{eq:WALLS:W11}. This completes the strict degree bound.

\subsection{From a positive order to a double zero}\label{sec:WALLS:5}

Use the selected axis of \S\ref{sec:WALLS:4}. In addition to the ordinary product there can be incidences with affine singular curves and odd angular factors. We must keep these distinct from the ordinary part. Each orbit of singular-curve incidences has nonnegative comparison order in \eqref{eq:WALLS:W5}. Indeed a curve not contained in the reflection plane has incidence of compression order zero, since a generic line in that plane misses the curve. If it is contained there and has homogeneous plane equation \(C_1\) of degree \(a\), its incidence for \(Q=U+b\nu,\ X=R+s\nu\) is
\[
C_1(bR-sU,b)=0.
\]
It is primitive even at \(b=0\) by its top homogeneous part, and has compression order \(a\). Its degree along \(K\) is \(a\) since \(U+\gamma_y l/2=u\) is a generic transverse direction. This proves the comparison by \eqref{eq:WALLS:W4}. Each such orbit over the whole conjugation group gives an input prime, since a fixed irreducible curve has geometrically irreducible image in the generic parallel projection. Two different curves do not give the same generic incidence by their conormal marking. Every input angular factor has nonnegative order.

If an output highest form contains the absolute, the enhancement in \S\ref{sec:WALLS:4} already proves the double order. Otherwise the output discriminant class has no generic null factor. A general null direction has full height degree, and generic position avoids tangencies and singularities. The same holds for quadratic signs, which have no angular factors. Work in a direction chart normalized by a fixed transverse component nonzero at \(v_0\).

The class on input and that on output have identical leading units modulo squares at the generic null, since \eqref{eq:ANGLES:A2} splits there. In particular the reduced products on both sides have orders at \(v_0\) equal modulo two. A product of output angular factors, excluding the plane \(b=0\), is even in \(b\) up to the choice of its constant. It is preserved up to scalar by reflection, and oddness would make it divisible by \(b\). The transverse null coordinate varies as a function of \(b^2\), so this part contributes even order.

We check the possible missing plane sign at a high label. At a general direction in this plane there is no general finite branching, so an odd sign must come from infinity. A branch in the notation of \S\ref{sec:WALLS:3} with transverse equation the axial coordinate has a general moving line described by
\[
\eta=x+s z,\qquad y_1=y_0+z r_0 .
\]
The local degree over \(x=0\) is \(\min(r,e)\) for generic \(s\), contributing \(\min(r,e)-1\) to the sign exponent. This contribution comes from the sign of the cycle on the distinct nearby roots and is independent of the integral height basis. Branches exchanged by reflection contribute an even total. On a fixed branch reflection fixes \(y_1,z\) and negates \(\eta\), so it acts by \(\xi\mapsto-\xi\), being a nontrivial involution fixing \(\xi^e\) over the generic residue field. It follows that \(e\) is even and \(r\) odd. Here \(\eta\) cannot be identically zero on the branch of a nonlinear irreducible surface with this linear equation. Odd contribution requires \(r>e\).

We show that such a branch forces at least \(e\) extra powers of \(s\) beyond \(c_0\) in \(T((u,0),(r_0,s))\). Writing \(\eta_*(\xi)=\eta(\xi,y_0+\xi^e r_0)\), we obtain the ordinary tangency equations
\[
s=\frac{\eta_*'(\xi)}{e\xi^{e-1}},\qquad x=\eta_*(\xi)-s\xi^e .
\]
The two coordinates have orders \(r-e,r\), respectively. To use these orders for the reduced germ in \((s,x)\) we need the parametrization to be generically one-to-one. At nonzero generic \(\xi\) the affine point is on a smooth branch and the slope is moving with nonzero derivative. Varying also \(y_0,r_0\) gives a three-dimensional family of ordinary tangencies, since the marked line has a finite set of such contacts.

The point conormal precludes two generic markings of the same image and hence proves the required generic injectivity. Thus the reduced germ has multiplicity \(r-e\) and its order on \(x=0\) is \(r\), by the plane-curve intersection formula, equivalently by preparing the \(r-e\) roots over \(s\). The remaining factors cannot decrease their orders on restriction. The generic order in \((s,x)\) is \(c_0\). This proves the extra divisibility in \S\ref{sec:WALLS:4}, now at least two.

In the remaining case a total input order of one at the selected point would imply that the strictly positive ordinary scalar order accounts for all of it. All output nonangular orders would be zero there by the other nonnegative comparison orders, and the angular order is even. This violates unit comparison. Conjugation gives the same result at the other point.

\subsection{Which factors can be discarded at a central actor}\label{sec:WALLS:6}

A primitive line prime of direction degree \(m\) and affine position degree \(l\) has \(m\ge l\). To see this directly, its highest position term is annihilated by \(V\cdot\partial_P\) by line invariance. In bidegree \((m,l)\) such a vector in the finite polynomial representation of the two-column \(\mathrm{SL}_2\) is a highest weight vector, so \(m-l\ge0\). Equivalently use the elementary raising and lowering commutators. For equality it is invariant under both shears, hence a polynomial in \(V\times P\). We verify that dropping the primes with equality cannot destroy the double order.

\begin{itemize}
\item For the orbit of a singular curve the ordinary incidence has a nonzero top spatial term of full direction degree. In fact the projective curve of degree \(a\) has Chow equation of degree \(a\) in line minors, by counting intersections in a general pencil. A general spatial line at infinity misses the finitely many points at infinity of this curve, so restriction there is nonzero. Thus the spatial leading part is \(\Psi(V\times P)\) alone.

If the corresponding input prime also has equal degrees, comparing leading parts on two independent null columns \(v,w\) gives a constant scalar. Indeed the position degree is preserved by the invertible affine offset substitution and remains unchanged at generic null on both sides, since a nonzero spatial polynomial is nonzero on a generic pair of nulls. Interchanging \(v,w\) shows the scalar at \(v\) equals the scalar at \(w\). We may cancel this entire orbit on both sides of the parity comparison.
\item With a two-dimensional normal image the ordinary tangent at generic direction is geometrically irreducible in offset. Apply the irreducibility form of Bertini to \(n(Y)\cdot V=0\) on the smooth surface, a base-point-free hyperplane system with two-dimensional image. The geometric generic image in offsets is therefore irreducible. A conjugation orbit gives one prime on input. For a high sign the label is single. For quadratic orbits with this rank the positive scalar order holds for each orbit at the chosen axis.

In the nonlinear case the proof of \S\ref{sec:WALLS:4.1} applies to each orbit. In the linear case \(d_B=0\) for these quadrics, since a central nondegenerate spatial form has no linear factor and a parabolic rank-two spatial form has only simple factors. Thus \S\ref{sec:WALLS:4.3} applies. If the input had equal degrees, its spatial leading polynomial would stay nonzero at generic null. The leading position degree must then survive in the output \eqref{eq:WALLS:W6}. Interchanging independent null columns now shows that the comparison scalar times \(A_0(v)\) is constant. Positive order at \(v_0\) is impossible since \(A_0\) is polynomial. Thus these input primes are all retained.
\item A normal curve of full span is nonlinear. Denote its irreducible homogeneous equation by \(\Gamma_i\), of degree at least two, and let \(e_i\) count the tangent planes over a general normal. At general direction the ordinary offset components are precisely the hyperplanes supplied by the normals in its perpendicular pencil, with their \(e_i\) intercepts.

At a generic null they remain finite and distinct for each label, since only a finite exceptional set of parameters must be avoided and tangency to the normal curve for a generic null pencil would make that curve the absolute by duality. The normal curve has a real arc. The calculation of \S\ref{sec:BRANCHES:1} applies here also to full cones. Hence the leading position product at generic null is up to a direction multiplier
\begin{equation}
\prod_i \Gamma_i(v\times P)^{e_i}.
\tag{\thesection.W12}\label{eq:WALLS:W12}
\end{equation}
An input prime of equal degrees among them has top term \(P_1(v\times P)\) which stays nonzero at generic null. Every irreducible factor of \(P_1\) divides \eqref{eq:WALLS:W12} as a spatial polynomial. Indeed at a general point \([m_0]\) of that factor take a null \(v\perp m_0\) avoiding the finite exceptional set. One of the two choices always varies, since two fixed independent nulls fix \([m_0]\) and a unique null for varying isotropic \(m_0\) varies itself.

The nonvanishing of the full leading position degree permits the leading-term comparison. In particular \(P_1\) has no linear spatial factor. Such an input prime therefore has no whole zero at any special null, since otherwise \(P_1\) vanishes on \(v_0^\perp\). Even after an angular splitting it contributes no lost order.
\end{itemize}

The ordinary and singular types in this argument are separated before taking limits by the point conormal test in Proposition~\ref{prop:angular}. The only possible lost orders were therefore the equal-degree singular orbits, with exactly the same orders on output. Cancel them in \S\ref{sec:WALLS:5}. All the positive comparison order and any enhancement survive, and the same parity argument proves the double order for the retained product. This finishes the wall assertion.
\end{proof}

\subsection{The consequence for the acting surface}\label{sec:WALLS:7}

At a high actor use the real reflection integral of \S\ref{sec:PHASE:1}. At a central nonspherical full Gauss rank actor use the retained primes of \S\ref{sec:WALLS:6}. Each has a good diagonal as in \S\ref{sec:TRANSVERSE:1}. Indeed a line section of degree \(m>l\) vanishes on all lines at infinity. One can see this by writing it in homogeneous line minors, where the two groups are direction \(V\) and moment \(P\times V\).

For detail, a polynomial in \(V,P\) invariant under the additive shear in \(P\) descends regularly on the minor quadric \(V\cdot m_0=0\) over \(V\ne0\), by solving \(P\times V=m_0\) on a nonzero component. The quadric is normal and \(V=0\) has codimension two. The extension is graded both by velocity degree and by moment degree, so has no pure moment term in this case.

A generic spatial point \(Y\) of the central quadric at infinity has nonisotropic normal since the spatial matrix \(A_s\) is invertible nonscalar. Choose \(X\) orthogonal to \(Y\) for this matrix with \(X^t A_s X\ne0\) in the nondegenerate quotient. The spatial line \(Y,X\) is an ordinary double contact. Properness of the two-root incidence gives a good diagonal for every dominating lift.

At a nonrotational paraboloid use all primes containing the whole wall at either point. They also have a good diagonal. If \(v_0^t A_s v_0\ne0\) one can use a finite general tangent with nonisotropic normal in \(v_0^\perp\) and nonzero axial normal component. If this expression vanishes, \(v_0^t A_s^2 v_0\ne0\) since the two nonzero eigenvalues are distinct and \(v_0\) is null. Every chord joining \((v_0,0)\) to a general second mark has the specified direction. Taking the latter mark to the former gives the good diagonal, using both orders. The acting tangent is not a whole zero in either test. These arguments allow us to use the one-step identity by \S\ref{sec:TRANSVERSE:1}.

For all these actors we now have a double zero of a reflection integral. The rank and derivative argument of \S\ref{sec:TRANSVERSE:2} gives a repeated generic null component at \(w=R_n v_0\). At such a direction a finite nonspherical ordinary contact is simple and marked by its conormal on the null rays, as in \S\ref{sec:PHASE:1}. A singular-curve incidence is likewise simple, since at a generic point and null direction it is transverse and projection immerses the curve, with conormal \(m\cdot(dP+t\,dw)\), where \(m\) annihilates the curve tangent and \(w\).

The normal \(m\) is not proportional to \(w\) generically. This conormal recovers \(t\), so these finite components cannot coincide with one another or with ordinary tangencies. A limiting ordinary contact at a finite singular point cannot contribute another component. The part of the closed Gauss graph above the singular locus has dimension at most one, with only finitely many perpendicular nulls at each normal. This is short of the required dimension two.

An ordinary contact escaping at a generic null requires the absolute in the leading form. At its generic point use the expansion of \S\ref{sec:WALLS:3} with \(C\) the absolute. The spatial normal tends projectively to the normal to the absolute, since the longitudinal derivative and \(z\,\partial_z\eta\) tend to zero. The same conclusion holds for a branch identically on \(\eta=0\). The limiting offset conormal thus points along \(w\).

Even for a multiple limiting equation this follows by taking derivatives of a Puiseux branch of the graph over a complementary offset coordinate, as for \eqref{eq:WALLS:W6}, using a nonzero limiting normal component to choose the dependent coordinate. A singular curve has only finitely many points at infinity and cannot escape at a generic null. A sphere already gives the repeated radial factor \(((P-O)\cdot w)^2\). Therefore the repeated component in question satisfies
\begin{equation}
P\cdot w=H_0(w)
\tag{\thesection.W13}\label{eq:WALLS:W13}
\end{equation}
with finitely many algebraic values at each generic direction, using a local homogeneous choice of \(w\).

If the normal rank of the actor is one, varying the ruling forces its real direction \(r\) to satisfy \(r\cdot w=r\cdot v_0=0\). This makes the ruling direction fixed, contrary to full normal span. In rank two take a homogeneous local support \(S(n)=n\cdot P(n)\), so \(\nabla S=P\). At fixed null \(v_0\), the normal \(n=v_0+t w\) reflects \(v_0\) to \(-t w\), for a generic other null \(w\). These lines of normals cover a dense open projectively. Differentiate \eqref{eq:WALLS:W13} in \(t\) and use \(S''(n)n=0\) to obtain
\[
w^t S''(n)w=v_0^t S''(n)v_0=0 .
\]
Apply also the conjugate null. The transverse Hessian on \(\nu^\perp\) is scalar, and its scalar is independent of both transverse variables by equality of third partials. Integration and degree-one homogeneity give
\[
S(n)=O\cdot n+\frac{k\,n_{\nu^\perp}^2}{2n_\nu},
                             \qquad k\ne0 .
\]
The resulting support function is that of a rotational paraboloid, excluding all the acting types treated here. The ordered rotational paraboloid requires a separate argument because the two good-diagonal tests can both fail on its axial wall.

\subsection{An explicit computation at the absolute}\label{sec:WALLS:8}

A family illustrates the need for the primitive position equation in \eqref{eq:WALLS:W7}. Let \(e>r>0\) be coprime, \(d=2e-r\), \(h=e-r\), and take the surface
\[
(X\cdot X)^e=X_1^d .
\]
It has regular real patches with \(0<X_1<1\). It is irreducible over \(\mathbb C\), since after inverting \(X_2+\mathrm iX_3\) one can use \(X\cdot X\) as a coordinate in place of \(X_2-\mathrm iX_3\), and no power of the inverted coordinate divides the equation. At a general point of the absolute at infinity the transverse branch is exactly of orders \((e,r)\) in \S\ref{sec:WALLS:3}. Both orders can be arbitrarily large.

Normalize \(V_1=1,\ P_1=0\), set \(A=V^2,\ B=2P\cdot V,\ C=P^2\). The height polynomial and an auxiliary quadratic are
\[
\fitformula{.98}{
F(t)=Q(t)^e-t^d,\qquad Q(t)=At^2+Bt+C,\qquad
      H(t)=rAt^2-hBt-dC.
}
\]
The identity \(tF'-dF=Q^{e-1}H\) gives
\begin{equation}
\fitformula{.83}{
\operatorname{disc}_t F=(-1)^e A^{e(r-1)} C^{d(e-1)} T,\qquad
               T=\frac{\operatorname{Res}_t(H,F)}{A^r C^e}.
}\tag{\thesection.W14}\label{eq:WALLS:W14}
\end{equation}
Indeed \(\operatorname{Res}(F,Q)=A^r C^d,\ \operatorname{Res}(F,t)=C^e\), and the leading coefficient of \(F\) is \(A^e\). At \(AC\ne0\) every multiple root is an ordinary tangent or its specialization. A singular finite incidence has \(t=0,\ C=0\). A general ordinary tangent is simple as a branch divisor. The following calculations show that \(T\) is polynomial, with neither of the discarded factors.

Let \(t_1,t_2\) be the roots of \(H\). At \(C=0\) one root tends to zero as \(-dC/(hB)\), and there \(Q\sim-eC/h\), so its \(F\)-value has order \(e\). The other \(F\)-value is a unit. At \(A=0\) the roots tend to \(-dC/(hB)\) and asymptotically \(hB/(rA)\), respectively. The latter \(F\)-value has a pole of order \(d\), since \(d>e\). The resultant has order \(2e-d=r\) in \(A\). In fact
\[
T|_{A=0}=r^r\big((-d)^d C^h-(-e)^e h^h B^d\big).
\]
These are generic valuations of the two source factors, since \(A,B,C\) vary freely on the chart and \(B\) stays general on each component concerned. For the full leading position term, use \(Q(t_i)=e(B t_i+2C)/r\), so \(Q(t_1)Q(t_2)=e^2 C(4AC-B^2)/(r^2 A)\). Scaling \(P\) scales \(t_i\) with weight one, and the \(Q^e\) term dominates in \(F(t_i)\). This gives
\begin{equation}
T_{2e}=e^{2e}A^{e-r}(4AC-B^2)^e,\qquad
           \deg_P(T|_{A=0})=d=2e-r .
\tag{\thesection.W15}\label{eq:WALLS:W15}
\end{equation}
The factor in parentheses is \(4(V\times P)^2\). This realizes the \(e\) copies of the dual absolute, the direction order \(e-r\) of the leading coefficient and the exact drop \(r\) of the position degree at once. For \(r>1\) the unreduced discriminant vanishes identically when specialized first. For \(e\) odd and \(r\) even this is even an \textbf{odd} angular order in the original discriminant, explaining the separate absolute case of \S\ref{sec:WALLS:5}. The calculation concerns this explicit family. The general argument uses \eqref{eq:WALLS:W6}--\eqref{eq:WALLS:W10}.

\subsection{The ordered rotational paraboloid}\label{sec:PARABOLIC}
This finishes the nonidentity full-dimensional case of (T). The actor is
\begin{equation}
r^2+2k s-k^2=0,\qquad k\ne0,
\tag{\thesection.P5}\label{eq:PARABOLIC:P5}
\end{equation}
in transverse and axial position \(P=(r,s)\) about its focus, with axis \(e\). Suppose the gap is nonidentity. None of the geometric ordinary input factors equals the acting tangent by \S\ref{sec:BRANCHES}. Assume invariance of the class on the ordered field by a nonzero power. No directional parity is required in this part.

\subsection{Two simultaneous motions}\label{sec:PARABOLIC:1}

Write a null velocity \(V=z(u,1)\), \(u^2=-1\), and put
\[
K=z^2(r\cdot u+s),\quad b=z(r+(r\cdot u)u),\quad B=b^2.
\]
These quantities are unchanged by translation along the line. At the chosen mark we put \(C=z(r\cdot u+k)\) and obtain
\begin{equation}
\fitformula{.83}{
C^2=2kK+B,\qquad s-k=K/z^2-C/z,\quad
       r=(k-C/z)u+b/z.
}\tag{\thesection.P6}\label{eq:PARABOLIC:P6}
\end{equation}
A reflection about the normal \((r,k)\) followed by passing to the other mark on the new chord preserves \(K,B,C\). Indeed the reflection negates the normal contraction \(C\) and so does taking the other root. Since the squared normal is \(-2k(s-k)\), substitution gives
\begin{equation}
\fitformula{.83}{
\begin{aligned}
   1/z'&=1/z-C/K,\\
   u'&=(1-C^2/(kK))u+C b/(kK),\\
   b'&=BC u/(kK)+(1-C^2/(kK))b .
 \end{aligned}
}\tag{\thesection.P7}\label{eq:PARABOLIC:P7}
\end{equation}
The last matrix has determinant one with distinct eigenvalues for \(KBC\ne0\).

Consider the generic point of a limiting ordinary component with these three quantities nonzero and normalize initially to \(z=1\). The limiting zero set on input contains the curve with \(u\) fixed and
\begin{equation}
(b,K)\mapsto(\lambda b,\lambda^2 K).
\tag{\thesection.P8}\label{eq:PARABOLIC:P8}
\end{equation}
Here is why one may use this assertion even at a multiple limiting component. By \eqref{eq:PARABOLIC:P6} the ordered chart at such a line has two simple finite marks. Start with an ordinary input divisor contributing this component, \textbf{before} specializing to nulls. Its ordered lifts have odd order. Choose one iteration direction in which \(1/z_j=1-jC/K\) never vanishes for the relevant half-orbit. At most one integer can give zero. The squared normal at the forward step is \(-2kK(1/z_j)(1/z_{j+1})\), and the reverse uses the previous index.

Every finite segment is thus a sequence of local isomorphisms at the limiting point. The generic lifted divisors have genuine transforms through these points. At multiples of the prescribed power the transforms still have odd order, lying over the input support on the two-simple-root chart. They do not become the null divisor since the unnormalized direction square is preserved and the generic divisor was non-null. Specializing their zero sets therefore keeps all the indicated points. This uses no parity inference after specialization.

On that progression \((u,b)\) are Laurent polynomials in powers of one eigenvalue, while \(1/z\) translates by a nonzero constant. If the eigenvalue is torsion take multiples of its order. Otherwise the sequences \(j^a\xi^{l j}\) for finitely many distinct multipliers are independent over the generic field by successive difference operators. Thus after clearing denominators a polynomial identity on the progression holds for an independent translation with the matrix power set to identity. Returning to normalized representatives \(b/z,K/z^2\) gives \eqref{eq:PARABOLIC:P8}.

\subsection{The only possible targets}\label{sec:PARABOLIC:2}

At a general point \((r,s)\) of a nonsphere output label with real unit normal \((m_t,m_z)\), use its ordinary null tangencies from \S\ref{sec:PHASE:1}. Their two normalized transverse velocities are
\[
u=-m_z m_t/m_t^2\ \pm\ \mathrm i Jm_t/m_t^2 .
\]
Both parts of the normal are nonzero generically by full span and nonlinearity. The value \(B=r^2+(r\cdot u)^2\) cannot vanish identically. At general real positions vanishing would force \(r\perp m_t\) and then \(m_t^2=1\), impossible. If \(K=0\) identically, the position annihilates both tangent nulls by conjugation, giving a sphere about the focus. If \(C=0\) identically, the actor and label have the same ordinary null tangent component and the marked conormal recovers the same surface, already of type \eqref{eq:PARABOLIC:P5}.

Otherwise differentiating \eqref{eq:PARABOLIC:P8} at \(\lambda=1\) gives
\begin{equation}
m_t\cdot r+(2s+r\cdot u)m_z=0 .
\tag{\thesection.P9}\label{eq:PARABOLIC:P9}
\end{equation}
Indeed the representative \((b,K)\) at \(z=1\) is on the line, and the derivative \((b,2K)\) pairs with its ordinary contact normal. The finite ordinary null component is distinct at its generic point from the others by \S\ref{sec:WALLS:7}. Applying \eqref{eq:PARABOLIC:P9} to both velocities gives \(r\parallel m_t\), so locally we can write \(s=g(L)\), \(L=r^2\). With the proportional normal \((-2g'r,1)\) we obtain
\[
g=Lg'-1/(4g'),\qquad g''(L+1/(4(g')^2))=0 .
\]
The second factor is positive at general real points, so the label is another rotational paraboloid with the same focus and axis. A sphere with center \(O\) would instead give \(K=O\cdot(u,1)\). Unless \(O=0\), \(K\ne0\) and the other two quantities are nonzero generically by free transverse variation of \(b\). Equation \eqref{eq:PARABOLIC:P8} contradicts this value of \(K\). Thus all remaining labels are either focal spheres or members \(r^2+2a s-a^2=0\) of this parabolic pencil. Their ordinary equations are full rank on generic offsets. No high or conical label remains.

\subsection{Reduction to one axial change}\label{sec:PARABOLIC:3}

The isometries of \S\ref{sec:WALLS:1} preserve the focus, hence their centered action vanishes in these coordinates. In the parabolic case they preserve the axis line as well. Suppose a momentum pole at an axis \(\nu\) not parallel to \(e\) occurs in any order. The reflection \(R_\nu\) preserves each sphere and in the parabolic case \(\nu\perp e\) and it preserves each member. Each has \(c_0=0\), since a general line in this symmetry plane is not tangent.

The primitive calculation \eqref{eq:WALLS:W4}--\eqref{eq:WALLS:W5} gives a positive order for a whole wall of the corresponding input ordinary support. For this use, even at a pole appearing only later, the critical value \(\gamma\) is nonzero, \(K_{\mathrm{crit}}/b_{\mathrm{crit}}\to\nu\) in \eqref{eq:WALLS:W2} and the critical offset direction \(K_{\mathrm{crit}}\) is independent of \(Q\). For a sphere the coefficient linear in its translation at generic offset \(X\) is
\[
2(X\cdot Q)(Q\cdot K_{\mathrm{crit}})
                      -2Q^2 X\cdot K_{\mathrm{crit}},
\]
not identically zero. For a paraboloid the equation at \(Q=(Q_t,Q_z)\) is
\[
(r\cdot Q_t+aQ_z)^2-Q_t^2(r^2+2a s-a^2).
\]
Here \(Q_t^2\ne0\) already at the wall, since \(v_0\cdot e\ne0\). Vanishing of the position-dependent part of the directional derivative would force the transverse translation vector proportional to \(Q_t\), and its constant part then gives the same proportion for the axial components. This contradicts independence. These direct arguments do not require \eqref{eq:WALLS:W3}.

A prime containing this wall meets a good diagonal since the acting spatial form is nonzero on \(v_0\). We may therefore apply \S\ref{sec:TRANSVERSE:1} to this prime. At a general acting position \(P=(r,s)\) we have the two identities \(R_n e=P/(s-k)\) and \(P^2=(s-k)^2\). Hence for \(w=R_n v_0\) we have
\[
w_z=P\cdot v_0/(s-k),\qquad
                  P\cdot w=(s-k)(v_0\cdot e).
\]
The latter is nonzero, excluding the focal spherical null component. The parabolic null polynomial of parameter \(a\) at that mark is
\[
(P\cdot w)^2+2(a-s)w_z(P\cdot w)+(s-k)^2 w_z^2 .
\]
At fixed generic \(s\) the value \(w_z\) varies with \(r\) and \(P\cdot w\) is constant, excluding a finite union of such equations. This is impossible for a reflected whole wall. Thus all momentum poles are confined to the axis \(e\).

Every transverse coefficient of the difference must now vanish. Indeed the first nonzero transverse one would be regular on the entire null conic by the local stabilizer argument of \S\ref{sec:WALLS:1} and have negative degree. The only possible nonidentity is therefore a single change at the focal plane
\[
\fitformula{.98}{
V=(u,x),\quad D=V^2,\quad \alpha=N'/N>0,\quad \alpha\ne1,\qquad
      Q=(u,b),\quad b^2=x^2+(\alpha-1)D,\qquad X=(r,s b/x).
}
\]
The aligned root is understood. The position formula follows by \eqref{eq:ANGLES:A1}, with action zero.

\subsection{Ordinary directions}\label{sec:PARABOLIC:4}

The change has genuine quadratic conjugation since its ternary form has rank three. In the parabolic case the two parameters \(a,-a\) must both occur. Put \(L=x(P\cdot V)-sD\). The primitive equations on input for the pair and for a sphere of radius \(R\), respectively, are
\begin{equation}
\fitformula{.83}{
\begin{aligned}
  &x^2\big((r\cdot u)^2-u^2r^2+a^2\alpha D\big)^2-4a^2 b^2 L^2,\\
  &L^2-\alpha D\big(x^2(P^2-R^2)-2sL-s^2D\big).
 \end{aligned}
}\tag{\thesection.P10}\label{eq:PARABOLIC:P10}
\end{equation}
Direct substitution gives these formulas. There is no common angular factor since the ordinary equations are primitive off \(xb=0\), and neither special divisor makes the whole tuple zero. The individual geometric offset equations are nonsingular conics at generic direction. The two parabolic conics are exchanged, so each displayed polynomial is an individual prime.

Both vanish on the chord with \(s=x=0,\ r^2=k^2,\ u\perp r,\ u^2\ne0\), giving an ordinary good double contact. Single-reflection invariance now follows from \S\ref{sec:TRANSVERSE:1}. In the parabolic case at \(D=0\) the first polynomial is \(x^2\) times two distinct ordinary null tangencies. Their generic components are simple, with no escaping contacts since the highest spatial form is transverse square.

The double axial wall would force a repeated component at generic null by \S\ref{sec:TRANSVERSE:2}, impossible. For the sphere, reflection interchanges \(x\) and \((P\cdot V)/(s-k)\). Thus \(L,D\) are unchanged while \(x^2\) changes generically and \(P^2-R^2\) is not identically zero. The second polynomial in \eqref{eq:PARABOLIC:P10} cannot be invariant. This excludes the last nonidentity gap.

\clearpage
\part{Norm obstructions and the angular kernel}
Matching and transfer have restricted the possible odd support. Even if a selected prime splits, we still have to follow its components under the ordered advance. The orbit equation forces the sum of the orders to be even along any two-sided infinite orbit of regular generic translates.
\section{Norms between full affine quadrics}\label{sec:AFFINE}
The two requirements in Theorem~\ref{thm:elementary}, splitting at the selected prime and even parity along the relevant orbit, are independent even for two physical speeds. In Remark~\ref{rem:split} the transformed discriminant is a genuine norm, yet the orbit test is still needed. We begin with two invertible homogeneous matrices, using effective radii for spheres and taking norms in the actual ratio field.
\begingroup\small
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.145\linewidth}*{3}{>{\raggedright\arraybackslash}p{.245\linewidth}}@{}}
\caption{Norm classification by acting sign (row) and target (column). The lower rows specify the field and endpoint tests for the whole matrix.}\label{tab:norms}\\
\toprule
Actor & Full affine & Cylinder & Cone\\
\midrule
\endhead
Full affine & Metric and meridian, \S\ref{sec:AFFINE:1}--\ref{sec:AFFINE:5} & Projection and split section, \S\S\ref{sec:LOWRANK:2}, \ref{sec:LOWRANK:5} & Vertex and split section, \S\S\ref{sec:LOWRANK:4}--\ref{sec:LOWRANK:5}\\
\addlinespace
Cylinder & Passive law and rational split, \S\ref{sec:LOWRANK:3} & Common plane, \S\ref{sec:CYLNORM:1}--\ref{sec:CYLNORM:6} & Rank exclusion, \S\ref{sec:LOWRANK:1}\\
\addlinespace
Cone & Dual restriction, \S\ref{sec:LOWRANK:4}, \S\ref{sec:CIRCLE:5} & Rank exclusion, \S\ref{sec:LOWRANK:1} & Common vertex, \S\ref{sec:LOWRANK:6}, \S\S\ref{sec:CIRCLE:5}--\ref{sec:CIRCLE:6}\\
\midrule
Radii & \multicolumn{3}{>{\raggedright\arraybackslash}p{.78\linewidth}@{}}{Ordinary pairings use \eqref{eq:QUADRICS:Q1}. For a circular cylinder test both ordinary and altered radii on either side by \eqref{eq:RANK3:R2}--\eqref{eq:RANK3:R3}.}\\
Spaces & \multicolumn{3}{>{\raggedright\arraybackslash}p{.78\linewidth}@{}}{The common active plane is forced for two cylinders. Distinct spaces with one full member require the binary restriction test of \S\ref{sec:LOWRANK:1}.}\\
Gaps & \multicolumn{3}{>{\raggedright\arraybackslash}p{.78\linewidth}@{}}{Collect identical families across identity or passive gaps. For each nonpassive gap test the transported rows before the ordered orbit. At full span the aligned passive law is the identity.}\\
Splitting & \multicolumn{3}{>{\raggedright\arraybackslash}p{.78\linewidth}@{}}{Geometric splitting over closed direction coefficients gives necessary rank conditions. Return to the rational cut for the square and orbit tests, including \S\ref{sec:LOWRANK:3.2}.}\\
Ends & \multicolumn{3}{>{\raggedright\arraybackslash}p{.78\linewidth}@{}}{The matrix concerns line ends. Tangential ends use \S\S\ref{sec:QUADRICS:3.1}--\ref{sec:QUADRICS:3.2}, \S\ref{sec:PASSIVE:4}, \S\ref{sec:RANK3:5} and \S\ref{sec:NESTED:5}. For transport use Proposition~\ref{prop:generator}.}\\
Correction & \multicolumn{3}{>{\raggedright\arraybackslash}p{.78\linewidth}@{}}{Use \eqref{eq:RANK3:R1} ordinarily. Only the circular cone exchange needs \eqref{eq:CIRCLE:C5} with correction. Spherical signs remain uncorrected. At a terminal half use \eqref{eq:CIRCLE:C15}--\eqref{eq:CIRCLE:C17}. The separate marked extension is \eqref{eq:NESTED:N5}.}\\
\bottomrule
\end{longtable}
\endgroup
\subsection{Hypotheses and reduction to metric comparisons}\label{sec:AFFINE:1}
\begin{proposition}[Full affine norm]\label{prop:affineNorm}
At the acting line \(K\) let \(A\) be one of the active full affine quadrics and \(d_A\) its ordinary line discriminant in ratios. In the field \(K(\sqrt{d_A})\) use the ordered law \(T_A\). A test \(\beta\in K^*\) has the following properties.

\begin{enumerate}
\item Over the angular field it has the nonangular odd offset factors of a selected visible product after one aligned plane sequence. All its selected full affine members \(B\) occur in a single common confocal family, or are concentric spheres in their effective radii. A match with any collected acting member is excluded. The gap has input and output levels \(N,N'>0\).
\item Its class is a norm from \(K(\sqrt{d_A})\), and on this field
\begin{equation}
[\beta]=(1+(T_A^r)^*)[g],\qquad r\ne0 .
\tag{\thesection.F1}\label{eq:AFFINE:F1}
\end{equation}
These are the residue and orbit conditions of \eqref{eq:RANK3:R1}. Every selected nonangular prime must therefore split, and no isolated odd prime can have an infinite two-sided orbit of regular generic translates. In \eqref{eq:AFFINE:F1} we assume no additional nonangular term from a lower-rank target remains in the \textbf{nontrivial single axial gap} of \S\ref{sec:AFFINE:4}. This is automatic when only full affine labels are present. With the nested sphere and cone list the rank qualification is checked below.
\end{enumerate}

No full affine term can be selected. We make no assertion here about an exclusively directional \(\beta\).
\end{proposition}
\begin{proof}
Suppose a full affine \(B\) is selected. With oriented momenta let \(p\mapsto q\) be the gap, with action \(G\) as in \S\ref{sec:ANGLES}. In offset coordinates on its two sides the homogeneous tangent conics have rank three. The input and the transported one differ, up to scalar, by rank at most one by \eqref{eq:CIRCLE:C7}, since the split persists over geometric direction coefficients. The same holds on passing to the inverse forms since
\(X^{-1}-Y^{-1}=X^{-1}(Y-X)Y^{-1}\).
Write \(A^*,B^*\) for the original inverse \(4\)-by-\(4\) matrices on the dual hyperplanes \((n,h)\) with sign convention \(n\cdot X=h\), and \(B_g^*\) for the pullback by
\[
(n,h)\mapsto(dq\,n,h-dG(n)).
\]
Then on \(n\perp p\) we must have
\begin{equation}
\operatorname{rank}(A^*-s B_g^*)\le1.
\tag{\thesection.F2}\label{eq:AFFINE:F2}
\end{equation}
Here \(s\ne0\) may be initially taken algebraic. Restriction of a nonsingular form to a hyperplane has rank at least two, also on the limiting null hyperplanes. Thus \(s\) is a unit there. In the limit, before restriction the difference has rank at most three, since restriction lowers rank by at most two. This fixes the limiting scalar among finitely many roots of a constant determinant.

If the vector defining the restricting hyperplane is outside the image of the constant difference, the rank is unchanged on restriction by projecting off the radical. Otherwise its image contains the span of the null direction covectors, the whole spatial three-space. In the latter case the difference consists of a nonsingular spatial block alone. Its rank on \(v^\perp\) drops for every null \(v\), so its inverse quadratic vanishes on the null conic and is scalar. The alternatives after constant rescaling are consequently
\begin{equation}
\fitformula{.83}{
A^*=B^*+\kappa(\ell,h_0)(\ell,h_0)^t,\qquad
  A^*=B^*+k\,\operatorname{diag}(I,0),\quad k\ne0 .
}\tag{\thesection.F3}\label{eq:AFFINE:F3}
\end{equation}
The scalar can be taken real since in the rank-one case two different values would give a nonsingular difference of two rank-one forms, and in the spatial case the last row fixes it. Normalize \(s\) to have limit one. We work with the actual limiting branch of \eqref{eq:AFFINE:F2}. No uniqueness just on an exceptional fiber is needed.

\subsection{Conjugate angular charts}\label{sec:AFFINE:2}
The definition of \(\beta\) forces angular conjugates to identify the finite family of full conics, separated from lines by rank. Corollary~\ref{cor:affine} and Proposition~\ref{prop:angular} give a finite group of relative isometries.
For a central family take its common center as origin, \(B^*(n,h)=n^t Dn-h^2\). The group fixes each spatial block \(D\) by its trace, since the family is \(D_0+b I\). For a parabolic family use the origin and scale in which
\begin{equation}
\fitformula{.83}{
B^*_b(n,h)=n^t(D_0+b I)n+2h\,e\cdot n,\qquad
       D_0 e=0,\quad \operatorname{tr} D_0=0,\quad e^2=1 .
}\tag{\thesection.F4}\label{eq:AFFINE:F4}
\end{equation}
Indeed the common cross row gives \(e\), translation removes the mixed entries and sets the axial entry to the transverse mean, and the pencil adds a multiple of the spatial metric. An isometry of the list fixes the axial line. If the axis vector is carried to \(\sigma e\) then the transverse trace carries \(b\) to \(\sigma b\). The mixed and axial entries now force the translation to vanish. In both frames Proposition~\ref{prop:angular} gives zero action, the polynomial degree bound and the polar reflection test.
For the paraboloid \(Z=q\cdot e\) one has \(Z^2=z^2+H\), \(z=p\cdot e\), by polynomial growth and invariance of the axial line. If \(H=0\) the aligned sign gives \(Z=z\), so all group elements preserve the axis vector. If \(H\ne0\) the first axial pole gives reflection across \(e^\perp\) in the group, forcing \(D_0=0\) in \eqref{eq:AFFINE:F4} and a pair \(b,-b\) in the list, with \(b\ne0\). We treat this special pair next.

\subsubsection{A reversed parabolic axis}\label{sec:AFFINE:2.1}

Normalize the two pulled-back forms to \(b\,dq^2\pm2h g\,dz\) with \(g=z/Z\), where the notation refers to quadratic forms on momentum variations and \(h\) is the last coordinate. Both must pass \eqref{eq:AFFINE:F2}.

If the last diagonal entry of \(A^*\) is zero, both cross rows of the differences must be zero. Hence the input cross row is proportional to \(e\) by varying \(p^\perp\). Normalize it to \(e\), and denote its spatial part by \(D_A\). The spatial restrictions of \(D_A\pm (b/g)dq^2\) have rank at most one, writing \(D_A\) here for its form on \(dp\). In the limiting comparison \(D_A\pm bI\) each has rank at most one or is scalar by \eqref{eq:AFFINE:F3}.

They cannot both have rank at most one since their difference has rank three. Thus \(D_A\) is scalar and nonzero by invertibility of the whole matrix. Taking the difference of the two binary determinants gives \(\operatorname{tr}_{dp^2}(dq^2)=0\). This is impossible by the limit \(1+N'/N\), computed directly in the coordinates of \S\ref{sec:AFFINE:3} below.

If the last diagonal \(C\ne0\), both limits in \eqref{eq:AFFINE:F3} are rank-one differences. The two comparison scalars coincide since different scalars would give a spatial difference of rank three. Rescale to one. The two rank-one remainders span the axial and last coordinates since their difference has exactly that image. The corresponding input block \((L,w;w,C)\) satisfies \((L-b)C=(w\pm1)^2\), hence \(w=0\), \((L-b)C=1\), \(L\ne0\). The transverse block is \(bI\). Eliminating the last coordinate in the actual comparison gives
\[
sb\,dq^2=b\,dp^2+(L-b-s^2g^2/C)\,dz^2 .
\]
Write \(p_\perp=\sqrt{x}\,u,\ q_\perp=\sqrt{x+E}\,u'\) with \(x=N-z^2,\ E=N'-N-H\) and \(u,u'\) unit transverse vectors. Vanishing mixed terms imply \(\partial_z u'=0\) at fixed \(u\), since the transverse differential is onto. On taking \(z\) to infinity with generic \(u\), the aligned limit gives \(u'=u\) on matching the leading square roots.

An element algebraic over the \(u\) field is determined there because the place is trivial on those constants. Hence \(q_\perp=\sqrt{1+E/x}\,p_\perp\). This would have a pole over \(x=0\) at a nonzero transverse null vector if \(E\ne0\), impossible by integrality. Now \(s=1\) by transverse variation, and the \(dz^2\) equation is \(b(g^2-1)=(1-g^2)/C\), forcing \(L=b+1/C=0\). This excludes a changed parabolic axis.

\subsection{Three tests on the first metric difference}\label{sec:AFFINE:3}

We now have a fixed central or directed parabolic member, with spatial matrix \(D\) in \S\ref{sec:AFFINE:2}, and
\[
M=dq^tD\,dq-dp^tD\,dp,\qquad q^tDq-p^tDp=C
\]
for a constant \(C\) by polynomial growth. At each polar wall \(\nu\) the corresponding reflection preserves \(D\), so \(D\nu=d_\nu\nu\) with \(d_\nu\ne0\). In the parabolic case \(\nu\perp e\) and the transverse block is invertible. If a first momentum correction \(\tau^j W\) exists, \(k_1=2j-1\), the first scaled metric term is the symmetric differential \(M_1(n,n)=2n\cdot D\,dW_v(n)\) on \(v^\perp\). At a pole of order \(a\) with leading vector \(c_\nu\nu\), it has leading part
\begin{equation}
-2a c_\nu d_\nu\,(\nu\cdot n)^2/(v\cdot\nu)^{a+1},
\tag{\thesection.F5}\label{eq:AFFINE:F5}
\end{equation}
which is nonzero there. There must be a pole by negative homogeneity. Moreover \(v\cdot DW\) is constant, zero for \(j>1\), and
\begin{equation}
M_1(v,n)=-(k_1+1)n\cdot DW,\qquad
             M_1(v,v)=-2k_1 v\cdot DW.
\tag{\thesection.F6}\label{eq:AFFINE:F6}
\end{equation}
These follow by differentiating the constant pairing and using Euler homogeneity. At the radial pair the two formulas agree since \(v\cdot DW=0\) for \(k_1\ne1\).

\subsubsection{Proportionality to an ambient block}\label{sec:AFFINE:3.1}

The tensor \(M_1\) cannot be proportional to the restriction of a constant real symmetric matrix \(S\) of rank at least two. For scalar \(S\) the whole row \(M_1(v,n)\) vanishes, so \(DW\parallel v\), contradicted at a pole by the real leading vector of \(DW\). Otherwise the proportionality factor is a nonzero constant divided by \(v^t S v\) by \eqref{eq:AFFINE:F5}--\eqref{eq:AFFINE:F6}, forcing \(j=1\). At one wall \(v^t S v\) has at least a double zero at each conjugate point by \eqref{eq:AFFINE:F5}.

These exhaust its degree four on the parametrizing conic. Thus \(S=\alpha I+\beta\nu\nu^t\) with \(\alpha\beta\ne0\), and there is just one wall. Now \(W\) consists of a single axial summand by \eqref{eq:ANGLES:A2}, and \(M_1\) has rank one. But the restriction of this \(S\) to a generic \(v^\perp\) has rank two, since the metric has rank one there and the added form is nonzero on its radical. This proves the test.

In the rank-one alternative of \eqref{eq:AFFINE:F3} with \(\kappa h_0^2\ne0\), eliminate the last row of the actual difference (its last entry is a unit at the limit). For central \(B\) this gives
\[
\fitformula{.98}{
M=\frac{1-s}{s}
             \left(D-\frac{\kappa\ell\ell^t}{s-1+\kappa h_0^2}\right)
                  \quad\text{on }p^\perp.
}
\]
For parabolic \(B\) the parenthesis instead is
\(D-(\ell e^t+e\ell^t)/h_0-(1-s)ee^t/(\kappa h_0^2)\).
In both cases its limiting block has rank at least two, by central invertibility or by restriction to the transverse plane. It therefore does not vanish on the generic limiting hyperplane. Comparing the first change gives precisely the prohibited proportionality, including the immediate contradiction \(M=0\) if \(s=1\). Thus this case has no momentum change.

\subsubsection{The scalar spatial alternative}\label{sec:AFFINE:3.2}

Suppose now \(A^*=B^*+k\operatorname{diag}(I,0)\), \(k\ne0\). Necessarily \(s=1\), since the parabolic cross row fixes it, and otherwise a nonzero last diagonal in the actual difference would force the entire spatial difference zero, contrary to the limit. Hence
\begin{equation}
\det(k\,dp^2-M)=0.
\tag{\thesection.F7}\label{eq:AFFINE:F7}
\end{equation}
To compare the first correction with the scalar spatial term, we use the null parametrization \(V(a)\) of \S\ref{sec:CIRCLE:4}. In an oriented chart at infinity write
\[
\fitformula{.98}{
\begin{aligned}
 p&=tV+t^{-1}B,\qquad B=-N V''/2,\\
 q&=tV+t^{-1}(B+H)+t^{-3}J+O(t^{-5}).
 \end{aligned}
}
\]
Here \(B\) is a constant vector, \((V')^2=1\), \(V\cdot B=N/2\), \(B^2=V'\cdot B=0\). The aligned expansion gives \(H=\sum_\nu a_\nu\nu/(\nu\cdot V)\), with real combined first weights \(a_\nu\). In coordinates \((d\log t,da)\) one has \(dp^2=\operatorname{diag}(-N,t^2)\). The squared diagonal entries for \(dq\) are \(-N'+O(t^{-2})\) and \(t^2+O(1)\) by \(q^2=N'\), proving the trace limit in \S\ref{sec:AFFINE:2.1}.

For the \(D\)-metric let \(U=2B\cdot DH+H\cdot DH\). The constant difference gives \(2V\cdot D H=C,\ 2V\cdot D J=-U\), so direct differentiation yields
\[
\fitformula{.98}{
M_{00}=-C+4U/t^2+O(t^{-4}),\qquad
  M_{01}=-2V'\cdot D H+O(t^{-2}),\qquad M_{11}=O(1).
}
\]
The first two coefficients of \eqref{eq:AFFINE:F7} now give
\begin{equation}
C=k N,\qquad k U+(V'\cdot DH)^2=0.
\tag{\thesection.F8}\label{eq:AFFINE:F8}
\end{equation}
In particular \(H\ne0\). Choose the null chart to have the two zeros for a nonzero \(a_\nu\) finite. At either zero \((V'\cdot\nu)^2=1\), by the discriminant of \(\nu\cdot V(a)\) and \(\nu^2=1\). The double-pole coefficient in the second identity, with parameter \(V\cdot\nu\), is
\[
a_\nu^2 d_\nu(k+d_\nu).
\]
This is impossible because \(D+k I\) is invertible in the central case and invertible on \(e^\perp\) in the parabolic case, by invertibility of the ambient input form and the unchanged last column. This argument treats a spherical output and a nonspherical output at once.

\subsubsection{A spatial rank-one difference, including equality}\label{sec:AFFINE:3.3}

In the remaining rank-one case the last columns are the same. A nonzero cross row or a nonzero limiting spatial difference again gives \(s=1\). When the two central labels coincide and \(s\ne1\), one gets \(M=(1-s)D/s\), impossible for a first change by \S\ref{sec:AFFINE:3.1}. Thus for a nontrivial gap one must have
\begin{equation}
\fitformula{.83}{
\operatorname{rank}(\kappa\ell\ell^t-M)\le1
                             \quad\text{on }p^\perp .
}\tag{\thesection.F9}\label{eq:AFFINE:F9}
\end{equation}
If the constant term is nonzero, the first metric term vanishes on \(v^\perp\cap\ell^\perp\), by the minor with the first coordinate complementary to that kernel. This forces every first polar axis parallel to \(\ell\), by \eqref{eq:AFFINE:F5}. Indeed \(\nu\in\langle v,\ell\rangle\) on its wall would require the real projection of \(\ell\) on \(\nu^\perp\) to be proportional to a nonreal null line, or zero.

If the constant term is zero, \(M_1\) has rank at most one. Its value on \(v,v\) cannot vanish identically since then its entire row there would vanish, contradicting \eqref{eq:AFFINE:F6} at a pole. Thus \(j=1\) and
\[
M_1=-\sum_\nu c_\nu\,\nu\nu^t/(v\cdot\nu)^2,\qquad
              c_\nu=2 a_\nu d_\nu,\qquad \sum_\nu c_\nu\ne0 .
\]
In the minor on \(v,n\), multiply by \((v\cdot\nu)^2\) and take the value at this wall with \(\nu\cdot n\ne0\). It gives \(c_\nu\sum c_\mu=c_\nu^2\). Thus there is just one nonzero summand.

In either case the only possible first correction is a single axial summand. Indeed a first change at \(j>1\) with only one polar axis is impossible by the improved pole bound and the degree of the null conic, as in \S\ref{sec:CIRCLE:6}. Denote the axis by \(e_0\). Its first weight gives the total squared jump \(\delta=N'-N\ne0\). Subtract the law \(q_0\) of a single change along \(e_0\). Its exact metric change is
\[
M_0=-d_{e_0}\frac{\delta}{(p\cdot e_0)^2+\delta}\,e_0e_0^t .
\]
The comparison in \eqref{eq:AFFINE:F9} is now with a nonzero rank-one term along \(e_0\) of leading degree zero or one in \(\tau\). Any first further difference would have later order. As before the first further metric change must vanish on \(v^\perp\cap e_0^\perp\), and at a wall other than \(e_0\) its leading pole still has form \eqref{eq:AFFINE:F5}. Thus its only possible wall is \(e_0\). The pole bound after subtracting the pure subword again excludes it. This proves the exact single-axis law.

\subsection{Even roots and the last meridian}\label{sec:AFFINE:4}

If \(q=p\), then also \(G=0\) in the aligned chart by \S\ref{sec:AFFINE:2}, and the distinct ordinary affine sign is excluded by \S\ref{sec:QUADRICS:3}, test 1. Suppose henceforth the single-axis alternative of \S\ref{sec:AFFINE:3.3} holds. Write \(z=p\cdot e_0\). In the central case in a common centered frame the two spatial duals are
\[
D_A=\operatorname{diag}(D_\perp,l),\qquad
        D_B=\operatorname{diag}(D_\perp,m),\qquad lm\ne0.
\]
The common last entry is \(-1\). In the parabolic case \(e_0\perp e\). Choose the vertex of the output member as origin. The shared cross row is \(e\), the active transverse coefficient in the remaining orthogonal direction is \(c\ne0\), and the coefficients along \(e_0\) are \(l,m\ne0\). The two pulled duals have spatial difference
\[
\frac{(l-m)z^2+l\delta}{z^2+\delta}\, e_0e_0^t .
\]
On the geometric offset conic of the transported member its equation is already defined over rational \textbf{unoriented} angles, since the only changed coefficient is \(m z^2/(z^2+\delta)\), the cross row being unchanged.

We detail the necessary rational square condition. Take a determinant-one basis of homogeneous position with last vector \((p/p_*,0)\). The input discriminant in the complementary coordinates is, up to a constant, \(X^t\operatorname{adj}(D_*)X\), where \(D_*\) is the restricted dual in the dual frame. This is the complementary-minor identity for the two-column minor through the direction. At a rank-one addition \(a uu^t\) to the restricted output dual \(B_*\), on \(X^tB_*^{-1}X=0\) one gets
\[
X^t\operatorname{adj}(B_*+a uu^t)X
                =-a\det B_*\, (X^tB_*^{-1}u)^2 .
\]
The linear factor is nonzero generically and rational in the ordinary coordinates. Thus \(a\det B_*\) must be square on the direction field by geometric integrality. For the changed ambient dual, compute \(\det B_*\) by contracting its adjugate with \((p/p_*,0)\). Discarding a constant and the square of \(z/(p_*(z^2+\delta))\) gives two expressions that must be squares,
\begin{equation}
\fitformula{.83}{
\begin{array}{ll}
 ((l-m)z^2+l\delta)
        \big(p_\perp^tD_\perp^{-1}p_\perp+(z^2+\delta)/m\big),
                                       &\text{central},\\[2mm]
 ((l-m)z^2+l\delta)
        \big(y^2/c+(z^2+\delta)/m\big), &\text{parabolic}.
 \end{array}
}\tag{\thesection.F10}\label{eq:AFFINE:F10}
\end{equation}
Here \(y\) is the transverse coordinate orthogonal to \(e_0,e\) in the second formula. An actual root must be even under \(p\mapsto-p\).

In either formula at fixed generic \(z\), extend the coefficients algebraically. A square of the second factor on the projective closure of \(p_\perp^2=N-z^2\) is a linear square modulo the conic equation, by the regular-section argument of \eqref{eq:CIRCLE:C7}. In the central case
\[
\operatorname{diag}\left(D_\perp^{-1}-\lambda I,\, (z^2+\delta)/m+\lambda(N-z^2)\right)
\]
must have rank at most one, with \(\lambda\) a constant eigenvalue of \(D_\perp^{-1}\). In the parabolic case replace the first matrix by \(\operatorname{diag}(1/c,0)-\lambda I\). The last entry cannot vanish identically, as that would require \(\lambda=1/m,\ N'=0\). Thus the upper block is zero. This excludes the parabolic case directly and leaves \(D_\perp=c I\). For the resulting square in \(\mathbb C(z)\) this field is algebraically closed in the oriented function field since the generic transverse conic is geometrically integral. The product to test is
\[
((l-m)z^2+l\delta)((c-m)z^2+mN+c\delta).
\]
When \(l\ne m\) the first factor has two simple roots, so the factors must be proportional. When \(l=m\) either \(c=m\) or the nonconstant second factor would have to be proportional to \(z^2\), prohibited by evenness of the root in \eqref{eq:AFFINE:F10}. Hence
\begin{equation}
N'(l-c)=N(m-c).
\tag{\thesection.F11}\label{eq:AFFINE:F11}
\end{equation}
At most one full member is selected, since the gap fixes its axis and the transverse coefficient is different for different members of the output pencil.

We recall the lower-rank qualification. If alongside this member a different family is visible, it must be an inner cone and the full member a sphere about its vertex. The gap has zero action in this centered frame. The two geometric offset lines of the cone split the acting full conic test only if each is tangent to the acting offset conic in its projective plane. Indeed restriction to a line must have rank at most one. Both pass through the center of the acting conic.

Its dual on the two linear forms with constant coefficient zero is \(n^tD_A n\) on \(p^\perp\). Since in this case \(c=m\), \eqref{eq:AFFINE:F11} gives \(l=c\), so \(D_A=c I\). The corresponding two tangency directions would be the nulls in that plane, impossible in the aligned limit, since \(cI|_{v^\perp}\) has a repeated root, while the output cone restriction has two distinct roots at a generic null. Thus this additional family is absent.

\subsection{An actual norm and the obstruction at a meridian}\label{sec:AFFINE:5}

To see how the pulled-back tangent meets the acting one, we restrict to a meridian with transverse and axial coordinates \(X,Y\). We write the line as \(X-bY=L\), with \(p=(bz,z)\), \(z^2=N/(1+b^2)\), and put \(\eta=\delta/N'\ne0,1\). By \eqref{eq:AFFINE:F11} the pulled-back tangent and the acting determinant there satisfy
\begin{equation}
L^2=\frac{c+l b^2}{1+\eta b^2},\qquad
            c+l b^2-L^2=\eta b^2 L^2 .
\tag{\thesection.F12}\label{eq:AFFINE:F12}
\end{equation}

\begin{remark}[A genuine norm at two physical levels]\label{rem:split}
The arithmetic condition left by splitting is sharp for the norm. To see this on the full line space, take the foot in the plane through the center perpendicular to the axis of the jump. Write \(z\) for the axial momentum, \(x,u\) for the transverse position and momentum there. Put \(w=x\cdot u/c\), \(H=x^2/c-1\). With the same momentum scale the two discriminants are
\[
\fitformula{.98}{
d_A=w^2-H\left(\frac{N-z^2}{c}+\frac{z^2}{l}\right),\qquad
 d_{B,g}=w^2-H\left(\frac{N-z^2}{c}+\frac{z^2+N'-N}{m}\right).
}
\]
In physical coordinates these have the displayed values, and in ratios divide by the square of the common component. Under \eqref{eq:AFFINE:F11} they satisfy
\begin{equation}
\fitformula{.83}{
d_{B,g}=Jd_A+(1-J)w^2,\qquad
        J=\frac{N'l}{Nm},\qquad 1-J=\frac{c(N-N')}{Nm}\ne0.
}\tag{\thesection.F13}\label{eq:AFFINE:F13}
\end{equation}
Thus \(d_{B,g}\) is a norm on the actual ratio field with complex constants. Use \(\sqrt{1-J}\,w+\sqrt{-J}\sqrt{d_A}\), with the ratio convention throughout. This is why the orbit equation in \eqref{eq:AFFINE:F1} is independently necessary.

For example take \(N=1,N'=2,c=1,l=2,m=3\). This is allowed even with just the two physical levels, for \(\mu=1/2,\lambda_{\mathrm{L}}=0\). At \(b=1\) one of the two acting intersections is the axial vertex. Reflection there sends the line back into \eqref{eq:AFFINE:F12}. A single regular fiber can therefore be misleading even after testing the norm. At \(b=2\) both orders fail to give a one-step link. These are incidence examples, with no claim of a closed physical ray.
\end{remark}

\subsubsection{Exclusion by the fifth-order jet}\label{sec:AFFINE:5.1}

Here is a direct proof of isolation on the ordered cover. It needs neither a global parametrization of the tested prime nor a recurrence for the degree of its translates. The origin of the parameter on the meridian is a good tangent. Work over complex constants, allowing the semiaxes to have either squared sign. Parametrize the acting conic by
\[
P(t)=(\sqrt c\cos t,\sqrt l\sin t).
\]
Choose \(L\) near \(\sqrt c\) in \eqref{eq:AFFINE:F12}, with \(b\) near zero. The two ordered determinations then meet on the diagonal \(t_0=t_1=0\). For the chord \(P(t_i),P(t_{i+1})\) it is convenient to use the mean and half-difference \(s_i=(t_{i+1}+t_i)/2,\ \alpha_i=(t_{i+1}-t_i)/2\). A direct calculation gives
\[
b_i=-\sqrt{c/l}\tan s_i,\qquad
 L_i=\sqrt c\,\cos\alpha_i/\cos s_i .
\]
Thus a selected meridian chord is given by
\begin{equation}
\tan s_i=r\tan\alpha_i,\qquad
              r^2=l/(c\eta),\qquad r\ne0,\quad r^2\ne1 .
\tag{\thesection.F14}\label{eq:AFFINE:F14}
\end{equation}
The last exclusion follows from \(l-c\eta=m(1-\eta)\ne0\).

Use the signed unit direction proportional to \((-\sqrt c\sin s_i,\sqrt l\cos s_i)\) with the same choice of unit factor near zero. The two contractions with \((\cos t/\sqrt c,\sin t/\sqrt l)\) are opposite. Reflection at the second endpoint reverses this contraction. Thus
\begin{equation}
\fitformula{.83}{
u=\frac{\sin\alpha_i}{\sqrt{1+q\sin^2 s_i}},\qquad q=c/l-1,
        \qquad s_{i+1}-s_i=\alpha_i+\alpha_{i+1}
}\tag{\thesection.F15}\label{eq:AFFINE:F15}
\end{equation}
is the recurrence with one signed invariant \(u\). These are regular power-series equations also for negative iterates. The linear coefficient of the equation for the next mean is one at zero. Each branch in \eqref{eq:AFFINE:F14} has uniformizer \(u\), with \(s_i=ru+O(u^3)\). This use of an oriented chord is only local, with no change to the residue field in \eqref{eq:AFFINE:F10}.

An identity of a shifted lift with a tested lift at index \(j\ne0\) would force the ending leading coefficient \(r+2j\) to be \(r\) or \(-r\). Only \(r=-j\) is possible. In particular \(j^2\ne1\). We give the two higher comparisons, retaining the full dependence on \(j\). Write \(x_i=r+2i\) and
\[
s_i=x_i u+y_i u^3+z_i u^5+O(u^7).
\]
Only odd powers occur by uniqueness and symmetry. At a selected end the cubic coefficient must be \(B_3(x_i)\). On the entire path \(y_i-P_3(x_i)\) is constant, where
\[
B_3(x)=x/2+(q/2-1/3)x^3,\qquad
 P_3(x)=q x^3/6+(2q+1)x/6 .
\]
Indeed the cubic coefficient of \(\alpha_i\) in \eqref{eq:AFFINE:F15} is \(a_3(x_i)=q x_i^2/2+1/6\). Expanding \eqref{eq:AFFINE:F14} gives \(B_3\), and \(P_3(x+2)-P_3(x)=a_3(x)+a_3(x+2)\). At the two ends \(x_0=-j,x_j=j\), so oddness requires
\[
0=P_3(j)-B_3(j)=(1-q)j(j^2-1)/3 .
\]
The cubic comparison leaves only \(q=1\), equivalently \(c=2l\), so we must go to fifth order. Since \(y_i=(x_i^3+3x_i)/6\) for all \(i\), the fifth coefficient of \(\alpha_i\) becomes
\[
\fitformula{.98}{
a_5(x_i)=x_i y_i-7x_i^4/24+x_i^2/4+3/40
              =-x_i^4/8+3x_i^2/4+3/40.
}
\]
Expanding \eqref{eq:AFFINE:F14} and solving the same difference equation at order five gives
\[
\fitformula{.98}{
B_5(x)=x(-17x^4+30x^2+15)/40,\qquad
 P_5(x)=x(-3x^4+10x^2+77)/120 .
}
\]
Here \(z_i=B_5(x_i)\) at selected ends and \(z_i-P_5(x_i)\) is constant since \(P_5(x+2)-P_5(x)=a_5(x)+a_5(x+2)\). The required equality would give
\begin{equation}
0=P_5(j)-B_5(j)=2j(j^2-1)(3j^2-2)/15,
\tag{\thesection.F16}\label{eq:AFFINE:F16}
\end{equation}
impossible for this integer. Thus neither ordered lift can return at any nonzero index, including a return to the opposite order.

To pass to the original divisor, its offset conic is smooth at a generic point of the meridional branch and the acting determinant is a unit there by \eqref{eq:AFFINE:F12}. The two rational determinations of the acting sign at the prime therefore extend to those points by normality. They give the two orders in the calculation. The ordered chart can use a marked contact and a direction. At the limiting diagonal the normal is nonisotropic and the line quadratic has nonzero leading coefficient.

Reflection and the switch to the other root are regular with regular inverses there, and the limiting marked tangent is fixed. Thus each prescribed finite string of shifts is regular on a neighborhood of the generic lifted branch. The only possible direction-only odd factors lie on the characteristic of the acting spatial form, by rank three of the offset equation elsewhere. That characteristic misses the limiting tangent direction. An ambient link to another odd prime would therefore specialize to the prohibited link in \eqref{eq:AFFINE:F14}. This proves the contradiction in \eqref{eq:AFFINE:F1} using valuations of the ambient prime. The unknown rational function \(g\) itself is never specialized.

This proof used the correction-free norm equation. In \S\ref{sec:CIRCLE:3} a spherical active sign always has \(b_j^*=1\), so its equation \eqref{eq:CIRCLE:C5} satisfies precisely that condition.
\end{proof}
\clearpage
\section{Cylindrical and mixed-rank line norms}\label{sec:CYLNORM}
When an offset form drops rank, the comparison of two invertible matrices no longer applies directly. We first determine the possible ranks on the effective spans. This separates the case of two cylinders with a common active plane from the comparisons between different ranks.
\subsection{Effective dual forms}\label{sec:LOWRANK}\label{sec:LOWRANK:1}
Let \(A\) be an active sign at the terminal cut \(K_b\). We apply \eqref{eq:RANK3:R1} and the residue test to an actual class whose geometric odd offsets agree after one gap with selected visible pairings. By (M) none matches the actor. We pass to closed direction coefficients only to compute ranks. Both splitting and orbits must be tested back over \(K_b\).

In homogeneous offset coordinates \((P\bmod p,1)\) invert the primal matrix on its effective span of linear forms. Up to common factors the dual forms are

\begingroup\small\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.28\linewidth}>{\raggedright\arraybackslash}p{0.29\linewidth}>{\raggedright\arraybackslash}p{0.34\linewidth}@{}}
\toprule
\textbf{Label} & \textbf{Space of dual coordinates} & \textbf{Dual quadratic} \\
\midrule
\endhead
Full affine (nonsingular projective) & \(n\perp p,\ h\) arbitrary & restriction of the inverse homogeneous form \\
\addlinespace[3pt]
Cylinder with active plane \(U\) & \(n\in U\cap p^\perp,\ h\) arbitrary & same formula on \(U\), using the effective radius for a circle \\
\addlinespace[3pt]
Cone at \(O\) & \(n\perp p,\ h=O\cdot n\) & \(n^tD n\) for the inverse spatial matrix \\
\bottomrule
\end{longtable}
\endgroup

The dual row means \(n\cdot P=h\). The first two assertions follow by eliminating the line parameter in the homogeneous equation. For the last, the normal of the motion plane through \(O\) is \(m=(P-O)\times p\), and tangency means the line of generators in this plane is tangent to the projective conic. Its equation is \(m^tD m=0\). In a cylinder the finite factors are two parallel lines or one line for a parabola, the remaining factor then being at infinity. The two cone lines meet at the vertex offset. The dual-coordinate change is \((n,h)\mapsto(dq_p n,h-dG_p(n))\).

If the selected label \(B\) is full affine, its conic is geometrically integral. A square of the acting determinant on it implies \(L_A-\alpha L_B=l^2\) for the primal equations, \(\alpha\ne0\), by \S\ref{sec:CIRCLE} \eqref{eq:CIRCLE:C7}. If \(A\) has rank two, the added vector \(l\) in \(L_B\) is independent of its effective two coordinates, so the dual form of \(B\) restricts to a multiple of the dual of \(A\) on those coordinates.

If \(B\) has lower rank, restriction of \(L_A\) to each finite line of \(B\) must be square. For full affine \(A\) this says precisely that the transported row of each such line is isotropic for \(A^*\). For rank-two \(A\) it says the line passes through the intersection of the acting lines in the homogeneous offset plane, including that point at infinity for a cylinder. Indeed two independent linear forms on a projective line have nonsquare product.

The aligned limit of the row change is the identity at generic null \(v\), also with passive radicals. Both shifted circular types have their ordinary limiting radius since \(v_U^2\ne0\) generically. We obtain the following alternatives.

\begin{enumerate}
\item With rank two on both sides the labels are either cylinders in the same active plane or cones with the same vertex. For cylinders the limiting directions of the rows span the active plane, also with just the finite parabolic factor. A cone and a central cylinder cannot match these line intersections. A parabolic finite line cannot pass through a common vertex for all limiting active directions.

Two cones must have identical limiting vertex offsets, and for varying \(v\) this identifies the vertices. For the two cylinders the input derivative in \(U\cap p^\perp\) maps into \(U\cap q^\perp\), by the row condition at finite direction. Hence \(q_Z=S(z)\) for \(Z=U^\perp\), exactly as required in \S\ref{sec:CYLNORM:1}. Apply that proof for cylinders.
\item For a cylinder and a full affine form, the constant restriction of the latter dual to \(n\in U,h\) arbitrary is proportional to the homogeneous inverse of the ordinary directrix. Indeed at the limit the two restrictions are proportional on the binary spaces \(n\in U\cap v^\perp,h\) arbitrary. With the cylinder as output the larger form vanishes on the varying dual conic of its finite tangents, which already proves the result even for a parabola.

With the cylinder as input, proportionality on each binary space implies the proportionality is constant because the difference has determinant zero on the ternary space by rank at most two, giving finitely many scalars since the cylinder inverse is nonsingular. A fixed difference vanishing on infinitely many planes is zero. The larger restriction to the ternary space has rank at least two so is not identically zero. In particular both types are central or both parabolic by the \(h^2\) coefficient. A full central inverse has the form \(n^tD n-(h-O\cdot n)^2\). The projected center is therefore the cylinder center.
\item For a cone and a full affine form the constant restriction to \(h=O\cdot n\) is proportional to the nonsingular indefinite spatial dual of the cone. With the cone as input this is the same rank argument over the infinitely many \(v^\perp\). With the cone as output use its two finite lines, whose normals sweep the dual conic. The restriction has rank at least two. This is independent of any nonsingularity of the limiting full primal equation.
\item Two full affine forms are treated in \S\ref{sec:AFFINE}, with the other ranks in the same selected support accounted for below. A terminal list of full labels has just an affine pencil, a cone pencil, or the combination of a common-vertex cone pencil and concentric spheres. Any list containing a cylinder consists entirely of that family.
\end{enumerate}
\subsection{Assumptions and the angular map}\label{sec:CYLNORM:1}

For a common active plane take the acting field \(K_b=K\mathcal B_Z\). Select conics \(B\) in one active pencil or circular pairings with possible shifts at a common center. Use the oriented passive value for radii and collect every continuation through a passive law. Two necessary conditions remain.

\begin{itemize}
\item Every selected finite prime must split, since (M) separates it from the actor.
\item Equation \eqref{eq:RANK3:R1} excludes a single odd divisor on a regular infinite orbit, including all directional contributions.
\end{itemize}

Both properties persist on orienting and on adjoining the algebraic closure of the constants over the generic axial momentum \(z\). The extension is étale at generic nonangular primes. We work on this slice with \(\rho^2=N-z^2\), \(p=(x,z)=(\rho u,z)\), \(u=(\cos\theta,\sin\theta)\). A generic passive foot is free. All projected divisors below have that free coordinate. It is translated by a rational function on an ordered step, including \eqref{eq:RANK3:R3}, so none of the projected valuation calculations loses degree in that direction.

By rank inclusion, \(q_Z=S(z)\) as in \S\ref{sec:BRANCHES} \eqref{eq:BRANCHES:B7}. At the center of the output pencil, or at the common focus of parabolas, we also have
\begin{equation}
y=q_E=\rho' u(\phi),\quad (\rho')^2=\rho^2+E,\qquad
                            \partial_\theta G=0
\tag{\thesection.Y1}\label{eq:CYLNORM:Y1}
\end{equation}
for the aligned action \(G\). Indeed the conjugates over the passive field preserve the selected geometric support. By (M) their relative active maps are real isometries permuting the matched conics, with remaining law passive. These preserve the common center or focus. For central blocks \(D_0+bI\) trace distinguishes \(b\). For parabolas the focus and axial line are intrinsic. Proposition~\ref{prop:angular} on the passive slice proves \eqref{eq:CYLNORM:Y1} and the Laurent order bound for each invariant polynomial.

Any active conic pairing can now be considered in the ordinary oriented active line coordinates. In particular a circular pairing with radius \(R\) and shift \(\kappa\) uses effective radius \(R\sqrt{1+\kappa/\rho^2}\) on its own side. On this plane \eqref{eq:RANK3:R3} acts by the ordinary circle rotation at that radius. Henceforth the oriented offset of a line through \(P\) is \(P\cdot Ju\). The transported offset from a branch with support function \(H_B(\phi)\) equals \((\rho'/\rho)H_B(\phi)\phi_\theta\), measured at the output origin. Translating to an acting origin adds just a fixed linear functional of \(Ju\).

\subsection{Why the shifted divisors are ordinary at their generic points}\label{sec:CYLNORM:2}

On a common finite curve of angle and position data the oriented form \(\rho H\,d\theta\) is preserved modulo exact differentials by each gap and each step. This follows from the impulse derivative, or \eqref{eq:BRANCHES:B8}. When following the ordered active action alone the ordinary circle or conic law has the same property. On every moving component of an output tangent it is nonexact even after finite pullback.

For the circle and parabola the explicit logarithmic forms in \S\ref{sec:BRANCHES:5.1} have nonzero residues. For a central noncircle the form is, up to a constant and an exact term, \(Y\,dw/w^2\), with \(Y^2=P(w)\) an even quartic with four simple roots and nonzero extreme coefficients. If it were exact, take an odd primitive under \(Y\mapsto-Y\). It equals \(f(w)Y\) and has poles of order at most one only over zero and infinity. At a branch root a pole of \(f\) would still give a pole, so \(f=c/w\). Comparing the extreme coefficients of \(c(wP'-2P)/2=P\) is impossible. A finite pullback can be exact only if the original is, by normalized trace.

Consequently a line component so obtained cannot have constant direction, or pass through a fixed point, after any number of ordinary ordered advances. Both cases give an exact form. This also justifies iteration. A fixed mark at infinity would give constant direction. A constant tangent mark, a mark with isotropic normal, or a marked pencil through a singular point would have fixed point or direction.

If the advancing line were identically tangent to the acting conic, reversing at that marking shows the initial line already tangent to it, excluded by (M). Thus all advances and their inverses are regular at the generic ordered divisors used here, and no directional term can interfere. A nonconstant active projection stays nonconstant after adjoining the passive foot, which is a free variable.

Write \(D_A\) for the homogeneous dual conic in line coordinates \([a:b:c]\) and let \(\lambda=D_A/(a^2+b^2)\) with a fixed scaling. The ordered step preserves this level by the squared normal pairing. A constant level with moving nonexact lines can consist only of another nonsingular member of this pencil. Indeed a degenerate member is made of lines in the dual plane, equivalently fixed point pencils or fixed directions. If the gap is passive, a constant level would therefore have been collected already. Equality of effective circular members at generic \(z\) implies equality of both radius and shift. For a nonpassive gap we exclude constant level directly in \S\S\ref{sec:CYLNORM:4}--\ref{sec:CYLNORM:5}.

For the direction degrees we use \S\ref{sec:CYLNORM:3}. On a passive gap the ordinary conic calculation of Corollary~\ref{cor:orbits} suffices. We treat the nonpassive case by separating the two output types.
\subsection{A nonpassive gap with noncircular output}\label{sec:CYLNORM:4}

When \(B\) is not circular, the conjugate relative active isometries in \S\ref{sec:CYLNORM:1} are diagonal by signs in its principal axes. This uses the two distinct central eigenvalues or the distinguished axial line of a parabolic family. Thus
\begin{equation}
y_i^2=x_i^2+E_i,\quad i=1,2
\tag{\thesection.Y4}\label{eq:CYLNORM:Y4}
\end{equation}
with real constants independent of \(z\). In fact the differences are polynomial functions on each oriented input angular circle by integrality and invariance, and bounded at both ends on the aligned determinations, hence constant there. Their limiting values are independent of \(z\). In the active-infinity expansion the leading correction at a nonpassive step is \(\Delta\nu/(2x\cdot\nu_E)\), while the passive steps do not affect the active coordinates.

Multiplication by \(2x_i\) and passage to either end gives that independence. Reality follows also from the real coefficients at the generic-null chart. The possibility of a sign change of the axial component of an output parabola is allowed. At least one \(E_i\ne0\), since otherwise alignment and \eqref{eq:CYLNORM:Y1} give passivity.

There are at most two offsets for a given projective direction on any one of these curves. More precisely, put
\[
\fitformula{.98}{
r=x_2/x_1,\quad X=1+(E_1/\rho^2)(1+r^2),\quad
  Y=r^2+(E_2/\rho^2)(1+r^2),\quad h=P_2-rP_1
}
\]
in the centered or focus frame. Since \(\phi_\theta=x_1x_2/(y_1y_2)\), the equations are
\begin{equation}
\fitformula{.83}{
\begin{array}{ll}
  \text{central:}& h^2=r^2\,\dfrac{aY+bX}{XY},
          \qquad ab(a-b)\ne0 ,\\[3pt]
  \text{parabolic:}& h^2=c^2\,\dfrac{r^2(1+r^2)^2}{X Y^2},
          \qquad c\ne0 .
 \end{array}
}\tag{\thesection.Y5}\label{eq:CYLNORM:Y5}
\end{equation}
For the parabola take the axis along the first coordinate and include the factor \((\rho')^2/\rho^2\) in \(c\). The equation may split into individual signed branches. We only use the components actually selected. The coefficients \(a,b\) are nonzero constants independent of the passive parameter, which varies generically. Translations of the acting origin add a linear expression to \(h\).

At \(r=\pm\mathrm i\), \(X=1,Y=-1\). The offsets are analytic in the regular projective direction there, including the two separate germs if a plane model has a node. Thus all null zeros and poles of the slope \(\eta\) are \textbf{simple} on every normalized projective curve. Every component has at least two distinct nonisotropic finite directions with offset poles. For a central branch take the roots of either changed \(X\) or changed \(Y\).

Each such quadratic has two distinct finite nonzero roots, disjoint from the other and from the numerator, since \(\rho^2\) varies. The numerator \(aY+bX\) gives another pair of simple branch values. Thus the central direction double cover has genus at least one by Riemann--Hurwitz. For a parabolic branch, if \(E_1\ne0\), both roots of \(X\) and the roots of \(Y\) give poles, with the latter contributing \(r=0\) if \(Y=r^2\).

This gives at least three places. If \(E_1=0\), the direction degree is one and the two roots of \(Y\) give poles. A vertical nonsingular conic has at most one finite nonisotropic direction with a pole in this representation. A central member has none, and a parabola has only the axial one. Thus the curves are nonvertical.

Suppose a link between two ordered loci exists. Project to the projective direction data. By \S\ref{sec:ADVANCES:4} it suffices to exclude a positive shift between two split lifts there. On a common normalization their degrees satisfy \(1\le r_0,r_l\le2\) for the nonzero shift \(l>0\). By convexity \(r_1\le2\). The intermediate position \(t_1\) is nonconstant. All positions \(t_i\) and the directions here are functions on this same curve, even if an additional orientation was used to verify convexity.

\begin{itemize}
\item For a central noncircle \(A\) we must have \(e_1=1\) and \(r_0=r_1=2\) by \eqref{eq:CYLNORM:Y2}. Thus the curve is rational. This contradicts the genus bound for a central target. A parabolic target of degree two has at least three distinct poles of the offset. The point \(t_1\) belongs to its incident line and must be at infinity at each such pole, impossible for a degree-one map to a conic having only two points at infinity.
\item For a parabolic \(A\), \(e_1\le2\). If \(e_1=2\), equality \(2e_1=r_0+r_1=4\) implies no cancellation in the product in \eqref{eq:CYLNORM:Y2}. Since \(\eta_0\) has two simple zeros and two simple poles, \(m_1\) has exactly those zeros and poles, each simple. Hence \(m_1\) is proportional to \(\eta_0\). Its degree-one dependence on \(t_1\) makes this contact, and thus the original ray, a rational function of direction, contradicting \(r_0=2\) on a split lift. For \(e_1=1\) even two poles are impossible since the parabola has a single point at infinity.
\item For a circular \(A\), choose the convention \(s_i=t_i t_{i+1}\) in \S\ref{sec:CYLNORM:3}, proportional to the null slope or its reciprocal. Writing \(d=\deg\xi>0\), we deduce from \(s_1=s_0\xi^2\) that \(2d\le r_0+r_1\le4\). We also have the parity constraint \(\operatorname{div}s_0\equiv\operatorname{div}\xi\) modulo two. If \(d=1\), simplicity of the zeros and poles of \(s_0\) gives \(s_0\) proportional to \(\xi^{\pm1}\). If \(d=2\), equality in the degree triangle inequality gives opposite orders of \(s_0\) and \(\xi\) wherever both occur. The two zeros and two poles of \(s_0\) exhaust the orders of \(\xi\) by parity, so \(s_0\) is proportional to \(1/\xi\). Either conclusion fixes \(t_0\) or \(t_1\), excluded in \S\ref{sec:CYLNORM:2}.
\end{itemize}

\subsection{A nonpassive gap with circular output}\label{sec:CYLNORM:5}

In the output center frame the active line intercept is
\begin{equation}
H=P\cdot Ju=\pm K(z)\phi_\theta,\qquad
        K(z)=R\sqrt{(\rho')^2+\kappa}/\rho\ne0 .
\tag{\thesection.Y6}\label{eq:CYLNORM:Y6}
\end{equation}
The square \(\phi_\theta^2\) is rational on the oriented input circle over the passive constants, since relative output matrices are orthogonal. At both angular ends \(w=0,\infty\) it is regular with value one by the leading angular expansion of \S\ref{sec:BRANCHES:5}. It has a finite nonzero pole somewhere. Otherwise it is constant, giving \(w'=K_0 w^{\pm1}\) and hence passivity by the two-end calculation in \S\ref{sec:BRANCHES:5.1} and \eqref{eq:CYLNORM:Y1}.

Each normalized component of \eqref{eq:CYLNORM:Y6} is unramified at both ends and has a pole above each pole of the square. Its affine intercept in a regular null-slope chart is finite with a nonzero term of order one in \(w\) or \(1/w\), respectively, since one divides by an active component with a simple pole. Translation adds a constant plus terms of order at least two in the local null parameter \(w\) or \(1/w\), since the projective slope varies to second order. Its nonconstant part cannot cancel the odd term. These facts exclude a vertical noncircle. A vertical circle would have no finite nonisotropic pole.

Use the \textbf{oriented} active chart in this paragraph. The ordered lift at \(A\) is split there by the residue hypothesis. At a noncircular actor an incident limiting line with null direction has finite contact positions, since the real homogeneous quadratic part does not vanish there. It cannot be an isotropic tangent. Indeed in the null-slope chart the discriminant at such a tangent is a simple function of the intercept, because the restriction of the dual to the direction pencil has a simple finite root there (two distinct finite roots at a central noncircle and one at a parabola).

The linear term just found would give order one in the local unit angle, contrary to splitting on the oriented curve itself. In \eqref{eq:CYLNORM:Y2} at an initial zero of \(\eta_0\), \(m_1\) therefore cannot vanish, and at a pole it cannot have a pole. Thus the absolute order of \(\eta_1\) is at least that of \(\eta_0\) at every angular end, with the opposite sign. Equality of total degrees would make \(\eta_0\eta_1\) constant by its divisor, fixing \(t_1\). This proves strict increase \(r_1>r_0\).

For a circular actor the signed distance to its center divided by its effective radius is, up to sign, \((\sqrt{\xi}+1/\sqrt{\xi})/2\). At an angular end this is bounded if the centers agree, and otherwise has pole order the absolute order of \(w\), since their center difference is real nonzero. Therefore \(\xi\) has order zero or absolute order that of \(s_0\), as \(s_0\) is proportional to \(w^{\pm2}\). In \(s_1=s_0\xi^2\) the absolute order at each end is at least the original one. There is an additional nonzero order at a finite nonisotropic pole of \eqref{eq:CYLNORM:Y6}. This proves strict increase again.

The same argument holds in the reverse direction, with the opposite ordering at the terminal end. Convexity excludes a link between two such components, since the sequence cannot strictly increase from both ends. All selected members are circular in this case, so there is no remaining type of nonangular component with which to link.

\subsection{Conclusion}\label{sec:CYLNORM:6}

In each case a selected prime has an infinite two-sided orbit of distinct ordered divisors disjoint from all the other odd orders, including any directional ones. All statements at the generic points survive the harmless free passive foot extension. The parity sum in \eqref{eq:RANK3:R1} gives a contradiction. Thus (N) holds in the equal-cylinder case, including an altered acting radius or selected shifted circular radii.

\subsection{Angular conjugations and the cylinder as output}\label{sec:LOWRANK:2}
For full output, angular conjugates over the oriented input with any acting passive field preserve the union of geometric primes. Group affine members by their irreducible conics and cone members by line pairs, since (M) matches both lines from one. Apply Proposition~\ref{prop:angular} to the collection. Each central dual block is fixed by trace in \(D_0+bI\). A single cone is fixed at its vertex and its spatial dual matrix is preserved, since the proportionality scalar is real and its cube is one by the determinant.

With a cone on the other side there is at most one selected full affine member, since the restrictions of two would differ by a nonzero multiple of the spatial metric and be proportional to a common nonscalar indefinite form. With a cylinder on the other side this uniqueness follows from the nonzero common last row in the binary restrictions before varying \(v\), and the metric difference. With a full affine actor there is at most one selected cone by the same indefinite-form argument. We use a separate discussion for an entire cone pencil in \S\ref{sec:LOWRANK:6}.
For a single selected paraboloid take its vertex as origin and write the dual as
\(n^tDn+2h\,e\cdot n\), with \(e\) unit, \(De=0\) and \(D\) nonsingular on \(e^\perp\). The cross row determines only the \emph{line} of \(e\). Indeed an isometry \(X\mapsto RX+d\) sends \((n,h)\) to \((Rn,h+d\cdot Rn)\). Comparison up to a scalar gives, with \(u=R^td\),
\[
 R^te=\sigma e,\qquad \sigma=\pm1,\qquad
 R^tDR+\sigma(ue^t+eu^t)=\sigma D .
\]
The mixed and axial entries give \(u_\perp=0\) and \(2u\cdot e=0\). Hence the vertex is fixed and \(R^tDR=\sigma D\). A hyperplane reflection reversing \(e\) would have to reflect across \(e^\perp\), which preserves the nonzero transverse block \(D\). Consequently every hyperplane reflection in this group fixes \(e\).

\emph{Full input.} By Proposition~\ref{prop:angular}, the invariant axial square satisfies \((e\cdot q)^2-(e\cdot p)^2=H\) for a constant \(H\). Put \(V=p/p_*,\ Y=q/p_*,\ \tau=p_*^{-2}\). Since both scaled momenta reduce to \(v\),
\[
 e\cdot(Y-V)=\frac{\tau H}{e\cdot(Y+V)}
            =\tau\frac{H}{2e\cdot v}+O(\tau^2).
\]
Choose the scaling component nonzero at the wall \(e\cdot v=0\). If \(H\ne0\), the pole there forces reflection across \(e^\perp\) into the group by Proposition~\ref{prop:angular}. The single-member comparison above rules out this reflection. Thus \(H=0\), and alignment selects \(e\cdot q=e\cdot p\), whose right side is fixed by every conjugate. Since \(q\) is generic, each actual linear part fixes \(e\) and therefore preserves \(D\). This argument requires one preserved member and leaves the paired labels of \S\ref{sec:AFFINE:2.1} separate.
With the fixed output point as common origin, the action vanishes at full input and is constant in the active angle at cylindrical input, by the two descent assertions. In the latter case first vary the passive parameter in the differential, then specialize.

For a full affine actor and cylindrical output in \(U\), relative conjugates act orthogonally in real active coordinates with center or focus translation by \S\ref{sec:BRANCHES:5}. Thus \(q_U^2\) is invariant and the same polynomial argument gives constant \(q_U^2-p_U^2\). Hence \(q_Z\) is algebraic in \(z=p_Z\) and \(dq:U\cap p^\perp\to U\cap q^\perp\) is invertible. Isotropy of the pulled row for the dual restriction to \(U,h\) identifies each selected finite offset hyperplane with an actual tangent of the constant projected directrix of \S\ref{sec:LOWRANK:1}. One match gives passivity and zero shift by \S\ref{sec:BRANCHES:5.1}. The resulting ordinary cylindrical prime modulo directions is excluded in \S\ref{sec:LOWRANK:5}.

\subsection{A cylindrical actor and a full affine output}\label{sec:LOWRANK:3}

\subsubsection{A passive momentum law is forced}\label{sec:LOWRANK:3.1}

In the centered or vertex frame of \S\ref{sec:LOWRANK:2} the full output dual takes the form \(n^tD n-h^2\) for a central member and \(n^tD n+2h(e\cdot n)\), \(De=0\), for a paraboloid at its vertex. In the latter case \(D\) is nonsingular on \(e^\perp\).

Let \(Z=U^\perp\) be the passive axis and \(q_{\rm pas}\) the output of the passive subword of \S\ref{sec:ANGLES:2}. We first determine which components of the scaled output \(Y=q/p_*\) can have poles at a nonpassive wall \(v\cdot\nu=0\), \(\nu_U\ne0\). There \(v_Z\ne0\), since a nonzero real active projection cannot annihilate a nonzero null vector in \(U\). We may therefore scale by \(p_*=p_Z\) here. Both active null coordinates are units, their product being \(-v_Z^2\) at the limit.
The passive coefficients have Laurent expansions with only powers of \(v_Z\) in their denominators, since \(\sqrt{z^2+c}/z\) expands in \(\tau/v_Z^2\). The local proof of Proposition~\ref{prop:angular} therefore applies unchanged at a nonpassive wall. The passive radicals are already regular there. Every possible polar reflection fixes \(e\) in the parabolic case by \S\ref{sec:LOWRANK:2}, so \(e\cdot Y\) is regular to every order.

For a paraboloid keep the scaled passive coordinate fixed and nonzero. A first nonzero coefficient of \(e\cdot(q-q_{\rm pas})/p_*\) would now have no finite pole on the active circle, since \eqref{eq:ANGLES:A2} allows only the walls just considered. At both active infinities each nonpassive increment tends to zero coefficient by coefficient because its real active projection pairs nontrivially with each null direction. The passive steps limit to those of the passive subword by \S\ref{sec:ANGLES:2}. The coefficient therefore extends to the completed rational circle and vanishes at both ends, so is zero. We conclude that
\[
 e\cdot q=e\cdot q_{\rm pas},\qquad
 e\cdot dq(n)=e\cdot n\quad(n\in U\cap p^\perp).
\]
Indeed \(q_{\rm pas}=(p_U,S(z))\) belongs to the input and passive field. The first equality thus forces every actual conjugate to fix \(e\), by genericity of \(q\), and hence to preserve \(D\).

On \(n\in U\cap p^\perp\) the action derivative satisfies \eqref{eq:CYLNORM:Y1} by \S\ref{sec:LOWRANK:2}. The comparison scalar of \S\ref{sec:LOWRANK:1} is therefore fixed by the same last row as at the null limit. Thus
\begin{equation}
(dq\,n)^t D(dq\,n)-n^t D n
                        = R^2\kappa\, n^2/p_U^2 ,
\tag{\thesection.L1}\label{eq:LOWRANK:L1}
\end{equation}
where the right side is zero except for an altered circular actor, in the central normalization. The input cross row and position terms are precisely the constant restriction already found.

If \(q\ne q_{\rm pas}\), the first scaled vector difference has a pole at some nonpassive wall by the same two-end argument of \S\ref{sec:ANGLES:2}. The local polar argument above shows that its polar part is parallel to \(\nu\) and reflection across \(\nu^\perp\) belongs to the group.

Write the highest polar term \(c\nu/(v\cdot\nu)^a\), \(a\ge1,\ c\ne0\) at the wall. The reflection preserves \(D\), and in the parabolic case fixes \(e\). Thus \(D\nu=d_\nu\nu\) with \(d_\nu\ne0\). Differentiation gives leading polar coefficient of the left side of \eqref{eq:LOWRANK:L1}
\[
-2ac\,d_\nu(\nu\cdot n)^2 .
\]
It is nonzero. For \(n=J v_U\), the alternative \(v_U\parallel\nu_U\) together with \(v\perp\nu\) and \(v_Z\ne0\) would make \(v\) proportional to a real vector, or force a nonzero multiple of \(\nu_U^2\) to be zero. Both are impossible. The right side of \eqref{eq:LOWRANK:L1} is regular since \(v_U^2=-v_Z^2\ne0\). This contradiction proves equality with the passive momentum. The action is already passive by \S\ref{sec:LOWRANK:2}. Equation \eqref{eq:LOWRANK:L1} also excludes a nonzero shift of the acting radius.

\subsubsection{The square that survives in direction}\label{sec:LOWRANK:3.2}

Move this passive law before the acting calculation and work on its output chart. A passive law commutes with the ordinary incidence, and the actual passive fields are identified by \S\ref{sec:ANGLES:2}. Write now \(q=\rho u+t e_z\) with \(e_z\) the axial unit vector, \(\rho^2+t^2=N'>0\). At fixed generic \(t\), orient \(u\) and give all algebraic constants. On the ternary dual space of the full label take the basis with spatial directions \(Ju,\ e_z-(t/\rho)u\) and the pure last direction, ordering the latter second. In these coordinates
\[
\fitformula{.98}{
M_B=\begin{pmatrix}M_A&l\\ l^t&c\end{pmatrix}
}
\]
with \(M_A\) the binary dual of the acting directrix by \S\ref{sec:LOWRANK:1}. In primal coordinates \(Z\) dual to the first two entries and axial foot \(C\) dual to the third, the active discriminant is \(Z^t\operatorname{adj}(M_A)Z\) up to squares. This follows by complementary minors using unit \(u\). The choice of \(\rho\), coefficient normalizations, and offset homogenization have square effect over these constants. At the output tangent the Schur complement gives
\begin{equation}
Z^t\operatorname{adj}(M_A)Z
       =-\frac{(\det M_A)^2}{\det M_B}\,(C-l^tM_A^{-1}Z)^2 .
\tag{\thesection.L2}\label{eq:LOWRANK:L2}
\end{equation}
Its split requires \(\det M_B\) square already over the active \emph{direction} field since the offset conic is geometrically integral. Completing the two spatial directions by \(u\) and taking complementary minors gives the required square
\begin{equation}
(u+(t/\rho)e_z)^t B_{\mathrm{sp}}
                                (u+(t/\rho)e_z),
\tag{\thesection.L3}\label{eq:LOWRANK:L3}
\end{equation}
where \(B_{\mathrm{sp}}\) is the original primal spatial block of the output.

The parameter \(t/\rho\) varies freely. Every nonvertical reduced component of the projective direction conic of \(B_{\mathrm{sp}}\) has simple intersections with a generic member of the pencil \(v_Z^2/v_U^2=\text{constant}\) by separability. These are genuine zeros on the active direction circle, since the base has codimension two and the chart \(v_Z=t/\rho\) identifies the generic pencil member away from the base with the unit circle.

A full affine spatial block has rank at least two. For rank three its conic must therefore be a pencil member. At rank two the only reduced pair of vertical lines defined over the reals is \(v_U^2=0\). Indeed the zero member is the double line \(v_Z=0\), the nonzero finite members are smooth, and the two lines at infinity in the pencil are exchanged by conjugation. That rank-two form would give a paraboloid with axis \(e_z\), whose restriction to the active dual has zero last row, impossible. Thus only a central form remains, with centered spatial inverse
\[
D_B=\operatorname{diag}(R^2 I_U,L),
                                      \qquad L\ne0 .
\]
Its acting projection is the circle of radius \(R\).

Write \(h\) for the signed active angular momentum and \(c_A^2=R^2\rho^2-h^2\). On the generic ordered level the two simple zeros of the full tangent in the axial foot \(C\) are
\[
C=\pm\sqrt{L+R^2t^2/\rho^2}\ c_A/(R\rho).
\]
This follows directly from the diagonal dual block. The shift of \(C\) in an ordered ordinary advance is \(\pm2t c_A/\rho^2\), with fixed signed pairing. Connecting distinct roots by an integer power requires \(1+L\rho^2/(R^2t^2)\) to be that integer squared, impossible since it varies. A self-return is excluded by the nonzero translation. There is only one selected full member by \S\ref{sec:LOWRANK:2}, and no other eligible prime or directional entry can supply another finite \(C\) root. Applying \eqref{eq:RANK3:R1} to either point proves the exclusion.

\subsection{One full affine member and one cone}\label{sec:LOWRANK:4}

The uncorrected comparison works in either order. In each order we place the origin at the center or vertex of the \textbf{output} label, which is unique of its type by \S\S\ref{sec:LOWRANK:1}--\ref{sec:LOWRANK:2}. This choice gives \(G=0\) and allows us to work with the invariant spatial inverse block \(D\) of that label. For a parabolic output the full-input argument of \S\ref{sec:LOWRANK:2} gives both this invariance and \(e\cdot q=e\cdot p\). Write \(S\) for the nonsingular indefinite dual of the cone rescaled by the limiting comparison.

With the cone acting, restrict the pulled-back affine dual to \(h=O_A\cdot n\). The terms involving that last coordinate are independent of the differential change, since in the central case it is \(-(O_A\cdot n)^2\) and at a paraboloid use the unchanged axial row. With the cone selected, restrict the fixed acting dual to the preimage of the cone space \(h=0\). Its spatial restriction is already proportional to the conical dual by \S\ref{sec:LOWRANK:1}. In either case the first effect of a nonzero scaled momentum correction \(\tau^j W\), \(k=2j-1\), is
\begin{equation}
2n\cdot D\,dW_v(n)=f(v)n^t S n,\qquad n\perp v .
\tag{\thesection.L4}\label{eq:LOWRANK:L4}
\end{equation}
The limiting binary of \(S\) is generically rank two since its inverse is nonscalar. By constancy of \(q^tDq-p^tDp\), \(v\cdot D W\) is constant, zero at \(j>1\). If zero, taking \(n=v\) gives \(f=0\), since \(S\) is nonscalar. Polarize with \(v\) and differentiate \(v\cdot DW=0\) as in \S\ref{sec:MATCH:2}. This gives \(DW=0\), hence \(W=0\), using \(e\cdot W=0\) at a paraboloid. Otherwise \(j=1\) and \(f\) is a nonzero constant divided by \(v^tS v\).

At each axis of the first discrepancy, the left side of \eqref{eq:LOWRANK:L4} has a double pole with coefficient a nonzero multiple of \((\nu\cdot n)(D\nu\cdot n)\). Both linear factors are nonzero on the null perpendicular plane there since the two fixed real vectors are nonzero, using \(e\cdot\nu=0\) at a paraboloid. The right side thus requires a double zero of \(v^tS v\) at both corresponding null points. This nonzero quartic on the null parameter has room for only one real axis. A single first-order momentum term then gives a binary of rank at most one, since \(v\cdot DW\) constant for \(W=c\nu/(v\cdot\nu)\) implies \(D\nu\parallel\nu\) by spanning of nulls. This contradicts rank two in \eqref{eq:LOWRANK:L4}.

This forces the identity gap. If the actor is the cone, split at an ordinary affine target is impossible on the original rational direction field. For example at a generic point \(Y\) of the affine target the acting quadratic is nonzero. Its restriction to the tangent plane there has homogeneous rank three, since that plane generically misses the acting vertex. Otherwise the full target would be a cone by differentiation in that vertex direction.

The acting discriminant on lines of this plane through \(Y\) has rank two by the Schur complement. It is nonsquare on this pencil, so the required residue cannot split. In particular this argument does not orient the ambient direction before testing the square. For a circular cone the calculation with an angular correction in \S\ref{sec:CIRCLE:5} is also applicable. If the actor is full affine the split is treated in \S\ref{sec:LOWRANK:5}.

\subsection{The split inside a full affine ordered quadric}\label{sec:LOWRANK:5}

Suppose a selected lower-rank prime has reduced to an ordinary cylindrical or conical label \(B\) at an acting full affine quadric \(A\). Its dual is a smooth plane section of the dual quadric of \(A\), by \S\ref{sec:LOWRANK:1}. This situation includes the identity gap and passive cylinder case. We give the argument with possible extra directional factors in the norm, following \S\S\ref{sec:ADVANCES:2}--\ref{sec:ADVANCES:4}.

On \(A\) identify the dual section by polarity with a bilinear equation \(h(u,v)=0\) in Segre coordinates \((u,v)\). It has both projections nonconstant. At a generic point of the section the spatial part of the corresponding homogeneous normal has nonzero square, since its real points are dense by the real nondegenerate label \(B\), and at most one real dual point is purely the last coordinate. An ordinary chord of points \((u,v),(u',v')\) lies in the two tangent planes to \(A\) at the opposite corners \((u,v'),(u',v)\) of its ruling rectangle. Hence the split lifts are exactly
\[
h(u,v')=0,\qquad h(u',v)=0 .
\]
Indeed containment in a tangent plane of \(B\) is its ordinary tangent condition on the generic chord, by intersection with the contact ruling.
For this \(A\) use \eqref{eq:ADVANCES:A6} with \(B=A,\ G=\operatorname{diag}(I_3,0)\). The two independent coordinates of the lifted section have distinct derivative indices as in \S\ref{sec:Segre}, so no nonzero shift can return to either assignment. The nonzero generic pairing \(L=(X,P)\) precludes contraction.

A prime in direction alone cannot contribute. At any generic projective direction \(v\) with \(v^t A_{\mathrm{sp}}v\ne0\), the acting discriminant has geometrically rank-three homogenized offset equation by elimination. It cannot be square in the residue of a directional factor. Thus the only possible odd directional support is on \(v^t A_{\mathrm{sp}}v=0\), where at least one homogeneous chord position must be at infinity on an ordinary ordered pair.

No iterate of a mixed prime forces this, since the plane-at-infinity section either has different diagonal trace, or is that same section and has a single derivative index in both coordinates. This also proves the needed generic finiteness of both marks. The resulting infinite divisor orbit has a single odd valuation, contradicting \eqref{eq:RANK3:R1}.

If a full affine term is selected as well, it must be spherical in a list also containing a cone. The identity gap from \S\ref{sec:LOWRANK:4} applies to the whole list. Such a full term cannot split at a different full affine actor, since along its generic tangent plane the acting restriction would have to have rank at most two by the tangent-pencil calculation in \S\ref{sec:LOWRANK:4}. Hence the full affine dual surface would be contained in the acting dual surface, forcing equality, which was already excluded. This proves in particular the rank qualification in \S\ref{sec:AFFINE:1}.

\subsection{Two conical labels}\label{sec:LOWRANK:6}

Only the case of a noncircular acting cone requires an additional argument here, since \S\S\ref{sec:CIRCLE:5}--\ref{sec:CIRCLE:6} apply also with zero correction for a circular actor. The ordinary and corrected tests on a circle are made on the same momentum law. By \S\S\ref{sec:LOWRANK:1},~\ref{sec:LOWRANK:4} any remaining selected term is conical.

Its limiting vertex is the acting vertex, placed at zero. The two finite lines on the output must pass through the image of zero, giving \(dG=0\) on the true direction shell. Aligned decay gives \(G=0\). Write \(D_A\) for the acting spatial inverse and \(D_b\) for the selected dual matrices, and use \(m=P\times p\) in a common scale. Over the angular field the homogeneous binary offset product is
\begin{equation}
\prod_b (dq\,m)^tD_b(dq\,m),\qquad m\perp p .
\tag{\thesection.L6}\label{eq:LOWRANK:L6}
\end{equation}
Indeed \(m\cdot P=0\), and the transported motion plane has normal \(dq\,m\) by the row rule. The product at a generic null \(v\) has separate simple roots. Each restriction is generically nonsingular, since the inverse matrix is nonscalar. Two members of the same pencil differ by a scalar multiple of the metric, so a common null-restriction root would have to be \(m\parallel v\), impossible for a generic \(v\).

\subsubsection{Two tests using the direction on an ordered chord}\label{sec:LOWRANK:6.1}

At \(v^2=0,\ m\cdot v=0\), the leading nonangular support is, up to a scalar function of \(v\),
\begin{equation}
\prod_b m^tD_b m .
\tag{\thesection.L7}\label{eq:LOWRANK:L7}
\end{equation}
Take the squarefree homogeneous representative of the nonangular part of the smaller-field class. Its binary coefficients on a regular direction chart are rational, since the geometric odd factors with multiplicity one are permuted under the angular group. Locally clear common denominators and divide out any common divisorial factor in the direction coordinates. This is the primitive tuple used below. At the generic null it is nonzero. Its restriction there is proportional to \eqref{eq:LOWRANK:L7} by the small-root expansion. At a particular point of the null conic all coefficients of the primitive tuple can still vanish together.

We obtain a contradiction in each of two cases.

\begin{enumerate}
\item If some \(D_b\) is outside \(\operatorname{span}(D_A,I)\), take a general \([m]\) on its smooth conic and a null \(v\in m^\perp\). The direction varies and \eqref{eq:LOWRANK:L7} supplies a genuine odd offset divisor there. The parameter \(\lambda=m^tD_A m/m^2\) is nonconstant, since a constant would give a proportional conic equation.
\item If the primitive tuple vanishes at a null \(v_0\) with \(v_0^tD_A^{-1}v_0\ne0\), take \([m]\) general on the line \(m\cdot v_0=0\). Again there is a genuine odd offset divisor through such a point. In fact there is no remaining directional factor in the tuple, and all nonangular factors have multiplicity one on the ambient chart. The parameter varies since the metric has rank one there and \(D_A\) restricts with rank two.
\end{enumerate}

At fixed \([m]\) order the two generators in \(m^\perp\). The normal is perpendicular to the generator, so reflection carries the motion plane to the reflected plane through that generator. This is the spherical root switch of Proposition~\ref{prop:degree}, in the transverse case by the three distinct eigenvalues.

On the ordered generator product, the initial lift of a conic in case 1 has bidegree \((2,2)\) or consists of two \((1,1)\) components since a ruling would project to a line. The pencil in case 2 gives one \((1,1)\) component, since its vertex \(v_0\) misses the acting conic. Thus \(e_0=e_1=1\) or \(2\) on its normalization. Formula \eqref{eq:ADVANCES:A7} gives successive positive degrees, with unequal adjacent entries after any nonzero shift.

It follows that no shifted family lies on a fixed line or a smooth conic in the \([m]\)-plane. A line through a fixed generator would require a constant contact, and all other such lines and conics have equal bidegree lifts. The ordered shifts are birational on their generic image curves because all contacts vary and avoid the finitely many isotropic-normal or undefined values.

In particular the shifted null direction varies, since a fixed direction would confine the shifted \([m]\) to a line. Hence it misses the finitely many exceptional null directions, and in particular the acting characteristic at infinity. The ordered positions lift to ordinary finite hits, since the velocity misses the cone at infinity, the motion plane is nondegenerate and the line misses the vertex. At the initial pair in case 2 these facts use the explicit condition on \(v_0\).

Thus the ordered map and its inverse on the actual chord chart are regular at the generic lifted family for each prescribed shift. At the initial family the ordered cover of the line chart is étale, as \(m^tD_A m\ne0\) generically there. Choose an ambient odd offset prime through this family and its indicated ordered lift. After every nonzero shift the family misses the tuple zeros by \eqref{eq:LOWRANK:L7}, and misses all possible directional odd primes too. Indeed a directional odd prime must be a rank drop of the acting binary by the residue split. The full null conic is not such a locus. This rules out a second odd valuation in the orbit of the ambient prime. It contradicts \eqref{eq:RANK3:R1} in each case.

\subsubsection{The common pencil}\label{sec:LOWRANK:6.2}

It follows that all \(D_b\), with the acting member, can be written \(D_0+b I\) after individual constant rescalings, with \(D_0\) trace-free and real with three distinct eigenvalues. An angular conjugation permutes the selected members by a real orthogonal map as in \S\ref{sec:LOWRANK:2}. Its action on the trace-free matrix is \(D_0\mapsto\pm D_0\) by preservation of its squared norm. A pole of the first momentum difference at \(v\cdot\nu=0\) therefore has polar part parallel to \(\nu\) and its reflection belongs to this group, by Proposition~\ref{prop:angular}.

In the plus case \(\nu\) is an eigenvector. The inverse acting matrix is nonscalar on its perpendicular plane since the other two eigenvalues differ. Thus the null wall point \(v_0\) is off the acting characteristic. In the minus case the eigenvalues of \(D_0\) must be \(-d,0,d\) and the reflection interchanges the two extreme eigenaxes. Its normal bisects them. The two eigenvalues of the compressed acting inverse on \(\nu^\perp\) are \(1/a\) and the mean of \(1/(a-d),1/(a+d)\), where \(D_A=D_0+a I\). These are distinct by \(d\ne0,\ a(a^2-d^2)\ne0\). Again case 2 of \S\ref{sec:LOWRANK:6.1} would apply at this wall if the primitive tuple vanished.

Write the vector in \(v_0^\perp\) as \(m=L v_0+J\nu\). At the first difference the highest polar term of the change in \eqref{eq:LOWRANK:L6} is a nonzero scalar multiple of \(J\partial_J\) applied to \eqref{eq:LOWRANK:L7}. This follows by differentiating the highest pole of \(q\) along \(m\) as in \eqref{eq:LOWRANK:L1}. One can choose an ordinary frame for \(p^\perp\) regular at this point. In the plus case the factors of \eqref{eq:LOWRANK:L7} have the form \(\alpha L^2+\beta_b J^2\) with \(\alpha\beta_b\ne0\).

In the minus case they have the form \(2\alpha L J+bJ^2\), \(\alpha b\ne0\), by the bisector and nonsingularity conditions. In both cases the product has at least two different powers of \(J\). Its displayed derivative is not proportional to it. Thus some projective coefficient ratio with nonzero limiting denominator has a pole at that order. If the primitive tuple were nonzero at this point, the same ratio would be regular in both wall and null parameters by comparison with that tuple. This forces the second contradiction of \S\ref{sec:LOWRANK:6.1}.

A nonzero negative-homogeneous difference has a pole somewhere, so there is no such momentum difference. With \(q=p,\ G=0\) and common pencil these conical signs would already have been collected. This completes (N) for the remaining line comparisons. It does not use the general transfer condition (T).

\clearpage
\section{The circular cone and the corrected norm}\label{sec:CIRCLE}
We return to the difficulty illustrated by Remark~\ref{rem:disjoint}. After adjoining directions we have to exclude new classes in the kernel, even though we already know linear disjointness. For a circular cone an angular automorphism can exchange the two components of a pairing. The exchange contributes a term to the norm equation which we must retain in the orbit calculation.
\begin{proof}[Proof of Proposition~\ref{prop:enlarge}]
At the present length we have only the smaller kernel and the departing assertion. The enlarged result is available on strictly shorter words. We shall need the correction through the phase calculation even when the terminal cut is a half. Indeed, already for a single reflection one function can realize both norms (Remark~\ref{rem:oneCone}).
\subsection{Descent to the exchanged factors}\label{sec:CIRCLE:1}

At the first nonlinear step we assume the smaller kernel assertion of \eqref{eq:ANGLES:A3}, with its actual signed roots in \(E_0\), and use the disjointness \eqref{eq:ANGLES:A4}. An exceptional class has a representative in a finite normal angular layer \(L_f/K_0\) and a square root in \(L_f E_0\), after enlarging the layer if necessary. The group \(G\) is a 2-group. If the enlarged kernel modulo the old span \(V\) is nonzero, an orbit span of finite dimension over \(\mathbb F_2\) gives a nonzero fixed vector in the quotient. Indeed the number of nonzero vectors in that span is odd. Choose a representative \(a\in L_f^*\) with \([a]\notin V\), \(w^2=a,\ w\in L_f E_0\). Then
\[
\fitformula{.98}{
[\sigma a]+[a]=\sum c_i(\sigma)[d_i]\quad\text{on }L_f,
}
\]
where \(d_i\) are the listed pairings and each \(\sigma\) fixes \(E_0\). Indeed the class identity holds first on \(L\). For \(r_i\in E_0\) with \(r_i^2=d_i\), the quotient
\[
  \frac{\sigma w}{w}\prod_i r_i^{-c_i(\sigma)}
\]
has its square in \(L_f\) and is a square root of that element in \(L\), since the two possible roots differ only by sign. It belongs to \(L_f E_0\), so \eqref{eq:ANGLES:A4} puts it in \(L\cap L_f E_0=L_f\). At a fixed private prime the two orders on the left agree, forcing \(c_i=0\). At an exchanged pair the coefficient is the parity difference of those two orders in \(a\), times the permutation character.

Here are all the possible exchanges. A rank-three homogeneous offset conic and the unique finite factor for a parabolic cylinder give fixed primes. A central nonround cylinder has binary splitting character \((a_1p_1^2+a_2p_2^2)/p_*^2\), \(a_1a_2(a_1-a_2)\ne0\), in principal coordinates on its active plane. This follows by substituting the transverse normal \((-p_2,p_1)\) in the dual conic. At an active round cylinder the shifted character \((N+\kappa-p_z^2)/p_*^2\) is already split over the passive field by \eqref{eq:ANGLES:A1}, so either prime is fixed.

For a cone the binary is the restriction of its dual spatial form to \(p^\perp\). Its splitting character is the original spatial form on \(p/p_*\) by complementary minors. In the nonround central-cylinder case and the cone case with three distinct eigenvalues the character has simple zeros after restriction to the projective null conic. For the latter, diagonalize and solve the two simultaneous equations in the three coordinate squares. They fix their ratios with none zero, giving four simple intersections. The central-cylinder case is the same with one eigenvalue zero. Thus no root is possible by the Laurent residue field of \S\ref{sec:ANGLES:1}.

Only a full circular cone remains. Put the vertex at the origin, let \(e\) be the axis, \(0<t<1\) the squared sine of the semiangle, and put
\[
m=X\times p,\qquad h^2=m^2,\qquad
 \lambda=m_e^2/h^2,\qquad D_t=I-ee^t/t .
\]
The pairing \(d_t=m^tD_t m/p_*^2\) is given up to a constant multiple. The character exchanging the two linear factors is
\begin{equation}
b_t=(p_e^2-(1-t)N)/p_*^2 .
\tag{\thesection.C1}\label{eq:CIRCLE:C1}
\end{equation}
Indeed for \(e\) the third axis and \(p=(u,w,z)\) restrict \(D_t\) to the columns \((z,0,-u),(0,z,-w)\). The determinant is \(z^2(z^2-(1-t)N)/t\). Each \(b_t\) splits in the full angular field by the single auxiliary jump \(-(1-t)N\). Distinct \(t\) give distinct nonsingular projective direction conics, hence independent classes. The other readable terms at this cut are only cones of this pencil and concentric spheres. Now \(K_0=K\).

Let \(T\) index just the nonzero discrepancies. If it is empty, trace \(cw\) to \(E_0\) for \(c\in L_f\) giving nonzero trace \(u\). Such a choice is possible by separability and the span of \(L_f\) over \(E_0\) in the compositum. The ratios \(\sigma w/w\) lie in \(L_f\), so \(u/w\in L_f\) and \(u^2\in L_f\cap E_0=K_0\). This contradicts the smaller kernel. This proves the enlarged conclusion immediately outside the exceptional cone.

Otherwise put \(M=K(\sqrt{b_t}:t\in T)\) and \(H=\operatorname{Gal}(L_f/M)\). Now trace \(cw\) with \(c\in L_f\) to \(ME_0\), obtaining nonzero \(w_0\). Write \(a_0=w_0^2\). As before \(w_0/w\in L_f\), so \(a_0\in M\), and its class still lies outside \(V\) on \(L_f\). Write \(D_i^\#\in E_0\) for the actual square roots of \(d_i\), choosing either normalization. If \(\rho_t\) flips just \(\sqrt{b_t}\) on \(M\), then
\begin{equation}
\rho_t w_0/w_0=u_t D_t^\#,\qquad u_t\in M^*.
\tag{\thesection.C2}\label{eq:CIRCLE:C2}
\end{equation}
Indeed divide the corresponding ratio by the indicated root. For a lift of the flip the result is both in \(L_f\) and in \(ME_0\), hence in \(M\). The exact discrepancies have thus survived restriction to \(M\).

\subsection{The combined block}\label{sec:CIRCLE:2}

Before its first obstruction collect the readable spheres and cone steps, moving pure cone reflections to the right of the centered spheres. Stop on a line after the collected pure steps or on an arriving tangential half of a changing cone. One cannot pass a cone change to read a later sphere. All the intervening gaps are aligned identities by \S\ref{sec:ANGLES:2}. Let \(C=K(D_i^\#:\text{all listed }i)\), \(K_+\) the terminal line or tangential field, and \(E'\) the continuing field on it, omitting the arriving normal in the latter case.

Use a shortest representative under the earlier allowed reductions. In addition one may cancel any two opposite contributions at the same squared optical radius in a full spherical run. Each contribution is an incoming radius pairing with plus sign or an outgoing one with minus sign. Group the remaining contributions arbitrarily in pairs. With incoming squared level \(N_1\) and chosen optical squares \(s_1,s_2>0\), take one sphere of radius \(\sqrt{s_1/N_1}\) and outgoing level \(N_1s_2/s_1\), with the prescribed two signs.

Reality follows since \(h^2\) is unchanged, so all the same real roots still exist. Equal radii give a reflection or cancellation. The total frame rotation and the centered impulse are unchanged by \S\ref{sec:QUADRICS:2.2}. The final level can be readjusted by a centered similarity with zero centered impulse, conjugating the later labels. This shortens the word if any opposite pair was removed. The operation is for \textbf{full spheres}. It need not respect a cylinder's axial translation.

Consequently every retained signed exponent \(m_i\) is nonzero. For pure cone steps it is \(2k_i\) for a signed count \(k_i\). At a terminal half \(b\) the corresponding count is \(2k_b\pm1\). At spheres count signed incoming minus outgoing contributions. Independence over the initial line follows by the private orders. Over a terminal line use the same argument in the terminal normalization. At a tangential end let \(r\) be signed radius, \(a_r\) radial speed and \(\eta\) unit-link-tangent component, at incoming level \(N_+\). Then
\[
h^2=r^2(N_+-a_r^2),\qquad m_e^2=r^2t_b\eta^2 .
\]
The cone factors have distinct graphs \(N_+-a_r^2-(t_b/t_i)\eta^2\) in oriented coordinates, and the sphere factors \(s_i-h^2\) have free \(r\). Each has a private simple order. The ratio formulas have the same property by restriction. Thus \(C\) is elementary over either end, generated in each case by the listed signs using the line reconstruction of \S\ref{sec:QUADRICS} and \S\ref{sec:NESTED}.

The switches \(I_i,J_i\) fix respectively the initial and terminal fields, and \(I_iJ_j=J_jI_i\) for \(i\ne j\). A sphere preserves \(m\), a pure cone acts orthogonally on the sphere frame, and an arriving half records its generator, which is preserved under the sphere motion. This gives the cross commutations in addition to those within the elementary families.

At a terminal line the shorter enlarged kernel and the single-match test across the next gap exclude the reappearance of a collected branch. Such a match would extend the collection in the same aligned frame. At a tangential end we use the \textbf{departing} calculation of \S\ref{sec:NESTED:5} with shorter following tests. Its classes are the post-change graphs for cones of the same pencil and post-change centered spheres with level \(N'\ne N_+\). No old graph can occur by the two formulas above and the free radius and link velocity. These inputs give
\begin{equation}
C\perp_{K_+} E',\qquad CE'=E_0.
\tag{\thesection.C3}\label{eq:CIRCLE:C3}
\end{equation}
The equality is taken with the actual terminal convention of Table~\ref{tab:fields}. The foot, positions, measured velocities, and contributions to a retained total of the collected block are rational in the initial coordinates and the recorded signs, and conversely the terminal cut is recovered. If the first contact is itself a cone conversion, the departing assertion may involve the same number of positions because only the arriving half has been removed. Every full word used in that assertion is strictly shorter.

\subsection{A corrected norm equation}\label{sec:CIRCLE:3}

We seek an element of the field of the collected block that becomes a square on adjoining the continuation. Dividing by one angular coefficient will allow us to descend to this field while keeping track of the exchanged factors. In the angular basis \(r_A=\prod_{t\in A}\sqrt{b_t}\) of \(M\) choose a nonzero coefficient \(u\) of \(w_0\) over \(E_0\) and set
\[
v=w_0/u,\qquad z=u^2 .
\]
The coefficient is \(2^{-|T|}\sum_\rho\rho(r_A^{-1}w_0)\) for the chosen index \(A\). Dividing this sum by the element being expanded gives a linear combination, with angular coefficients, of the ratios \(\rho w_0/w_0\). Each ratio belongs to \(MC\) by \eqref{eq:CIRCLE:C2}. Taking the reciprocal of the sum so obtained gives \(v\in MC\) and hence \(z=a_0/v^2\in MC\cap E_0=C\) by \eqref{eq:ANGLES:A4}. This is the desired element, since it is a square in \(CE'\).

To determine its class under the initial switches, we extend \(I_j\) to \(MC\) by fixing \(M\). The relation \(\rho_t(I_jv/v)=(-1)^{\mathbf{1}_{t=j}} I_jv/v\) follows from \eqref{eq:CIRCLE:C2}. Since the independent flips over \(C\) have one-dimensional eigenspaces, the quotient belongs to the line spanned by the angular basis element with this character. Squaring and passing to square classes gives
\begin{equation}
\fitformula{.83}{
(1+I_j)[z]=[b_j^*]\quad\text{in }C,\qquad
  b_j^*=\begin{cases}b_j&j\in T,\\1&j\notin T.\end{cases}
}\tag{\thesection.C4}\label{eq:CIRCLE:C4}
\end{equation}
Indeed \(I_jz/z=(v/I_jv)^2\). At least one right hand side is nonzero by \eqref{eq:ANGLES:A4}. No action of \(I_j\) on \(E'\) is presumed.

Let \(C_j\) be fixed by all \(J_i\), \(i\ne j\), and set \(g=N_{C/C_j}z,\ \gamma=N_{C/K_+}z\). Both norms become squares on the corresponding composita with \(E'\) by \eqref{eq:CIRCLE:C3}. To pass from the first norm to the second we commute \(I_j\) with the other switches, retaining the contribution of the character just computed. This gives
\begin{equation}
\fitformula{.83}{
[\gamma]=(1+J_jI_j)[g]+[J_j N_{C/C_j} b_j^*]\quad
                     \text{on } C_j.
}\tag{\thesection.C5}\label{eq:CIRCLE:C5}
\end{equation}
Each odd prime of \(\gamma\) away from the listed signs must also split in every \(C_j/K_+\). Here it is essential to take the norm on the actual fields before extending to geometric angles. In comparing orders we use only unramified prolongations.

Consider first a terminal line. At a spherical sign the correction in \eqref{eq:CIRCLE:C5} vanishes, so the ordinary spherical line test applies. It remains to treat the case of cone signs alone. If the class of \(\gamma\) has become purely directional, its vanishing on \(K_+\) is justified separately in \S\ref{sec:CIRCLE:7}. The terminal half is treated in \S\ref{sec:CIRCLE:8}.

\subsection{A null-coordinate rigidity lemma}\label{sec:CIRCLE:4}

\begin{lemma}[Null-coordinate rigidity]\label{lem:nullRigid}
Suppose the differential of the momentum part of an aligned plane gap sends, at a generic input \(p\), the pair of projective directions
\[
n\in p^\perp,\qquad n^tD_t n=0
\]
onto the corresponding pair at the output for the same \(0<t<1\) and axis. Then its momentum part is the identity.
\end{lemma}
\begin{proof}
In coordinates with \(e=(0,0,1)\) the projective null conic has the lift
\[
V(a)=((1-a^2)/2,\ \mathrm i(1+a^2)/2,\ a).
\]
It satisfies \(V(a)\cdot V(b)=-(a-b)^2/2\). Write \(V=V(a)\), \(V_b=V(b)\). The directions in question on the limiting tangent plane are
\[
n=V+(b-a)V'/2,\qquad \frac{(a+b)^2}{(b-a)^2}=t .
\]
The two roots are simple at generic \(a\). We first follow the root \(b=\zeta a\) with \(\zeta=(\sqrt t-1)/(\sqrt t+1)\in(-1,0)\), reserving the reciprocal \(\zeta^{-1}\) for the conjugate calculation. Direct substitution gives
\[
D_t n=\frac{bV+aV_b}{a+b}.
\]
If the first momentum correction of the scaled law is \(\tau^j W\), put \(k=2j-1\) and \(D=V\cdot W\). Then \(D\) is constant and \((k-1)D=0\). Lifting a simple direction \(n\) in \(p^\perp\) and subtracting its own quadratic equation at the input gives
\[
(D_t n)\cdot(-k W+(b-a)W'/2)=0,
\]
using homogeneity and differentiation on the cone. Set \(T(a)=V_b\cdot W(V(a))\). Substituting \(V\cdot W'=-V'\cdot W\) and \(V_b'\cdot W=-V'\cdot W+2(T-D)/(b-a)\), with \(V_b'\) differentiated in \(b\), gives
\begin{equation}
\fitformula{.83}{
0=(1-k)bD-(ka+b)T+\tfrac12 a(b-a)T',
    \qquad aT'=-\big(k-1+(k+1)\sqrt t\big)T.
}\tag{\thesection.C6}\label{eq:CIRCLE:C6}
\end{equation}
The last derivative is along \(b=\zeta a\). By \S\ref{sec:ANGLES:1} the pole order of \(W\) at \(a=0\) is at most \(k\). Since \(V_b-V=O(a)\) and \(D\) is constant, \(T\) has pole order at most \(k-1\). Since a nonzero rational solution of \eqref{eq:CIRCLE:C6} would have larger pole order, \(T=0\). The real structure on the conic is \(a\mapsto-1/\bar a\), so the same vanishing holds with \(\zeta^{-1}\). For \(k>1\), \(D=0\) and the three distinct null lifts span three-space, forcing \(W=0\).

For \(k=1\), write \(W=\sum d_\nu\nu/(\nu\cdot V)\) with distinct real axes and nonzero coefficients. In \(T\) the ratio \((\nu\cdot V(\zeta a))/(\nu\cdot V(a))\) can have no pole at any finite nonzero root of its denominator. Other axes have disjoint pole pairs. Each such pair of roots must therefore be preserved by multiplication by \(\zeta\), impossible since \(0<|\zeta|<1\). If one root is \(0\), its mate is \(\infty\), and the only such axis is \(e\). Its term in \(T\) is \(d_e\zeta\ne0\). This excludes every first nonzero correction. The identity of the series proves the algebraic identity. This proof concerns only the momentum part. A zero momentum discrepancy alone would not identify the action of a plane sequence.
\end{proof}

\subsection{The residue split at a terminal line}\label{sec:CIRCLE:5}

Assume for now that the combined block has only cone signs. Work at one acting \(j\), \(t=t_j\). The shorter enlarged assertion for \(E'\) prescribes the entire odd offset support of \(\gamma\) over the angular extension, as a product of visible pairings after one gap. It need not identify the direction coefficient on the original field. An acting factor is absent there by maximal collection and the single-match test. The unramified splits forced by the norm persist at each geometric offset component. Take the origin at the acting vertex and temporarily use oriented coordinates for the affine maps of \S\ref{sec:ANGLES:1}.

At fixed geometric momentum the acting binary is homogeneous in the two offsets about the origin. Its two linear factors pass through that origin. If its restriction to a tested affine line is square, that line must pass through the origin. Otherwise there are two separate simple zeros on the projective line, possibly one at infinity, also impossible for a square. Thus the two finite factors of a selected cone or a central cylinder must pass through the origin.

The latter is impossible since the parallel lines are distinct and affine invertibility preserves this. The finite factor of a parabolic cylinder is impossible as well. In the aligned null limit at generic projected direction the plane law has identity derivative and zero action derivative, and this would require all the different ordinary tangent lines of the projected parabola to pass through the same point.

For a selected full nonsingular projective quadric let \(B\) be its homogenized offset equation after the gap, and \(A\) the acting binary. Over geometric direction coefficients the split gives
\begin{equation}
A-\xi B=l^2,\qquad \xi\ne0
\tag{\thesection.C7}\label{eq:CIRCLE:C7}
\end{equation}
for a linear form \(l\). Indeed a rational square root on the conic is a section of \(\mathcal O(1)\), regular since its square is regular, and every such section is the restriction of a linear form. The coefficient of homogenization in \(l\) is nonzero, by rank three of \(B\). In coordinates of the two offsets and \(l\), \eqref{eq:CIRCLE:C7} is block diagonal. The inverse form of \(B\) on the two old linear forms is therefore proportional to the inverse of \(A\) there. Equivalently, with \(D_B\) the spatial block of the homogeneous inverse of the \textbf{output surface} in coordinates about the same origin, one has
\begin{equation}
\fitformula{.83}{
(dq\,n)^t D_B(dq\,n) -2dA_g(n)\,\ell_B(dq\,n)
                    +c_B dA_g(n)^2\ \propto\ n^t D_t n
          \quad(n\in p^\perp),
}\tag{\thesection.C8}\label{eq:CIRCLE:C8}
\end{equation}
where the terms in the gap action differential use the cross and last coefficients of the inverse written on \((n,b)\) for \(n\cdot X=b\). The specific sign of \(\ell_B\) depends on the dual chart. The inverse-form rule follows also by eliminating the coordinate along the velocity in the original surface equation. Passing to the generic null limit makes the last two terms zero and \(dq\) the identity.

The two limiting binary forms are nonzero, since a nonzero quadratic cannot vanish on infinitely many planes and \(D_B\) has rank at least two. The proportionality is constant on the limiting conic, since its value must be a root of \(\det(D_B-\xi D_t)=0\), and \(D_t\) is nonsingular. Thus \(D_B\) is proportional to \(D_t\) by vanishing on infinitely many planes.

The affine terms in \eqref{eq:CIRCLE:C8} must be removed before using Lemma~\ref{lem:nullRigid}. The full conics form one affine confocal family, possibly concentric spheres. Their inverse matrices have common cross and final columns even after translation, and spatial blocks differing by multiples of \(I\) by \eqref{eq:QUADRICS:Q1}. Since each selected spatial inverse is proportional to the nonscalar \(D_t\), at most one is selected. The offset ranks therefore force the relative conjugate laws to preserve this member.

By \S\ref{sec:MATCH} the relative law is a fixed real isometry of that full quadric. This uses the exact dual comparison including the affine displacement, also when the limiting primal conic is degenerate. There is no comparison with a cylinder in this step, since a full conic is irreducible over geometric direction coefficients.
By Proposition~\ref{prop:angular} the relative isometries form a finite group. Write the central dual as
\[
B^*(n,b)=n^t D n-(b-O\cdot n)^2.
\]
For a paraboloid use \(n^tDn+2b\,e_B\cdot n\) at the vertex. By \S\ref{sec:LOWRANK:2} the vertex is fixed, \(R^te_B=\sigma e_B,\ R^tDR=\sigma D\), and every hyperplane reflection fixes \(e_B\).
Apply Proposition~\ref{prop:angular} at the common fixed point \(O\) of the central or parabolic member. Keeping the input origin at the cone vertex and translating only the output adds \(O\cdot q\) to \(A_g\). Its leading term is \(O\cdot p\), so the degree bound and aligned decay give
\begin{equation}
A_g=O\cdot(p-q).
\tag{\thesection.C9}\label{eq:CIRCLE:C9}
\end{equation}
In particular the dual image of \(b=0\) at an input direction \(n\) is \((dq\,n,O\cdot(dq\,n-n))\).

For the paraboloid we have one selected member and full input. Apply the square argument of \S\ref{sec:LOWRANK:2} to \(e_B\). A nonzero constant difference of axial squares would force the excluded reflection across \(e_B^\perp\). Alignment therefore gives \(e_B\cdot q=e_B\cdot p\), and the conjugates preserve \(D\). In particular \(e_B\cdot dq(n)=e_B\cdot n\), so the mixed term in vertex coordinates is unchanged. Thus for either type, on substituting \eqref{eq:CIRCLE:C9}, the only change in the pulled-back form on \(b=0\) is
\begin{equation}
(dq\,n)^t D(dq\,n)-n^t Dn .
\tag{\thesection.C10}\label{eq:CIRCLE:C10}
\end{equation}
Here \(D\) is the centered matrix, of full rank in the central case and nonsingular on \(e_B^\perp\) in the parabolic case, with \(D e_B=0\). At a paraboloid take the vertex as center for \eqref{eq:CIRCLE:C9} and \eqref{eq:CIRCLE:C10}. The form is invariant under all the linear parts of the deck isometries. Thus \(q^tDq-p^tDp\) is constant by Proposition~\ref{prop:angular}.

We claim \(q=p\). If the first momentum difference is \(\tau^j W,\ k=2j-1\), comparison in \eqref{eq:CIRCLE:C8} and \eqref{eq:CIRCLE:C10} gives
\[
2 n\cdot D\,dW_v(n)=f(v)n^t D_t n,\qquad n\perp v .
\]
The preceding constant difference gives \(v\cdot D W\) constant, zero for \(j>1\). Evaluate at \(n=v\). If that constant is zero, \(f=0\), and the polarization argument of \S\ref{sec:MATCH:2} gives \(D W=0\). In the parabolic case \(e_B\cdot W=0\) as well. This forces \(W=0\). Otherwise \(j=1\) and \(f\) is a nonzero constant divided by \(v^tD_t v=-v_e^2/t\). For any term \(d_\nu\nu/(\nu\cdot v)\) of \(W\) with \(\nu\) nonaxial, the left side has a double pole on its wall with numerator \(-2d_\nu(\nu\cdot n)(D\nu\cdot n)\).

This is a nonzero polynomial on \(v^\perp\) there. In fact in the parabolic case the term satisfies \(e_B\cdot\nu=0\) by the separate poles and \(e_B\cdot W=0\). Both real nonzero vectors in the numerator are independent of the nonreal null line. The right hand side is regular. Thus only the term with \(\nu=e\) could occur. But on a generic \(n\in v^\perp\cap e^\perp\) the left side would vanish and \(n^t D_t n=n^2\ne0\). This proves the claim, and \eqref{eq:CIRCLE:C9} now gives zero action.

It remains to test \textbf{rational} splitting for this aligned identity, since \eqref{eq:CIRCLE:C7} used geometric coefficients. The full affine offset equation is \(B=B_2(X)+2B_1(X)+B_0\), \(B_0\ne0\) by \eqref{eq:CIRCLE:C7}. Completing the square shows on the conic that the proposed square of the acting binary differs by a direction factor from \(B_0(1+B_1/B_0)^2\). To specify the factor, write \(H\) for the homogeneous \(4\)-by-\(4\) surface matrix and \(p^\circ=(p/p_*,0)\). Normalize \(B\) to the line discriminant
\[
B(X)=(X_h^t H p^\circ)^2-(X_h^t H X_h)((p^\circ)^tH p^\circ),
 \qquad X_h=(X,1).
\]
The constant term is the value on \(p/p_*\) of the spatial form
\(H_{14:34} H_{14:34}^t-H_{44} H_{\mathrm{sp}}\), where \(H_{14:34}\) denotes the column of its first three entries above \(H_{44}\). This matrix is invertible because the spatial inverse block \(D_B\) is invertible, hence \(H_{44}\ne0\), and \(H\) is invertible. It is proportional to \(D_t^{-1}\), since the spatial inverse is proportional to \(D_t\). The comparison factor is obtained more directly by evaluating the centered Schur complement \(B_2-B_1^2/B_0\). After removing the last row and column at the origin it is
\[
\fitformula{.98}{
B_2-B_1^2/B_0
       = -((p^\circ)^t H p^\circ)
          \left(X^t S X-\frac{(X^t S p)^2}{p^t S p}\right),\quad
   S=H_{\mathrm{sp}}-H_{14:34}H_{14:34}^t/H_{44}.
}
\]
To see this, eliminate the homogenization coordinate and the line parameter in either order. Since \(S^{-1}=D_B\), the parentheses equal
\(\det(S)\,m^tD_Bm/(p^t S p)\) by complementary minors. On \(B=0\) the acting binary \(m^tD_t m/p_*^2\) is therefore, up to squares and constant factors,
\[
\frac{B_0\, (p^t S p)/p_*^2}{(p^\circ)^t H p^\circ}
                  \ \sim\ (p^\circ)^t H p^\circ ,
\]
because \(B_0=-H_{44}p^t S p/p_*^2\). This last class is nonsquare in rational direction ratios, since \(H_{\mathrm{sp}}\) has rank at least two, so its quadratic has a simple projective component. It remains nonsquare on a geometrically integral offset conic. Thus no full affine target is selected.

Only cones can remain. Their offset lines passing through the origin imply the output vertex is the image of that origin modulo the output momentum. At the aligned null limit it must be the origin, by variation of the momentum. Thus \(dA_g=0\), and aligned decay gives \(A_g=0\). In particular the term for a selected dual cone \(B\) is now
\[
(dq\,m)^t D_B(dq\,m)
\]
up to angular factors, since \(m=X\times p\) is the normal of the plane through the input line and the vertex. The limit of the entire odd offset product is the product of \(m^tD_B m\) on \(m\perp v,\ v^2=0\), up to a directional factor. The binary restrictions are nonsingular generically. Distinct members of a confocal pencil have no common root there, since subtracting two gives \(m^2=0\) and would force \(m\parallel v\) at a generic null.

\subsection{The conical line test with the correction present}\label{sec:CIRCLE:6}

Take the primitive squarefree polynomial of the nonangular odd offset factors of \(\gamma\) on a rational direction chart. Clear any common direction factors, working locally if necessary. Its zero set in the regular offset chart has exactly the nonangular components under consideration. Its restriction to a generic null direction is, up to scalar, the product in \S\ref{sec:CIRCLE:5}. This uses equality of the complete support on the angular extension and simple offset multiplicities. We will need two sorts of subfamilies on the null divisor.

\begin{itemize}
\item If a selected \(D_B\) is outside the span of \(I,D_t\), take varying \([m]\) on its nonsingular conic, arbitrary scale, and either null direction \(v\perp m\). These directions vary. The value \(\lambda=m_e^2/m^2\) varies, because a constant value on the whole conic would put the conic in the pencil.
\item If the primitive polynomial has all coefficients zero at a null direction \(v_0\) with \(v_0\cdot e\ne0\), take \(v=v_0\) and the whole plane \(m\perp v_0\). Here \(\lambda\) again varies, since \(m^2\) has rank one on that plane with radical \(v_0\), and \(m_e\) does not annihilate the radical.
\end{itemize}

In either case an actual nonangular odd prime passes through the generic family. We show it would be isolated on an infinite orbit for \eqref{eq:CIRCLE:C5}. We include the necessary circle argument to specify precisely which degeneracies matter.

In circular parameters \(x,y\) the chord \(m^\perp\) has equation \(X+xyY=x+y\). The ratio \(y/x\) up to inversion is fixed by \(\lambda\) via \((x+y)^2/(xy)\). Reflection keeps \(m_e^2,m^2\) and switches the chord through the second generator, giving \(x_l=x^{1-l}y^l\) as in \S\ref{sec:ADVANCES:3}.

The pencil through \(v_0\) lifts to an irreducible \((1,1)\) because \(v_0\) is null with \(v_0\cdot e\ne0\), hence off the acting cone. The first test conic differs from the branch conic. Its lifts and the pencil therefore obey Corollary~\ref{cor:orbits}. The contact degrees are convex as half the sums of absolute orders of \(x^{1-l}y^l\). Equal positive initial degrees exclude constant generators. Exchange reverses the advance, so a link between an invariant lift and a split one would link two split lifts at twice the shift (\S\ref{sec:ADVANCES:4}). No nonzero shift can lie on a fixed line or nonsingular conic in \([m]\).

A fixed shifted null direction would confine \([m]\) to a line. Generically the varying direction misses the finitely many exceptional nulls, including \(v_e=0\) on the cone at infinity. The original family does too by variation or the wall condition. Thus neither generator is generically exceptional, \(m^2\) and the acting pairing are nonzero and the cover is étale. All fixed iterates and inverses are regular there. Since \(J_j I_j\) is a nonzero power, every shift misses the selected conics and exceptional coefficient directions. The null divisor is itself preserved locally in both directions, so cannot be the shifted prime.

The correction in \eqref{eq:CIRCLE:C5} does not change this isolation. Its odd support is invariant under rotations around \(e\) because all cone operations and sign switches commute with them, up to the square of the momentum normalization. Each individual component is invariant by connectedness. The rotations of the first chosen family are dense in the null divisor, since its conic of \([m]\) is not rotational, so its translates are dense in the projective plane, the scale is free, and the choice of \(v\perp m\) is finite.

The rotations of the second family are dense too, since the only fixed null points have \(v_e=0\). Thus an invariant prime equal to the chosen lift, or to a shift of it, would project onto the null divisor after pulling back the shift. Here one uses the finite ordered cover on the open neighborhoods just described and the equivariance of the shifts. This is impossible for the selected nonangular prime. Summing \eqref{eq:CIRCLE:C5} on its infinite orbit now gives odd parity on the left and even on the right, since a rational function has only finitely many odd orders on the fixed ordinary chart. Both tests are therefore impossible.

All selected dual matrices must now be in the acting pencil, so normalize them to \(D_{t_l}=I-ee^t/t_l\), \(0<t_l<1\). We next show that the aligned law has only one possible form,
\begin{equation}
q_\perp=p_\perp,\quad q_e^2=p_e^2+\delta,\quad
        \delta=N_{\mathrm{out}}-N_+,\qquad A_g=0.
\tag{\thesection.C11}\label{eq:CIRCLE:C11}
\end{equation}
This part uses a projective coefficient ratio in place of any classification of the finite angular group. Compare the momentum law with the identity. If the first correction \(W\) has a pole at \(v_0\perp\nu\) for a real axis \(\nu\not\parallel e\), its leading polar vector \(R\) is nonzero in \(v_0^\perp\) by \(v\cdot W=\mathrm{const}\). At this wall \(v_0\cdot e\ne0\), since two different real axes have disjoint pairs. On a regular lift of \(v^\perp\) the leading pole of the change in the product \(P(m)=\prod m^tD_{t_l}m\) is proportional to
\[
(\nu\cdot m)\,\partial_R P(m).
\]
Indeed differentiating the polar term raises its order by one, and all other terms in that coefficient have lower pole order. At \(v_0\) this binary polynomial is \textbf{not} proportional to \(P\). All the roots of \(P\) are distinct there, by \(v_{0,e}\ne0\) and the complementary-minor calculation. The vector field \(m\mapsto(\nu\cdot m)R\) would have to fix every projective root. Its kernel line is \(v_0\), which is not a root, and it has at most one other eigenline.

There are at least two roots. Therefore some projective coefficient ratio of the pulled-back product has a pole in this order, using a denominator nonzero on the limiting product. If the primitive tuple did not vanish at \(v_0\), the same ratio would be regular in both the wall and null parameters, by agreement at the generic point and proportionality of the limiting tuples. This would contradict the pole. The second test above has already excluded vanishing there.

Only an axial pole is possible. At order one this leaves only the axial summand of \S\ref{sec:ANGLES:1}, necessarily with total jump \(\delta\). Compare now to the single axial law with that jump. At any other wall its coefficients and differential are regular, so at the first further difference the same polar calculation applies.

If the first remaining difference is of higher order \(j\), the individual pole order at either axial point is at most \(2j-2\), since in the momentum expansion the terms from the pure axial subword agree with the comparison, and every other monomial either contains a different axis or is a lower-order term differentiated on lifting, as in \S\ref{sec:ANGLES:1}. But a nonzero homogeneous coefficient of degree \(-(2j-1)\) on the null cone is a meromorphic section of \(\mathcal O(-2(2j-1))\) on its parametrizing projective line and requires total pole order at least \(2(2j-1)\). This is impossible with only those two poles. It applies also if there was no order-one difference from the identity. This proves \eqref{eq:CIRCLE:C11}.

For \(\delta=0\) the list would already have been collected. Otherwise, at variable \(\lambda\) use the phase \(\phi\) of \(p\) in \(m^\perp\) measured from the projection of \(e\). Thus \(p_e^2=N_+(1-\lambda)\cos^2\phi\). The derivative of \eqref{eq:CIRCLE:C11} multiplies the axial component by \(p_e/q_e\), so the shifted cone \(l\) has equation
\begin{equation}
(1-\lambda/t_l)p_e^2+(1-\lambda)\delta=0,\qquad
           \cos^2\phi=-\frac{\delta t_l}{N_+(t_l-\lambda)}.
\tag{\thesection.C12}\label{eq:CIRCLE:C12}
\end{equation}
These are simple phase points. Their directions vary since \(p_e^2\) varies and azimuth is free, and \(q_e\ne0\) generically there. A possible directional prime of the norm has to be a direction of rank drop of the acting binary by the residue split. Away from \eqref{eq:CIRCLE:C1} that binary has rank two and is nonsquare on the geometric offset plane even if its two factors are separate. At \eqref{eq:CIRCLE:C1} the phase values are the acting angles \(\pm\theta_j\bmod\pi\) of \S\ref{sec:CIRCLE:8}.

As shown there, no point of \eqref{eq:CIRCLE:C12} lies on an orbit of any correction or any of these angular points. Different terms have different coefficient poles and the roots of one term have opposite orders. In particular a shift by a nonzero multiple of the acting angle cannot join any two of these points. The phase form of \eqref{eq:CIRCLE:C5} therefore contradicts parity at a point of \eqref{eq:CIRCLE:C12}. This finishes the nonangular test for a line with only circular cone signs.

\subsection{Why a directional norm vanishes on the smaller field}\label{sec:CIRCLE:7}

Suppose \(\gamma\) has no nonangular odd factor. Its root is in the terminal angular field \(L_+\), by the shorter enlarged kernel and private offset orders. Use the one-sign subfield \(C_j/K_+\) in \S\ref{sec:CIRCLE:3}. Its quadratic generator is still independent over \(L_+E'\), since the corresponding offset factor is missing from the shorter list. The norm of \(g\) has become square on \(L_+\), so \([g]\) is invariant under \(J_j\) on \(L_+ C_j\).

Since \(g\) is killed on \(C_j E'\), weighted trace of its root, as in \S\ref{sec:CIRCLE:1}, gives a class \([\beta]\) on \(L_+\), squared on \(L_+E'\), agreeing with \([g]\) on \(L_+ C_j\). Any two angular conjugates of \([\beta]\) over \(K_+\) can differ only by the class defining \(C_j\). That difference must be zero by the same missing factor. The product of the monic odd offset factors of \(\beta\) is consequently defined over \(K_+\). Here one can use any fixed monomial order in two independent offset coordinates and work on a finite normal part of the angular extension.

Divide \(g\) by that product. Its class becomes purely angular over \(L_+ C_j\), and so acquires a root in \(C_j\) extended by a finite normal direction extension, by adjoining also the square root of the remaining direction coefficient and taking conjugates. This direction extension is disjoint from \(C_j\) by the simple offset order. Thus an index-two character over \(C_j\) in this extension is already the restriction of one over \(K_+\). Both the removed product and this character have square norm. This proves
\begin{equation}
\fitformula{.83}{
[\gamma]=0\quad\text{on }K_+ .
}\tag{\thesection.C13}\label{eq:CIRCLE:C13}
\end{equation}
It would not suffice to know that the norm vanished on the enlarged field. This trace argument also applies in an ordinary line comparison without correction when the corresponding intermediate norm \(g\) is killed.

\subsection{The phase and the terminal half}\label{sec:CIRCLE:8}

In comparing phases we must let the conserved quantities vary. Two phase points can coincide on a single fiber and separate over the coefficient field, as in Remark~\ref{rem:fiber}. The corresponding orbit calculation for a terminal line is described in Remark~\ref{rem:phases}.

Regard \(h^2,\lambda\) as algebraically independent. Over the algebraic closure of their function field choose \(h,\alpha,b_0\) with \(\alpha^2=\lambda,\ b_0^2=1-\lambda\). The azimuth of \(u=m/h\) with \(u_e=\alpha\) is still free. In the plane \(u^\perp\) use
\[
n=(e-\alpha u)/b_0,\quad w=u\times n,\qquad
 p=\sqrt N(n\cos\phi+w\sin\phi),\quad x=\exp(\mathrm i\phi).
\]
Trigonometric notation here abbreviates Laurent coordinates on a torus. A sign choice selects generator \(F=n\cos\theta_i+w\sin\theta_i\) or sphere angle \(\gamma_i\), where
\begin{equation}
\fitformula{.83}{
\cos^2\theta_i=\frac{1-t_i}{1-\lambda},\quad
 \sin^2\theta_i=\frac{t_i-\lambda}{1-\lambda},\qquad
 \cos^2\gamma_i=\frac{h^2}{s_i},\quad \sin^2\gamma_i=1-\frac{h^2}{s_i}.
}\tag{\thesection.C14}\label{eq:CIRCLE:C14}
\end{equation}
For a generator choose \(e\cdot F=\sqrt{1-t_i}\). The point is \(rF\) with \(r=h/((F\times p)\cdot u)\). Reflection \(R\) with normal \(e-(e\cdot F)F\) changes \(u\) to \(-Ru\), keeping \(\alpha\). In the new frame \(F\) has coordinates \((\cos\theta_i,-\sin\theta_i)\), by the formula for \(R\) or by taking its scalar products with the new frame. The velocity keeps its angle relative to this generator, giving a phase shift \(-2\theta_i\). The azimuth changes by a value depending only on the coefficient data.

Indeed it is independent of \(\phi\) in the formula for \(-Ru\), and equivariance under axial rotations makes it a translation. An arriving half measures from the generator and uses just one signed angle. At a sphere the incident foot is \(p\times m/N\). The angle of its radius from that foot is \(\gamma_i\) with the signed sine of \S\ref{sec:CIRCLE:2}. Changing levels uses the incident minus outgoing angle. Thus the calculation works with actual sphere conversions.

At fixed terminal cut, flipping sign \(i\) changes the initial phase by \(\pm2m_i\theta_i\) or \(\pm2m_i\gamma_i\). The displacements for a subset add with the signs on the original geometric sheet. Write \(\tau_i\) for the associated translations of phase divisors on that sheet. The multipliers are independent modulo torsion, since in any monomial relation, continuation about \(\lambda=t_i\) or \(h^2=s_i\) reverses just the corresponding sine. Dividing by the original relation would make a positive power of a nonconstant multiplier constant. This also proves that \(1+\tau_i\) is injective on finite parity vectors of points, even on the set of \(\tau_j\)-orbits when \(i\ne j\).

We take valuations on the fixed input torus at \textbf{constant phase points} over the free azimuth, with \(x\ne0,\infty\), retaining both lifts of any specified \(x^2\). Translation takes this set to itself and no other divisors into it. Denote the parity vectors of \(z,b_j^*,\gamma\) by \(Z,A_j,\Gamma\) on this sheet. By \eqref{eq:CIRCLE:C4}, flipping signs in a subset at fixed input adds the corresponding \(A_j\)'s to \(Z\). Switching at fixed terminal cut then translates that vector by the subset displacement. Summing the full norm gives
\begin{equation}
\Gamma=\prod_i(1+\tau_i)Z+
             \sum_j\tau_j\prod_{i\ne j}(1+\tau_i) A_j .
\tag{\thesection.C15}\label{eq:CIRCLE:C15}
\end{equation}
Each nonzero \(A_j\) has exactly the two lifts each of \(\theta_j,-\theta_j\) modulo \(\pi\), by \eqref{eq:CIRCLE:C1} and \eqref{eq:CIRCLE:C14}. They are simple. The normalizing component gives an even order everywhere. In the one-sign intermediate norm \eqref{eq:CIRCLE:C5} the correction support is likewise in the translates by integral sums of the angles in \eqref{eq:CIRCLE:C14}, using the same subset description. The full line norm has already been treated except for the phase isolation claimed in \S\ref{sec:CIRCLE:6}.

At an arriving half let \(\psi\) be the terminal phase relative to its generator and \(y=\sin^2\psi\). Its displacement from \(\phi\) is an integral sum of angles \eqref{eq:CIRCLE:C14}. Write \(H=h^2,\ \Delta=N'-N_+\ne0\). Here
\[
a_r^2=N_+(1-y),\quad r^2=H/(N_+y),\quad
        \eta^2=N_+\lambda y/t_b .
\]
The departing graphs of \S\ref{sec:CIRCLE:2} are \(N'-a_r^2-(t_b/t_l)\eta^2\) and \(s'-r^2(N'-a_r^2)\). Their zeros, up to even factors, are
\begin{equation}
\fitformula{.83}{
y=-\frac{\Delta t_l}{N_+(t_l-\lambda)}
        \quad\text{or}\quad
           y=\frac{\Delta H}{N_+(s'-H)}.
}\tag{\thesection.C16}\label{eq:CIRCLE:C16}
\end{equation}
This includes \(l=b\). The radius denominator has even phase order, and no normalization can change a simple order.

For \eqref{eq:CIRCLE:C12} and \eqref{eq:CIRCLE:C16} put \(Y=\exp(2\mathrm i\psi)\) when \(\sin^2\psi=f\), replacing \(f\) by \(1-f\) for cosine. Then \(Y^2+(4f-2)Y+1=0\). At the simple pole \(\lambda=t_l\) or \(H=s'\) the numerator is nonzero. The roots have opposite nonzero orders by their sum and product. All other entries and correction points are units. The sines and cosines of \eqref{eq:CIRCLE:C14} are integral even at coincident parameters, so each multiplier and its inverse are units.

Thus a generic simple graph point lies outside all correction orbits. No shift reaches a different graph or opposite-order partner, and independence modulo torsion excludes a nonzero shift to either lift of the same angle. This proves the isolation used in \S\ref{sec:CIRCLE:6}. At a half, nonzero \([\gamma]\) would contain a departing graph by \eqref{eq:CIRCLE:C3}. Summing \eqref{eq:CIRCLE:C15} over the joint orbit of a simple point would give \(1=0\), proving \eqref{eq:CIRCLE:C13} also here.

\begin{remark}[An intersection on one fiber]\label{rem:fiber}
Only generic coefficients are meant. For example with \(N_+=1,N'=5/9,t_l=t_b=1/2,\lambda=1/4\) one has \(\sin^2(2\theta_b)=8/9\), exactly the departing value. The phase derivative still has nonzero square \(32/81\). Such an intersection in a single fiber does not give equality over the coefficient field, since at \(\lambda=t_b\) the left side vanishes and the right side has a pole.
\end{remark}

\subsection{The remaining discrepancy at a half}\label{sec:CIRCLE:9}

Now that \(\Gamma=0\), we can isolate each correction by summing \eqref{eq:CIRCLE:C15} over each orbit of \(\tau_j\) with \(A_j\ne0\). The other differences act injectively on the quotient set of orbits, so every \(\tau_j\)-orbit of \(A_j\) has even parity. A nonzero displacement cannot join lifts of one angle modulo \(\pi\). To join opposite angles would require \(k m_j=\pm1\) for an integer \(k\). At a line all conical \(m_j\) are even and nonzero. At a half the only remaining possibility is \(j=b,\ |m_b|=1\).
\begin{lemma}[Terminal-half trace]\label{lem:half}
At an arriving half with \(|m_b|=1\), the remaining discrepancy in \eqref{eq:CIRCLE:C15} cannot give a nonzero class on \(C\).
\end{lemma}
\begin{proof}
In this case let \(P\) be the pair of lifts selected so that \(A_b=(1+\tau_b)P\). The unique finite solution to \eqref{eq:CIRCLE:C15} on these points is
\begin{equation}
Z=\tau_b P,
\tag{\thesection.C17}\label{eq:CIRCLE:C17}
\end{equation}
by injectivity of the product of differences. In particular it need not be zero. On any other sheet the support is still in the joint correction orbits by \eqref{eq:CIRCLE:C4} and the subset rule.

If \([z]\ne0\) on \(C\), in the span of its terminal conjugates choose a nonzero vector fixed by the terminal 2-group. All these classes die on \(CE'\) by \eqref{eq:CIRCLE:C3}. Let \(q\) represent the fixed vector, and take \(w_1^2=q\) there. All the ratios \(Jw_1/w_1\) lie in \(C\). Weighted trace as in \S\ref{sec:CIRCLE:1} gives \(u_1\in E'\), \(u_1/w_1\in C^*\), so \(u_1^2\in K_+\) represents \([q]\) on \(C\).

This is a nonzero restriction of a departing kernel class. Its phase support on the chosen geometric sheet is contained in the correction orbits by \eqref{eq:CIRCLE:C17}. Yet every nonempty product of the departing graphs has a simple phase point outside those orbits by \S\ref{sec:CIRCLE:8}. This contradiction forces \([z]=0\) on \(C\), contrary to \eqref{eq:CIRCLE:C4}. The trace is necessary since empty phase support by itself would not prove a square on \(C\).
\end{proof}

The trace excludes the last possible discrepancy at a half. Thus no circular exchange adds a direction character, and Proposition~\ref{prop:enlarge} follows with just the shorter and ordinary hypotheses specified there.
\end{proof}
\begin{remark}[Terminal phases on a line]\label{rem:phases}
With only cone signs, sum \eqref{eq:CIRCLE:C15} over each \(\tau_j\)-orbit before excluding the norm. For a discrepancy at \(j\), the four points of \(A_j\) have distinct orbits by evenness and independence. All other corrections drop out and the remaining differences act injectively. Hence an odd terminal phase would have to lie on a translated orbit. Adding the phase displacement gives, with signs absorbed in the angles and \(a_i\in\mathbb Z\),
\begin{equation}
\fitformula{.83}{
\phi_+=\sum_i k_i\theta_i\pmod\pi,\qquad
       k_j=\pm1+(2a_j+1)m_j,\quad k_i=(2a_i+1)m_i\quad(i\ne j)
}\tag{\thesection.E1}\label{eq:RESONANCE:E1}
\end{equation}
For \(K=\sum |k_i|>1\) take \(r^2=1-\lambda,\ \alpha^2=1-r^2,\ \alpha\to1,\ a=(c,s,0),\ c^2+s^2=1\), with free azimuth and terminal level \(N\). Then
\[
\fitformula{.98}{
u=m/h=\alpha e+ra,\qquad n=re-\alpha a,\qquad w=(s,-c,0),
 \qquad p=\sqrt N\,(n\cos\phi_++w\sin\phi_+).
}
\]
Independent signs of \((\sqrt{1-t_i}\pm\sqrt{1-t_i-r^2})/r\) at the distinct branch places give \(\exp(\mathrm i\phi_+)\sim Cr^{-K}\), \(C\ne0\). The axial pole has order \(K-1\), every real nonaxial projection order \(K\) by the transverse isotropic leading term. On any prolongation through a plane gap, for some real orthogonal \(O_0\),
\begin{equation}
\fitformula{.83}{
q=O_0p+O(r^{K-1}),\qquad dq=O_0+O(r^{2K-2}),
}\tag{\thesection.E2}\label{eq:RESONANCE:E2}
\end{equation}
Indeed \(\sqrt{\xi^2+\Delta}=\pm\xi+O(1/\xi)\) with derivative \(\pm1+O(1/\xi^2)\). Pulling each real axis back by the preceding orthogonal map preserves the pole bound for this ambient differential.
\end{remark}
\begin{remark}[The norm in a single reflection]\label{rem:oneCone}
For one cone with \(|m_j|=2\) the correspondence is a single signed reflection or its inverse. Let \(b,b_+\) denote \eqref{eq:CIRCLE:C1} on its two lines. Even here one function has both norms
\begin{equation}
[N_{C/K_{\mathrm{in}}}g_0]=[b],\qquad [N_{C/K_+}g_0]=[b_+] .
\tag{\thesection.E3}\label{eq:RESONANCE:E3}
\end{equation}
To see this take the common marked point \(X\), and set \(g_0=X_1+\mathrm i X_2\). For a vector \(Y\) write \(Y_\pm=Y_1\pm\mathrm iY_2\), and write the cone as
\(Q(Y)=(1-t)Y_+Y_- - tY_e^2=0\).
On the line \(P+\rho p\) the two conjugate contacts at roots \(\rho_1,\rho_2\) give
\[
\fitformula{.98}{
\prod_{i=1,2}(P_++\rho_i p_+)
 =\frac{p_+^2 Q(P-pP_+/p_+)}{Q(p)}
 =\frac{t(P_e p_+-p_e P_+)^2}{p_e^2-(1-t)N}.
}
\]
The scale cancels. The contact is the same for either line, so the calculation gives both norms before taking classes. Constant factors are squares over \(\mathbb C\).
A norm identity alone therefore cannot settle the exchange. The phase obstruction and the trace above distinguish it from the abstract extension in \eqref{eq:INDUCTION:D1}.
\end{remark}
\clearpage
\part{From regular fixed sets to the sharp elastic count}
The angular calculation completes the exclusion of the orientation root forced by positive action. We can now return to a smooth billiard and deduce finite order at each regular fixed point. For the spectral argument we shall need only the resulting measure-zero statement for each finite word, together with a separate treatment of trajectories with infinitely many contacts in finite time.
\section{Nullity, suspension and elastic boundary channels}\label{sec:NULLITY}
A regular return in the interior determines a preceding impact on the section. Suspension along the flights relates the two measures. We must also account for exceptional contacts on both sheets before introducing the amplitude matrices.
\subsection{From the formal obstruction to nullity}\label{sec:NULLITY:1}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}]
Suppose the return agrees with the identity to all orders at a regular fixed point. By transversality the initial section variables give four independent line parameters, and by \S\ref{sec:ACTION:1} the return gives a similarity with positive excess. Lemma~\ref{lem:Reduction} then supplies an algebraic interval on which Lemma~\ref{lem:Orientation} forces the orientation root. This contradicts the two kernel assertions and the transport across an initial gap in Corollary~\ref{cor:algebraic}.

At each fixed point some component of the return defect therefore has a nonzero derivative. If \(j\) is the least positive order of such a derivative at that point, a partial derivative of order \(j-1\) vanishes there with nonzero gradient. The point thus lies on the regular zero set of this lower derivative. Countably many charts on the section and on all such regular zero sets suffice. We need no locally uniform bound on \(j\). This argument applies to every finite choice of a propagating branch, including those with zero conversion amplitude.
\end{proof}

\subsubsection{Order and size at a fixed number of flights}\label{sec:jetbound}
For ordinary reflection, Peng and Wu~\cite[Theorem~A.1 and Appendix~A]{PWscalar} give a finite jet test, a realization by smooth obstacles and estimates for approximate and exact returns. For a fixed number of flights we can go beyond the pointwise order used above. We adapt these arguments to changing slownesses. Here the reduction over real closed constants allows the descent to the reals to be made after the walls have become algebraic.

\begin{corollary}[Uniform order for mixed words]\label{cor:jetbound}
For each \(m\ge1\) there is a least positive integer \(J_m\) bounding the order in Theorem~\ref{thm:geometry} for all words of \(m\) flights, all positive slownesses and all bounded smooth tables in dimension three. It is computable and the same bound holds for \(C^{J_m+1}\) walls.

For a fixed word and table at this regularity, let \(K\) be compact in a regular chart and \(E=K\cap\operatorname{Fix}B\). In any smooth local metric, as \(\epsilon\downarrow0\),
\[
\begin{aligned}
 \operatorname{vol}\{z\in K:\operatorname{dist}(Bz,z)<\epsilon\}
   &=O_K(\epsilon^{1/J_m}),\\
 \operatorname{vol}\{z:\operatorname{dist}(z,E)<\epsilon\}
   &=O_K(\epsilon).
\end{aligned}
\]
In particular \(E\) has finite three-dimensional Hausdorff measure.
\end{corollary}
\begin{proof}
For a positive integer \(j\) we ask whether an \(m\)-flight return can agree with the identity through degree \(j\). Repeated visits to a vertex must use the same wall jet. We therefore partition the successive vertices according to equality and assign to each distinct vertex a position, an orthonormal frame with inward third axis and one graph polynomial through degree \(j+1\) with zero constant and linear terms. Each flight joins distinct endpoints, has positive length and contains no vertex in its open segment. Writing \(X_m=X_0\) and \(n_m=n_0\), introduce positive variables \(n_i,\ell_i\) with
\[
 \ell_i^2=|X_{i+1}-X_i|^2,\qquad p_i=n_i(X_{i+1}-X_i)/\ell_i,\qquad 0\le i<m .
\]
At each vertex, including \(X_0\), the incoming and outgoing momenta must have equal tangential components and the strict physical normal signs.

With the cut on the first flight, we require the outgoing oriented line at the last impact to agree through degree \(j\) with the initial one in four local line coordinates. This tests the section return since the transverse change between these coordinates and the section is a local diffeomorphism. Incidence uses a simple height root, and the outgoing normal equation a simple root with the prescribed sign. At each order the graph gradient costs at most one additional degree. The recursive equations are therefore polynomial after clearing nonzero denominators, in finitely many choices of line charts. All the other tests, including open-segment avoidance, are semialgebraic over the rationals. Real quantifier elimination decides each test.

These conditions are necessary even for \(C^{j+1}\) walls. For the converse we realize all the prescribed jets at once. In disjoint small neighborhoods of the vertices missing the nonincident chords, we place round closed obstacles, each tangent at its vertex on the exterior side. In inward coordinates \((x,z)\), every outgoing half-edge from this vertex, including a reversed incoming edge, satisfies \(z\ge c|(x,z)|\) for some common \(c>0\). Replace the top cap near zero by the polynomial, interpolating with a smooth cutoff to the old cap. Both heights are \(O(|x|^2)\), so a small enough change preserves all the open chords and stays above the opposite cap. Removing these obstacles from a large open ball realizes the data. Compactness away from the endpoints and transversality there preserve the first contacts locally. All occurrences of each vertex use the same cap.

If every test succeeded, we could choose solutions for \(j\to\infty\) with fixed partition and charts, padding higher coefficients by zeros. In a nonprincipal ultrapower of the reals they define formal graphs, one coefficient at a time. Each fixed return coefficient vanishes in the defect because it depends on only finitely many entries and vanishes eventually. The strict signs persist, even for infinitesimal lengths or normal components. The formal identity thus has strictly positive excess.

Since the ultrapower is real closed, the reduction of Part~II applies over these constants in the formal coordinates of \S\ref{sec:RECONSTRUCT:6}. Only once the list is algebraic do we quantify all its data existentially, including the levels. As in \S\ref{sec:INCIDENCE:1}, finite generation of the ideal of the identity coefficients and real closed field transfer give a real algebraic list with positive excess. This contradicts Corollary~\ref{cor:algebraic}. Hence the first infeasible \(j\) is reached and, by realization, equals \(J_m\). This includes the vacuous case \(m=1\). The argument gives no growth estimate in \(m\).

For instance \(J_2=1\). A two-flight orbit retraces a normal chord since the tangential components of the opposite directions agree after multiplication by positive slownesses. Vary the initial unit direction by a nonzero tangent vector \(v\) at the fixed starting point. If the return differential were the identity, the last endpoint would have zero variation. The returning unit direction would then vary by \(-v\), so the final tangential momentum would vary by \(-n_1v\) instead of \(n_0v\).

Near a fixed point some scalar component \(f\) of the defect has a directional derivative of order \(1\le k\le J_m\) bounded away from zero. On a small box the sublevel set \(|f|<C\epsilon\) has length \(O(\epsilon^{1/k})\) on each parallel line. Indeed, a set of length \(\ell>0\) contains \(k+1\) points separated by at least \(\ell/(3k)\), so the divided difference bounds the derivative somewhere by \(O_k(\epsilon/\ell^k)\). Integration and a finite cover give the first estimate, since the displacement has a positive minimum on the remaining compact set if nonempty.

For the second estimate choose four independent directions so close to the first one that all mixed derivatives of order \(k\) in this basis are nonzero on a smaller closed box with edges in these directions. On subdividing each side into \(l\) pieces, only \(O_k(l^3)\) cells meet \(f=0\). To see this, induct on \(k\), starting with a nonvanishing function at \(k=0\). Grid edges account for at most this many cells by Rolle's theorem on each grid line. In any remaining cell with a zero, the vertices have the same strict sign. Some first partial must vanish there, since otherwise coordinatewise monotonicity puts both extrema at vertices. Each such partial satisfies the induction hypothesis at order \(k-1\). Taking \(l\) comparable to \(\epsilon^{-1}\) and enlarging the selected cells by \(\epsilon\) proves the tube bound and the Hausdorff measure assertion.
\end{proof}

\subsubsection{Three flights and the principal directions}\label{sec:triangle}
For ordinary reflection the exact orders for two and three flights are due to Peng and Wu~\cite[Appendix~A, Exact orders for short returns]{PWscalar}. For three flights with arbitrary slownesses the Hessian of the weighted perimeter gives a useful additional restriction. It distinguishes one tangent line at the starting point, even if the first variation of the return detects no displacement.

\begin{proposition}[Three flights]\label{prop:triangle}
In Euclidean dimension \(d\ge3\), for each prescribed triple of positive slownesses the regular three-flight fixed set on a \(C^2\) wall has section measure zero. On \(C^3\) walls the return defect at each such point has order at most two. For every triple this order is attained on some bounded smooth table. In particular \(J_3=2\) in dimension three.
\end{proposition}
\begin{proof}
The vertices \(X_0,X_1,X_2\) form a genuine triangle, since on a line one of them would interrupt an open flight. Write \(u_i=(X_{i+1}-X_i)/\ell_i\), with cyclic indices. Each outward normal \(\nu_i\) lies in the triangle plane since
\[
 n_{i-1}u_{i-1}-n_i u_i=c_i\nu_i,\qquad c_i>0 .
\]
In particular the outgoing tangential momentum is nonzero. The triple is stationary for \(S=\sum_i n_i|X_{i+1}-X_i|\) on the product of the three wall patches. Write \(H=(H_{ij})\) for its Hessian.

The first two vertices are local coordinates for the initial state by transversality. The return differential is the identity precisely when every variation of these two vertices extends to a vector in \(\ker H\). Indeed the three rows are the linearized tangential matching equations. The row at \(X_1\) determines the variation of \(X_2\), the row at \(X_2\) imposes return to the varied \(X_0\), and the remaining row imposes return of tangential momentum. The needed off-diagonal blocks are invertible, as the following formula shows.

Let \(W\) be the orthogonal complement of the triangle plane and let \(t_i\) be the rotation of \(\nu_i\) through a fixed right angle in the oriented plane. In the frames \((t_i,W)\), with a common orthonormal basis on \(W\), the off-diagonal blocks are
\[
 H_{i,i+1}=-\frac{n_i}{\ell_i}
  \operatorname{diag}\big((\nu_i\cdot u_i)(\nu_{i+1}\cdot u_i),I_W\big).
\]
This is the restriction of \(-n_i(I-u_i u_i^t)/\ell_i\) to the two tangent spaces. The first entry is positive and the transverse entries are negative. When the differential is the identity, eliminating the variation of \(X_2\) in the row at \(X_1\) gives
\[
 H_{00}=H_{02}H_{12}^{-1}H_{10}=\operatorname{diag}(a,-b I_W),\qquad a,b>0 .
\]
On the other hand \(H_{00}=\operatorname{diag}(A_0,B_0 I_W)+c_0\,\mathrm{II}_0\), where \(\mathrm{II}_0\) is the normal component of the second derivative of the wall parametrization. Here \(B_0=n_2/\ell_2+n_0/\ell_0\) and \(A_0\) has the same two terms multiplied by \((\nu_0\cdot u_i)^2\) for \(i=2,0\), respectively. Since \(A_0\le B_0\), the eigenvalue of \(\mathrm{II}_0\) on \(t_0\) exceeds that on \(W\) by \((a+b+B_0-A_0)/c_0>0\). For each \(X_0\) this confines the initial tangential momentum to at most one line. Fubini gives nullity there. At every other fixed point a component of the defect has nonzero differential, giving nullity by the implicit function theorem and a countable cover.

If the return agreed through order two, the block identities would hold to first order along every variation of the initial state. Indeed, along a smooth variation \(z_s\) in section coordinates the \(C^2\) return satisfies
\[
 B(z_s)-z_s=o(s^2),\qquad DB(z_s)-I=o(s).
\]
Thus over \(\mathbb R[s]/(s^2)\) the trajectory closes and the return differential is the identity. The linearized matching equations therefore still admit every initial variation. The plane, its orthogonal frames and the inverses above are defined over this ring since the triangle has nonzero area and the contacts are transverse. No family of exactly closed triangles is needed. Fix \(X_0\) and rotate the initial tangential momentum through angle \(s\) towards a unit vector of \(W\), keeping its length fixed. The line \(\mathbb R t_0\) rotates with it. The mixed entry of the fixed form \(\mathrm{II}_0\) in the rotating two-frame has nonzero derivative, equal up to sign to the difference of its two eigenvalues. This contradicts the diagonal identity to first order.

Finally, on an equilateral triangle choose each normal along \(n_{i-1}u_{i-1}-n_i u_i\). Since \(u_{i-1}\cdot u_i=-1/2\), both signs are strict for any positive triple. Prescribe
\[
 H_{ii}=H_{ik}H_{jk}^{-1}H_{ji},\qquad \{i,j,k\}=\{0,1,2\}.
\]
These symmetric blocks can be realized independently by choosing the three second forms, since every \(c_i\) is nonzero. In each frame component the resulting three-by-three matrix has rank one, as its off-diagonal entries are nonzero and its diagonal entries are the indicated products of two divided by the third. Thus \(\ker H\) has dimension \(2(d-1)\) and projects isomorphically onto the first two variations by the row at \(X_1\). The cap construction in the proof of Corollary~\ref{cor:jetbound} works in any dimension and realizes these jets. The return differential is the identity, proving sharpness.
\end{proof}

\subsection{Exceptional histories and suspension}\label{sec:NULLITY:2}

The principal eigenvalues are \(c_P^2|\xi|^2,c_S^2|\xi|^2\), with multiplicities one and two, separated away from zero. The elastic energy is positive on nonzero strains in the stated parameter range. Korn's inequality gives the closed semibounded compact-resolvent problems for the form domains \(H^1_0\) and \(H^1\). The traction row has invertible normal-derivative coefficient \(\mu I+(\lambda+\mu)\nu\nu^t\).

In a static half-space, integration of the strain form against a decaying solution at nonzero tangential frequency gives zero strain under either row, hence zero solution. This gives the complementing condition. For positive frequency the regular real and decaying channels are those solved by the matrix in \S\ref{sec:CHANNELS:1}. The Rayleigh zero of the free problem belongs to a different tangential region.

On sheet \(j\), a unit-frequency interior state has velocity \(c_j u\) and momentum \(n_j u\), \(u^2=1\). Its outgoing boundary section is \((y,\eta)\in T^*Y,\ |\eta|<n_j\), using the inward normal choice on launch, with volume \(d\beta=dy\,d\eta\). The next first-hit map \(B_j\) keeps the tangential projection at the exit. On a transverse flight of time \(\tau=n_j\ell\) it satisfies \(d\tau=B_j^*\theta-\theta\), where \(\theta=\eta\,dy\).

Thus it preserves the section volume, and its inverse on its image is backward first hit. Selection at a hit leaves \(\eta\) unchanged. For any open chord, the unit-frequency shell density \(n_j^3\,dX\,dS(u)\) becomes \(ds\,d\beta\), with \(s\) elapsed time. Indeed the two Jacobians are \(c_j|\nu\cdot u|\) for position and \(n_j^2|\nu\cdot u|\) for momentum projection.

We first discard the exceptional sets attached to finite histories. A tangency is parametrized by two wall coordinates, one tangent direction and one time in the five-dimensional interior shell. Smooth images in bounded charts are null, also when the tangent point is on a different boundary component. Suspension along a preceding transverse chord transfers this nullity to the section. The threshold of either normal root and normal incidence form section null sets by integration in \(\eta\). All finite regular preimages on both sheets remain null by the volume formula. This includes the case when only the unchosen mode is at threshold.

To exclude infinitely many impacts in bounded time, choose \(\rho>0\) smaller than a uniform tubular radius. Tangent balls on both sides give \(|(y'-y)\cdot\nu_y|\le |y'-y|^2/(2\rho)\), and likewise at \(y'\). Hence a flight has
\[
\tau_j\ge 2\rho\max(a_j(y,\eta),a_j(B_j(y,\eta))),\qquad
                          a_j=\sqrt{n_j^2-|\eta|^2}.
\]
At a conversion the shear end has \(a_S\ge\sqrt{n_S^2-n_P^2}\). Since each complete shear flight can be charged at most twice, an infinite history in bounded time must eventually stay on one sheet. The pure first-hit map, after discarding tangencies and all their finite preimages in either direction, is invertible and preserves a finite measure. Recurrence on the countable sets \(\tau_j\ge1/k\) shows that almost every point has nonsummable positive flight times.

Pulling these exceptional sets back by \textbf{all} finite prefixes still removes only a null set. Outside it no continuation has infinitely many impacts in bounded time. The tree through each bounded horizon is therefore finite, since an infinite finitely branching tree has an infinite branch. A disconnected boundary or a nonconvex chord configuration changes none of these arguments.

Every interior phase return restores its sheet and the preceding first hit, hence is the suspension of a section fixed point for a finite word. The regularity conditions in \S\ref{sec:INTRO} include all positive-volume possibilities. For the two elastic slownesses there are only countably many finite words. The sole geometric hypothesis needed below is that each of their regular section fixed sets has zero four-volume, a stronger condition than cancellation of symbols on an overlapping return. Remark~\ref{rem:horizon} gives a quantitative bound on the number of flights outside a set of small section measure.

\begin{remark}[A finite horizon]\label{rem:horizon}
There is a quantitative version of the truncation on either initial sheet. Fix \(T>0\), \(L\ge1\) and set
\[
 K=\left\lfloor\frac{T}{\rho\sqrt{n_S^2-n_P^2}}\right\rfloor,\qquad
 M_r=\left\lceil L\sqrt{\prod_{s<r}M_s}\right\rceil
       \quad(0\le r\le K),
\]
with empty product one. Outside a set of section volume at most
\[
 \frac{9\pi|Y|}{16\rho^2}\,(K+1)\frac{T^2}{L^2},
\]
every regular continuation completes fewer than \(\sum_{r=0}^K M_r\) flights by time \(T\).

Indeed, let \(E\) be the set completing \(m\) consecutive flights on one prescribed sheet by time \(T\), and let \(v\) be its volume. At each launch the image of \(E\) has volume \(v\). Since \(\beta\{a_j\le x\}\le\pi|Y|x^2\) for \(x\ge0\), the integral of \(a_j\) on each image is at least
\[
 \int_0^{\sqrt{v/(\pi|Y|)}}(v-\pi|Y|x^2)\,dx
   =\frac{2v^{3/2}}{3\sqrt{\pi|Y|}} .
\]
Summing the flight lower bounds and integrating the time constraint gives \(v\le 9\pi|Y|T^2/(16\rho^2 m^2)\). The power of \(m\) is sharp for one sheet in the unit ball, where \(a_j\) is constant along the orbit and \(\tau_j=2a_j\).

Among completed flights there are at most \(K\) changes by the shear bound. Number the successive constant runs from zero. For the first run \(r\) reaching its prescribed length \(M_r\), there are at most \(\prod_{s<r}M_s\) possible prefixes, since each change determines the other sheet. Each prefix preserves section volume on its domain. Pulling back the one-sheet estimate and summing gives the claimed bound. The recursion gives \(M_r\le (2L)^{(3/2)^r}\) by induction. It does not control the separation of the resulting finite family from near returns.
\end{remark}

\subsection{Elastic boundary channels}\label{sec:CHANNELS}\label{sec:CHANNELS:1}

At tangential momentum \(p\) with \(0<p<n_P\), put
\[
a^2=n_P^2-p^2,\quad b^2=n_S^2-p^2,\quad H=b^2-p^2 .
\]
To keep track of the two shear amplitudes we order the frame by the tangent in the incidence plane, the outward normal and the common perpendicular. We denote the shear polarization in the incidence plane by SV and the perpendicular one by SH. The signed columns for P, SV and SH in displacement and traction (the latter divided by \(i\mu\)) give the full six-dimensional state matrix
\[
\fitformula{.98}{
\mathcal C=\begin{pmatrix}D_+&D_-\\T_+&T_-\end{pmatrix},
 \quad D_e=\begin{pmatrix}p& eb&0\\ea&-p&0\\0&0&n_S\end{pmatrix},
}
\]
\[
\fitformula{.98}{
T_e=\begin{pmatrix}2eap&H&0\\H&-2ebp&0\\0&0&eb n_S\end{pmatrix}.
}
\]
Here \(e=+1\) is incident. Indeed, set \(\xi=(p,e\alpha,0)\), with \(\alpha=a\) on P and \(\alpha=b\) on S. For a displacement column \(v\) the traction divided by \(i\mu\) is
\[
  (\lambda/\mu)\nu(\xi\cdot v)+\xi(v\cdot\nu)+v(\xi\cdot\nu).
\]
Substitution gives the columns of \(T_e\). With \(W=\operatorname{diag}(a,b,b)\),
\[
\fitformula{.98}{
\det\mathcal C=-8ab^2 n_S^6,\qquad
 \mathcal C^t\begin{pmatrix}0&I\\I&0\end{pmatrix}\mathcal C
       =2n_S^2\operatorname{diag}(W,-W).
}
\]
The scattering on the propagating channels in flux frames is \(-W^{1/2}C_-^{-1}C_+W^{-1/2}\), with \(C=D,T\), respectively. It is unitary on this interval. SH has the signs \(-1,+1\), and opposite conversion entries multiply to
\[
-\frac{4abp^2}{(p^2+ab)^2},\qquad
   -\frac{16abp^2H^2}{(H^2+4abp^2)^2}
\]
in the two rows. For \(n_P<p<n_S\) the outgoing solve has \(a=i\sqrt{p^2-n_P^2}\), and the surviving sagittal S multiplier has unit modulus by conjugation. Shear frames along each S flight must be compared in their common two-plane.

For \(p>n_S\) both outgoing roots decay, and the vanishing condition for the free sagittal determinant is \((2-x)^2=4\sqrt{(1-x)(1-gx)}\), where \(x=n_S^2/p^2\). Squaring this equation gives \(x P(x)=0\) with
\[
P(x)=x^3-8x^2+8(3-2g)x-16(1-g).
\]
The sides are positive, \(P(0)<0<P(1)=1\), and
\((1-x)P'(x)-(1-P(x))=(1-x)^2(7-2x)\).
Thus there is exactly one simple root in \((0,1)\). It is a surface branch outside the two propagating disks. Conservation of tangential momentum excludes a regular bulk leg coupled to this branch at unit frequency. The leading surface count enters the free coefficient. No aperiodicity of surface geodesics is assumed.

\subsection{An auxiliary period measure on regular fixed sets}\label{sec:CHANNELS:2}
For either of the two rows we can now attach a flux weight to a regular return. Let \(E_w\) denote the regular fixed set of a based word, \(T_w\) its period, \(\tau_0\) its first complete flight time and \(M_w\) the returning flux product. Between impacts the shear space is identified by constant Euclidean transport, with the corresponding changes of basis at the ends. A scalar phase of modulus one may also be included. Define an auxiliary measure on positive time by the pushforward
\[
\mathcal P_{\mathcal B,w}=(2\pi)^{-3}(T_w)_*
          \big(\mathbf{1}_{E_w}\tau_0\operatorname{tr}M_w\,dy\,d\eta\big).
\]
Each term has total variation zero by Theorem~\ref{thm:geometry}. Thus the countable sum \(\mathcal P_{\mathcal B}=\sum_w\mathcal P_{\mathcal B,w}\) satisfies
\[
\mathcal P_{\mathcal B}=0,\qquad
           \int_{(0,\infty)} e^{(iR-\sigma)t}\,d\mathcal P_{\mathcal B}(t)=0
                \quad(R\in\mathbb R,\ \sigma\ge0).
\]
The matrix-valued measures vanish even before tracing or damping, simply because they are integrated against section measure on regular fixed sets. This gives no vanishing assertion for the distributional wave trace. A lower-dimensional family can have nonzero returning matrix trace. In the spectral comparison we use section nullity directly, after the exclusions of \S\ref{sec:NULLITY:2}.
\clearpage
\section{Localized spectral comparison and collar summation}\label{sec:PACKETS}
The finite-horizon estimate in Remark~\ref{rem:horizon} controls the number of flights but gives no separation from near returns. In the interior, nullity lets us choose compact families of regular histories with this separation on each fixed test interval. Near the boundary the time available for free propagation shrinks with the distance to the wall, and summing the errors over dyadic shells would cost a logarithm. We recover this loss by following most packets through a possible first reflection.
\begin{proposition}[Spectral implication]\label{prop:spectral}
For either homogeneous boundary condition of \S\ref{sec:INTRO}, regular section nullity for every finite word implies \eqref{eq:weyl} with coefficients \eqref{eq:coeff}, counting all multiplicities including zero modes.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:spectral}]
The proof combines the regular trees of \S\ref{sec:NULLITY:2}, the dilated-domain estimates of \S\ref{sec:COLLAR} and the coefficient calculation of \S\S\ref{sec:SPECTRUM:1}--\ref{sec:SPECTRUM:3}. Only regular finite-time beams are needed.

Indeed, comparison with free waves for times of order the distance \(d\) to the boundary costs order \(R^2\) on \emph{each} shell of thickness comparable to \(d\). In the coordinates of such a shell we propagate for a longer time \(L\), omitting an angular set of size \(O(1/L)\). For the remaining directions even the converted outgoing wave stays away from the wall after one reflection. The short-time free comparison is still exact on the omitted packets. The loss from each shell is thereby reduced to \(O(R^2/L)\). A slow power of the smaller of \(1/d\) and \(Rd\) suffices for \(L\).

\subsection{Localized spectral comparison}\label{sec:PACKETS:1}

Work first in coordinates with an interior patch of bounded diameter, at distance bounded below from the wall. Write \(P=\sqrt{L_{\mathcal B}}\), \(P_0\) for its whole-space analogue, and \(\chi\) for a smooth real function supported in this patch. All supports and their fixed neighborhoods \(K\) lie in a bounded ball in these coordinates. The lower distance bound applies to \(K\) too. The estimates are uniform for families with these bounds and bounded smooth seminorms. In this section \(\Lambda\ge1\) is the frequency in these coordinates, \(h=\Lambda^{-1}\). Put
\[
D_\chi(\Lambda)=\operatorname{Tr}\big(\chi\mathbf{1}_{[0,\Lambda]}(P)\chi\big)
       -\operatorname{Tr}\big(\chi\mathbf{1}_{[0,\Lambda]}(P_0)\chi\big).
\]
The free term is \(a\Lambda^3\int\chi^2\), \(a=(n_P^3+2n_S^3)/(6\pi^2)\), by Fourier transformation. For each of the three unit coordinate vectors \(e_j\) use the packets
\[
f_{x,\xi,j}(y)=\chi(y)(\pi h)^{-3/4}
          \exp\!\left(\frac{\mathrm i\,\xi\cdot(y-x)}h-\frac{|y-x|^2}{2h}\right)e_j .
\]
Their projectors integrate against \(d\pi_h=(2\pi h)^{-3}dx\,d\xi\) and the sum in \(j\) to multiplication by \(\chi^2 I\), on either domain. This is Plancherel followed by integration of a normalized Gaussian. In particular all subsequent positive spectral traces may be computed by this integral. No localization error is incurred in the leading volume term.

For each packet \(f\) let \(\mu_f\) be the symmetrization of its spectral measure for \(P\). Thus
\(\widehat{\mu_f}(t)=\langle\cos(tP)f,f\rangle\).
We write \(\mu_f^0\) for the free measure and take \(J=\mathbf{1}_{[-\Lambda,\Lambda]}\) with the endpoints included. There is a common short time \(0<t_*<1\) so small that the free wave from \(\operatorname{supp}\chi\) does not reach the wall for \(|t|\le t_*\). On this interval the two transforms agree for \textbf{every} packet. This follows from the wave equation, uniqueness and finite speed \(c_P\), or from the decomposition into compressional and shear waves.

The latter gives finite speed directly by writing the cosine as a scalar cosine times the identity plus \(\partial_i\partial_j\) applied to the difference of the two scalar cosines divided in Fourier space by \(-|k|^2\). The divided difference is an integral of scalar sine propagators over speeds between \(c_S\) and \(c_P\).

The gain in the comparison will come from a longer interval on a large set of directions. Fix \(T\ge1\). In \(K\times\mathbb S^2\) choose a measurable set \(G\) of good positions and directions whose complement there has measure \(\delta\) in \(dx\,dS\). We call a packet good when \((x,\xi/|\xi|)\in G\) and \(n_P/2\le|\xi|\le 2n_S\). Suppose
\begin{equation}
|\widehat{\mu_f}(t)-\widehat{\mu_f^0}(t)|\le E
       \qquad(t_*\le |t|\le T)
\tag{\thesection.P1}\label{eq:PACKETS:P1}
\end{equation}
for all good packets. Then
\begin{equation}
|D_\chi(\Lambda)|\ \le\, C\Lambda^2(T^{-1}+\delta)+C\Lambda^{-2}
             +C\Lambda^4 T E .
\tag{\thesection.P2}\label{eq:PACKETS:P2}
\end{equation}
The constants outside \(E\) are independent of \(G,T\) and of the wave dynamics and domain outside the patch. In particular, for the omitted directions the short-time comparison suffices, with no trace asymptotics for a boundary operator.

\subsubsection{A positive majorant}\label{sec:PACKETS:1.1}

Choose an even nonnegative Schwartz probability \(k\) with Fourier support in \([-1,1]\), for example by squaring an even real band-limited Schwartz function. For \(b>0\) write \(k_b(s)=b k(bs)\). There is an even nonnegative function \(\phi\) with integrable transform supported in \([-1,1]\), bounded above and below by constants times \((1+|s|)^{-12}\), such that
\[
|J-k_b*J|(s)\le \phi(b(s-\Lambda))+\phi(b(s+\Lambda)).
\]
For instance add the twelfth powers of \(\sin(\epsilon s)/(\epsilon s)\) and its two translates by \(\pm\pi/(2\epsilon)\), with \(12\epsilon<1\). The lower bound follows from the sine and cosine pair and the continuous values at zero denominators. Multiply by a sufficiently large constant using the rapid tails of \(k\). This also covers exact equality at a jump.

For good packets the longer comparison allows \(b=T\), while for the others we take \(b=t_*\). We integrate the inequality against the two positive measures and compare the smoothed terms. The Fourier \(L^1\) norm of each window is bounded uniformly, and that of \(k_b*J\) is at most \(C b\Lambda\). Thus
\begin{equation}
\fitformula{.83}{
\left|\int J\,d(\mu_f-\mu_f^0)\right|
 \le 2\int [\phi(b(s-\Lambda))+\phi(b(s+\Lambda))]\,d\mu_f^0(s)
       + C\mathbf{1}_{\mathrm{good}}\Lambda T E.
}\tag{\thesection.P3}\label{eq:PACKETS:P3}
\end{equation}
Here the actual positive windows were replaced by the free ones, using \eqref{eq:PACKETS:P1} only for good packets. Since the good set of centers and momenta has bounded volume, the error in \eqref{eq:PACKETS:P3} costs at most the last term of \eqref{eq:PACKETS:P2}.

\subsubsection{Free windows on a small set of directions}\label{sec:PACKETS:1.2}

At width \(b^{-1}\) the free trace of the two windows over all packets is \(O(\Lambda^2/b)\) for \(b\ge t_*\), by integration of
\(\phi(b(c_j r\pm\Lambda))r^2\,dr\)
on the two sheets. This gives the first term with \(b=T\). For the other packets Fourier transformation with physical wave vector \(k'\) gives for every \(m\)
\begin{equation}
\fitformula{.83}{
|\widehat f_{x,\xi,j}(k')|^2
 \le C_m h^{3/2}
 \left(1+\frac{\operatorname{dist}(x,\operatorname{supp}\chi)}{\sqrt h}\right)^{-m}
 \left(1+\frac{|\xi-h k'|}{\sqrt h}\right)^{-m}.
}\tag{\thesection.P4}\label{eq:PACKETS:P4}
\end{equation}
Scale \(y-x\) by \(\sqrt h\) and integrate by parts. The free matrix projections have norm at most one. With \(x\in K\), integrate the last radial factor first in the direction of \(k'\) at fixed length and then in the length of \(\xi\). The result with \(\xi/|\xi|\) fixed is independent of that direction and bounded by \(C h^{3/2}\), since its further angular average is the full \(\xi\)-integral. Thus restriction to \((K\times\mathbb S^2)\setminus G\) costs \(C\delta\Lambda^2\) for \(b=t_*\).

Outside \(K\) the first factor gains arbitrary powers of \(h\) after integration. For \(\xi\) outside the good annulus and \(\big|c_j\,|k'|-\Lambda\big|\le\Lambda/4\), the last factor has a fixed separation in its numerator and again gives arbitrary powers. The remaining radial tail of the free window is \(O(\Lambda^{3-12})\). These estimates prove \eqref{eq:PACKETS:P2}.

\subsection{The bulk at a fixed distance}\label{sec:PACKETS:2}

Suppose first that the support of \(\chi\) stays a fixed distance from the boundary. For each \(T\), the argument of \S\ref{sec:NULLITY:2} and the assumed section nullity give a set of full \(dx\,dS\) measure on which both sheets and both signs have regular finite histories with no phase return up to time \(2T\). This uses finitely many initial choices, including reversal. We may exclude exact impacts at the end of the time interval by suspension.

Compact subsets of this good set can be chosen with \(\delta\) arbitrarily small. A finite cover by regular flow charts then gives uniform transversality, clearance off the contacts, separation from thresholds, and separation from the initial phase point on all continuations for \(t_*\le t\le T\). The assertions are stable on the chart by smooth dependence, including of first contacts. The charts have a uniformly bounded number of hits and sheets. Compactness here is at fixed \(T\).

By \S\S\ref{sec:BEAMS:1}--\ref{sec:BEAMS:5}, \eqref{eq:PACKETS:P1} holds with \(E=O_{G,T}(h^8)\). The free packet also leaves its phase center for these times. Letting \(\Lambda\to\infty\) and then \(\delta\to0,\ T\to\infty\) in \eqref{eq:PACKETS:P2} gives \(D_\chi(\Lambda)=o(\Lambda^2)\), uniformly for \(\chi\) in bounded smooth families supported on one such compact interior set.

\subsection{A uniform single-reflection estimate in a collar}\label{sec:PACKETS:3}

\begin{lemma}[Single-reflection estimate]\label{lem:collar}
Center at a point of the boundary and dilate by \(1/d\), where \(d\) will be small. The support now lies in a ball of fixed size at scaled depth bounded above and below by positive constants. The same holds on a fixed neighborhood \(K\). Write \(\Lambda=Rd\). We claim that for some \(a_0>0\), uniformly at small \(d\) and large \(\Lambda\),
\begin{equation}
|D_\chi(\Lambda)|\le
        C\Lambda^2\big(d^{a_0}+\Lambda^{-a_0}\big).
\tag{\thesection.P5}\label{eq:PACKETS:P5}
\end{equation}
\end{lemma}
\begin{proof}
Both the count on this patch and its free comparison are invariant under this simultaneous spatial and frequency scaling.

The propagation time must grow slowly enough to control both the variation of the normal and the losses in the packet construction. We take \(L=\min(d^{-a_0},\Lambda^{a_0})\) and \(T=L\). Suppose first that \(L\) exceeds a fixed large constant. A single graph patch around the center in the dilated domain suffices, with normal \(\nu_0\) at its origin. In a ball of radius \(C_1 L\), sufficient for every ray until time \(2L\), the normal varies by \(O(dL)\), the second derivatives are \(O(d)\) and all fixed higher derivatives are bounded. This follows from the fixed tubular charts of the original smooth compact boundary. We exclude directions near grazing and near the conversion threshold, removing the union of the sets
\[
|v\cdot\nu_0|\le L^{-1},\qquad
 \left|n_P^2-n_S^2(1-(v\cdot\nu_0)^2)\right|\le L^{-2}
\]
whose total area is \(O(L^{-1})\) since the coordinate \(v\cdot\nu_0\) has constant density and the second expression has simple zeros. If we take \(a_0<1/4\), the normal variation \(O(dL)\) is \(o(L^{-2})\) for large \(L\). At any encounter, both the incoming normal speed and the absolute values of all normalized normal roots, including the imaginary root, are at least \(c/L\). The P to S root has a fixed lower bound.

Every propagating outgoing velocity has inward normal component at least \(c/L\) throughout the patch, so it makes no second contact. The signed height over the wall is strictly monotone on each straight piece, with derivative bounded away from zero by \(c/L\) in absolute value. This gives polynomial clearance from the wall outside polynomially small neighborhoods of the marked times.

The unreflected displacement for \(t\ge t_*\) has a fixed lower bound. At reflection in the same sheet the normal momentum changes by at least \(c/L\), and at a change of sheet the length of momentum changes by a fixed amount on the chosen initial annulus. Hence all the good centers miss their initial phase point with separation at least \(c/L\). This uses separation in position \textbf{or} momentum. In particular one need not discard a neighborhood of normal incidence.

By \S\ref{sec:BEAMS:6} there are finite \(B,C\), independent of \(d,L,\Lambda\), such that, for \(h=\Lambda^{-1}\) sufficiently small compared with \(L^{-B}\), one can take \(E=C h^8 L^B\) in \eqref{eq:PACKETS:P1}. We can now decrease \(a_0\) so that \(a_0(B+1)<1/2\). This second restriction ensures the required smallness and makes the last term of \eqref{eq:PACKETS:P2} \(O(\Lambda^{-7/2})\). This proves \eqref{eq:PACKETS:P5} for large \(L\). For bounded \(L\) take all packets bad and use the fixed short-time comparison in \eqref{eq:PACKETS:P2}, increasing the constant.
\end{proof}

\subsection{Summation and the last layer}\label{sec:PACKETS:4}

Let \(r\) be inward boundary distance. We use a smooth nondecreasing function \(\rho\) equal to 0 for \(s\le1\) and to \(\pi/2\) for \(s\ge2\), and set \(\theta(s)=\cos^2\rho(s)\). Fix a large \(M\) and a small \(\varepsilon\) within the uniform collar. For large \(R\) we take \(d_0=M/R,\ d_k=2^k d_0\) and stop at \(d_K\in(\varepsilon/2,\varepsilon]\). The weights for the counting trace and the corresponding free trace are
\[
\theta(r/d_0),\qquad
  \theta(r/d_{k+1})-\theta(r/d_k)\ (0\le k<K),\qquad
  1-\theta(r/d_K).
\]
They are squares of smooth functions. For the middle ones the square root is \(\sin\rho(r/d_k)\) up to \(r=2d_k\) and \(\cos\rho(r/d_{k+1})\) thereafter. The last weight is constant beyond the collar. For fixed \(\varepsilon\) its contribution to the trace difference is \(o_\varepsilon(R^2)\) by \S\ref{sec:PACKETS:2}, uniformly in \(d_K\).

We cover each middle shell by \(O(d_k^{-2})\) patches of diameter \(O(d_k)\) and use a smooth partition by squares in the wall coordinates with uniformly bounded seminorms after dilation. For instance, we can divide each member of a bounded-overlap array of rescaled compact bumps by the square root of their sum of squares, bounded below, and extend by normal projection.

When we sum \eqref{eq:PACKETS:P5} over the patches, the square of the shell depth in the scaled frequency cancels the cost of covering the shell. The two remaining powers sum geometrically from opposite ends of the collar, one from the largest depth and one from the smallest. Thus the absolute error of all middle shells is bounded by
\begin{equation}
C R^2(\varepsilon^{a_0}+M^{-a_0}).
\tag{\thesection.P6}\label{eq:PACKETS:P6}
\end{equation}
The constant is uniform in \(M,\varepsilon\).

For the first weight write \(e_+(s)=e_{+,\mathcal B}(s)\) for the trace of the full half-space spectral projector on the diagonal at depth \(s\) through unit squared frequency. Isotropy removes dependence on the wall point. Lemma~\ref{lem:projector} gives uniform convergence for fixed \(M\), including the discontinuous cutoff. Tubular coordinates then give the limiting first trace difference divided by \(R^2\) as
\[
C(M)=|Y|\int_0^{2M}\theta(s/M)(e_+(s)-a)\,ds .
\]
For zero traction the half-space spectral projector whose diagonal trace is \(e_{+,F}\) already includes the Rayleigh branch. Adding a separate surface count would count it twice.
For \(H(R)=R^{-2}(N_{\mathcal B}(R)-a|\Omega|R^3)\) we now have, sending first \(R\) to infinity in the limsup and then \(\varepsilon\) to zero,
\[
\limsup_{R\to\infty}|H(R)-C(M)|\le C M^{-a_0}.
\]
Thus \(C(M)\) is Cauchy as \(M\to\infty\) and \(H(R)\) has the same limit. The elementary Abelian step and the static computation of \S\S\ref{sec:SPECTRUM:1}--\ref{sec:SPECTRUM:3} identify it as \(|Y|b_{\mathcal B}\). This proves the proposition, including the ordinary endpoint convention, without any uniform expansion at grazing incidence.
\end{proof}

\clearpage
\section{Gaussian packets through regular contacts}\label{sec:BEAMS}
The spectral comparison requires two estimates of the form \eqref{eq:PACKETS:P1}. In the interior we may work on a compact family for a fixed time. In the collar each retained continuation has at most one impact, but the time grows and the retained rays can approach grazing. We construct Gaussian packets whose imaginary Hessians stay positive through focal points and keep track of the time dependence of the equation and boundary residuals.

\subsection{Precise assertions}\label{sec:BEAMS:1}

Consider the packets \(f=f_{x,\xi,j}\) of \S\ref{sec:PACKETS:1} with \(x\in K\) and \(n_P/2\le|\xi|\le2n_S\) on the time interval \(t_*\le |t|\le T\). We require the classical paths from \((x,\xi)\) on both sheets and with both signs of the time Hamiltonian. At each hit we normalize by the conserved absolute temporal frequency, which for incoming momentum \(\zeta\) in sheet \(j\) is \(\omega=c_j|\zeta|\). Tangential and normal momenta at reflection are divided by \(\omega\) when using the unit-frequency matrix of \S\ref{sec:CHANNELS:1}. Along each continuing tree \(\omega\) is fixed, bounded above and bounded away from zero. Thus positions, travel times and directions are independent of \(|\xi|\).
\begin{proposition}[Packet correlations]\label{prop:beam}
\textbf{Fixed horizon.} On compact sets as in \S\ref{sec:PACKETS:2}, for each \(m\) the two correlations
\[
\langle\cos(tP)f,f\rangle,\qquad \langle\cos(tP_0)f,f\rangle
\]
are \(O_m(h^m)\) uniformly on the test interval. A phase return means simultaneous equality of the center and the spatial momentum with \((x,\xi)\). The assumptions exclude such a return on every propagating continuation, even one of zero amplitude.

\textbf{Collar horizon.} In \S\ref{sec:PACKETS:3} with \(T=L\), on the retained set, for each fixed \(m\) there are constants \(B_m,C_m\) such that both correlations are bounded by \(C_m h^m L^{B_m}\) when \(h\le c_m L^{-B_m}\). The numbers depend on finitely many uniform smooth bounds of the rescaled charts and cutoffs. Only one impact is needed on any continuation.
\end{proposition}
\begin{proof}
We use the spectral theorem, the elastic initial-boundary value equation and finite Taylor and Gaussian estimates. Below \(t\ge0\) by evenness of cosine. In the fixed-horizon argument all constant bounds are uniform on the specified compact families. In the collar argument, a polynomial bound means a bound by \(C L^B\) with a finite exponent for each fixed jet order. A polynomial lower bound for a positive quantity means \(c L^{-B}\). We check these bounds in the constructions and collect them in \S\ref{sec:BEAMS:6}.

\subsection{Initial data and propagation on a straight segment}\label{sec:BEAMS:2}

Write \(\mathcal D=(h/\mathrm i)\nabla\). For the elastic wave equation \(u_{tt}+L_{\mathcal B}u=0\) in the interior we use scalar potentials. The gradient \(\mathcal D A\) of a scalar P wave and the curl \(\mathcal D\times(b A)\) of a scalar S wave, with \(b\) constant, are exact elastic waves. The intertwining identities also hold on residuals since the coefficients are constant.

We first describe a scalar construction. The scalar speed is \(c\), the sign is \(\sigma=\pm1\), and
\begin{equation}
\fitformula{.83}{
p(\eta)=\sigma c\sqrt{\eta\cdot\eta},\quad
 \Phi_t+p(\nabla\Phi)=0,\qquad
 U=e^{\mathrm i\Phi/h}\sum_{\ell\ge0}(h/\mathrm i)^\ell A_\ell .
}\tag{\thesection.B1}\label{eq:BEAMS:B1}
\end{equation}
The square root is continued from positive real length near a real carrier. The amplitudes and phase are Taylor jets in the space variables along a straight ray. The normalization factor \((\pi h)^{-3/4}\) will be understood on all the beams. At the initial center the spatial phase is
\(\Phi_0(y)=\xi\cdot(y-x)+\mathrm i|y-x|^2/2\).
After an impact we will again have real phase and gradient at the center and a complex symmetric spatial Hessian \(H\) with positive definite imaginary part.

To see why a focal point causes no singularity in the phase, we follow the spatial Hessian along one segment. Taking the initial time of the segment to be zero and measuring the variables at its starting center, we use the formal characteristic map
\[
F_t(y_0)=y_0+t\,p'(\nabla\Phi_0(y_0)),\qquad
 \Phi(t,F_t(y_0))=\Phi_0(y_0).
\]
The second equality follows from homogeneity of degree one. Differentiation verifies the eikonal equation since \(p''(\eta)\eta=0\). The central line is \(y_c(t)=y_c(0)+t\,p'(\zeta)\), with constant real momentum \(\zeta\). Along this line, with \(D=p''(\zeta)\) and \(J=I+t D H\), differentiation gives the spatial Hessian
\begin{equation}
\fitformula{.83}{
H(t)=H J^{-1}=(H^{-1}+tD)^{-1},\qquad
       \operatorname{Im}H(t)=J^{-*}(\operatorname{Im}H)J^{-1}.
}\tag{\thesection.B2}\label{eq:BEAMS:B2}
\end{equation}
In particular \(H\) is invertible and \(-\operatorname{Im}H^{-1}=H^{-*}(\operatorname{Im}H)H^{-1}>0\). Since \(D\) is real symmetric, this gives invertibility for all real \(t\), with no conjugate-point restriction. If \(H\) and \((\operatorname{Im}H)^{-1}\) are polynomially bounded and \(|t|\le 3L\), so are \(H(t),J,J^{-1}\) and \((\operatorname{Im}H(t))^{-1}\).

For example \(J^{-1}=H^{-1}H(t)\), and the inverse of a matrix with strictly negative imaginary part has norm bounded by the reciprocal lower bound on its negative imaginary part. All finite jets of the inverse characteristic map follow recursively by differentiating the inverse relation, using \(J^{-1}\) at each stage. The operations are on Taylor coefficients. No evaluation of a nonanalytic initial function at a complex point is needed.

With \(\Box_c=\partial_t^2-c^2\Delta\), insertion of \eqref{eq:BEAMS:B1} gives
\begin{equation}
\fitformula{.83}{
2\Phi_t(\partial_t+p'(\nabla\Phi)\cdot\nabla) A_\ell+
       (\Box_c\Phi)A_\ell=-\Box_c A_{\ell-1},\qquad A_{-1}=0.
}\tag{\thesection.B3}\label{eq:BEAMS:B3}
\end{equation}
Indeed \(\Box_c\Phi/(2\Phi_t)=\tfrac12\operatorname{div}p'(\nabla\Phi)\) by the eikonal equation. On characteristics multiply by the continuous root of \(\det dF_t\), starting at one, for the integrating factor of \eqref{eq:BEAMS:B3} divided by \(2\Phi_t\). This gives \(A_0(t,F_t)=A_0(0,\cdot)/\sqrt{\det dF_t}\). For each higher coefficient integrate the preceding right side times the integrating factor divided by \(2\Phi_t\), then divide by the factor.

The square root has bounded inverse up to polynomial losses by \eqref{eq:BEAMS:B2}, on any real segment. Its higher spatial derivatives in the initial variable require only inverse matrices and derivatives of \(F_t\), and the time integrations cost at most the segment length at each order. Mixed time derivatives follow from the same formulas. Hence all finite jet bounds remain polynomial, including those of the transport equations.

To match \(f\), take a vector \(Z\) with this initial oscillatory factor \(e^{\mathrm i\Phi_0/h}\), solving
\[
(\mathcal D\cdot\mathcal D) Z=f
\]
in formal amplitudes at the center. Successive coefficients are obtained by dividing by \(\nabla\Phi_0\cdot\nabla\Phi_0\), nonzero there. Give the P scalar potential the initial value \(\mathcal D\cdot Z\), and the vector of S potentials the initial value \(-\mathcal D\times Z\), using the three coordinate vectors as constant \(b\)'s. Then
\[
\mathcal D(\mathcal D\cdot Z)-\mathcal D\times(\mathcal D\times Z)
                       =(\mathcal D\cdot\mathcal D)Z .
\]
For each of these potentials propagate half of its initial data by each sign of \eqref{eq:BEAMS:B1}. The two local constructions are time reversals at the initial point, with identical initial amplitudes, so their time derivatives cancel there to all orders. This realizes both displacement \(f\) and velocity zero, with the quantitative truncation error specified in \S\ref{sec:BEAMS:4.2} and the final correlation test in \S\ref{sec:BEAMS:5}. No spatial projector with long tails at the wall has been applied to the initial data.

\subsection{Matching at an impact}\label{sec:BEAMS:3}

\subsubsection{Phase}\label{sec:BEAMS:3.1}

At a transverse impact \((t_i,Y(0))\) take local boundary coordinates \(z=(z_1,z_2)\), \(Y(z)\), and inward signed normal distance \(r\). The incoming phase supplies its full trace jet \(\psi(t,z)=\Phi_i(t,Y(z))\) at the impact. Its time derivative is \(-\sigma\omega\) and its spatial covector along the surface is the incident tangential projection. If \(v_i\) is the incoming velocity, the imaginary Hessian of this trace in \((t,z)\) is
\[
B_i^t\,\operatorname{Im}H_i\, B_i,\qquad B_i=[-v_i,\ Y_{z_1},\ Y_{z_2}].
\]
Indeed the Hessian in space-time on the ray is the pullback of the spatial Hessian by \((\delta t,\delta y)\mapsto\delta y-v_i\delta t\), and the term from the real gradient times the second derivative of \(Y\) is real. The matrix \(B_i\) is invertible by transversality. The imaginary Hessian is positive with polynomial lower bound under the collar hypotheses.

At the outgoing speed \(c_j\) prescribe the same trace jet and solve the eikonal equation for the inward derivative by
\begin{equation}
\Phi_r^2=c_j^{-2}\Phi_t^2-g_r^{ab}\Phi_{z_a}\Phi_{z_b},
\tag{\thesection.B4}\label{eq:BEAMS:B4}
\end{equation}
where \(g_r\) is the induced metric on the parallel surfaces. For a real root choose the sign with group velocity into the domain, and for an imaginary root take positive imaginary part. All these roots are nonzero on the regular chart. Equation \eqref{eq:BEAMS:B4} determines successive normal derivatives by division by \(2\Phi_r\). It gives finite jets also for the decaying solution and at negative temporal orientation. In the real case let \(o\) index the outgoing phase, write \(\zeta_i,\zeta_o\) for the spatial carriers and use the outgoing matrix \(B_o\). The spatial Hessian at time \(t_i\) is determined by
\begin{equation}
\fitformula{.83}{
B_o^t H_o B_o=B_i^t H_i B_i+
 \begin{pmatrix}0&0\\0&(\zeta_i-\zeta_o)\cdot Y_{zz}\end{pmatrix}.
}\tag{\thesection.B5}\label{eq:BEAMS:B5}
\end{equation}
It has positive imaginary part and both required bounds since \(B_o^{-1}\) costs only the inverse normal speed. Propagate the spatial jets with \S\ref{sec:BEAMS:2}. The spacetime jets agree with \eqref{eq:BEAMS:B4} at the impact by uniqueness of the jet recursion in time, using \(\Phi_t\ne0\).

For an evanescent root the phase is used only in an impact neighborhood. On its inward side, Taylor truncations of sufficiently high order satisfy
\begin{equation}
\operatorname{Im}\Phi\ge c L^{-C}
                   \big(|t-t_i|^2+|z|^2+r\big),\qquad r\ge0,
\tag{\thesection.B6}\label{eq:BEAMS:B6}
\end{equation}
on a neighborhood of polynomially bounded below radius. In the compact case the \(L\)-factors can be replaced by constants. This follows first at \(r=0\) from the trace Hessian, and then by positivity of the imaginary normal derivative on a sufficiently small chart. No propagating center continues on this branch.

\subsubsection{Boundary equations for all amplitudes}\label{sec:BEAMS:3.2}

To solve the three boundary equations we use one outgoing P potential and two outgoing S potentials. For the latter we choose real constant vectors \(b_1,b_2\) forming an orthonormal basis perpendicular to the central outgoing S momentum. The corresponding curls have independent transverse principal vectors, while the P potential has principal vector \(\nabla\Phi_P\) even when it is complex. After formally factoring out the common exponential on the wall, we use the displacement trace for clamping and the traction trace multiplied by \(h/(\mathrm i\mu)\) for the free problem.

At order \(\ell\) the principal boundary matrix acts on the three outgoing scalar amplitude traces. The system is recursive even as a jet identity in the boundary variables, since all terms with amplitude derivatives, including normal ones, involve only the lower orders already determined. At the central impact the matrix is exactly the outgoing block of the six-column solve in \S\ref{sec:CHANNELS:1} up to nonzero frequency factors and a change of transverse basis. The incoming right side is known, and linearity permits a separate solve for each incoming beam.

To estimate the inverse when both modes propagate, we use the absolute values of the sagittal determinants in these conventions, namely \(p^2+ab\) and \(H^2+4abp^2\). The SH factors have absolute values \(n_S\) and \(b n_S\). In the shear-only region put \(a=\pm\mathrm i|a|\) as required by the time sign in the real S columns, so the two terms of each sagittal determinant are real and purely imaginary. Equivalently at reversed time take the negative conjugate of the momenta with reversed tangential direction.

The determinants stay nonzero. On the collar chart \(|a|,b\ge c/L\). Near \(p=0\) use \(ab\) for displacement and \(H^2\) for traction, and away from zero use \(p^2\) and \(4|a|bp^2\), respectively. These give polynomial lower bounds. No continuously varying sagittal frame through \(p=0\) is needed because the curl basis is regular there. The lower bound holds also when \(H=0\), provided the roots are separated as required.

At the P threshold the traction determinant tends to \(n_S^4(1-2g)^2\). In the exceptional case \(g=1/2\) we have on either side
\[
H=2a^2,\qquad H^2+4abp^2=4n_P^2\sqrt{n_S^2-n_P^2}\,a+O(a^3).
\]
The linear zero is harmless on the retained set because \(b\) stays bounded below near that threshold and \(|a|\ge c/L\).

Inverting the boundary matrix determines the three trace jets of \(A_\ell\) uniquely. For each potential, \eqref{eq:BEAMS:B3} now determines all its normal derivatives at the impact since the normal coefficient before division is \(-2c_j^2\Phi_r\ne0\). Traverse the orders \(\ell=0,1,\ldots\). This proves the recursion and polynomial bounds. For propagating beams, propagate their resulting spatial jets by \S\ref{sec:BEAMS:2}, giving the same spacetime jets at the impact. For the decaying potential use its spacetime Taylor polynomial directly. This constructs an approximate reflected tree by recursion over the finitely many incoming paths. It permits coincident hits of different paths since the equation and the boundary rows are linear.

\subsection{From formal jets to a wave}\label{sec:BEAMS:4}

We spell out the error control. It is useful to separate the construction of the local fields from the estimate of their residuals.

Fix a desired exponent \(m\). In estimates of this section an error of order \(h^m\) permits a factor \(C_m L^{B_m}\) on the collar chart. All eventual bounds have this form, with finitely many fixed exponents. We use Taylor polynomials of degree \(J_0\) at the moving spatial center, depending smoothly on real time, and spacetime Taylor polynomials of degree \(J_0\) at each decaying impact. We retain amplitudes through order \(N_0\). Since we constructed the jets first to all orders, both truncation orders can be taken arbitrarily large. Each finite set of coefficients requires only finitely many higher derivatives of the earlier data, and no convergence of the ansatz is needed.

\subsubsection{Supports and endpoints}\label{sec:BEAMS:4.1}

For each real ray segment use a spatial tube about its center of sufficiently small radius, with smooth cutoff one on the concentric half-tube. Inside it \(\operatorname{Im}\Phi\ge c L^{-C}|y-y_c(t)|^2\), by \eqref{eq:BEAMS:B2}, Taylor's theorem and a choice of radius bounded below polynomially. Extend the segment a small time beyond a terminal hit and backwards before a starting hit, so its center is then outside the domain.

Cut off in time on these extensions, with the tube radius smaller than half the distance of the center to the domain on the support of the time-cutoff derivatives. This is possible by transversality and bounded curvature. At the original \(t=0\) use the common incident data, with no such time cutoff. For decaying waves use a spacetime cutoff in the neighborhood of \eqref{eq:BEAMS:B6}, equal to one on a smaller neighborhood. All cutoff derivatives have polynomial bounds of each fixed order.

The clearance available for the cutoffs depends on which of the two time intervals we consider. In the fixed compact family, transverse segments can be continued on a common small interval across each hit, and the interior subsegments have positive clearance away from their endpoints. The chosen horizon can be extended to cover nearby impacts, as in \S\ref{sec:PACKETS:2}. In the collar case every incoming segment with a hit before \(2L\) has normal speed at least \(c/L\), and the outgoing real beams have the same lower bound.

On each extended line the height over the graph has derivative of one sign of size at least \(c/L\), by the uniform normal variation and the chosen direction exclusions. Thus outside an impact interval of radius \(L^{-C_1}\) the distance from the wall is at least \(c L^{-C_1-1}\). For an approaching line without a hit through \(2L\) there is clearance on \([0,L]\) by the same estimate. A line moving away has the initial lower depth bound.

The clearance bounds determine how small the spatial tube must be once the time intervals have been fixed. We first choose the extension times and the trace chart neighborhoods small enough for Taylor positivity and disjointness from the other endpoints of the segment. We then choose a still smaller spatial tube radius using the bounds just proved. Wherever the support meets the boundary the beam now lies in the selected trace chart, and the time-cutoff derivatives have no support in the domain. The distance from the spatial cutoff transitions to the center has a polynomial lower bound. Thus all these choices cost only \textbf{powers} of \(L\), even for the near-glancing rays retained in \S\ref{sec:PACKETS:3}.

On the wall near a marked time the incoming and reflected propagating phases have imaginary part at least \(c L^{-C}|w|^2\), \(w=(t-t_i,z)\), by the trace Hessians. When different cutoffs are used there is a smaller neighborhood of polynomially bounded below radius where all are one. Outside it all surviving traces and each fixed number of their derivatives are negligible to arbitrary order, with polynomial losses. The analogous assertion for the decaying field follows from \eqref{eq:BEAMS:B6}.

\subsubsection{Equation and trace residuals}\label{sec:BEAMS:4.2}

For each fixed \(q\) use
\begin{equation}
\sup_{\rho\ge0}\rho^q \exp(-cL^{-C}\rho^2/h)
                 \le C_q L^{Cq/2} h^{q/2}.
\tag{\thesection.B7}\label{eq:BEAMS:B7}
\end{equation}
On truncated jets, taking any fixed \(k\) derivatives and multiplying by the Gaussian thus converts vanishing of order \(J_0-k\) in spatial deviation to an \(O(h^{(J_0-k)/2})\) bound. The same holds on the trace in \(w\) and in spacetime at an evanescent hit, since \eqref{eq:BEAMS:B6} dominates the square of the full deviation. Each derivative on the exponential costs at most another \(h^{-1}\) with polynomial factor. Terms on cutoff transitions are negligible to any chosen order by \eqref{eq:BEAMS:B7}, or by \(e^{-z}\le C_q z^{-q}\) with the lower bounds on the transition radii. The equality of phase jets on the wall controls even the exponentials, since
\[
|e^{\mathrm i\Phi/h}-e^{\mathrm i\Psi/h}|
 \le h^{-1}|\Phi-\Psi|\,e^{-\min(\operatorname{Im}\Phi,\operatorname{Im}\Psi)/h}.
\]

For example one may take \(N_0=m+30\) and \(J_0=4(m+30)\), increasing the \textbf{input} jet orders to construct these outputs. In the interior the eikonal and transport identities for retained coefficients use at most three derivatives of the scalar polynomials after the potential is differentiated. The final unsolved transport source has a factor at least \(h^{N_0}\) before the normalization and fixed differentiations.

On the wall take up to two further time or space derivatives of the residual. This uses at most four differentiations of the phases and amplitudes including the potential and traction. Differences of the exponentials can be estimated as above after the derivatives, losing at most one extra inverse power. Passing from scaled to ordinary traction costs one inverse power. Allowing for the factor \(h^{-3/4}\), the total bounds are covered, for \(0<h\le1\), by
\[
C L^B h^{-12}\big(h^{N_0}+h^{(J_0-8)/2}\big)
\]
plus arbitrarily small cutoff terms. These deliberately loose bounds follow term by term by counting the derivatives just indicated, using \eqref{eq:BEAMS:B3} before estimating the solved coefficients. The Taylor remainders here are those of finite smooth polynomials on the ray and of their compositions with the smooth boundary chart. Bounds use finite smooth seminorms. In particular no estimate of the modulus of convergence of a formal series is being used.

Denote the sum after applying the potential operators by \(u_{\mathrm{app}}\). Its initial displacement and time derivative differ from \(f,0\) by \(O(h^m)\) in \(L^2\), by the same calculation and Taylor's theorem applied to \(\chi\). The Gaussian tails beyond the initial tube obey \eqref{eq:BEAMS:B7}. Its wave residual is \(O(h^m)\) in \(L^2\) uniformly in time. Its actual boundary residual and its derivatives through order two are \(O(h^m)\) in the respective charts. The support volumes needed for these estimates are at most polynomial. All statements are for the indicated time interval beginning at zero.

\subsubsection{Energy estimate including the boundary residual}\label{sec:BEAMS:4.3}

Lift the displacement residual \(g\) by \(\zeta(r)g(t,z)\), where \(\zeta\) is a compactly supported cutoff equal to one near zero in inward normal distance. For an ordinary traction residual \(g\), lift by
\[
- r\zeta(r)\,[\mu I+(\lambda+\mu)\nu\nu^t]^{-1}g(t,z).
\]
Indeed the second lift is zero on the wall, has zero tangential derivatives there and realizes the given outward traction. After a partition on the traces if necessary, all these extensions can be made in uniformly smooth collars, or in polynomially small subcharts with polynomial cutoff bounds. Their initial \(L^2\) data and wave residuals have the same smallness as above by the two-derivative bounds. After subtraction of the lift the difference from the exact cosine solution has homogeneous boundary data. The estimate for a solution \(v\) with homogeneous boundary data and forcing \(F\) is
\[
\|v(t)\|_2\le \|v(0)\|_2+t\|v_t(0)\|_2+
                         \int_0^t(t-s)\|F(s)\|_2\,ds,
\]
by nonnegativity of the self-adjoint elastic realization and the scalar sine bound. It applies also in the zero eigenspace of the free problem. Adding back the lift proves that \(u_{\mathrm{app}}\) approximates \(\cos(tP)f\) in \(L^2\) to the prescribed order. The argument on free space is just the incident construction.

\subsection{Testing at the initial packet}\label{sec:BEAMS:5}

The evanescent terms have no overlap of their small supports with the interior packet center. Their pairing is negligible by the Gaussian tail bound. On any real segment for \(t_*\le t\le T\), the current phase center and spatial momentum are separated from the initial pair. In the compact case this is a fixed separation. In the collar case it is bounded below polynomially by \S\ref{sec:PACKETS:3}. On a small overlap neighborhood, if the spatial centers are separated, the two Gaussian factors give the estimate directly.

Otherwise a component of the real momentum difference is bounded below. Restrict to the part within a sufficiently small neighborhood of \emph{both} centers and discard the other part by \eqref{eq:BEAMS:B7}. The radius can be taken polynomially bounded below by the gradient and Hessian bounds. On the retained part the component of \(\nabla_y(\Phi(t,y)-\xi\cdot(y-x)+\mathrm i|y-x|^2/2)\) has nonzero real part bounded away from zero by a polynomial lower bound.

Integrate by parts in that coordinate with \(h/\mathrm i\) times the inverse complex phase derivative. Each integration gains \(h\) with at most polynomial losses. No boundary term occurs since \(\chi\) is supported in the interior. The exponential is bounded by one even after the derivatives are moved off it. Arbitrarily many fixed integrations overcome the normalization of the two Gaussians. For the free waves the center moves by at least \(t_* c_S\). This proves the stated correlations.

\subsection{Quantifiers in the uniform bound}\label{sec:BEAMS:6}

Only one impact per incoming branch occurs on the collar time interval. For each fixed \(m\) the following list accounts for all time and geometry dependence.

\begin{itemize}
\item The initial annulus is compact with positive inner radius, and the initial \(K\), smooth seminorms and distance bounds are uniform.
\item Straight segments of length in time at most \(3L\) use characteristic derivatives, matrix inverses controlled by \eqref{eq:BEAMS:B2}, and finitely many integrations of polynomially bounded functions. They cost powers of \(L\). In particular no Grönwall estimate with exponential growth in \(L\) is used.
\item Boundary jet recursions divide by the nonzero normal roots, by time frequency, and by the displacement or traction determinant only. The inverse normal speeds in \eqref{eq:BEAMS:B5}, trace lower bounds, evanescent decay in \eqref{eq:BEAMS:B6}, tube sizes, wall clearance and phase separation all have the stated polynomial estimates.
\item The cutoff estimates, lift, energy estimate to time \(L\), and integration by parts require only a finite number of additional derivatives for any specified order. The number of parallel potentials and outgoing beams is bounded independently of \(L\).
\end{itemize}

Taking a maximum of the finitely many resulting exponents (and increasing the constant) proves the collar assertion of \S\ref{sec:BEAMS:1}. In the compact fixed-horizon family the same argument applies inductively over a bounded number of impacts, with constants depending on the family and the horizon. This proves both estimates needed in \S\ref{sec:PACKETS}. The calculation does not require a uniform time bound on the trees of all initial points, nor any regularity assertion for a beam hitting a threshold.
\end{proof}

\clearpage
\section{The sharp projector and the static half-space coefficients}\label{sec:COLLAR}
The packet estimates leave a layer of bounded depth in the dilated coordinates. At each fixed \(M\) we compare the full sharp projector there with its half-space counterpart. This completes the argument for existence of the sharp limit. To identify its value we then use a heat integral, for which the only half-space data needed are the static displacement and traction maps.
\subsection{Flattening the boundary}\label{sec:COLLAR:1}

Let \(A_R\) denote the squared-frequency operator in the domain scaled by \(R\) about a point of \(Y\), in orthogonal coordinates with the third axis inward. Let \(A_+\) denote the same operator on the upper half-space. Write \(e_R(s),e_+(s)\) for the traces of their projection diagonals at \((0,0,s)\) with squared frequencies in \([0,1]\).

\begin{lemma}[Convergence of the full sharp projector]\label{lem:projector}
For each \(M<\infty\) \(e_R(s)\to e_+(s)\) uniformly at the wall point and for \(0<s\le 2M\).
\end{lemma}
\begin{proof}

All kernel bounds used below hold to the closure from the interior. The \(H^2\) estimate and two-resolvent factorization in \S\ref{sec:SPECTRUM:1} give a common bound and Hölder exponent \(1/4\) in both variables for projections through squared frequency at most two.

A larger chart reduces the error from differentiating the cutoff but increases the error in flattening the boundary. We balance the two by taking \(B=R^{1/2}\). In a ball of radius \(B\) we flatten the boundary by the volume-preserving shear \(\Phi(z',s)=(z',s+\varphi_R(z'))\) with \(\varphi_R(0)=0,\ \nabla\varphi_R(0)=0,\ |\nabla\varphi_R|\le C B/R\). Here and below we may decrease fixed fractions of the radius to stay in the chart. We leave the Cartesian vector components unchanged under the shear. Let \(J\) denote transport from the half-space by this chart, with zero extension for data compactly supported in the chart. For \(f\) supported in the ball of radius \(B/8\), \(-1\le x\le2,\ 0<\eta\le1,\ z=x+\mathrm i\eta\), we have
\begin{equation}
\fitformula{.83}{
\left|\langle(A_R-z)^{-1}J f,J f\rangle-
          \langle(A_+-z)^{-1} f,f\rangle\right|
         \le C R^{-1/2}\eta^{-2}\|f\|_2^2 .
}\tag{\thesection.C20}\label{eq:COLLAR:C20}
\end{equation}
Indeed the form norm after adding one is uniformly equivalent to \(H^1\) on the form domain by the scaled Korn estimate, in either problem. The resolvent from the dual of that domain into it is bounded by \(C/\eta\), by the spectral theorem applied to \((1+\lambda)/(\lambda-z)\). Let \(u=(A_+-z)^{-1} f\) and choose a smooth cutoff \(\chi\) equal to one on the ball of radius \(B/4\) and zero beyond \(B/2\), with derivative \(O(B^{-1})\). We can then insert \(J(\chi u)\) in the other variational equation, since both form domains allow these operations. The gradient changes by a matrix within \(C B/R\) of the identity. The two terms from moving the cutoff to the test function involve just one cutoff derivative. Thus the norm of the residual in the dual domain is at most
\[
C(B/R+B^{-1})\|u\|_{H^1}.
\]
Indeed we compare the two strain forms using the pulled-back test function multiplied by \(\chi\), which has the required support and trace. The mass terms agree by unit Jacobian. Applying the other resolvent and testing against \(J f\) proves \eqref{eq:COLLAR:C20}. No boundary condition has to be differentiated through the shear.

For \(b\) close to one put
\[
F_b(\lambda)=\pi^{-1}\int_{-1}^{b}
               \frac{\eta\,dx}{(\lambda-x)^2+\eta^2}.
\]
On \(\lambda\ge0\), the characteristic function of \([0,1]\) is between \(F_{1-\gamma}-C\eta/\gamma\) and \(F_{1+\gamma}+C\eta/\gamma\) for \(0<\gamma<1/4\), by the two tails of the Poisson kernel. Conversely the projections at \(1\pm2\gamma\) bound the two smooth cutoffs on the outside with the same loss. Applying \eqref{eq:COLLAR:C20} to the imaginary parts thus places the \(A_R\) projection form between the two \(A_+\) projection forms with error at most
\[
C(R^{-1/2}\eta^{-2}+\eta/\gamma)\|f\|^2 .
\]

\subsection{Removing the smoothing}\label{sec:COLLAR:2}

Use a nonnegative average of integral one over the intersection of the half-space with a ball of radius \(\rho\) about \((0,0,s)\), in each coordinate component. Its squared norm costs at most \(C\rho^{-3}\). The kernel bound gives an error at most \(C\rho^{1/4}\) on replacing the averages by the diagonals, since the chart fixes the center and has bounded differential. By dilation the half-space diagonal through squared frequency \(b\) is \(b^{3/2}e_+(\sqrt b\,s)\). Moving the endpoint by \(2\gamma\) therefore costs at most \(C_M\gamma^{1/4}\). Altogether the absolute difference is bounded by
\[
C_M\left(\rho^{1/4}+\gamma^{1/4}
        +\rho^{-3}(R^{-1/2}\eta^{-2}+\eta/\gamma)\right).
\]
Send \(R\) to infinity first, then \(\eta\) to zero, followed by \(\gamma\) and \(\rho\). This proves the stated uniform convergence and justifies integration with the cutoff in \S\ref{sec:PACKETS:4}, including the free surface state.
\end{proof}

\subsection{Identification of the boundary coefficients}\label{sec:SPECTRUM}
The sharp limit was proved up to its value in \S\ref{sec:PACKETS:4}. In dimension three the radial tangential measure is a constant multiple of \(d(p^2)\). After subtracting a reflection problem this makes the boundary heat coefficient a zero-energy resolvent trace. We give the details, including the freezing of the wall.

\subsection{Freezing for the heat trace}\label{sec:SPECTRUM:1}

Let \(H_D,H_F\) denote the matrix heat kernels and \(H_0\) the full-space kernel. At \(t=h^2\), dilation by \(h^{-1}\) about \(y\in Y\) changes the heat kernel by \(h^{-3}\) and reduces the time to one. The rescaled operator and boundary condition have the same Lamé parameters. At a fixed inward depth \(r>0\) on this scale, the diagonal tends to the diagonal of the tangent half-space. At points of rescaled boundary distance \(r\ge1\) its difference from the free diagonal is bounded by \(C\exp(-c r^2)\).

For both assertions we need bounds uniform under dilation. The ordinary elliptic \(H^2\) estimate for the complementing homogeneous problem, Korn's second inequality and the Sobolev embedding on smooth charts have uniform constants on the expanded domains for \(0<h\le1\). In the second derivative estimate on the fixed domain the lower term after scaling is \(Ch^2\|u\|\), the gradient estimate follows from the strain bound with lower term \(Ch\|u\|\), and boundary charts of a fixed small radius have uniformly bounded graph and extension constants after expansion. Consequently
\((1+L)^{-1}:L^2\to C^{0,\alpha}\)
is uniformly bounded locally up to the wall for \(0<\alpha<1/2\). In particular the kernel of a spectral multiplier \(m(L)\) is locally bounded and equicontinuous under a uniform bound on \(\sup_{s\ge0}(1+s)^2|m(s)|\). Indeed, factoring the multiplier between two resolvents allows us to use the norm and Hölder bounds on point evaluations. These arguments apply on the half-space by the same local estimates.

To see convergence, act on \(L^2(\mathbb R^3)\) by restriction, the rescaled resolvent at \(-1\), and extension by zero. Both the solutions and their interior gradients extended separately by zero are weakly precompact in \(L^2\). A limit vanishes outside the half-space and the gradients agree with the weak gradients in its interior. In the clamped case the limit extends in \(H^1\) by zero. Test the variational equation by smooth functions supported inside the limit half-space in the clamped case and by restrictions of arbitrary smooth compactly supported ambient functions in the free case.

Graph convergence gives the limiting weak problem and density gives uniqueness. Lower semicontinuity for the positive strain form, together with the energy identity against the solution, yields convergence of the \(L^2\) norms and hence strong convergence. Continuous functional calculus on \([0,1]\) for the function \(x\mapsto\exp(1-1/x)\), taken as zero at zero, now gives strong heat convergence. The kernel bounds upgrade distributional convergence to local uniform convergence in the open half-space.

For the off-wall estimate, write \(e^{-L}\) by the Gaussian cosine integral. With an even smooth time cutoff supported in \(|s|<r/(2c_P)\) and equal to one on half this interval, the localized and free kernels of the cutoff part agree near the point. This is the interior domain of dependence of the constant-coefficient elastic wave equation, equivalently the full-space solution up to the first contact of its support with the wall. Integrating the remaining Gaussian four times by parts gives \(\sup_{\lambda\ge0}(1+\lambda)^2|m_{\mathrm{tail}}(\lambda)|\le C e^{-c r^2}\). The uniform evaluation estimate proves the assertion.

Subtract the free diagonal and integrate in a fixed tubular collar with normal distance \(hr\), using dominated convergence. Outside the collar the exponentially small bound suffices. The coefficient of \(t^{-1}\) per unit area is thus
\begin{equation}
b_{\mathcal B}^{\mathrm{heat}}
   =\int_0^\infty\operatorname{tr}\big[H_{\mathcal B,+}(1;r,r)-H_0(1;0)\big]\,dr .
\tag{\thesection.S4}\label{eq:SPECTRUM:S4}
\end{equation}
The half-space diagonal includes tangential Fourier inversion. The free diagonal trace is \((n_P^3+2n_S^3)/(4\pi)^{3/2}\) at time one. Integrating a count \(A R^3+B R^2+o(R^2)\) against \(2tR e^{-tR^2}dR\) gives \(A\Gamma(5/2)t^{-3/2}+B t^{-1}+o(t^{-1})\), including any finite zero eigenspace. In particular there is no gamma factor to divide out of \eqref{eq:SPECTRUM:S4}.

\subsection{Reduction to one static mode}\label{sec:SPECTRUM:2}

Let \(M\) impose zero normal displacement and zero tangential traction. Its kernel is obtained by even extension of tangential components and odd extension of the normal one, since the whole-space operator intertwines the spatial and vector reflections. In \eqref{eq:SPECTRUM:S4} the image contribution is
\[
\fitformula{.98}{
\int_0^\infty \operatorname{tr}\big[H_0(1;2r\nu)(I-2\nu\nu^t)\big]\,dr
  =\frac14\int_{\nu^\perp} e^{-c_P^2|\eta|^2}\frac{d\eta}{(2\pi)^2}
  =\frac{g}{16\pi\mu}.
}
\]
Indeed the integrand is even and the two shear polarizations at zero normal momentum have opposite parity. Reversing all parities gives the auxiliary problem \(V\) with coefficient \(-g/(16\pi\mu)\).

Let \(A_B\) be the half-line operator with tangential momentum of length one and shear modulus divided out, for \(B=D,F,M,V\). At length \(p>0\) the operator is unitarily equivalent to \(\mu p^2 A_B\), up to rotation. Each \(A_B\) is nonnegative and has a strict spectral gap. For \(D\) use the Fourier lower bound after zero extension, and for \(M,V\) use parity. For \(F\), the difference of resolvents at \(-1\) from \(D\) has rank at most three by the decaying homogeneous solutions. The essential spectrum therefore has the same lower edge, and a zero eigenfunction would have zero strain. At tangential frequency one this forces the field to vanish.

For any two choices \(B,C\) the resolvent difference has rank at most three off the spectra. Integrate on rays from a common point strictly between zero and the spectral gap, with arguments \(\pm\theta,\ 0<\theta<\pi/2\), surrounding the positive spectral half-line. The trace norm of the resolvent difference there is bounded by \(C_\theta/(1+|z|)\) from the two operator norms. The heat difference consequently has trace norm \(O(1+|\log u|)\) at small positive time \(u\) and \(O(e^{-cu})\) for \(u\ge1\). Its integral is \(A_B^{-1}-A_C^{-1}\) in trace norm, by the ordinary Laplace formula. Thus
\begin{equation}
\fitformula{.83}{
b_B^{\mathrm{heat}}-b_C^{\mathrm{heat}}
  =\frac1{4\pi\mu}\int_0^\infty
        \operatorname{Tr}(e^{-uA_B}-e^{-uA_C})\,du
  =\frac1{4\pi\mu}\operatorname{Tr}(A_B^{-1}-A_C^{-1}).
}\tag{\thesection.S5}\label{eq:SPECTRUM:S5}
\end{equation}
For clarity, first integrate over a finite normal interval in \eqref{eq:SPECTRUM:S4}, use tangential Fourier inversion there, and let the interval increase. After the unitary normal dilation, the interval projections tend strongly to one at each \(p>0\). The preceding trace-norm bound with \(u=\mu p^2\) dominates the integral against \(p\,dp/(2\pi)\). This justifies the interchange even for the surface eigenvalue.

\subsection{Direct static lift}\label{sec:SPECTRUM:3}

Take depth \(r>0\), outward normal derivative \(-\partial_r\), tangential derivative \(\mathrm i\) and the ordering of \S\ref{sec:CHANNELS:1}. The static Dirichlet solution \(Yf\) of boundary value \(f\in\mathbb C^3\) and its outward traction \(Zf\) in the normalization of \(A_B\) are
\begin{equation}
\fitformula{.83}{
\begin{aligned}
 Y(r)&=e^{-r}\left[I+\frac{g-1}{g+1}r
            \begin{pmatrix}1&-\mathrm i&0\\-\mathrm i&-1&0\\0&0&0\end{pmatrix}\right],\\
 Z&=\frac1{1+g}\begin{pmatrix}2&2\mathrm i g&0\\-2\mathrm i g&2&0\\0&0&1+g\end{pmatrix},\\
 B_0=Y^*Y&=\int_0^\infty Y(r)^*Y(r)\,dr
   =\frac1{2(1+g)^2}\begin{pmatrix}
   3g^2+1&-\mathrm i(g-1)^2&0\\
   \mathrm i(g-1)^2&g^2+3&0\\0&0&(1+g)^2\end{pmatrix}.
 \end{aligned}
}\tag{\thesection.S6}\label{eq:SPECTRUM:S6}
\end{equation}
These follow by differentiating with divergence \(\mathrm i u_1-\partial_r u_2\), \(\lambda/\mu=1/g-2\), and integrating \(r^j e^{-2r}\). In particular \(Z\) is positive definite. The linear term in \(r\) is necessary because the two decaying exponents coincide at zero.

If the allowed trace subspace is \(E\) and traction vanishes on \(E\), the form domain splits as the zero-trace space plus \(Y E\), orthogonally for the strain form. Restricting \(Y,Z,B_0\) to the indicated columns or principal blocks gives
\[
\fitformula{.98}{
A_E^{-1}-A_D^{-1}=Y_E Z_E^{-1}Y_E^*,\qquad
     G_E:=\operatorname{Tr}(A_E^{-1}-A_D^{-1})=\operatorname{tr}(Z_E^{-1}B_{0,E}).
}
\]
Indeed test the inhomogeneous equation separately on the two summands. For \(M,V,F\) the index sets are \(\{1,3\},\{2\},\{1,2,3\}\), giving
\[
\fitformula{.98}{
G_M=\frac{3g^2+2g+3}{4(1+g)},\qquad
    G_V=\frac{g^2+3}{4(1+g)},\qquad
    G_F=\frac{3-g}{2(1-g^2)}.
}
\]
Equations \eqref{eq:SPECTRUM:S4}--\eqref{eq:SPECTRUM:S5} yield
\[
16\pi\mu b_D=g-4G_M=-g-4G_V,\qquad
 16\pi\mu b_F=16\pi\mu b_D+4G_F.
\]
These are precisely the coefficients in Theorem~\ref{thm:weyl}. The free gap used in \eqref{eq:SPECTRUM:S5} lies below the positive surface eigenvalue, which is included in the inverse.

\subsection{Determinant cross-check}\label{sec:SPECTRUM:4}
Use the decaying columns of \S\ref{sec:CHANNELS:1} at \(p=1\), \(a=\mathrm i\sqrt{1-gt},\ b=\mathrm i\sqrt{1-t}\), \(H=t-2\) and unit SH displacement. Up to constant traction factors the ordered determinants \(d_B(t)\) are
\[
D=-(1+ab),\quad F=b((2-t)^2+4ab),\quad M=-abt,\quad V=bt .
\]
Cancel the common frame zero at \(t=0\) in every ratio. For \(t<0\), decaying frame \(U\), boundary rows \(C_B\) and \(R_B=(A_B-t)^{-1}\), boundary correction and differentiation give
\[
R_B-R_C=-U(C_BU)^{-1}C_B R_C,\qquad
 R_C U=U'-U(C_CU)^{-1}C_C U'.
\]
Cycling the finite-rank trace gives \(-\partial_t\log(d_B/d_C)\). Continuity at zero and expansion to second order recover \eqref{eq:SPECTRUM:S5} for both parity references \(M,V\).
\subsection{Completion of the proof of Theorem 2}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:weyl}]
By Theorem~\ref{thm:geometry} and the suspension argument of \S\ref{sec:NULLITY:2}, a compact regular family of histories missing its initial phase point can be chosen up to a set of arbitrarily small measure at every fixed horizon. The wave estimates of \S\ref{sec:BEAMS} therefore apply in the positive comparison of \S\ref{sec:PACKETS:1}. The order of limits in the interior is important. We first let the frequency tend to infinity, then let the exceptional measure decrease to zero, and finally let the horizon tend to infinity. This gives an error \(o(R^2)\) on every fixed compact interior region.

By \eqref{eq:PACKETS:P6}, after normalization by \(R^2\) and passage to the upper limit, the intermediate shells contribute at most \(C(\varepsilon^{a_0}+M^{-a_0})\). The layer at depth \(M/R\) has the limit \(C(M)\) described in \S\ref{sec:COLLAR}. Shrinking \(\varepsilon\) and then sending \(M\) to infinity gives a single limit for the normalized difference, by \S\ref{sec:PACKETS:4}. With existence of this sharp limit established, the heat integral in \S\ref{sec:SPECTRUM:1} identifies its value as \(|Y|b_{\mathcal B}\). The static lifts of \S\ref{sec:SPECTRUM:3} then give \eqref{eq:coeff}. This proves \eqref{eq:weyl} for each of the two boundary conditions.
\end{proof}

\begin{corollary}[Spatially weighted count]\label{cor:weighted}
Let \(w\in C^\infty(\overline\Omega;\mathbb C)\) and let \(u_k\) be an orthonormal eigenbasis for \(L_{\mathcal B}\), with eigenvalues \(\lambda_k\). With \(a=(n_P^3+2n_S^3)/(6\pi^2)\),
\[
 \sum_{\lambda_k\le R^2}\int_\Omega w\,|u_k|^2\,dX
  =aR^3\int_\Omega w\,dX+b_{\mathcal B}R^2\int_Y w\,dS+o(R^2).
\]
\end{corollary}
\begin{proof}
By linearity and \(4v=(v+1)^2-(v-1)^2\) for real \(v\), it suffices to treat \(w=\psi^2\) with \(\psi\) real. Multiplying each interior and middle-shell cutoff by \(\psi\) preserves the uniform smooth bounds in the corresponding coordinates. Thus the interior error is still \(o_\varepsilon(R^2)\) and \eqref{eq:PACKETS:P6} still holds with a constant depending on \(\psi\). In the first layer, for fixed \(M\), the rescaled weight converges uniformly to its boundary value. By Lemma~\ref{lem:projector} the normalized difference there tends to
\[
 \int_Y w\,dS\int_0^{2M}\theta(s/M)(e_{+,\mathcal B}(s)-a)\,ds .
\]
The second integral tends to \(b_{\mathcal B}\) by the unweighted calculation in \S\ref{sec:PACKETS:4} and Theorem~\ref{thm:weyl}. Letting \(\varepsilon\) decrease to zero and then \(M\) increase to infinity gives the claim.
\end{proof}
\subsection*{Verification}
The companion \texttt{verify.py} reports 49 finite checks. They include symbolic identities for elastic columns, flux, the Rayleigh polynomial, static impedance and both parity references. The geometric checks include local chord and fold expansions, cubic and quartic signs, cone momenta and phase identities, the split example and the fifth-order obstruction. Further tests cover seven confocal pencils with 28 root choices, group examples in degrees three through seven, residual traces, formal root expansions with seven odd cusps, potential identities and 24 signed Gaussian propagation examples. Some auxiliary identities are independent checks on coordinates.

The common-line argument, reconstruction over arbitrary jet fields, induction at every length, classification at arbitrary degree, valuation and orbit arguments, uniform packet bounds, projector convergence and the sharp remainder are proved analytically. The finite checks do not certify these assertions or compute the bounds \(J_m\) in Corollary~\ref{cor:jetbound}.
\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}